\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem,booktabs,longtable,array}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,pdftitle={Bistable porous medium equations},pdfauthor={}}
\usepackage{fancyhdr}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\loc}{\mathrm{loc}}
\newcommand{\esssup}{\operatorname*{ess\,sup}}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\allowdisplaybreaks[2]

\begin{document}
\title{Bistable porous medium equations:\\stationary solutions and critical thresholds}
\author{}
\title{Stationary solutions and critical thresholds for bistable porous medium equations}
\author{Yuanyang Hu\\[0.5em]
	\small School of Mathematics and Statistics, Henan University\\
	\small Kaifeng 475004, China}
\date{}
\maketitle
\begin{abstract}
We study stationary solutions and threshold phenomena for porous medium equations with bistable reaction in several space dimensions. We describe the zero sets and limits at infinity of bounded nonnegative radial stationary solutions. An integral involving the reaction determines whether decaying radial stationary solutions have compact support. Classical elliptic existence, compact support and symmetry results provide the description of decaying stationary solutions. We also construct families of radial solutions vanishing at the origin. We then consider continuously ordered families of compactly supported initial functions. Two parameters separate uniform vanishing from invasion, and solutions at intermediate parameters approach compact connected sets of decaying stationary solutions. When the stationary integral diverges, the two parameters coincide. When it is finite, we give conditions ensuring a single threshold and construct families with prescribed transition intervals. For radial initial functions, every solution vanishes uniformly, invades, or converges uniformly to one decaying stationary solution. We also study critical amplitudes and the dependence of the critical ball radius on the initial height.
\end{abstract}
\tableofcontents
\section{Introduction and main results}\label{sec:introduction}
How do the stationary solutions of a bistable porous medium equation determine the transition between vanishing and invasion? We study
\begin{equation}\label{eq:model}
 u_t=\Delta(u^m)+f(u)\quad\text{in }\R^n\times(0,\infty),\qquad u(\cdot,0)=u_0,
\end{equation}
where $n\ge2$, $m>1$, and $u_0$ is nonnegative, bounded and compactly supported. The evolution results use $f\in\Lip_{\loc}([0,\infty))$. Each stationary result states its reaction regularity explicitly. Vanishing means uniform convergence to zero as $t\to\infty$, and invasion means local uniform convergence to one. We identify measurable initial functions up to equality almost everywhere; thus $u_0\ne0$ means $\|u_0\|_{L^1(\R^n)}>0$. We use the energy weak solution defined in Section~\ref{sec:weak} and its continuous representative for positive times.

Lou and Zhou \cite{LouZhou2026} studied convergence and thresholds for the one-dimensional porous medium equation with reaction. Their bistable analysis relates stationary solutions to the large-time behaviour of solutions from compactly supported initial functions. Here we first describe the stationary solutions in several dimensions and then use their order and support properties to study parameter-dependent initial functions. Compact stationary solutions may have several disjoint positive components. The integral at zero distinguishes the case in which such components occur from the case in which every nonzero stationary solution is positive.

The elliptic equation for $U^m$ connects this question with the existence theory of Berestycki and Lions \cite{BerestyckiLions1983}, the compact-support criteria of Gazzola, Serrin and Tang \cite{GazzolaSerrinTang2000}, and the local symmetry theorem of Brock and Tak\'a\v c \cite{BrockTakac2019}. For equations with linear diffusion, convergence and thresholds were studied by Zlato\v s \cite{Zlatos2006}, Du and Matano \cite{DuMatano2010}, Pol\'a\v cik \cite{Polacik2011}, and Muratov and Zhong \cite{MuratovZhong2017}. The weak-solution and regularity results used below are drawn from Sacks \cite{Sacks1983}, DiBenedetto and Friedman \cite{DiBenedettoFriedman1985}, and V\'azquez \cite{Vazquez2006,Vazquez2007}.

For $r>0$ and $x_0\in\R^n$, let $B_r(x_0)=\{x:|x-x_0|<r\}$ and $B_r=B_r(0)$. The symbol $\supp$ denotes closed support for continuous functions and essential support for measurable functions. We write $\|v\|_p=\|v\|_{L^p(\R^n)}$ for $1\le p\le\infty$. Local uniform convergence means uniform convergence on every compact subset of $\R^n$. A radial function is radial about the origin unless a different centre is specified.
\subsection{Stationary solutions}

For bistable reactions, we assume
\begin{equation}\label{intro:bistable}
 \begin{gathered}
 0<a<1,\qquad f(0)=f(a)=f(1)=0,\\
 f<0\text{ on }(0,a),\qquad f>0\text{ on }(a,1),\qquad
 f<0\text{ on }(1,\infty),\\
 F(s)=m\int_0^s r^{m-1}f(r)\,dr,\qquad F(1)>0.
 \end{gathered}
\end{equation}
In Theorems~\ref{intro:radial-stationary-bistable} and \ref{intro:origin-stationary-family}, the reaction is locally Lipschitz on $[0,\infty)$. Theorems and corollaries concerning continuous reactions specify that regularity separately.
The following integral determines whether a decaying radial stationary
function has compact support:
\begin{equation}\label{intro:finite-integral}
 \int_0^{\delta^m}\frac{dz}{\sqrt{-2F(z^{1/m})}}<\infty
       \quad\text{for some }\delta\in(0,a).
\end{equation}
The denominator is positive by the bistable signs. The integral measures the width of a stationary one-dimensional absorption profile decreasing from $\delta$ to zero with zero flux derivative at its endpoint.
It is finite, for example, if $f(s)\le-C_1s^\nu$ near zero for
some $C_1>0$ and $1\le\nu<m$. It is also finite for
$f(s)\sim-C_1s^m(\log(1/s))^\gamma$ with $\gamma>2$.
Lemma~\ref{ener:integral-examples} verifies these two integral calculations. The existence of a nonzero radial decaying stationary solution and the criterion distinguishing compact support from positivity are consequences of Gazzola, Serrin, and Tang \cite[Theorem~1(i)]{GazzolaSerrinTang2000}, applied to $g(z)=f(z^{1/m})$ with elliptic exponent two. Proposition~\ref{rstat:ground-existence} verifies the source hypotheses. Theorem~\ref{intnec:characterization} also records a direct proof of the equivalence between \eqref{intro:finite-integral} and the existence of a nonzero compactly supported radial nonincreasing stationary solution.

For a nonnegative function $v$ with
$v^m\in H^1_{\loc}(\R^n)$,
$\nabla v^m\in L^2(\R^n)$ and $F(v)\in L^1(\R^n)$, define
\begin{equation}\label{eq:conv:energy}
 \mathcal E(v)=\int_{\R^n}
       \left(\frac12|\nabla v^m|^2-F(v)\right)\,dx.
\end{equation}

For this subsection, let $n\ge2$ and $m>1$.
A bounded nonnegative stationary function $U$ satisfies
\begin{equation}\label{intro:stationary-class}
 U^m\in H^1_{\loc}(\R^n),\qquad
 \Delta(U^m)+f(U)=0\quad\text{in distributions on }\R^n.
\end{equation}
We use the continuous representative supplied by elliptic regularity
and write $W=U^m$. We also set $g(z)=f(z^{1/m})$ and $G(z)=\int_0^z g(s)\,ds=F(z^{1/m})$ for $z\ge0$. If $U$ is radial, we use the same symbols
$U(r)$ and $W(r)$ for its radial profiles and set
\begin{equation}\label{intro:stationary-positive-radii}
 P_U=\{r\ge0:U(r)>0\}.
\end{equation}
All radial limits below are taken as $r\to\infty$; spatial limits for functions on $\R^n$ are taken as $|x|\to\infty$.

For a bistable reaction satisfying \eqref{intro:bistable}, let
$b\in(a,1)$ be the unique number with $F(b)=0$.

The existence of a radial decaying solution and its compact-support criterion are supplied by \cite[Theorem~1(i)]{GazzolaSerrinTang2000}. We include these assertions in the following classification so that the possible limits and zero sets are stated together.

\begin{theorem}\label{intro:radial-stationary-bistable}
Let $n\ge2$, $m>1$, and $f\in\Lip_{\loc}([0,\infty))$ satisfy \eqref{intro:bistable}. Every bounded nonnegative radial weak stationary solution $U$ of \eqref{intro:stationary-class} is one of the constants $0,a,1$, or belongs
to one of the following two classes.
\begin{enumerate}
\item The function tends to zero. Its central value lies in
$(b,1)$, and it is strictly decreasing throughout its positive
radii. Its set $P_U$ is $[0,R)$ for some
$R\in(0,\infty]$, with zero continuation when $R<\infty$.
The radius $R$ is finite precisely when
\eqref{intro:finite-integral} holds.
\item The function tends to $a$, and $W'(r)\to0$ as
$r\to\infty$. Its set $P_U$ is one of
\begin{equation}\label{intro:stationary-bistable-positive-sets}
 \begin{gathered}
 [0,\infty),\qquad (R,\infty)\text{ with }R\ge0,\\
 [0,R_0)\cup(R_1,\infty)
       \text{ with }0<R_0\le R_1<\infty.
 \end{gathered}
\end{equation}
There is $r_1>0$ such that $U$ either decreases strictly to $a$ on $[r_1,\infty)$, increases strictly to $a$ on that interval, or crosses $a$ infinitely often as $r\to\infty$. If $n=2$, every function in this second class crosses $a$ infinitely often.
On an oscillatory tail, consecutive crossings are separated by
exactly one extremum; the upper extrema decrease to $a$ and
the lower extrema increase to $a$.
\end{enumerate}
There is at least one function in the first class. For each
$q\in(0,b]$ with $q\ne a$, there is exactly one bounded positive
radial stationary function with central value $q$, and it belongs
to the second class.
For each prescribed $R>0$, a radial weak stationary solution with $P_U=(R,\infty)$ exists
precisely under \eqref{intro:finite-integral}; it is then unique.
\end{theorem}

The existence and compact-support assertions for the first class follow from \cite[Theorem~1(i)]{GazzolaSerrinTang2000}. The radial classification and the assertions about $P_U$ are established below using the decreasing radial energy and its limiting value. Theorem~\ref{rstat:bistable} proves the full
alternative and the positive-set classification.
Proposition~\ref{rstat:ground-existence} gives the exact integral
criterion, and Corollary~\ref{rstat:low-central-value} identifies
the indicated central values. Theorem~\ref{rstat:outgoing}
constructs the branch leaving a prescribed zero ball and proves
its uniqueness. Corollary~\ref{rstat:vacuum-annulus} consequently
represents every profile with two positive components.
The explicit example in Proposition~\ref{rstat:isolated-zero}
has positive set $(0,\infty)$.

For radial nonincreasing functions, the second class consists
of strictly decreasing profiles above $a$.
In dimensions $n\ge3$, such a profile is excluded by
\begin{equation}\label{intro:bistable-right-integral}
 \int_0^\delta
       \frac{f(a+s)}{s^{2(n-1)/(n-2)}}\,ds=\infty
       \quad\text{for some }\delta\in(0,1-a).
\end{equation}
If, in addition,
$\int_0^{\delta_1}[-f(a-s)]s^{-2(n-1)/(n-2)}\,ds=\infty$
for some $\delta_1\in(0,a)$, every nonconstant radial profile
tending to $a$ oscillates about $a$.
Corollary~\ref{rstat:nonincreasing} proves these assertions;
the two integral conditions hold, in particular, when
$f'(a)>0$.

The zero at the origin also occurs in an uncountable family
for one reaction.
\begin{theorem}\label{intro:origin-stationary-family}
For every $n\ge2$ and $m>1$, there is a globally Lipschitz
$f\in C^1([0,\infty))$ satisfying \eqref{intro:bistable} and
\eqref{intro:finite-integral}, with $f'(a)>0$, such that the
equation \eqref{intro:stationary-class} has uncountably many distinct bounded
nonnegative radial weak solutions $U$ satisfying
\[
 U(0)=0,\qquad U(r)>0\quad\text{for }r>0,\qquad
 U(r)\to a\quad\text{as }r\to\infty.
\]
For the same fixed reaction $f$, every member of this family crosses $a$ infinitely often.
\end{theorem}

Theorem~\ref{rstat:origin-family} gives the construction.
It prescribes one reaction through an increasing radial flux,
then uses its inverse-radius equation to obtain distinct
solutions with the same reaction. A contraction on sequences
and the radial energy identity give the family and its
continuation to all radii.

For the next classification, $f$ is continuous on $[0,\infty)$. For $d_+\in(0,1-a^m)$ and $h_+\in C([0,d_+])$, define $H_+(s)=\int_0^s h_+(t)\,dt$ for $0\le s\le d_+$. The condition at one is the existence of such $d_+$ and $h_+$ satisfying
\begin{equation}\label{intro:stationary-upper-zero}
 \begin{gathered}
 h_+(0)=0,\qquad h_+(s)>0\text{ for }0<s\le d_+,\qquad
 \int_0^{d_+}\frac{ds}{\sqrt{H_+(s)}}=\infty,\\
 g(z)\le h_+(1-z)\quad\text{for }1-d_+\le z\le1.
 \end{gathered}
\end{equation}
For example, this holds when $f(s)\le C_1(1-s)$ on a
sufficiently small left neighbourhood of one.

The next theorem records the consequences of elliptic compact support, decomposition and comparison principles needed for the transition limits. The sources and the verification of their hypotheses are given immediately after the statement.

\begin{theorem}\label{intro:decaying-stationary-bistable}
Let $n\ge2$, $m>1$, and $f\in C([0,\infty))$ satisfy \eqref{intro:bistable}. Let $U$ be a bounded nonnegative weak stationary solution of \eqref{intro:stationary-class}.
\begin{enumerate}
\item Assume \eqref{intro:finite-integral} and \eqref{intro:stationary-upper-zero}. If $U(x)\to0$ as $|x|\to\infty$, then $U$ is either zero or has a representation
\begin{equation}\label{intro:stationary-decomposition}
 U(x)=\sum_{j=1}^k Q_j(x-x_j),
\end{equation}
where $k\ge1$, $x_j\in\R^n$, and each $Q_j$ is a nonzero compactly supported radial weak stationary solution of \eqref{intro:stationary-class}. There are radii $R_j>0$ such that $\{Q_j>0\}=B_{R_j}$ and the open balls $B_{R_j}(x_j)$ are pairwise disjoint. Each $Q_j$ is strictly decreasing on
its positive radii and satisfies $b<Q_j(0)<1$.
Every such finite sum is stationary.
\item If the integral in \eqref{intro:finite-integral} diverges and $U\not\equiv0$, then $U(x)>0$ for every $x\in\R^n$. If, in addition,
$f\in\Lip_{\loc}((0,\infty))$ and $f$ is nonincreasing
on some interval $[0,\delta_1]$ with $\delta_1>0$, and $U(x)\to0$ as $|x|\to\infty$, then $U$ is radial about one point and strictly decreasing in the distance from that point.
\end{enumerate}
\end{theorem}

For part (i), Theorem~\ref{classstat:compact} supplies the compact support principle needed for the continuous absorption term. Pucci, Serrin, and Zou \cite{PucciSerrinZou1999} established integral criteria for compact support and the strong maximum principle for elliptic inequalities. The ball decomposition is due to Brock and Tak\'a\v c \cite{BrockTakac2019}; here we verify its one-sided hypotheses at the positive zeros and prove a lower bound on component radii. In part (ii), Lemma~\ref{classstat:smp} proves positivity by annular comparison. The symmetry conclusion follows by adapting the moving-plane argument of Li and Ni \cite{LiNi1993} to local Lipschitz continuity at positive values. These steps prove
Theorem~\ref{r5ell:continuous-classification}.
Theorem~\ref{classstat:decaying} gives the special case with
local Lipschitz continuity at positive values.
For the divergent integral,
Lemma~\ref{classstat:smp} proves positivity through an annular
comparison. Theorem~\ref{classstat:positive-symmetry} gives the
stated symmetry by moving planes.
Theorem~\ref{r5ell:decaying-energy} also proves absolute
convergence of the stationary energy and the identity
$\mathcal E(U)=n^{-1}\int_{\R^n}|\nabla U^m|^2\,dx$
for every nonzero bounded decaying weak stationary solution
when $f$ is continuous and has the stated bistable signs.

The bounded-component class also has an exhaustive description for
arbitrary spatial dependence. If
$f\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfies \eqref{intro:bistable},
Proposition~\ref{r6stat:bounded-components} represents every bounded
nonnegative stationary function whose positive components are bounded as an empty,
finite, or countably infinite locally finite sum of compact radial
profiles on disjoint balls. Every such sum is stationary.
The radii have a common positive lower bound depending only on the
reaction, the dimension, and the diffusion exponent.

For the integral criterion for symmetry, assume $f\in C([0,\infty))\cap\Lip_{\loc}((0,\infty))$, choose $d_0\in(0,a^m)$, and define
\begin{equation}\label{intro:symmetry-functions}
 H_0(s)=-F(s^{1/m}),\qquad
 \Psi(s)=\int_s^{d_0}\frac{dt}{\sqrt{2H_0(t)}}
       \quad\text{for }0<s\le d_0.
\end{equation}
Write $[t]_+=\max\{t,0\}$. The derivative $g'$ is defined almost everywhere by local Lipschitz continuity on $(0,\infty)$; the essential supremum below is taken with respect to Lebesgue measure. The condition is
\begin{equation}\label{intro:symmetry-integral}
 \int_0^{d_0}\frac{ds}{\sqrt{H_0(s)}}=\infty,\qquad
 \lim_{\rho\downarrow0}\esssup_{0<s<\rho}
       \Psi(s)^2[g'(s)]_+<\frac{n^2}{4}.
\end{equation}

\begin{corollary}\label{intro:integral-symmetry}
Let $n\ge2$, $m>1$, and $f\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfy \eqref{intro:bistable} and
\eqref{intro:symmetry-integral}.
Every nonzero bounded nonnegative weak stationary function
tending to zero at infinity is positive and radially symmetric
about one point, with a strictly decreasing radial profile.
\end{corollary}

Corollary~\ref{r5ell:integral-bistable} proves the statement using a moving-plane argument and the half-space Hardy inequality. The condition \eqref{intro:symmetry-integral} gives the specific control on $[g']_+$ needed in that proof.
For each such $U$, the proof gives $R_0>0$ such that
$\Psi(U(x)^m)\ge |x|-R_0$ for $|x|\ge R_0$.
The integral lower bound controls the positive part of the divided differences of $g$ in the moving-plane argument, through the half-space Hardy inequality. Under \eqref{intro:divergent-integral}, nonincrease
of $f$ near zero implies \eqref{intro:symmetry-integral}.
Proposition~\ref{r5ell:integral-example} gives an oscillatory reaction satisfying the integral condition.
Theorems~\ref{r5ell:symmetry} and
\ref{r5ell:integral-symmetry} give the detailed derivative
criteria. Proposition~\ref{phhardy:ordered-equality} and
Corollary~\ref{r5ell:planar-ordered-equality} give equality
of ordered positive stationary functions under their stated
dimension-dependent bounds.

Proposition~\ref{phosc:nonradial-stationary} constructs, for every
real $m>1$, one smooth globally Lipschitz bistable reaction whose
stationary equation admits a continuum of bounded positive functions
with full spatial limit $a$ in each dimension $n\ge2$.
Every function in these families is nonradial about every point.
Proposition~\ref{r6stat:sphere-family} further gives an injective
family indexed by even integrable real functions on the unit sphere.
A member is radial about some point precisely when its density is
constant almost everywhere. The formulas follow from the Helmholtz
equation and the prescribed expression for $f$ near $a$.

\subsection{Assumptions at large values}
For the small-support conclusion in Theorem~\ref{intro:bistable-amplitude}, assume that there exist
$\theta,C_{11},A_0>0$, $K\ge0$, and $p>1$ such that
\begin{equation}\label{eq:intro:absorption}
 \begin{gathered}
 f(s)\le0\quad\text{for }0\le s\le\theta,\qquad
 f(s)\le Ks\quad\text{for }s\ge0,\\
 f(s)\le-C_{11}s^p\quad\text{for }s\ge A_0.
 \end{gathered}
\end{equation}
Put
\begin{equation}\label{eq:intro:critical-power}
 p_c=m+\frac2n.
\end{equation}

\subsection{Ordered initial functions and critical thresholds}
\label{intro:threshold-section}
Throughout this subsection, $n\ge2$, $m>1$, and $f\in\Lip_{\loc}([0,\infty))$ satisfies \eqref{intro:bistable}. Each theorem specifies the additional hypotheses on the initial family and the stationary integral.
Let
\begin{equation}\label{phsig:data-class}
 \mathcal X_n=
 \left\{\phi\in C_c(\R^n;[0,\infty)):
   \phi\not\equiv0,\quad
   \{\phi>0\}\text{ has finitely many connected components}
 \right\}.
\end{equation}
For $n=1$, this is the initial-data class in
Lou and Zhou~\cite{LouZhou2026}. We consider a family
$(\phi_\sigma)_{\sigma>0}$ satisfying
\begin{align}
 &(\Phi_1)\quad
 \phi_\sigma\in\mathcal X_n\text{ for every }\sigma>0,
 \quad
 \sigma\mapsto\phi_\sigma
     \in C((0,\infty);L^\infty(\R^n)),
 \label{phsig:phi1}\\
 &(\Phi_2)\quad
 0<\sigma_1<\sigma_2
 \ \Longrightarrow\ 
 \phi_{\sigma_1}\le\phi_{\sigma_2}\text{ and }\phi_{\sigma_1}\not\equiv\phi_{\sigma_2},
 \label{phsig:phi2}\\
 &(\Phi_3)\quad
 \lim_{\sigma\downarrow0}
       \|\phi_\sigma\|_{L^\infty(\R^n)}=0.
 \label{phsig:phi3}
\end{align}
The positive components may have arbitrary spatial geometry. Write $u_\sigma$ for the solution with initial value $\phi_\sigma$, and define
\begin{equation}\label{phsig:parameter-sets}
 \begin{aligned}
 \mathcal V&=
   \{\sigma>0:\|u_\sigma(\cdot,t)\|_\infty\to0
                      \text{ as }t\to\infty\},\\
 \mathcal P&=
   \{\sigma>0:u_\sigma(\cdot,t)\to1
                      \text{ locally uniformly as }t\to\infty\},\\
 \mathcal T&=(0,\infty)\setminus(\mathcal V\cup\mathcal P),\\
 \sigma_-&=\sup\mathcal V,\qquad
 \sigma_+=
 \begin{cases}
   \inf\mathcal P,&\mathcal P\ne\varnothing,\\
   \infty,&\mathcal P=\varnothing.
 \end{cases}
 \end{aligned}
\end{equation}
The supremum is taken in $[0,\infty]$, with
$\sup\varnothing=0$. Let $C_0(\R^n)$ denote the continuous functions
that tend to zero at spatial infinity. For a solution $u$, set
\begin{equation}\label{phsig:omega-definition}
 \omega(u)=\left\{
  U\in C_0(\R^n):
  \begin{array}{l}
  \text{there are }t_j\to\infty\text{ such that}\\
  \|u(\cdot,t_j)-U\|_\infty\to0
  \end{array}\right\}.
\end{equation}

We retain the number $b$ defined before Theorem~\ref{intro:radial-stationary-bistable}. For extended endpoints, $(\infty,\infty)$ and $[\infty,\infty]\cap(0,\infty)$ both denote the empty set.

\begin{theorem}\label{phsig:main}
Let $n\ge2$ and $m>1$. Assume
\eqref{intro:bistable} and
\eqref{phsig:phi1}--\eqref{phsig:phi3}. Then
\begin{equation}\label{phsig:main-intervals}
 \begin{gathered}
 0<\sigma_-\le\sigma_+\le\infty,\qquad
 \mathcal V=(0,\sigma_-),\qquad
 \mathcal P=(\sigma_+,\infty),\\
 \mathcal T=(0,\infty)\cap[\sigma_-,\sigma_+].
 \end{gathered}
\end{equation}
For each fixed $\sigma\in\mathcal T$, the set $\omega(u_\sigma)$ is
nonempty, compact and connected in the uniform norm, and
\begin{equation}\label{phsig:main-approach}
 \inf_{U\in\omega(u_\sigma)}
        \|u_\sigma(\cdot,t)-U\|_\infty\to0
        \quad\text{as }t\to\infty.
\end{equation}
Every $U\in\omega(u_\sigma)$ is nonnegative and has the following properties; the equation in \eqref{phsig:main-stationary-equation} holds in distributions:
\begin{equation}\label{phsig:main-stationary-equation}
 \begin{gathered}
 \Delta U^m+f(U)=0\quad\text{in }\R^n,\qquad
 U(x)\to0\quad\text{as }|x|\to\infty,\qquad
 \|U\|_\infty\ge a,\\
 U^m\in H^1_{\loc}(\R^n),\qquad
 \nabla U^m\in L^2(\R^n),\qquad F(U)\in L^1(\R^n).
 \end{gathered}
\end{equation}
Under the additional assumption \eqref{intro:finite-integral},
for each $\sigma\in\mathcal T$ there is a finite $R_\sigma>0$
such that
\begin{equation}\label{phsig:main-support}
 \operatorname{supp}u_\sigma(\cdot,t)
       \subset\overline B_{R_\sigma}
       \quad\text{ for every }t\ge0.
\end{equation}
For each such $\sigma$ and every
$U\in\omega(u_\sigma)$, there are an integer $k\ge1$,
points $x_j\in\R^n$, radii $R_j>0$, and functions
$W_j\in C^2([0,R_j];[0,\infty))$, extended by zero for
$r\ge R_j$, such that
\begin{equation}\label{phsig:main-stationary-sum}
 U(x)=\sum_{j=1}^k W_j(|x-x_j|)^{1/m}.
\end{equation}
The balls $B_{R_j}(x_j)$ are pairwise disjoint and contained
in $B_{R_\sigma}$. Each $W_j$ is positive and strictly
decreasing on $(0,R_j)$ and
satisfies
\begin{equation}\label{phsig:main-component-equation}
 \begin{gathered}
 W_j''+\frac{n-1}{r}W_j'+f(W_j^{1/m})=0
                 \quad\text{ for }0<r<R_j,\\
 W_j'(0)=0,\qquad W_j(R_j)=W_j'(R_j)=0,\qquad
 b<W_j(0)^{1/m}<1.
 \end{gathered}
\end{equation}
\end{theorem}

In particular, $\sigma_-=\infty$ means that every solution in the
family vanishes, while a finite $\sigma_+$ gives invasion for every
$\sigma>\sigma_+$. For the remaining parameters, the uniform subsequential limits satisfy \eqref{phsig:main-stationary-equation}. Finiteness of the integral in \eqref{intro:finite-integral} gives the fixed support bound \eqref{phsig:main-support} and the stationary decomposition \eqref{phsig:main-stationary-sum}.

For $0<\sigma_1<\sigma_2$, consider the condition
\begin{equation}\label{intro:componentwise-increase}
 \int_D(\phi_{\sigma_2}-\phi_{\sigma_1})\,dx>0
 \quad\text{for every connected component }D
                   \text{ of }\{\phi_{\sigma_1}>0\}.
\end{equation}

\begin{theorem}\label{intro:componentwise-threshold}
Let $n\ge2$ and $m>1$, and assume
\eqref{intro:bistable}, \eqref{intro:finite-integral}, and
\eqref{phsig:phi1}--\eqref{phsig:phi3}.
If \eqref{intro:componentwise-increase} holds for every
$\sigma_1<\sigma_2$, then
\begin{equation}\label{intro:componentwise-sharp}
 \sigma_- =\sigma_+ =:\sigma_*\in(0,\infty].
\end{equation}
The solution vanishes uniformly for $0<\sigma<\sigma_*$ and
invades for $\sigma>\sigma_*$. At a finite value $\sigma_*$,
the stationary limit set has the description in
Theorem~\ref{phsig:main}.

In particular, these conclusions hold if every set
$\{\phi_\sigma>0\}$ is connected. They also hold for
$\phi_\sigma=h(\sigma)\phi$, where $\phi\in\mathcal X_n$
and $h:(0,\infty)\to(0,\infty)$ is continuous, strictly
increasing, and tends to zero at the lower endpoint.
\end{theorem}

Theorem~\ref{phstrict:unique-threshold} follows from Theorem~\ref{phstrict:late-equality}: two ordered transition solutions agree for all sufficiently large times wherever the smaller solution is at least $b/4$. The equality follows by normalising the difference and applying the interior Harnack inequality and a positive Dirichlet eigenfunction. The strict
increase in \eqref{intro:componentwise-increase} forces a strict
inequality between the two solutions on that same set.

For the family $\phi_\sigma=\sigma\phi$, the lower reaction bound
$f(s)\ge-C_1(s+s^m)$ for all $s\ge0$ gives a finite critical
parameter and the explicit bounds in
Corollary~\ref{phstrict:amplitude-bounds}.
The same corollary gives an infinite critical parameter for the
stated large-density absorption and small-support conditions.
Remark~\ref{phstrict:weaker-continuous-families} extends the
strict-threshold conclusion to continuous compactly supported data with
arbitrarily many positive components and local $L^1$ dependence
on the parameter.

The amplitude conclusion also holds for arbitrary bounded measurable
profiles. Let $n\ge2$ and $m>1$, and assume \eqref{intro:bistable}.
Let $\phi\ge0$ be bounded and measurable, with compact essential
support and $\|\phi\|_{L^1(\mathbb R^n)}>0$.
For $u_\sigma$ with initial value
$\sigma\phi$, Corollary~\ref{r6amp:measurable-threshold} gives one
$\sigma_*\in(0,\infty]$ such that
\[
 \mathcal V=(0,\sigma_*),\qquad
 \mathcal P=(\sigma_*,\infty),\qquad
 \mathcal T=\{\sigma_*\}\cap(0,\infty).
\]
At a finite endpoint, every radial $\phi$ gives uniform convergence
to one nonzero decaying stationary function. The proof uses equality on a positive component and its initial trace to obtain strict comparison at positive times from strict initial order almost everywhere on $\{\phi>0\}$.

Strict increase can be restricted to initial components whose
height exceeds $a$. For every $0<\sigma_1<\sigma_2$, impose
the following condition on each connected component $D$ of
$\{\phi_{\sigma_1}>0\}$ with $\sup_D\phi_{\sigma_1}>a$:
\begin{equation}\label{intro:high-component-increase}
 \int_D(\phi_{\sigma_2}-\phi_{\sigma_1})\,dx>0.
\end{equation}

\begin{corollary}\label{intro:high-component-threshold}
Let $n\ge2$ and $m>1$, and assume
\eqref{intro:bistable}, \eqref{intro:finite-integral}, and
\eqref{phsig:phi1}--\eqref{phsig:phi3}.
If \eqref{intro:high-component-increase} holds for every
$0<\sigma_1<\sigma_2$, then
\eqref{intro:componentwise-sharp} and all limiting conclusions
of Theorem~\ref{intro:componentwise-threshold} hold.
\end{corollary}

Theorem~\ref{r6common:family-threshold} follows from comparison of solutions whose initial functions agree on some positive components.
Given $\varphi_i\in C_c(\mathbb R^n;[0,\infty))$ with
$\varphi_1\le\varphi_2$, let $c_{12}$ equal
$\varphi_1$ on the union of those components of
$\{\varphi_1>0\}$ on which $\varphi_1=\varphi_2$, and let it
equal zero elsewhere. Write $u_i$ for the solutions from
$\varphi_i$ and $v_{12}$ for the solution from $c_{12}$.
Theorem~\ref{r6common:asymptotic-equality} gives
\[
 \|u_1(\cdot,t)-v_{12}(\cdot,t)\|_\infty\to0
\]
whenever there is $R>0$ such that
$\limsup_{t\to\infty}\|u_2(\cdot,t)-1\|_{L^\infty(B_R)}>0$.
Thus, if $v_{12}$ vanishes and
$\limsup_{t\to\infty}\|u_1(\cdot,t)\|_\infty>0$,
Corollary~\ref{r6common:ordered-invasion} gives
$u_2(\cdot,t)\to1$ locally uniformly.
Under \eqref{intro:high-component-increase}, taking
$\varphi_i=\phi_{\sigma_i}$ gives $c_{12}\le a$.
Comparison with the pure porous medium equation then shows that the solution from the common initial components vanishes.
The same conclusion follows from
Corollary~\ref{r6common:connected-later} when
$\int_{\mathbb R^n}(\varphi_2-\varphi_1)>0$,
$\limsup_{t\to\infty}\|u_1(\cdot,t)\|_\infty>0$, and
the larger solution has a connected positive set at some positive time.

The complementary integral condition is
\begin{equation}\label{intro:divergent-integral}
 \int_0^{\delta^m}\frac{dz}{\sqrt{-2F(z^{1/m})}}=\infty
       \quad\text{for some }\delta\in(0,a).
\end{equation}
The sign of $F$ near zero makes divergence of the integral independent of the choice of $\delta\in(0,a)$.

\begin{theorem}\label{intro:divergent-threshold}
Let $n\ge2$ and $m>1$, and assume
$f\in\Lip_{\mathrm{loc}}([0,\infty))$,
\eqref{intro:bistable}, \eqref{intro:divergent-integral}, and
\eqref{phsig:phi1}--\eqref{phsig:phi3}.
Then
\begin{equation}\label{intro:divergent-sharp}
 \sigma_- =\sigma_+ =:\sigma_*\in(0,\infty].
\end{equation}
The solution vanishes uniformly for $0<\sigma<\sigma_*$ and
invades for $\sigma>\sigma_*$.
At a finite $\sigma_*$, the set $\omega(u_{\sigma_*})$ is
nonempty, compact and connected in the uniform norm, and
\eqref{phsig:main-approach} holds.
Every member is a positive stationary function tending to zero
at infinity, with the finite energy properties in
\eqref{phsig:main-stationary-equation}.
\end{theorem}

Theorem~\ref{phdivgen:unique-threshold} proves this statement.
Theorem~\ref{phdivgen:ordered-invasion} applies to solutions
$u_1,u_2$ from any two bounded nonnegative compactly supported initial functions with
$u_{0,1}\le u_{0,2}$ and
$\|u_{0,2}-u_{0,1}\|_{L^1}>0$.
It proves that $\limsup_{t\to\infty}\|u_1(\cdot,t)\|_\infty>0$
implies local uniform convergence of $u_2$ to one.
Positivity of each stationary limit, an interior positive eigenvalue and connectedness of the joint limit set give the ordered-invasion conclusion. The variational eigenvalue argument applies to positive stationary functions of arbitrary spatial dependence.

Theorems~\ref{intro:componentwise-threshold} and \ref{intro:divergent-threshold} together give a single critical parameter for each family $\phi_\sigma=h(\sigma)\phi$ satisfying \eqref{phsig:phi1}--\eqref{phsig:phi3}, with $\phi\in\mathcal X_n$, under the locally Lipschitz bistable signs and positive weighted area.
For every family in \eqref{phsig:phi1}--\eqref{phsig:phi3},
the integral determines the relevant alternatives: its divergence
gives \eqref{intro:divergent-sharp}, while its finiteness permits
the prescribed transition intervals constructed below.

Every admissible transition interval in \eqref{phsig:main-intervals} occurs.

\begin{theorem}\label{intro:prescribed-intervals}
Let $n\ge2$ and $m>1$, and assume
\eqref{intro:bistable} and \eqref{intro:finite-integral}.
For every integer $k\ge1$ and every pair $\rho,\tau\in(0,\infty]$ with $\rho\le\tau$, there is a family satisfying
\eqref{phsig:phi1}--\eqref{phsig:phi3} such that
\begin{equation}\label{intro:prescribed-sets}
 \mathcal V=(0,\rho),\qquad
 \mathcal P=(\tau,\infty),\qquad
 \mathcal T=[\rho,\tau]\cap(0,\infty).
\end{equation}
The initial positive set is the same union of $k+1$ separated
balls for every parameter. If $\rho<\infty$, there is a
stationary function $U$ with exactly $k$ positive components such
that $u_\sigma(\cdot,t)$ converges uniformly to $U$ for every
finite $\sigma\in[\rho,\tau]$. If $\rho=\tau=\infty$, all finite parameters
give uniform vanishing.
\end{theorem}

The construction in Theorem~\ref{phex:prescribed-interval} uses finitely many translates of a compact radial stationary function and one smaller component whose solution vanishes. Comparison keeps the supports separated, so the diffusion and reaction terms add exactly. The formula
\[
 f_0(s)=\frac{s(s-\tfrac14)(1-s)}{1+s^2}
       \quad\text{for }s\ge0
\]
gives one smooth globally Lipschitz reaction satisfying the
hypotheses for every $m>1$; see
Lemma~\ref{phex:reaction-properties}.

For $0<\sigma_1<\sigma_2$, define
\begin{equation}\label{phtrans:admissible-set}
 A_{\sigma_1,\sigma_2}
 =\{h\in\R^n:
       \phi_{\sigma_1}(x-h)\le\phi_{\sigma_2}(x)
                 \text{ for every }x\in\R^n\}.
\end{equation}
Infinitely many admissible translations between each ordered pair force the two endpoints to coincide.

\begin{theorem}\label{intro:translated-family}
Let $n\ge2$ and $m>1$. Assume
\eqref{intro:bistable}, \eqref{intro:finite-integral}, and
\eqref{phsig:phi1}--\eqref{phsig:phi3}.
If $A_{\sigma_1,\sigma_2}$ is infinite for every
$0<\sigma_1<\sigma_2$, then
$\sigma_-=\sigma_+=\sigma_*\in(0,\infty]$.
For example, this holds if every $A_{\sigma_1,\sigma_2}$
contains a neighbourhood of zero.
\end{theorem}

In Theorem~\ref{phtrans:sharp}, uniqueness follows from the order of compactly supported stationary components. If two transition parameters existed, each admissible translation would determine a distinct component centre in the larger stationary limit. Lemma~\ref{phtrans:finite-shifts}
bounds the number of such centres explicitly.
Corollary~\ref{phtrans:convex-family} gives a finite critical
parameter for families defined through the Minkowski functional
of any compact convex set containing zero in its interior.
Proposition~\ref{phgeom:radius-bounds} locates every limiting
component centre in the initial convex hull and bounds both its
radius and the number of components.

For each $\sigma\in\mathcal T$, under \eqref{intro:bistable} and \eqref{intro:finite-integral}, define
\begin{equation}\label{intro:phi-limiting-energy}
 E_\sigma=\lim_{t\to\infty}\mathcal E(u_\sigma(\cdot,t))
       \quad\text{for }\sigma\in\mathcal T.
\end{equation}
Lemma~\ref{phlevels:energy-on-omega} proves that this limit exists
and equals $\mathcal E(U)$ for every $U\in\omega(u_\sigma)$.
For a bounded nonnegative stationary function $U$ tending to zero
at infinity, let $k(U)$ be the number of its positive components,
with $k(0)=0$. Put $\eta_0=b/4$. For a bounded nonnegative continuous function $w$ and a level $\ell>0$, define
\begin{equation}\label{phcount:two-level-components}
 \mathcal C_\ell(w)=
 \bigl\{D:D\text{ is a connected component of }\{w>\ell\},
                 \ D\cap\{w>2\ell\}\ne\varnothing\bigr\}.
\end{equation}

\begin{theorem}\label{intro:phi-energy}
Let $n\ge2$ and $m>1$, and assume
\eqref{intro:bistable}, \eqref{intro:finite-integral} and
\eqref{phsig:phi1}--\eqref{phsig:phi3}.
Then $E_\sigma$ is positive, nondecreasing and right-continuous
on $\mathcal T$ in its relative topology, and takes only finitely many values on each
compact subinterval of $\mathcal T$.
For each $\sigma\in\mathcal T$, there is an integer
$k_\sigma\ge1$ such that
\begin{equation}\label{intro:phi-component-count}
 \begin{aligned}
 k(U)&=k_\sigma&&\text{for every }U\in\omega(u_\sigma),\\
 \#\mathcal C_{\eta_0}(u_\sigma(\cdot,t))&=k_\sigma
     &&\text{for all sufficiently large }t.
 \end{aligned}
\end{equation}
For all $\sigma_1,\sigma_2\in\mathcal T$ with $\sigma_1\le\sigma_2$, one has $k_{\sigma_1}\le k_{\sigma_2}$ and
\[
 k_{\sigma_1}=k_{\sigma_2}\quad\Longleftrightarrow\quad E_{\sigma_1}=E_{\sigma_2}.
\]
For each $\sigma\in\mathcal T$ with $\sigma<\sigma_+$,
there is $\delta>0$ such that
$[\sigma,\sigma+\delta]\subset\mathcal T$ and
$E_\lambda=E_\sigma$ for $\sigma\le\lambda\le\sigma+\delta$.
If $\sigma_1,\sigma_2\in\mathcal T$ and
$E_{\sigma_1}=E_{\sigma_2}$, then
\begin{equation}\label{intro:phi-equal-energies}
 \begin{gathered}
 \|u_{\sigma_1}(\cdot,t)-u_{\sigma_2}(\cdot,t)\|_\infty\to0
       \quad\text{as }t\to\infty,\\
 \omega(u_{\sigma_1})=\omega(u_{\sigma_2}).
 \end{gathered}
\end{equation}
\end{theorem}

Theorems~\ref{phlevels:family} and \ref{phcont:energy-continuity} establish the limiting energy properties. Theorem~\ref{phcount:parameter-law} relates the component count to the energy: each increase in energy is bounded below by a fixed positive constant times the increase in the number of components.
A negative energy gives a separate test for invasion.
Theorem~\ref{phenergy:invasion} shows that, under
\eqref{intro:bistable}, every solution with bounded compact
nonnegative initial data and $\mathcal E(u(\cdot,T))<0$
at a positive time $T$ invades. The same conclusion holds if
$u_0^m\in H^1(\R^n)$ and $\mathcal E(u_0)<0$.
Thus a member of the family satisfying either test at
$\sigma_0$ gives the strict bound $\sigma_+<\sigma_0$.

The hypotheses in these results have separate uses.
The continuity in \eqref{phsig:phi1} gives open vanishing and invasion
sets, the order in \eqref{phsig:phi2} makes them intervals, and
\eqref{phsig:phi3} makes the vanishing interval nonempty.
The integral in \eqref{intro:finite-integral} gives fixed support
and the finite component representation. Infinitely many translations
in \eqref{phtrans:admissible-set} give equality of the endpoints.
Under \eqref{intro:bistable}, Theorem~\ref{phweak:main} gives the
interval and stationary-limit conclusions for bounded measurable
compactly supported data satisfying \eqref{phweak:family}: nondecreasing
almost-everywhere order, local $L^1$ parameter continuity and
local $L^1$ convergence to zero at the lower endpoint.
If \eqref{intro:finite-integral} also holds,
Theorem~\ref{phweak:main} and Remark~\ref{phcont:weaker-family}
give all the energy conclusions above.
For radial functions, the following results identify one stationary
limit for every transition orbit.

For $\eta,R>0$, let $u_{\eta,R}$ denote the solution with initial
value $\eta\mathbf1_{B_R}$. For $\eta>a$, define
\begin{equation}\label{intro:critical-radius-definition}
 R_*(\eta)=
 \sup\{R>0:\|u_{\eta,R}(\cdot,t)\|_\infty\to0\text{ as }t\to\infty\}.
\end{equation}
Here the supremum is taken in the extended nonnegative
real line.

\begin{theorem}\label{intro:radial-bistable}
Let $n\ge2$ and $m>1$, and assume
\eqref{intro:bistable}.
For each nonnegative bounded compactly supported datum $u_0$ radial about the origin, its solution has exactly one of the following limits as $t\to\infty$: zero uniformly on $\R^n$; one locally uniformly on $\R^n$; or a nonzero radial stationary function $U=U[u_0]$ uniformly on $\R^n$, with $U(x)\to0$ as $|x|\to\infty$.
The limiting stationary function $U$ has compact support if and only if
\eqref{intro:finite-integral} holds.
It is strictly decreasing throughout its positive radial interval.
Under \eqref{intro:divergent-integral}, it is positive everywhere.
Under \eqref{intro:finite-integral}, the supports in the first
and third cases remain in one fixed ball for all $t\ge0$.

For every $\eta>a$, one has $0<R_*(\eta)<\infty$.
The ball family vanishes for $R<R_*(\eta)$, invades for
$R>R_*(\eta)$, and converges uniformly to one nonzero radial
stationary function tending to zero when $R=R_*(\eta)$.
This limiting stationary function has compact support if and only if \eqref{intro:finite-integral} holds.
The function $R_*$ is continuous and strictly decreasing on
$(a,\infty)$, with $R_*(\eta)\to\infty$ as $\eta\downarrow a$.
\end{theorem}

Theorem~\ref{r6rbi:convergence} proves the convergence assertion.
Uniform compactness of the noninvading orbit and the radial
stationary classification reduce the proof to convergence of
the central value. The radial intersection lemma then identifies
one stationary limit.
Corollary~\ref{gsharp:radius} and
Remark~\ref{pf:radius-height} give the unique critical radius,
its dependence on height, and the explicit bounds
\eqref{ener:radius-bounds}.
The parameter interval and translation comparison yield one
critical radius. Lemma~\ref{pf:lipschitz-separation} separates
two ordered orbits with a common stationary limit under local
Lipschitz regularity. Remark~\ref{pf:radius-height} then gives
strict dependence on height.

For the radial family statements below, the parameter sets remain
those in \eqref{phsig:parameter-sets}. Put
\begin{equation}\label{intro:radial-increase-radius}
 r_0=\left(\frac{2nb^m}{\max_{0\le s\le1}f(s)}\right)^{1/2}.
\end{equation}
For each pair $0<\sigma_1<\sigma_2$, consider
\begin{equation}\label{intro:radial-central-increase}
 \int_{B_{r_0}}(\phi_{\sigma_2}-\phi_{\sigma_1})\,dx>0.
\end{equation}

\begin{theorem}\label{intro:radial-transition-interval}
Let $n\ge2$ and $m>1$, and assume
\eqref{intro:bistable}, \eqref{intro:finite-integral}, and
\eqref{phsig:phi1}--\eqref{phsig:phi3}.
Suppose that every $\phi_\sigma$ is radial about the origin.
If $\mathcal T$ is nonempty, there is one nonzero compact radial
stationary function $Q$ such that
\[
 \lim_{t\to\infty}\|u_\sigma(\cdot,t)-Q\|_\infty=0
       \quad\text{for each fixed }\sigma\in\mathcal T.
\]
For every $\sigma_1,\sigma_2\in\mathcal T$, the initial functions
$\phi_{\sigma_1}$ and $\phi_{\sigma_2}$ agree on $\{Q>0\}$.
If \eqref{intro:radial-central-increase} holds for every ordered
parameter pair, then $\sigma_-=\sigma_+=:\sigma_*\in(0,\infty]$.
The same conclusion holds under \eqref{intro:high-component-increase}.
At a finite $\sigma_*$, the solution converges uniformly to one
nonzero compact radial stationary function.

For each pair $\rho,\tau\in(0,\infty]$ with $\rho\le\tau$, there is a radial family
satisfying \eqref{phsig:phi1}--\eqref{phsig:phi3} for which
\[
 \mathcal V=(0,\rho),\qquad
 \mathcal T=[\rho,\tau]\cap(0,\infty),\qquad
 \mathcal P=(\tau,\infty).
\]
Every member of the constructed family has the same positive set,
consisting of a ball and one disjoint concentric annulus.
\end{theorem}

Theorem~\ref{r6rbi:family-interval} identifies the common limit.
Proposition~\ref{r6common:initial-agreement-on-limit} proves a
stronger spatial assertion: for two ordered solutions whose upper
orbit satisfies \eqref{phsig:positive-local-error}, their initial
functions agree almost everywhere on the positive set of every
nonzero stationary limit of the lower orbit.
Theorem~\ref{r6rbi:prescribed-interval} constructs the stated radial
families, and Corollary~\ref{r6rbi:sharp-family} proves the two
sufficient conditions for a unique endpoint.
Under \eqref{intro:divergent-integral},
Corollary~\ref{r6rbi:divergent-family} gives one critical parameter
from \eqref{phsig:phi1}--\eqref{phsig:phi3} alone, and its radial
solution converges uniformly to one positive stationary function
at a finite endpoint.

The parameter may change the whole initial function. Let
$I=(\alpha,\beta)$, where
$-\infty\le\alpha<\beta\le\infty$, and let
$\phi_\lambda$, $\lambda\in I$, be nonnegative bounded compactly
supported radial nonincreasing functions. Assume
\begin{equation}\label{intro:parameter-family}
 \begin{gathered}
 \lambda\longmapsto\phi_\lambda
       \text{ is continuous into }L^1_{\loc}(\R^n),\\
 \phi_{\lambda_1}\le\phi_{\lambda_2}\text{ almost everywhere},
 \qquad
 \|\phi_{\lambda_2}-\phi_{\lambda_1}\|_{L^1(\R^n)}>0
       \quad\text{whenever }\lambda_1<\lambda_2\text{ in }I.
 \end{gathered}
\end{equation}
Let $u_\lambda$ solve \eqref{eq:model} with
$u_\lambda(x,0)=\phi_\lambda(x)$, and define
\begin{equation}\label{intro:family-sets}
 \begin{aligned}
 \mathcal V_I&=\{\lambda\in I:
          \|u_\lambda(\cdot,t)\|_\infty\to0\text{ as }t\to\infty\},\\
 \mathcal P_I&=\{\lambda\in I:
          u_\lambda(\cdot,t)\to1\text{ locally uniformly as }t\to\infty\},\\
 \mathcal T_I&=I\setminus(\mathcal V_I\cup\mathcal P_I).
 \end{aligned}
\end{equation}
When $\mathcal V_I\ne\varnothing$, put
\begin{equation}\label{intro:family-critical-value}
 \lambda_* = \sup\mathcal V_I
       \quad\text{in the extended real line}.
\end{equation}

\begin{theorem}\label{intro:general-family}
Let $n\ge2$, $m>1$, and $f\in\Lip_{\loc}([0,\infty))$ satisfy \eqref{intro:bistable}. Let $(\phi_\lambda)_{\lambda\in I}$ consist of nonnegative bounded compactly supported radial nonincreasing functions satisfying \eqref{intro:parameter-family}. The transition set $\mathcal T_I$ has
at most one member. If $\mathcal V_I=\varnothing$, then
$\mathcal P_I=I$. If $\mathcal V_I\ne\varnothing$, then
$\lambda_*\in(\alpha,\beta]$ and
\begin{equation}\label{intro:family-alternatives}
 \mathcal V_I=(\alpha,\lambda_*),\qquad
 \mathcal P_I=(\lambda_*,\beta).
\end{equation}
If $\lambda_*<\beta$, the solution from $\phi_{\lambda_*}$
converges uniformly on $\R^n$ to one nonzero radial stationary
function tending to zero at infinity. The limiting stationary function has compact support if and only if \eqref{intro:finite-integral} holds.
If $\lambda_*=\beta$, every parameter in $I$ gives uniform
vanishing. Moreover, $\lambda_*<\beta$ holds precisely when
$\mathcal P_I$ is nonempty.
\end{theorem}

Theorem~\ref{pf:general-bistable} and
Corollary~\ref{pf:open-interval} prove these assertions, including
the case of an infinite upper endpoint. The nonempty vanishing
set follows, for example, from
\begin{equation}\label{intro:small-family-endpoint}
 \phi_\lambda\to0\quad\text{in }L^1_{\loc}(\R^n)
       \quad\text{as }\lambda\downarrow\alpha.
\end{equation}
An invading plateau in one family member gives
$\mathcal P_I\ne\varnothing$ by Proposition~\ref{pf:endpoint-tests}.
The proof uses an interior eigenfunction and a Harnack estimate
for the difference of two ordered solutions. Radial change of
variables gives convergence in $L^1$ of the reaction coefficients
when $f$ is locally Lipschitz. For a merely nondecreasing
continuous family, Proposition~\ref{pf:repeated-transition-data}
proves that every parameter in a nonempty transition interval
has the same initial datum almost everywhere.

For a nonnegative bounded compactly supported radial nonincreasing
function $\phi$ with $\|\phi\|_1>0$, let $u^\phi_\sigma$ have initial value
$\sigma\phi$, and define
\begin{equation}\label{intro:critical-amplitude-definition}
 \sigma_*(\phi)=
 \sup\{\sigma>0:\|u^\phi_\sigma(\cdot,t)\|_\infty\to0\text{ as }t\to\infty\}.
\end{equation}
For a fixed radius, also define
\begin{equation}\label{intro:critical-height-definition}
 \eta_*(R)=
 \sup\{\eta>0:\|u_{\eta,R}(\cdot,t)\|_\infty\to0\text{ as }t\to\infty\},
 \qquad R_\infty=\inf_{\eta>a}R_*(\eta).
\end{equation}

\begin{theorem}\label{intro:bistable-amplitude}
Let $n\ge2$, $m>1$, and $f\in\Lip_{\loc}([0,\infty))$ satisfy \eqref{intro:bistable}. Fix a nonnegative bounded compactly supported radial nonincreasing function $\phi$ with $\|\phi\|_1>0$, and let $u^\phi_\sigma$ denote the solution with initial value $\sigma\phi$.
Then $\sigma_*(\phi)\in(0,\infty]$. The solution $u^\phi_\sigma$ vanishes uniformly if $0<\sigma<\sigma_*(\phi)$ and invades if $\sigma>\sigma_*(\phi)$. At a finite critical amplitude,
the solution converges uniformly to one nonzero radial
nonincreasing stationary function tending to zero. This function
has compact support precisely under \eqref{intro:finite-integral}.

For every $R>R_\infty$, there is one finite critical height
$\eta_*(R)>a$, determined by
\[
 R_*(\eta_*(R))=R.
\]
For $0<R\le R_\infty$, every finite height gives uniform vanishing.
If there is $C_2>0$ such that $f(s)\ge-C_2(s+s^m)$ for every
$s\ge0$, then
$\sigma_*(\phi)<\infty$ for every such $\phi$ and $R_\infty=0$.
If the bounds in \eqref{eq:intro:absorption} hold with
$p\ge m+2/n$, then $R_\infty\ge b_*>0$, and
$\sigma_*(\phi)=\infty$ whenever $\supp\phi\subset\overline B_{b_*}$.
Here $b_*$ is the radius in Theorem~\ref{thm:intro:absorption}.
\end{theorem}

The proofs first identify all stationary limits of transition solutions. Their order properties then determine whether the parameter interval reduces to one point. Sections~\ref{stat:section} and \ref{sec:stationary-symmetry} establish the stationary results. Section~\ref{sec:weak} supplies the evolution estimates, and Sections~\ref{sec:limits}--\ref{sec:thresholds} prove convergence and the threshold assertions.

\section{Radial stationary solutions}\label{stat:section}

Throughout this section, we study the semilinear elliptic equation for the $m$-th power of the density with $n\ge2$ and $m>1$. Unless otherwise specified,
$f\colon[0,\infty)\to\R$ is locally Lipschitz with $f(0)=0$.
For a nonnegative function $U$, set
\begin{equation}\label{stat:flux-variable}
 w=U^m,\qquad g(s)=f(s^{1/m}),\qquad
 G(s)=\int_0^s g(\tau)\,d\tau
      =m\int_0^{s^{1/m}}z^{m-1}f(z)\,dz.
\end{equation}
Thus the stationary equation becomes
\begin{equation}\label{stat:elliptic-equation}
 \Delta w+g(w)=0\qquad\text{in }\R^n.
\end{equation}
We call $U$ a weak stationary solution if $U$ is nonnegative and locally
bounded, $U^m\in H^1_{\loc}(\R^n)$, and
\begin{equation}\label{stat:weak-equation}
 \int_{\R^n}\left[-\nabla(U^m)\cdot\nabla\varphi
                  +f(U)\varphi\right]\,dx=0
 \quad\text{for every }\varphi\in C_c^\infty(\R^n).
\end{equation}
A stationary subsolution satisfies \eqref{stat:weak-equation} with $\ge0$ in place of equality for every nonnegative test function. If $w\in C^2(\overline\Omega)$ is nonnegative, solves \eqref{stat:elliptic-equation} in a bounded $C^2$ domain $\Omega$, and vanishes on $\partial\Omega$, the sign of its outward normal derivative determines whether the $m$-th root of its zero extension is a stationary subsolution.

\subsection{Zero extension and separated stationary components}

\begin{lemma}\label{stat:zero-extension}
Let $\Omega\subset\R^n$ be a bounded domain with $C^2$ boundary.
Suppose that $w\in C^2(\overline\Omega)$ is nonnegative,
$w=0$ on $\partial\Omega$, and
\[
 \Delta w+g(w)=0\qquad\text{in }\Omega.
\]
Let $\widetilde w$ be its zero extension to $\R^n$, let $\nu$ be the
outward unit normal, and let $\mathcal H^{n-1}$ denote surface measure.
Then
\begin{equation}\label{stat:boundary-measure}
 \Delta\widetilde w+g(\widetilde w)
 =-\partial_\nu w\,
      \mathcal H^{n-1}\lfloor_{\partial\Omega}
 \qquad\text{in distributions}.
\end{equation}
Consequently, $\widetilde w^{1/m}$ is a weak stationary solution if
and only if $\partial_\nu w=0$ on $\partial\Omega$.
It is a stationary subsolution whenever $\partial_\nu w\le0$.
\end{lemma}

\begin{proof}
Since $w\in C^2(\overline\Omega)$ and $w|_{\partial\Omega}=0$, we have $w\in H_0^1(\Omega)$ and hence $\widetilde w\in H^1(\R^n)$.
For $\varphi\in C_c^\infty(\R^n)$, Green's formula gives
\begin{align*}
 \int_{\R^n}\widetilde w\Delta\varphi\,dx
 &=\int_\Omega w\Delta\varphi\,dx\\
 &=\int_\Omega\Delta w\,\varphi\,dx
        -\int_{\partial\Omega}\partial_\nu w\,\varphi\,
              d\mathcal H^{n-1}.
\end{align*}
Since $g(0)=0$ and $\Delta w+g(w)=0$ in $\Omega$, adding the reaction term proves \eqref{stat:boundary-measure}. The boundary measure in \eqref{stat:boundary-measure} is zero precisely when $\partial_\nu w=0$ on $\partial\Omega$, by continuity of $\partial_\nu w$. If $\partial_\nu w\le0$, the measure is nonnegative, so $\widetilde w^{1/m}$ is a stationary subsolution.
\end{proof}

\begin{lemma}\label{stat:finite-gluing}
Let $U_1,\ldots,U_k$ be bounded, compactly supported, continuous weak
stationary solutions for the same $m$ and $f$. Suppose their positive
sets are pairwise disjoint. Then
\begin{equation}\label{stat:glued-profile}
 U=\sum_{j=1}^k U_j
\end{equation}
is a weak stationary solution.
\end{lemma}

\begin{proof}
The pairwise disjoint sets $\{U_j>0\}$ imply that at most one $U_j(x)$ is positive at each $x\in\R^n$. Hence
\[
 U^m=\sum_{j=1}^k U_j^m,\qquad
 f(U)=\sum_{j=1}^k f(U_j),
\]
where the second identity uses $f(0)=0$. Since each $U_j^m$ has compact support and belongs to $H^1_{\loc}(\R^n)$, the identity $U^m=\sum_{j=1}^k U_j^m$ gives $U^m\in H^1(\R^n)$. Summing the weak equations for the
$U_j$ proves \eqref{stat:weak-equation} for $U$.
\end{proof}

In particular, translated copies of one compact stationary solution
can be placed at any finite collection of positions for which their
positive sets are disjoint. The zero normal derivative of $U^m$ in
Lemma~\ref{stat:zero-extension} is the boundary condition that makes
each copy a solution on the whole space.

\subsection{Radial energy and the Pohozaev identity}

For a radial solution we write $w(x)=w(r)$, where $r=|x|$.
Whenever $w$ is twice continuously differentiable, the equation is
\begin{equation}\label{stat:radial-equation}
 w''+\frac{n-1}{r}w'+g(w)=0\quad\text{ for }r>0,
 \qquad w'(0)=0.
\end{equation}
The factor $z^{m-1}$ in the primitive defined in \eqref{stat:flux-variable} is needed in both the radial energy and the Pohozaev identities. We derive the radial energy identity and the
Pohozaev identity \cite{Pohozaev1965} in the form needed below.

\begin{lemma}\label{stat:radial-energy}
For a radial solution of \eqref{stat:radial-equation}, define
\begin{equation}\label{stat:energy-definition}
 E(r)=\frac12w'(r)^2+G(w(r)).
\end{equation}
Then
\begin{equation}\label{stat:energy-derivative}
 E'(r)=-\frac{n-1}{r}w'(r)^2\quad\text{ for }r>0.
\end{equation}
If $R>0$, $w\in C^2([0,R])$, $w'(0)=0$, and
$w(R)=w'(R)=0$, then
\begin{equation}\label{stat:central-energy}
 G(w(0))=(n-1)\int_0^R\frac{w'(r)^2}{r}\,dr.
\end{equation}
For a nonconstant profile, the right-hand side is strictly positive.
\end{lemma}

\begin{proof}
Multiplying \eqref{stat:radial-equation} by $w'$ gives
\eqref{stat:energy-derivative}. For the integral over $[0,R]$, the assumptions $w\in C^2([0,R])$ and $w'(0)=0$ give $|w'(r)|\le r\max_{[0,R]}|w''|$. In particular, $w'(r)^2/r$ is integrable at zero. The boundary conditions imply
$E(0)=G(w(0))$ and $E(R)=G(0)=0$. Integrating \eqref{stat:energy-derivative} from $0$ to $R$ gives \eqref{stat:central-energy}. Since $n\ge2$, equality to zero would
force $w'\equiv0$.
\end{proof}

\begin{proposition}\label{stat:pohozaev}
Let $w\in C_c^2(\R^n)$ be a nonnegative solution of
\eqref{stat:elliptic-equation}. Then
\begin{equation}\label{stat:pohozaev-identities}
 \int_{\R^n}|\nabla w|^2\,dx
   =\int_{\R^n}wg(w)\,dx,
 \qquad
 \frac{n-2}{2}\int_{\R^n}|\nabla w|^2\,dx
   =n\int_{\R^n}G(w)\,dx.
\end{equation}
In particular, the elliptic energy
\begin{equation}\label{stat:elliptic-energy}
 \mathcal J(w)=\int_{\R^n}
       \left(\frac12|\nabla w|^2-G(w)\right)\,dx
\end{equation}
satisfies
\begin{equation}\label{stat:energy-value}
 \mathcal J(w)=\frac1n\int_{\R^n}|\nabla w|^2\,dx>0
 \qquad\text{if }w\not\equiv0.
\end{equation}
\end{proposition}

\begin{proof}
All integrands have compact support. Multiplication by $w$ and
integration by parts give the first identity in
\eqref{stat:pohozaev-identities}. For the second, multiply by
$x\cdot\nabla w$. Direct differentiation gives
\begin{align*}
 \int_{\R^n}\Delta w\,(x\cdot\nabla w)\,dx
 &=-\int_{\R^n}|\nabla w|^2\,dx
       -\frac12\int_{\R^n}x\cdot\nabla(|\nabla w|^2)\,dx\\
 &=\frac{n-2}{2}\int_{\R^n}|\nabla w|^2\,dx,\\
 \int_{\R^n}g(w)(x\cdot\nabla w)\,dx
 &=\int_{\R^n}x\cdot\nabla G(w)\,dx
 =-n\int_{\R^n}G(w)\,dx.
\end{align*}
The chain rule for $G(w)$ and the integration by parts are justified by $G\in C^1$, $G(0)=0$ and $w\in C_c^2(\R^n)$. Adding the expressions for the integrals of $\Delta w(x\cdot\nabla w)$ and $g(w)(x\cdot\nabla w)$ gives the second identity in \eqref{stat:pohozaev-identities}. Substituting $\int_{\R^n}G(w)\,dx=\frac{n-2}{2n}\int_{\R^n}|\nabla w|^2\,dx$ from \eqref{stat:pohozaev-identities} into \eqref{stat:elliptic-energy} gives \eqref{stat:energy-value}; a compactly supported function with zero gradient is identically zero.
\end{proof}

\subsection{Compact bistable stationary solutions}

We first record the existence consequence of a general elliptic
theorem, and then give an explicit construction that also permits
several stationary components. Assume that $f$ has the bistable signs
\begin{equation}\label{stat:bistable-signs}
 \begin{gathered}
 f(0)=f(\theta)=f(1)=0,\qquad 0<\theta<1,\\
 f<0\text{ on }(0,\theta),\qquad
 f>0\text{ on }(\theta,1),\qquad
 f<0\text{ on }(1,\infty).
 \end{gathered}
\end{equation}

\begin{proposition}\label{stat:bistable-existence}
Suppose \eqref{stat:bistable-signs} holds, $f$ is $C^1$ near zero,
$f'(0)<0$, and
\begin{equation}\label{stat:weighted-area}
 \int_0^1 s^{m-1}f(s)\,ds>0.
\end{equation}
Then there exist $R>0$ and a nonzero radial weak stationary solution
$U$ which is positive and strictly decreasing for $0<r<R$ and zero
for $r\ge R$. Its flux $w=U^m$ belongs to $C^1(\R^n)$ and satisfies
$w(R)=w'(R)=0$.
\end{proposition}

\begin{proof}
We apply Theorem~1(i) of Gazzola, Serrin, and
Tang~\cite{GazzolaSerrinTang2000} with elliptic exponent two and
nonlinearity $g$ from \eqref{stat:flux-variable}. The function $g$
is locally Lipschitz on $(0,\infty)$ and integrable at zero.
The signs in \eqref{stat:bistable-signs} imply that $G$ decreases on $(0,\theta^m)$ and increases on $(\theta^m,1)$. Together with $G(1)>0$ from \eqref{stat:weighted-area}, this gives a unique
$\beta\in(\theta^m,1)$ such that
\[
 G(s)<0\quad\text{ for }0<s<\beta,\qquad G(\beta)=0,\qquad g(\beta)>0.
\]
The first zero of $g$ above $\beta$ is one. Local Lipschitz
continuity at one gives $g(s)\le C_1(1-s)$ as $s\uparrow1$.
These are hypotheses (H1), (H2), and (C1) of that theorem.

Write $\lambda=-f'(0)>0$. At zero,
\begin{equation}\label{stat:primitive-near-zero}
 G(s)=-\frac{\lambda m}{m+1}s^{(m+1)/m}(1+o(1)).
\end{equation}
Since $(m+1)/(2m)<1$,
$\int_0^\varepsilon |G(s)|^{-1/2}\,ds<\infty$ for small
$\varepsilon>0$. The finiteness of $\int_0^\varepsilon |G(s)|^{-1/2}\,ds$ verifies condition (1.5) of Theorem~1(i) of Gazzola, Serrin, and Tang.
The cited theorem gives a radial $C^1$ solution $w$ with compact support, strictly decreasing in the radius on its positive set. The profile satisfies $w(R)=w'(R)=0$ at its support radius $R$. Taking $U=w^{1/m}$ gives the stated weak stationary solution.
\end{proof}

The commonly used assumption $\int_0^1 f(s)\,ds>0$ implies
\eqref{stat:weighted-area} for a bistable reaction. Indeed,
\begin{equation}\label{stat:weight-comparison}
 \int_0^1s^{m-1}f(s)\,ds
 =\theta^{m-1}\int_0^1f(s)\,ds
   +\int_0^1\bigl(s^{m-1}-\theta^{m-1}\bigr)f(s)\,ds>0,
\end{equation}
because $(s^{m-1}-\theta^{m-1})f(s)\ge0$ on $(0,\theta)$ and on $(\theta,1)$.

\begin{theorem}\label{stat:bistable-example}
For every $n\ge2$, there is a globally Lipschitz
$f\in C^\infty([0,\infty))$ satisfying
\eqref{stat:bistable-signs},
\[
 f'(0)=-6,\qquad f'(1)=-1,\qquad \int_0^1f(s)\,ds>0,
\]
such that, for $m=3$,
\begin{equation}\label{stat:explicit-compact-profile}
 U(x)=\frac12(1-|x|^2)_+
\end{equation}
is a stationary solution. Every finite sum of translates with
pairwise disjoint positive sets is also stationary. In particular,
the same equation has compactly supported stationary solutions
which are not radial about any point.
\end{theorem}

\begin{proof}
Let
\begin{equation}\label{stat:bistable-polynomial}
 P(s)=3(n+4)s^2-6s,\qquad \theta=\frac2{n+4}.
\end{equation}
Choose $\chi\in C^\infty(\R)$ with $0\le\chi\le1$,
$\chi=0$ for $s\le1/2$, and $\chi=1$ for $s\ge3/4$.
Set
\begin{equation}\label{stat:bistable-reaction}
 f(s)=(1-\chi(s))P(s)+\chi(s)(1-s)\quad\text{ for }s\ge0.
\end{equation}
This is smooth and equals the affine function $1-s$ above $3/4$;
its derivative is therefore bounded. Since $\theta<1/2$,
the polynomial $P$ is negative on $(0,\theta)$ and positive on
$(\theta,1/2]$. On $(1/2,3/4)$ both terms in the convex combination
are positive. The signs of $P$ and of $1-s$ in \eqref{stat:bistable-reaction} give the bistable signs; differentiation at zero and one gives the endpoint derivatives.
Moreover,
\[
 \int_0^{1/2} f(s)\,ds
 =\left[(n+4)s^3-3s^2\right]_0^{1/2}
 =\frac{n-2}{8}\ge0.
\]
Since $f>0$ on $(1/2,1)$, adding the integral over that interval gives $\int_0^1f(s)\,ds>0$.

For \eqref{stat:explicit-compact-profile}, the flux is
\[
 w(x)=U(x)^3=\frac18(1-|x|^2)_+^3\in C_c^2(\R^n).
\]
Put $t=1-r^2$ for $0\le r<1$. Radial differentiation gives
\begin{equation}\label{stat:bistable-direct-check}
 -\Delta w=\frac34t\bigl((n+4)t-4\bigr)
           =P\left(\frac t2\right)=f(U).
\end{equation}
Both $-\Delta w$ and $f(U)$ vanish for $|x|\ge1$ and are continuous across $\partial B_1$. Thus $\Delta(U^3)+f(U)=0$ on $\R^n$.

The finite-sum assertion follows from Lemma~\ref{stat:finite-gluing}.
For example, choose two centres at distance greater than two.
The positive set of their sum consists of two disjoint unit balls.
If the sum were radial about a point $a$, rotations about $a$ would
preserve this positive set. The connected rotation group in
dimension $n\ge2$ would then preserve each of its two components.
Each ball would have to be centred at $a$, which is impossible
for two disjoint balls. 
\end{proof}

\subsection{Bounded radial stationary solutions}
\label{rstat:section}

The radial equation determines the limits of bounded nonnegative radial stationary functions. A nonconstant bistable profile may tend to the intermediate zero. Such a profile may oscillate or have zeros on a ball or an annulus. The radial identities below give the classification.

Throughout the radial classification below, $n\ge2$, $m>1$, and
$f\in\Lip_{\loc}([0,\infty))$ with $f(0)=0$.
We use the weak stationary formulation \eqref{stat:weak-equation}
and put
\[
 W=U^m,\qquad g(z)=f(z^{1/m}),\qquad
 G(z)=\int_0^z g(s)\,ds.
\]
The function $g$ is continuous on $[0,\infty)$, locally Lipschitz
on $(0,\infty)$, and locally H\"older continuous with exponent
$1/m$ at zero.

\begin{lemma}\label{rstat:regularity}
Let $U$ be a bounded nonnegative radial weak stationary solution.
Its flux belongs to $C^2(\R^n)$ and satisfies
\begin{align}
 W''+\frac{n-1}{r}W'+g(W)&=0\quad\text{for }r>0,
       &W'(0)&=0,\label{rstat:ode}\\
 W'(r)&=-r^{1-n}\int_0^r s^{n-1}g(W(s))\,ds.
 \label{rstat:radial-integral}
\end{align}
In particular, $W'(r)=O(r)$ as $r\to0$.
A regular radial solution with a prescribed positive central value
is unique until its first zero. At every finite zero of a
nonnegative solution, $W'=0$.
\end{lemma}

\begin{proof}
The right side of $\Delta W=-g(W)$ is locally bounded. Interior
Poisson estimates give $W\in W^{2,p}_{\loc}$ for every finite
$p$. Sobolev embedding then gives $W\in C^{1,\alpha}_{\loc}$
for $0<\alpha<1$. The H\"older continuity of $g$ makes $g(W)$
locally H\"older continuous, so interior Schauder estimates give
$W\in C^2(\R^n)$; see
\cite[Sections 4.3 and 9.4--9.5]{GilbargTrudinger2001}.
Radial symmetry gives $W'(0)=0$. Integration of
$(r^{n-1}W')'=-r^{n-1}g(W)$ proves
\eqref{rstat:radial-integral} and the bound at zero.

If the common central value is positive, choose a compact positive
interval containing the ranges of two solutions near zero,
and let $C_1$ be a Lipschitz constant for $g$ there. The integral
form of \eqref{rstat:radial-integral} gives
\[
 \sup_{0\le s\le r}|W_1(s)-W_2(s)|
 \le\frac{C_1r^2}{2n}
          \sup_{0\le s\le r}|W_1(s)-W_2(s)|.
\]
For small $r$ the two solutions therefore agree. Ordinary ODE
uniqueness continues the equality through every positive value.
Finally, a finite zero of a nonnegative differentiable function
is a minimum, so its derivative vanishes there.
\end{proof}

\begin{lemma}\label{rstat:upper-bound}
Suppose that $f(1)=0$ and $f<0$ on $(1,\infty)$.
Every bounded nonnegative radial weak stationary solution satisfies
$0\le U\le1$. If it takes the value one at a finite radius, then
$U\equiv1$.
\end{lemma}

\begin{proof}
Suppose first that $W(0)>1$. While $W>1$, the quantity
$r^{n-1}W'$ strictly increases from zero. Thus $W'>0$ and
$W(r)\ge W(0)>1$ for every positive radius.
Boundedness would give a limit $\ell>1$. Since $g(\ell)<0$,
equation \eqref{rstat:radial-integral} would then imply
$W'(r)\ge C_1r$ for all sufficiently large $r$, with $C_1>0$.
This contradicts boundedness.

If $W(0)<1$ and $W$ first reaches one at $R>0$, then
$W'(R)\ge0$. Equality would give the constant solution by
positive-range ODE uniqueness. If $W'(R)>0$, the same increasing
flux argument keeps $W$ strictly increasing above one and again
contradicts boundedness. The central value $W(0)=1$ gives the
constant solution by Lemma~\ref{rstat:regularity}.
Consequently $W\le1$. If equality holds at a positive radius,
the derivative is zero there, and uniqueness again gives $W\equiv1$.
\end{proof}

\begin{lemma}\label{rstat:limiting-energy}
Let $W$ be a bounded regular radial solution of
\eqref{rstat:ode}, with values in a compact interval $K$ on which
$g$ is continuous. Define
\begin{equation}\label{rstat:energy}
 E(r)=\frac12W'(r)^2+G(W(r)).
\end{equation}
There is a finite limit $E_\infty=\lim_{r\to\infty}E(r)$, and
\begin{equation}\label{rstat:critical-energy}
 E_\infty\in\{G(c):c\in K,\ g(c)=0\}.
\end{equation}
\end{lemma}

\begin{proof}
Multiplication of \eqref{rstat:ode} by $W'$ gives
\begin{equation}\label{rstat:energy-loss}
 E'(r)=-\frac{n-1}{r}W'(r)^2.
\end{equation}
Thus $E$ decreases and is bounded below by $\min_KG$.
The energy also bounds $W'$ uniformly. Equation
\eqref{rstat:ode} then bounds $W''$ uniformly on $[1,\infty)$.

Suppose that \eqref{rstat:critical-energy} fails.
There are $R>1$ and $C_2>0$ such that
\begin{equation}\label{rstat:window-dissipation}
 \int_r^{r+1}W'(s)^2\,ds\ge C_2\quad\text{for every }r\ge R.
\end{equation}
Indeed, otherwise there would be radii $r_j\to\infty$ for which
$\int_{r_j}^{r_j+1}W'(s)^2\,ds\to0$. The functions $W(r_j+\cdot)$ are
precompact in $C^1([0,1])$ by the derivative bounds. A convergent
subsequence has a constant limit $c\in K$.
Integrating \eqref{rstat:ode} on $[r_j,r_j+1]$ and passing to
the limit gives $g(c)=0$, since $(n-1)/(r_j+s)\to0$ uniformly
for $0\le s\le1$. The energy at $r_j$ gives
$E_\infty=G(c)$, a contradiction.

Using \eqref{rstat:window-dissipation} in
\eqref{rstat:energy-loss}, for every positive integer $N$ we obtain
\[
 E(R)-E(R+N)
 \ge(n-1)C_2\sum_{j=0}^{N-1}\frac1{R+j+1}.
\]
The right side tends to infinity, whereas the left side remains
bounded. This proves \eqref{rstat:critical-energy}.
\end{proof}

\begin{lemma}\label{rstat:tail-exclusion}
Suppose that $v\in C^2([R,\infty))$, with $R>0$, satisfies
\begin{equation}\label{rstat:positive-tail}
 v>0,\qquad v'<0,\qquad v(r)\to0,\qquad
 -v''-\frac{n-1}{r}v'>0.
\end{equation}
Then $n\ge3$. In that case, if a continuous function
$\psi:(0,v(R)]\to(0,\infty)$ satisfies
\[
 -v''-\frac{n-1}{r}v'\ge\psi(v)\quad\text{for }r\ge R,
\]
then
\begin{equation}\label{rstat:tail-integral}
 \int_0^{v(R)}
       \frac{\psi(s)}{s^{2(n-1)/(n-2)}}\,ds<\infty.
\end{equation}
In particular, such a function cannot satisfy
\begin{equation}\label{rstat:tail-power}
 -v''-\frac{n-1}{r}v'\ge C_3v^p
 \quad\text{for all sufficiently large }r,
 \qquad C_3>0,\quad 0<p\le\frac n{n-2}.
\end{equation}
\end{lemma}

\begin{proof}
Put $h(r)=-r^{n-1}v'(r)>0$. The last inequality in
\eqref{rstat:positive-tail} gives $h'>0$.
For $n=2$, the estimate $v'(r)\le-h(R)/r$ contradicts
positivity after integration to infinity.

Suppose that $n\ge3$. Since $v(r)\to0$,
\begin{equation}\label{rstat:tail-flux}
 v(r)=\int_r^\infty h(t)t^{1-n}\,dt
 \ge\frac{h(r)}{n-2}r^{2-n}.
\end{equation}
Set $q_n=2(n-1)/(n-2)>2$. The lower bound on the Laplacian
gives $h'(r)\ge r^{n-1}\psi(v(r))$. For every $T>R$,
the change of variable $s=v(r)$ and \eqref{rstat:tail-flux}
therefore yield
\begin{align*}
 \int_{v(T)}^{v(R)}\frac{\psi(s)}{s^{q_n}}\,ds
 &\le\int_R^T h(r)h'(r)r^{2-2n}v(r)^{-q_n}\,dr\\
 &\le(n-2)^{q_n}\int_R^T h(r)^{1-q_n}h'(r)\,dr\\
 &=\frac{(n-2)^{q_n}}{q_n-2}
       \left[h(R)^{2-q_n}-h(T)^{2-q_n}\right]\\
 &\le\frac{(n-2)^{q_n}}{q_n-2}h(R)^{2-q_n}.
\end{align*}
The cancellation uses $q_n(n-2)=2n-2$.
Letting $T\to\infty$ proves \eqref{rstat:tail-integral}.
Under \eqref{rstat:tail-power}, increase $R$ if necessary and
take $\psi(s)=C_3s^p$. The integral then diverges because
$p\le q_n-1=n/(n-2)$, giving the asserted contradiction.
\end{proof}

\subsection{Radial bistable limits and zero sets}
\label{rstat:bistable-section}

We now assume \eqref{intro:bistable}, retaining local Lipschitz
continuity of $f$. Put $A=a^m$, let $\beta$ denote the unique
zero of $G$ in $(A,1)$, and define $b=\beta^{1/m}$.
The signs of $g$ give
\begin{equation}\label{rstat:bistable-potential}
 G(A)<0,\qquad G(z)<0\quad\text{for }0<z<\beta,\qquad
 G(\beta)=0,\qquad G(1)>0.
\end{equation}
The function $G$ strictly decreases on $(0,A)$ and strictly
increases on $(A,1)$.

\begin{theorem}\label{rstat:bistable}
Let $n\ge2$, $m>1$, and assume \eqref{intro:bistable} with
$f\in\Lip_{\loc}([0,\infty))$.
Every bounded nonnegative radial weak stationary solution is
either one of the constants $0,a,1$ or belongs to exactly one
of the following two classes.
\begin{enumerate}
\item There is $R\in(0,\infty]$ such that
\begin{equation}\label{rstat:ground-class}
 \begin{gathered}
 b<U(0)<1,\qquad U>0\text{ on }[0,R),\\
 U'(r)<0\text{ for }0<r<R,\qquad
 U(r)\to0\text{ as }r\to\infty.
 \end{gathered}
\end{equation}
If $R<\infty$, then $U=0$ for $r\ge R$.
\item One has
\begin{equation}\label{rstat:middle-limit}
 U(r)\to a,\qquad W'(r)\to0\quad\text{as }r\to\infty.
\end{equation}
The set $\{r\ge0:U(r)>0\}$ is one of
\begin{equation}\label{rstat:positive-sets}
 \begin{gathered}
 [0,\infty),\qquad (R,\infty)\quad\text{with }R\ge0,\\
 [0,R_0)\cup(R_1,\infty)
        \quad\text{with }0<R_0\le R_1<\infty.
 \end{gathered}
\end{equation}
In the last case, the central branch extended by zero is a
compact radial stationary solution satisfying
\eqref{rstat:ground-class}.
On a sufficiently large interval, $U$ is either strictly
decreasing from above $a$, strictly increasing from below $a$,
or crosses $a$ infinitely often. In the last case, the crossings
are simple. On this tail there is exactly one extremum between
consecutive crossings, the upper extrema strictly decrease to
$a$, and the lower extrema strictly increase to $a$.
\end{enumerate}
There is no compact positive annular component.
When $n=2$, every nonconstant profile in the second class
crosses $a$ infinitely often.
\end{theorem}

\begin{proof}
Lemma~\ref{rstat:upper-bound} gives $W<1$ unless $U\equiv1$.
For $0\le z<1$, the potential satisfies $G(z)<G(1)$.
Thus $E(0)<G(1)$ for every other solution.
Lemma~\ref{rstat:limiting-energy} gives
\begin{equation}\label{rstat:two-energies}
 E_\infty\in\{0,G(A)\}.
\end{equation}
If $E_\infty=G(A)$, then
$G(A)\le G(W(r))\le E(r)\to G(A)$.
Since $A$ is the unique minimum point of $G$ on $[0,1]$,
we obtain $W(r)\to A$. The identity
$W'(r)^2=2(E(r)-G(W(r)))$ then gives $W'(r)\to0$.

Suppose that $E_\infty=0$ and the solution is nonzero.
The energy is nonnegative at every radius.
If $W(0)=0$, then $E(0)=0$, and \eqref{rstat:energy-loss} gives $E(r)<0$ at any radius $r$ for which $W'$ is not identically zero on $(0,r)$. Hence $W(0)>0$. If $G(W(0))=0$, then $E(0)=0$ and \eqref{rstat:energy-loss} gives $E(r)<0$ whenever $W'$ is not identically zero on $(0,r)$. This contradicts $E_\infty=0$, so
$W(0)>\beta$ by \eqref{rstat:bistable-potential}.
The solution initially decreases.
Its first possible critical point before reaching zero cannot
have value above $A$: there $W''=-g(W)<0$, which is
inconsistent with the first zero of an initially negative
derivative. At a critical point $r_0>0$ with $W(r_0)=A$, the data $(W(r_0),W'(r_0))=(A,0)$ give $W\equiv A$ by positive-range ODE uniqueness. A critical point below $A$
would give $E=G(W)<0$, also impossible.
Thus $W'<0$ until its first zero or for every positive radius.

If no zero occurs, the decreasing limit is a zero of $g$.
Indeed, a nonzero limiting value of $g(W)$ would force
$|W'(r)|\ge C_1r$ at large radii through
\eqref{rstat:radial-integral}.
If $W$ has a finite monotone limit $L$, then $W'(r)^2=2(E(r)-G(W(r)))\to-2G(L)$. The limit of $W'$ must be zero because $W$ is decreasing and converges to $L$.
The limit cannot be one, since $W(0)<1$, and cannot be $A$,
because $E_\infty=0$.
It is therefore zero. If a first zero occurs at $R$, then
$E(R)=0=E_\infty$. Equation \eqref{rstat:energy-loss}
forces $W'=0$ for every $r\ge R$, so $W$ remains zero there.
Thus $E_\infty=0$ yields a strictly decreasing positive central profile with either $W(r)\to0$ as $r\to\infty$ or $W=0$ for $r\ge R$.

We next determine the zero sets in the second class.
At every zero of $W$, its derivative and its energy are zero.
A positive component $(R,S)$ with $0<R<S<\infty$ would give
\[
 0=E(R)-E(S)
   =(n-1)\int_R^S\frac{W'(r)^2}{r}\,dr>0,
\]
a contradiction. Every positive component which does not
contain the origin must therefore be unbounded: the same
argument also applies with $R=0$, since $W'(r)=O(r)$ makes
the energy integral finite at zero.
There is at most one such component.
If a central positive component ends at $R_0$, then $E\ge0$
before $R_0$. The critical-point argument shows that the central profile strictly decreases from a value above $\beta$ to zero.
Its $C^2$ zero extension is a compact stationary solution.
Any later positive component is $(R_1,\infty)$ with
$R_1\ge R_0$. If the central value is zero, the only possible
nonempty positive set is $(R,\infty)$ for $R\ge0$.
These are exactly \eqref{rstat:positive-sets}.

Choose a sufficiently large radius beyond which $W>0$.
At a crossing $W=A$, the derivative cannot vanish, since
positive-range uniqueness would make the solution constant.
Crossing radii therefore have no finite accumulation point.
On each interval in this positive tail where $W>A$, the
quantity $r^{n-1}W'$
strictly decreases. There is exactly one maximum between
consecutive crossings bounding such an interval.
On an interval in the positive tail where $W<A$, the function $r^{n-1}W'$ strictly increases, giving exactly one minimum between consecutive crossings.
The energy strictly decreases between successive extrema.
The monotonicity of $G$ on either side of $A$ then shows that
the upper extrema decrease and the lower extrema increase.
Their limits are $A$ by \eqref{rstat:middle-limit}.

If only finitely many crossings occur, $W$ stays on one side
of $A$ at large radii. Above $A$, convergence to $A$ gives a
point where $W'<0$; the decreasing radial flux keeps this sign
afterward. Below $A$, convergence gives a point where $W'>0$,
and the increasing radial flux again preserves the sign.
Thus the tail is strictly monotone.
For either monotone tail, $v=|W-A|$ satisfies
\eqref{rstat:positive-tail}. Lemma~\ref{rstat:tail-exclusion}
excludes this possibility when $n=2$.
\end{proof}

\begin{corollary}\label{rstat:nonincreasing}
Under the assumptions of Theorem~\ref{rstat:bistable}, every
bounded nonnegative radial nonincreasing stationary solution
is one of the constants $0,a,1$, a profile in
\eqref{rstat:ground-class}, or a positive strictly decreasing
function satisfying
\begin{equation}\label{rstat:decreasing-middle-tail}
 a<U(0)<1,\qquad U(r)\to a\quad\text{as }r\to\infty.
\end{equation}
The last alternative is absent when $n=2$.
For $n\ge3$, it is absent under the condition
\begin{equation}\label{rstat:right-integral}
 \int_0^\delta
       \frac{f(a+s)}{s^{2(n-1)/(n-2)}}\,ds=\infty
       \quad\text{for some }\delta\in(0,1-a).
\end{equation}
For $n\ge3$, a nonconstant profile in
\eqref{rstat:middle-limit} must cross $a$ infinitely often if
both \eqref{rstat:right-integral} and
\begin{equation}\label{rstat:left-integral}
 \int_0^{\delta_1}
       \frac{-f(a-s)}{s^{2(n-1)/(n-2)}}\,ds=\infty
       \quad\text{for some }\delta_1\in(0,a)
\end{equation}
hold. The respective integral conditions follow from the
lower-power bounds
\begin{equation}\label{rstat:right-growth}
 f(a+s)\ge C_2s^p\quad\text{for }0<s\le\delta,\qquad
 C_2>0,\quad 1\le p\le\frac n{n-2},
\end{equation}
and
\begin{equation}\label{rstat:left-growth}
 -f(a-s)\ge C_3s^q\quad\text{for }0<s\le\delta_1,\qquad
 C_3>0,\quad 1\le q\le\frac n{n-2}.
\end{equation}
In particular, every nonconstant profile tending to $a$
crosses $a$ infinitely often if $f'(a)$ exists and is positive.
\end{corollary}

\begin{proof}
Theorem~\ref{rstat:bistable} gives the possible limits.
A nonconstant nonincreasing profile tending to $a$ stays above
$a$ at every finite radius. If $W'$ vanished at a positive
radius, the nonpositive differentiable function $W'$ would
have derivative zero there. Equation \eqref{rstat:ode} would
give $g(W)=0$, and uniqueness would make the profile constant.
Hence the decrease is strict.

For a monotone upper tail, $v=W-A$ solves
$-\Delta v=g(A+v)>0$. For a monotone lower tail,
$v=A-W$ solves $-\Delta v=-g(A-v)>0$.
Lemma~\ref{rstat:tail-exclusion} excludes both tails when $n=2$.
Suppose now that $n\ge3$.
The two changes of variables
\[
 z=(a+s)^m-a^m,\qquad z=a^m-(a-s)^m
\]
have derivatives bounded above and below by positive constants
on sufficiently small intervals. Each $z$ is also bounded
above and below by positive multiples of $s$.
Thus the corresponding integral in
\eqref{rstat:tail-integral} converges if and only if the
integral on the left of \eqref{rstat:right-integral} or
\eqref{rstat:left-integral}, respectively, converges.
The asserted divergences therefore exclude the respective
monotone tails. Theorem~\ref{rstat:bistable} leaves infinitely
many crossings when both tails are excluded.

The lower bounds for $f(a+s)$ and $-f(a-s)$ imply divergence of \eqref{rstat:right-integral} and \eqref{rstat:left-integral}, respectively, because the lower-bound exponents are at most $n/(n-2)$. If $f'(a)$ is positive, both bounds hold with exponent one.
\end{proof}

\subsection{Departure from zero and compact central profiles}
\label{rstat:zero-section}

For the bistable potential, define
\begin{equation}\label{rstat:width}
 B(z)=\sqrt{-2G(z)},\qquad
 J(z)=\int_0^z\frac{ds}{B(s)}
 \quad\text{for }0<z<A.
\end{equation}
The function $B$ is positive and increasing.
The finiteness of $J$ is precisely
\eqref{intro:finite-integral}, and does not depend on the
chosen positive upper endpoint below $A$.

\begin{proposition}\label{rstat:ground-existence}
Under \eqref{intro:bistable}, there is a nonzero bounded radial
stationary solution tending to zero.
Every such solution has compact support if and only if
$J(z)<\infty$ for one $z\in(0,A)$.
In the infinite-integral case, every nonzero bounded
nonnegative radial stationary solution is positive everywhere.
\end{proposition}

\begin{proof}
For existence, apply Theorem~1(i) of
Gazzola, Serrin, and Tang~\cite{GazzolaSerrinTang2000}, with
elliptic exponent two and nonlinearity $g$.
The function $g$ is continuous at zero, locally Lipschitz on
$(0,\infty)$, and integrable near zero.
Equation \eqref{rstat:bistable-potential} gives the first
positive zero $\beta$ of its primitive, with $g(\beta)>0$.
The next zero of $g$ is one, and local Lipschitz continuity
there gives $g(s)\le C_1(1-s)$ as $s\uparrow1$.
These verify the source hypotheses (H1), (H2), and (C1).
If $J<\infty$, source condition (1.5) holds.
If $J=\infty$, source condition (1.4) holds with
$\Phi=-G$ on a small interval, since $-G$ is increasing there.
The theorem gives a strictly decreasing radial ground state,
compact in the first case and positive in the second.

We prove the compactness criterion for every decaying profile.
Theorem~\ref{rstat:bistable} gives strict decrease before its
first zero. Suppose first that it remains positive for every
radius. Its energy tends to zero, so
$-W'\ge B(W)$ once $W<A$. Consequently, for $T>R$ sufficiently
large,
\[
 T-R\le\int_{W(T)}^{W(R)}\frac{dz}{B(z)}\le J(W(R)).
\]
Finite $J$ contradicts $T\to\infty$.

Conversely, suppose that the profile has finite support radius
$R$. For small positive $z$, let $r(z)$ be its inverse radius
and put $Y(z)=-W'(r(z))$. Then
\begin{equation}\label{rstat:incoming-inverse}
 Y(z)^2=B(z)^2+2(n-1)\int_0^z\frac{Y(s)}{r(s)}\,ds,
 \qquad
 R-r(z)=\int_0^z\frac{ds}{Y(s)}.
\end{equation}
Here $Y'=(n-1)/r-g/Y>0$ near zero.
Choose the interval so that $r\ge R/2$.
The first identity gives
\[
 Y(z)^2\le B(z)^2+C_2zY(z),\qquad
 Y(z)\le B(z)+C_2z,\qquad C_2=\frac{4(n-1)}R.
\]
Set $I(z)=\int_0^z[B(s)+C_2s]^{-1}\,ds$.
The second identity in \eqref{rstat:incoming-inverse} gives
$I(z)\le R-r(z)<\infty$ and $I(z)\to0$ as $z\to0$.
Since $B(s)+C_2s$ is increasing,
\[
 \frac z{B(z)+C_2z}\le I(z)\to0.
\]
Thus $B(z)/z\to\infty$, and $B(z)+C_2z\le2B(z)$ for small
$z$. It follows that $J(z)\le2I(z)<\infty$.

Finally, suppose that a nonzero bounded radial solution has
a zero. By \eqref{rstat:positive-sets}, either it has a compact
central component, already covered, or it leaves zero at some
finite radius $R\ge0$. For $r>R$ sufficiently close to $R$, we have $0<W(r)<A$, and \eqref{rstat:radial-integral} in differential form gives $(r^{n-1}W')'>0$, hence $W'>0$. Let $r(z)$ denote the inverse radius on the increasing branch near $R$. Since $E(R)=0$ and $E$ is nonincreasing by \eqref{rstat:energy-loss}, $Y(z)=W'(r(z))$ satisfies $Y(z)^2\le -2G(z)=B(z)^2$.
The finite distance from the zero gives
$J(z)\le\int_0^zY(s)^{-1}\,ds<\infty$.
Thus no such zero can occur when $J=\infty$.
\end{proof}

\begin{theorem}\label{rstat:outgoing}
Assume \eqref{intro:bistable} and let $R>0$.
There is a bounded nonnegative radial weak stationary solution
$V_R$ with
\begin{equation}\label{rstat:outgoing-values}
 V_R=0\quad\text{for }0\le r\le R,\qquad
 V_R>0\quad\text{for }r>R
\end{equation}
if and only if \eqref{intro:finite-integral} holds.
When it exists, it is unique, tends to $a$ as $r\to\infty$,
and its flux $W_R=V_R^m$ satisfies
\begin{equation}\label{rstat:outgoing-asymptotic}
 \frac{W_R'(r)}{B(W_R(r))}\to1,
 \qquad
 \frac{r-R}{J(W_R(r))}\to1
 \quad\text{as }r\downarrow R.
\end{equation}
\end{theorem}

\begin{proof}
Suppose first that \eqref{rstat:outgoing-values} holds.
The flux is $C^2$, with $W_R(R)=W_R'(R)=0$.
Near $R$, it has values in $(0,A)$, where
$(r^{n-1}W_R')'=-r^{n-1}g(W_R)>0$.
Thus $W_R'>0$ there.
Define its inverse radius $r(z)$ and speed
$Y(z)=W_R'(r(z))$. Differentiation gives
\begin{align}
 r(z)&=R+\int_0^z\frac{ds}{Y(s)},
       \label{rstat:outgoing-radius}\\
 Y(z)^2&=B(z)^2-2(n-1)\int_0^z\frac{Y(s)}{r(s)}\,ds.
       \label{rstat:outgoing-speed}
\end{align}
Integrating $YY'=-g-(n-1)Y/r$ from $z=0$, where $Y(0)=0$, gives \eqref{rstat:outgoing-speed}. Since the integral in \eqref{rstat:outgoing-speed} is nonnegative, $0<Y\le B$, so
$J(z)\le r(z)-R<\infty$.
Monotonicity of $B$ and finiteness of $J$ imply
\begin{equation}\label{rstat:small-width}
 \frac z{B(z)}\le J(z)\to0\quad\text{as }z\downarrow0.
\end{equation}
Using $r\ge R$ and $Y\le B$ in
\eqref{rstat:outgoing-speed}, we obtain
\begin{equation}\label{rstat:outgoing-ratio}
 0\le1-\frac{Y(z)^2}{B(z)^2}
 \le\frac{2(n-1)z}{RB(z)}
 \le\frac{2(n-1)}R J(z).
\end{equation}
By \eqref{rstat:outgoing-ratio}, $Y/B\to1$ as $z\downarrow0$. Integration of $1/Y$ proves both limits in \eqref{rstat:outgoing-asymptotic}.

Conversely, assume that $J$ is finite.
For small $z_0>0$, let $X$ be the closed subset
\[
 X=\{y\in C([0,z_0]):y(0)=1,\ 1/2\le y\le1\},
\]
equipped with the uniform norm.
For $y\in X$, define
\begin{align}
 r_y(z)&=R+\int_0^z\frac{ds}{B(s)y(s)},
       \label{rstat:fixed-radius}\\
 (Ty)(z)&=\left[1-
       \frac{2(n-1)}{B(z)^2}
             \int_0^z\frac{B(s)y(s)}{r_y(s)}\,ds
                 \right]^{1/2}\quad\text{for }z>0,
       & (Ty)(0)&=1.
       \label{rstat:fixed-map}
\end{align}
The expression subtracted from one is nonnegative and at most
$2(n-1)J(z_0)/R$, by \eqref{rstat:small-width}.
Choose $z_0$ so that $2(n-1)J(z_0)/R\le3/4$.
Then $T$ maps $X$ into itself, and continuity at zero follows
from $J(z)\to0$.

For $y,v\in X$, put $D=\|y-v\|_\infty$.
Since both functions are at least $1/2$,
\[
 |r_y(s)-r_v(s)|\le4D J(s).
\]
It follows that
\[
 \left|\frac{B(s)y(s)}{r_y(s)}
            -\frac{B(s)v(s)}{r_v(s)}\right|
 \le B(s)D\left(\frac1R+\frac{4J(s)}{R^2}\right).
\]
The two square roots in \eqref{rstat:fixed-map} have sum at
least one. Since $B$ is increasing, their difference is bounded by
\[
 |Ty(z)-Tv(z)|
 \le2(n-1)J(z_0)
       \left(\frac1R+\frac{4J(z_0)}{R^2}\right)D.
\]
Decrease $z_0$ until $2(n-1)J(z_0)(1/R+4J(z_0)/R^2)<1$.
The contraction theorem gives a unique fixed point $y\in X$.

Put $Y=By$ and $r=r_y$.
For $z>0$, equation \eqref{rstat:fixed-map} makes $Y^2$
continuously differentiable; since $Y>0$, we have $Y\in C^1$.
Also $r'=1/Y>0$.
Inverting $r$ gives a positive flux $W$ on
$(R,r(z_0)]$, with $W(R)=0$ and
\[
 W'=Y(W),\qquad W''=-g(W)-\frac{n-1}{r}W'.
\]
Since $0<Y\le B$ and $B(z)\to0$ as $z\downarrow0$, we have $W'(r)\to0$ as $r\downarrow R$. The displayed equation and $g(0)=0$ give $W''(r)\to0$. Therefore the extension $W=0$ for $r\le R$ is $C^2$ and satisfies the stationary equation across $R$.
Every other immediately positive branch satisfies
\eqref{rstat:outgoing-ratio}; its ratio $Y/B$ belongs to the
same set $X$ after reducing $z_0$. The contraction proves
local uniqueness, and positive-range ODE uniqueness continues it.

It remains to prove bounded global continuation.
Choose $r_1>R$ sufficiently close to $R$.
The energy has strictly decreased from zero, so
\[
 G(A)<e:=\tfrac12W'(r_1)^2+G(W(r_1))<0.
\]
Equality at the lower endpoint would give $W=A$, $W'=0$ and
the constant solution, contrary to departure from zero.
For $r\ge r_1$, the energy inequality confines $W$ to the
compact interval
$\{z\in[0,1]:G(z)\le e\}\subset(0,\beta)$.
Moreover, $W'(r)^2\le2(e-G(A))$ for $r\ge r_1$ by the energy identity. The pair $(W,W')$ remains in a compact subset of $(0,1)\times\R$, where the radial ODE is locally Lipschitz for $r\ge r_1>0$. ODE continuation gives a global positive bounded flux, which cannot return to zero or reach one.
Theorem~\ref{rstat:bistable} shows that its limit is $A$.
Taking the positive $m$-th root proves all the assertions.
\end{proof}

\begin{corollary}\label{rstat:vacuum-annulus}
Assume \eqref{intro:bistable} and
\eqref{intro:finite-integral}.
Let $Q$ be a nonzero compact radial stationary solution with
support radius $R_0$. For every $R\ge R_0$, the function
\begin{equation}\label{rstat:joined-profile}
 U_R(r)=
 \begin{cases}
 Q(r),&0\le r<R_0,\\
 0,&R_0\le r\le R,\\
 V_R(r),&r>R,
 \end{cases}
\end{equation}
is a bounded radial weak stationary solution tending to $a$.
Every bounded radial stationary solution with two positive
components has this form.
\end{corollary}

\begin{proof}
At $R_0$ the flux $Q^m$ and its first derivative vanish; at $R$ the flux $V_R^m$ and its first derivative vanish. By the radial equation and $g(0)=0$, the respective second derivatives tend to zero at $R_0$ and $R$.
Thus the flux in \eqref{rstat:joined-profile} is $C^2$ and
solves the equation throughout space.
The limit follows from Theorem~\ref{rstat:outgoing}.
Conversely, Theorem~\ref{rstat:bistable} makes the central
component a compact ground state and the other component an
exterior interval. The uniqueness in
Theorem~\ref{rstat:outgoing} identifies its exterior branch.
\end{proof}

For the reaction in Theorem~\ref{stat:bistable-example}, one may
take $m=3$, $R_0=1$, and $Q(r)=(1-r^2)_+/2$.
Formula \eqref{rstat:joined-profile} then gives a stationary
function for every $R\ge1$, with the same central value $1/2$.
For $R>1$ its zero set contains a genuine annulus.
Since that reaction has $f'(a)=6>0$, its exterior branch
crosses $a$ infinitely often by
Corollary~\ref{rstat:nonincreasing}.

\subsection{Examples of radial bistable solutions}
\label{rstat:examples-section}

\begin{corollary}\label{rstat:low-central-value}
Assume \eqref{intro:bistable}. For every $q\in(0,b]$ with
$q\ne a$, there is a unique bounded positive radial stationary
solution with $U(0)=q$. It tends to $a$ at infinity.
It crosses $a$ infinitely often when $n=2$, or when both
\eqref{rstat:right-growth} and \eqref{rstat:left-growth} hold.
In particular, it does so whenever $f'(a)$ exists and is positive.
\end{corollary}

\begin{proof}
The regular radial initial-value problem has a unique local
positive solution by the integral equation and positive-range
local Lipschitz continuity. If $q<b$, its initial energy is
$G(q^m)<0$. If $q=b$, the initial energy is zero and the
nonconstant solution immediately loses energy.
In either case choose a small positive radius $r_1$ with
$G(A)<E(r_1)<0$. The energy confines the continuation to a
compact positive subinterval of $(0,\beta)$ and bounds $W'$.
It therefore continues globally and remains positive.
Theorem~\ref{rstat:bistable} gives its limit $a$.
The oscillation assertions follow from that theorem and
Corollary~\ref{rstat:nonincreasing}.
\end{proof}

\begin{proposition}\label{rstat:oscillatory-example}
For every $n\ge2$ and $m>1$, the reaction
\begin{equation}\label{rstat:polynomial-reaction}
 f(s)=s(s-\tfrac12)(1-s)
\end{equation}
satisfies \eqref{intro:bistable} with $a=1/2$.
For every $q\in(0,1/2)$ there is a unique bounded positive
radial stationary solution with $U(0)=q$.
It tends to $1/2$ and crosses $1/2$ infinitely often.
\end{proposition}

\begin{proof}
The signs follow from \eqref{rstat:polynomial-reaction}, and
direct integration gives
\[
 F(1)=\frac{m(m-1)}{2(m+1)(m+2)(m+3)}>0.
\]
The regular radial solution with $W(0)=q^m$ initially has
negative energy. With $e=G(q^m)<0$, the energy bound $E(r)\le e$ gives $G(W(r))\le e$ and $|W'(r)|\le\sqrt{2(e-G(A))}$. The component of $\{z\in[0,1]:G(z)\le e\}$ containing $q^m$ is compact in $(0,1)$. These bounds ensure global positive continuation of $W$.
Theorem~\ref{rstat:bistable} gives its limit $a=1/2$.
Finally, $f'(1/2)=1/4>0$, so
Corollary~\ref{rstat:nonincreasing} gives infinitely many
crossings. Positive-range uniqueness gives uniqueness for the
prescribed central value.
\end{proof}

The alternative $(0,\infty)$ in \eqref{rstat:positive-sets}
also occurs. To give an explicit reaction, fix $n\ge2$ and
$m>1$, and put
\[
 \kappa=\frac{2m}{m-1},\qquad \gamma=\frac1m,
 \qquad A=\frac14,\qquad c=\frac1{16},\qquad a=A^{1/m},
\]
\[
 C_1=\kappa(\kappa+n-2)c,\qquad
 C_2=\frac{C_1}{A-c}.
\]
Define
\begin{equation}\label{rstat:isolated-zero-reaction}
 g(z)=
 \begin{cases}
 -C_1(z/c)^\gamma,&0\le z\le c,\\
 -C_1(A-z)/(A-c),&c\le z\le A,\\
 C_2(z-A)(1-z)/(1-A),&A\le z\le1,\\
 -mC_2(z^{1/m}-1),&z\ge1,
 \end{cases}
 \qquad f(s)=g(s^m).
\end{equation}

\begin{proposition}\label{rstat:isolated-zero}
The reaction \eqref{rstat:isolated-zero-reaction} is globally
Lipschitz and satisfies \eqref{intro:bistable} with the displayed
value of $a$. It admits a bounded nonnegative radial weak
stationary solution such that
\[
 U(0)=0,\qquad U(r)>0\quad\text{for }r>0,\qquad
 U(r)\to a\quad\text{as }r\to\infty.
\]
This solution crosses $a$ infinitely often.
\end{proposition}

\begin{proof}
The four branches of $g$ join continuously and have the
required signs. Their derivatives at $A$ agree and equal
$C_2$, so $f'(a)=ma^{m-1}C_2>0$.
For small $s$, one has $f(s)=-C_1c^{-1/m}s$; for $s\ge1$,
one has $f(s)=-mC_2(s-1)$. On the remaining compact interval
$f$ is continuous and piecewise continuously differentiable
with bounded derivative. Thus $f$ is globally Lipschitz.
Direct integration gives
\begin{align*}
 F(1)=G(1)
 &=C_1\left[-\frac{c}{\gamma+1}
       -\frac{A-c}{2}+\frac{(1-A)^2}{6(A-c)}\right]\\
 &=\frac{C_1(11m+13)}{32(m+1)}>0.
\end{align*}

Set $W(r)=cr^\kappa$ for $0\le r\le1$.
Since $\kappa\gamma=\kappa-2$,
\[
 \Delta W=C_1r^{\kappa-2}=-g(W).
\]
The inequality $\kappa>2$ makes this flux $C^2$ at the origin,
with zero value, gradient, and Laplacian there.
At $r=1$, continue the regular radial ODE from
$W(1)=c$ and $W'(1)=\kappa c$.
Its energy is
\[
 E(1)=\frac{\kappa^2c^2}{2}
       -\frac{C_1c}{\gamma+1}
     =-\frac{(n-1)\kappa^2c^2}{2(\kappa-1)}<0.
\]
The decreasing energy confines the continuation to a compact
positive subinterval of $(0,\beta)$ and bounds its derivative.
It therefore continues globally and remains positive.
Continuity of $g$ makes the flux $C^2$ across $r=1$.
Theorem~\ref{rstat:bistable} gives $W(r)\to A$.
Taking $U=W^{1/m}$ proves the asserted stationary solution.
Since $f'(a)>0$, Corollary~\ref{rstat:nonincreasing} gives
infinitely many crossings of $a$.
\end{proof}

\subsection{Families of radial profiles vanishing at the origin}
\label{rstat:origin-section}

A periodic equation for the inverse radius and slope of an increasing profile allows us to construct one bistable reaction with uncountably many radial stationary functions whose only zero is the origin.

\begin{lemma}\label{rstat:origin-periodic-coefficient}
Let $n\ge2$ and $\ell>2$.
There are $P>0$ and a positive smooth $P$-periodic function
$\kappa$ such that
\begin{equation}\label{rstat:origin-mean}
 k:=\frac1P\int_0^P\kappa(t)\,dt-(n-2)>\ell,
\end{equation}
and the period map of the linear equation
\begin{equation}\label{rstat:origin-linear}
 Z_t=\mathcal A(\kappa(t))Z,\qquad
 \mathcal A(q)=
 \begin{pmatrix}
 -1&-1\\ n-1&n-1-2q
 \end{pmatrix}
\end{equation}
has two distinct real eigenvalues $\lambda,\mu$ with
$|\lambda|>1$ and $0<|\mu|<1$.
\end{lemma}

\begin{proof}
Put $\nu=n-2$ and choose
\[
 T=
 \begin{cases}
 4,&\nu=0,\\
 \log(1+4\nu)/\nu,&\nu>0.
 \end{cases}
\]
Since $\mathcal A(0)^2=\nu\mathcal A(0)$, one has
$\exp(T\mathcal A(0))=I+4\mathcal A(0)$.
For $M>0$, put $\eta=M^{-1/2}$ and first take a periodic
coefficient equal to zero for time $T$ and equal to $M$ for
time $\eta$.
The characteristic polynomial of $\mathcal A(M)$ is
\[
 \xi^2-(n-2-2M)\xi+2M.
\]
As $M\to\infty$, its two eigenvalues are
$-1+O(M^{-1})$ and $-2M+n-1+O(M^{-1})$.
The spectral projection corresponding to the first tends to
$\operatorname{diag}(1,0)$. It follows that
\[
 \exp(\eta\mathcal A(M))\to
 \begin{pmatrix}1&0\\0&0\end{pmatrix}.
\]
Thus the period matrix tends to
\begin{equation}\label{rstat:origin-pulse-limit}
 \exp(\eta\mathcal A(M))\exp(T\mathcal A(0))
 \to
 \begin{pmatrix}-3&-4\\0&0\end{pmatrix}.
\end{equation}
Its determinant is positive for each finite $M$, since it is
\[
 \exp\bigl((n-2)(T+\eta)-2M\eta\bigr).
\]
For all sufficiently large $M$, the two eigenvalues are therefore
real and distinct, one of modulus greater than one and the other
of modulus strictly between zero and one. The mean of the
piecewise constant coefficient is
$\sqrt M/(T+M^{-1/2})$, which tends to infinity.
Choose and fix $M$ so large that the spectral inequalities and
\eqref{rstat:origin-mean} hold strictly.

Convolve this fixed periodic coefficient with a smooth periodic
mollifier and add a small positive constant. These approximations
are positive and smooth, converge in $L^1(0,T+\eta)$, and remain
uniformly bounded for the fixed $M$.
Normalize their fundamental matrices by $\Phi_i(0)=I$.
The integral equations and Gronwall's inequality give
\[
 \|\Phi_1(T+\eta)-\Phi_2(T+\eta)\|
 \le C_1\int_0^{T+\eta}|\kappa_1(t)-\kappa_2(t)|\,dt,
\]
where $C_1$ depends on the fixed coefficient bound and period.
Their means converge as well. A sufficiently close approximation,
with $P=T+\eta$, preserves all the strict inequalities above.
\end{proof}

\begin{lemma}\label{rstat:origin-backward-family}
Let $\mathcal V(t,Z)$ be a smooth $P$-periodic vector field near
$\R\times\{0\}\subset\R\times\R^2$, with
$\mathcal V(t,0)=0$.
Suppose that the derivative of its period map at zero has two
distinct real eigenvalues $\lambda,\mu$ satisfying
$|\lambda|>1$ and $|\mu|<1$.
There are $\sigma_0>0$ and solutions $Z_\sigma$ of
$Z_t=\mathcal V(t,Z)$ on $(-\infty,0]$, for
$|\sigma|<\sigma_0$, such that
\[
 Z_\sigma(t)\to0\quad\text{as }t\to-\infty.
\]
Their values at zero are distinct for distinct $\sigma$.
\end{lemma}

\begin{proof}
Let $\mathcal P$ denote the local period map.
In real eigenvector coordinates it has the form
\[
 \mathcal P(u,v)=(\lambda u,\mu v)+N(u,v),\qquad
 N(0)=0,\qquad DN(0)=0.
\]
Choose $\rho$ with $|\lambda|^{-1}<\rho<1$.
On a sufficiently small coordinate ball, $N$ is Lipschitz in the
maximum norm with a constant $\varepsilon$ such that
\begin{equation}\label{rstat:origin-contraction-bound}
 \max\left\{
 \frac{\varepsilon}{|\lambda|-\rho^{-1}},
 \frac{\varepsilon\rho}{1-|\mu|\rho}
 \right\}<\frac12.
\end{equation}
For sequences $\zeta=(\zeta_j)_{j\le0}$, use the norm
\[
 \|\zeta\|_\rho=\sup_{j\le0}\rho^j|\zeta_j|.
\]
For a real parameter $\sigma$, define
\begin{align}
 (\mathcal T_\sigma\zeta)_{j,1}
 &=\lambda^j\sigma-
   \sum_{l=j}^{-1}\lambda^{j-1-l}N_1(\zeta_l),
 \label{rstat:origin-sequence-first}\\
 (\mathcal T_\sigma\zeta)_{j,2}
 &=\sum_{l=-\infty}^{j-1}\mu^{j-1-l}N_2(\zeta_l).
 \label{rstat:origin-sequence-second}
\end{align}
The first sum is empty when $j=0$.
The two sums define Lipschitz maps in this sequence norm, with
constants bounded by the two quantities in
\eqref{rstat:origin-contraction-bound}.
For example, the first bound follows from
\[
 \sum_{l=j}^{-1}|\lambda|^{j-1-l}\rho^{j-l}
 \le\frac1{|\lambda|-\rho^{-1}},
\]
and the second follows from the geometric series with ratio
$|\mu|\rho$.
The linear term has norm at most $|\sigma|$.
For sufficiently small $\sigma_0>0$, the map
$\mathcal T_\sigma$ is consequently a contraction on
$\{\|\zeta\|_\rho\le2\sigma_0\}$ whenever
$|\sigma|\le\sigma_0$.
If $\|\zeta\|_\rho\le2\sigma_0$, then $|\zeta_j|\le2\sigma_0\rho^{-j}\le2\sigma_0$ for $j\le0$, so every $\zeta_j$ belongs to the coordinate ball.

The fixed-point equation gives
$\|\zeta^\sigma\|_\rho\le|\sigma|+\tfrac12\|\zeta^\sigma\|_\rho$.
Thus $\zeta^\sigma$ satisfies
\[
 \zeta^\sigma_{j+1}=\mathcal P(\zeta^\sigma_j),\qquad
 \zeta^\sigma_{0,1}=\sigma,\qquad
 |\zeta^\sigma_j|\le2|\sigma|\rho^{-j}.
\]
These identities follow directly from
\eqref{rstat:origin-sequence-first}--\eqref{rstat:origin-sequence-second}
at successive indices.
Return to the original vector coordinates and use the flow on each
interval $[jP,(j+1)P]$ to interpolate the sequence.
Periodicity makes the successive pieces agree.
After the coordinate ball is decreased if necessary, boundedness
of $D_Z\mathcal V$ and Gronwall's inequality give
\[
 \sup_{jP\le t\le(j+1)P}|Z_\sigma(t)|
 \le C_2|\zeta^\sigma_j|.
\]
The constant is independent of $j$, by periodicity.
Thus the interpolated solution tends to zero as $t\to-\infty$.
The equality $\zeta^\sigma_{0,1}=\sigma$ gives the asserted
distinctness.
\end{proof}

\begin{lemma}\label{rstat:origin-absorption-family}
Let $n\ge2$, $m>1$, and $d>0$.
There are a continuous function $h:[0,d]\to[0,\infty)$,
smooth and positive on $(0,d]$, a number $\sigma_0>0$, and
strictly increasing radial fluxes $w_\sigma$ on
$[0,R_\sigma]$, indexed by $|\sigma|<\sigma_0$, such that
\begin{equation}\label{rstat:origin-absorption-equation}
 w_\sigma''+\frac{n-1}{r}w_\sigma'=h(w_\sigma)
       \quad\text{for }0<r\le R_\sigma,\qquad
 w_\sigma(0)=0,\qquad w_\sigma(R_\sigma)=d.
\end{equation}
Each flux extends as a $C^2$ radial function at the origin.
The pairs $(R_\sigma,w_\sigma'(R_\sigma))$ are distinct.
Moreover, $s\mapsto h(s^m)$ belongs to $C^1([0,d^{1/m}])$,
with value and derivative zero at zero.
Writing $H(z)=\int_0^z h(s)\,ds$, one has
\begin{equation}\label{rstat:origin-finite-width}
 \int_0^d\frac{dz}{\sqrt{2H(z)}}<\infty.
\end{equation}
The energy of each branch is strictly negative at every positive
radius:
\begin{equation}\label{rstat:origin-negative-energy}
 \frac12w_\sigma'(r)^2-H(w_\sigma(r))<0
 \quad\text{for }0<r\le R_\sigma.
\end{equation}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{rstat:origin-periodic-coefficient} with
$\ell=2m/(m-1)$, and let $\kappa,P,k$ be as there.
Define
\begin{equation}\label{rstat:origin-base-profile}
 p(t)=C_1\exp\left(\int_0^t[\kappa(s)-(n-2)]\,ds\right),
 \qquad z(t)=\int_{-\infty}^t p(s)\,ds,
\end{equation}
where $C_1>0$ is chosen so that $z(0)=d$.
Both $p(t)$ and $z(t)$ are $e^{kt}$ times positive smooth
periodic functions. In particular, $z$ maps $(-\infty,0]$
strictly increasingly onto $(0,d]$.
Define $h$ by
\begin{equation}\label{rstat:origin-absorption-law}
 h(z(t))=\kappa(t)p(t)e^{-2t},\qquad h(0)=0.
\end{equation}
For $\gamma=1-2/k\in(1/m,1)$ there are $C_2,C_3>0$ such that
\[
 C_2z^\gamma\le h(z)\le C_3z^\gamma
 \quad\text{for }0<z\le d.
\]
The bounds by positive multiples of $z^\gamma$ give continuity of $h$ at zero and \eqref{rstat:origin-finite-width}.
Differentiation gives the exact formula
\begin{equation}\label{rstat:origin-absorption-derivative}
 h'(z(t))=
 [\kappa'(t)+\kappa(t)(\kappa(t)-n)]e^{-2t}.
\end{equation}
The derivative of $s\mapsto h(s^m)$ is therefore bounded in
absolute value by
$C_4\exp([k(m-1)/m-2]t)$ at $s=z(t)^{1/m}$.
This tends to zero as $t\to-\infty$, proving the asserted
$C^1$ extension.

The base flux $w_0(r)=z(\log r)$ has inverse radius
$r_0(z(t))=e^t$ and slope $y_0(z(t))=p(t)e^{-t}$.
For a second inverse radius and slope write
\begin{equation}\label{rstat:origin-inverse-variables}
 r_\sigma(z(t))=e^{t+X_\sigma(t)},\qquad
 y_\sigma(z(t))=p(t)e^{-t+Y_\sigma(t)}.
\end{equation}
The equations
\[
 \frac{dr_\sigma}{dz}=\frac1{y_\sigma},\qquad
 \frac{dy_\sigma}{dz}=
      \frac{h(z)}{y_\sigma}-\frac{n-1}{r_\sigma}
\]
are equivalent to
\begin{align}
 X_t&=e^{-X-Y}-1,
 \label{rstat:origin-inverse-first}\\
 Y_t&=\kappa(t)(e^{-2Y}-1)
          -(n-1)(e^{-X-Y}-1).
 \label{rstat:origin-inverse-second}
\end{align}
The linearization of this smooth periodic system at zero is
\eqref{rstat:origin-linear}.
By Lemma~\ref{rstat:origin-backward-family}, there are uncountably many solutions $(X_\sigma,Y_\sigma)$ tending to zero as $t\to-\infty$ and having distinct values at zero.

For each member of this family,
$dr_\sigma/dz=1/y_\sigma>0$ and $r_\sigma(z)\to0$ as
$z\downarrow0$. Its inverse defines $w_\sigma$ on
$[0,R_\sigma]$, where $R_\sigma=r_\sigma(d)>0$.
The derivative is $w_\sigma'=y_\sigma>0$, and the second
inverse equation proves \eqref{rstat:origin-absorption-equation}
with the same function $h$ for every $\sigma$.
The positive periodic factors in
\eqref{rstat:origin-base-profile} and the limits of
$X_\sigma,Y_\sigma$ give
\[
 w_\sigma(r)=O(r^k),\qquad
 w_\sigma'(r)=O(r^{k-1})\quad\text{as }r\to0.
\]
Equation \eqref{rstat:origin-absorption-equation} then gives
$w_\sigma''(r)=O(r^{k-2})$.
Since $k>2$, both $w_\sigma''$ and $w_\sigma'/r$ tend to
zero. The radial Hessian consequently extends continuously
by zero at the origin.
The map from $(X_\sigma(0),Y_\sigma(0))$ to
$(R_\sigma,y_\sigma(d))$ in
\eqref{rstat:origin-inverse-variables} is injective, proving
distinctness of the endpoint pairs.
Finally, multiplication of the equation by $w_\sigma'$ gives
\[
 \frac12w_\sigma'(r)^2-H(w_\sigma(r))
 =-(n-1)\int_0^r\frac{w_\sigma'(s)^2}{s}\,ds<0.
\]
The integral is finite by the estimates at the origin and
strictly positive because $w_\sigma'>0$.
\end{proof}

\begin{theorem}\label{rstat:origin-family}
For every $n\ge2$ and $m>1$, there is a globally Lipschitz
reaction $f\in C^1([0,\infty))$ satisfying
\eqref{intro:bistable} and \eqref{intro:finite-integral},
with intermediate zero $a\in(0,1)$ and $f'(a)>0$, for which
the stationary equation has an uncountable family of distinct
bounded nonnegative radial weak solutions $U_\sigma$ satisfying
\begin{equation}\label{rstat:origin-family-profile}
 U_\sigma(0)=0,\qquad U_\sigma(r)>0\quad\text{for }r>0,
 \qquad U_\sigma(r)\to a\quad\text{as }r\to\infty.
\end{equation}
Each $U_\sigma$ crosses $a$ infinitely often.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{rstat:origin-absorption-family} with
$d=1/16$ and put $A=1/4$.
Write $h_d=h(d)>0$ and define
\[
 C_1=\frac{h'(d)}{h_d}+\frac1{A-d},\qquad
 C_2=\frac{h_d e^{C_1(A-d)}}{A-d}>0.
\]
For a constant $C_3\ge0$ to be chosen, set
\begin{equation}\label{rstat:origin-family-reaction}
 g(z)=
 \begin{cases}
 -h(z),&0\le z\le d,\\
 -h_d\dfrac{A-z}{A-d}e^{C_1(z-d)},&d\le z\le A,\\
 C_2\dfrac{(z-A)(1-z)}{1-A}
       +C_3(z-A)^2(1-z)^2,&A\le z\le1,\\
 -mC_2(z^{1/m}-1),&z\ge1,
 \end{cases}
 \qquad f(s)=g(s^m).
\end{equation}
Put $G(z)=\int_0^z g(s)\,ds$.
The values and first derivatives match at $d,A,1$.
In particular, $g'(A)=C_2$ and $g'(1)=-C_2$.
The function $f$ is $C^1$ at zero by
Lemma~\ref{rstat:origin-absorption-family}, is $C^1$ with
bounded derivative on the remaining compact intervals, and is
affine for $s\ge1$. It is therefore globally Lipschitz and
belongs to $C^1([0,\infty))$.
The displayed formula gives the strict bistable signs, with
$a=A^{1/m}$ and $f'(a)=ma^{m-1}C_2>0$.
Since
\[
 \int_A^1(z-A)^2(1-z)^2\,dz=\frac{(1-A)^5}{30}>0,
\]
we can choose $C_3$ so large that
$F(1)=G(1)=\int_0^1g(z)\,dz>0$.
The finite-width condition follows from
\eqref{rstat:origin-finite-width}.

For each branch define
\[
 E_\sigma(r)=\frac12w_\sigma'(r)^2+G(w_\sigma(r)).
\]
Continue the local branch $w_\sigma$ from the point where it
reaches $d$. Its energy $E_\sigma(R_\sigma)$ is strictly negative by
\eqref{rstat:origin-negative-energy}.
Let $\beta\in(A,1)$ be the first positive zero of $G$ after
$A$. The connected component of
\[
 \{z\ge0:G(z)\le E_\sigma(R_\sigma)\}
\]
containing $d$ is a compact subinterval of $(0,\beta)$.
The decreasing energy and continuity confine the continuation
to this component and bound its derivative. Positive-range ODE
existence therefore continues it for all radii.
It remains positive for every $r>0$ and bounded by a constant
strictly below one.
Theorem~\ref{rstat:bistable} gives $w_\sigma(r)\to A$.
Taking $U_\sigma=w_\sigma^{1/m}$ proves
\eqref{rstat:origin-family-profile}.
Since $f'(a)>0$, Corollary~\ref{rstat:nonincreasing} gives
infinitely many crossings of $a$.
The endpoint pairs supplied by
Lemma~\ref{rstat:origin-absorption-family} are the distinct first
increasing crossing pairs at level $d$.
They give distinct global solutions by positive-range ODE uniqueness.
\end{proof}

\subsection{The integral condition and compact stationary solutions}
\label{intnec:section}

The finite integral in \eqref{ener:absorption} is also necessary for
the compactly supported radial stationary functions occurring at the bistable
threshold. Existence under this type of integral condition has a
classical elliptic antecedent in Gazzola, Serrin, and Tang
\cite[Theorem~1(i)]{GazzolaSerrinTang2000}. The sufficiency proof below uses the critical-radius theorem proved in Section~\ref{sec:thresholds}; the necessity proof is an inverse-profile calculation.

\begin{theorem}\label{intnec:characterization}
Let $n\ge1$, $m>1$, and assume \eqref{ener:bistable}.
The following statements are equivalent:
\begin{enumerate}
 \item the integral condition \eqref{ener:absorption} holds;
 \item there exists a nonzero bounded compactly supported radial
       nonincreasing weak stationary solution.
\end{enumerate}
Finiteness of the integral in \eqref{ener:absorption} is independent of the choice of $\delta_0\in(0,a)$.
\end{theorem}

\begin{proof}
We first prove that the existence of a compact radial stationary
function forces \eqref{ener:absorption}.
Let $W=U^m$ be a nonzero compact radial nonincreasing stationary
flux, and let $R$ be its support radius.
The regularity and strict decrease in
Lemma~\ref{ener:stationary-properties} use only the bistable signs,
local Lipschitz continuity, and the given compactness. Applying
that regularity argument under these hypotheses gives $W\in C_c^2$,
$W'(r)<0$ for $0<r<R$, and $W(R)=W'(R)=0$.

For small $z>0$, define its inverse radius $r(z)$ and speed
$Y(z)=-W'(r(z))$.
Set $g(z)=f(z^{1/m})$, $G(z)=F(z^{1/m})$, and
$B(z)=\sqrt{-2G(z)}$.
The negative reaction near zero makes $B$ positive and increasing.
Direct differentiation and integration from the known endpoint give
\begin{equation}\label{intnec:inverse-identities}
 Y(z)^2=B(z)^2+
       2(n-1)\int_0^z\frac{Y(s)}{r(s)}\,ds,\qquad
 R-r(z)=\int_0^z\frac{ds}{Y(s)}.
\end{equation}
For $0<\varepsilon<z$, $\int_\varepsilon^z ds/Y(s)=r(\varepsilon)-r(z)$. Letting $\varepsilon\downarrow0$ gives the finite value $R-r(z)$ in \eqref{intnec:inverse-identities}.
The equation
$Y'=(n-1)/r-g/Y>0$ makes $Y$ increasing.
On a sufficiently small interval, $r\ge R/2$, so the first
identity in \eqref{intnec:inverse-identities} yields
\begin{equation}\label{intnec:speed-upper}
 Y(z)^2\le B(z)^2+C_1zY(z),\qquad
 Y(z)\le B(z)+C_1z,\qquad C_1=\frac{4(n-1)}R.
\end{equation}

Define
\[
 I(z)=\int_0^z\frac{ds}{B(s)+C_1s}.
\]
Equations \eqref{intnec:inverse-identities} and
\eqref{intnec:speed-upper} give
$I(z)\le R-r(z)<\infty$ and $I(z)\to0$.
Since $B(s)+C_1s$ is increasing,
\[
 \frac{z}{B(z)+C_1z}\le I(z)\to0.
\]
Since $z/(B(z)+C_1z)=(B(z)/z+C_1)^{-1}\to0$ as $z\downarrow0$, we obtain $B(z)/z\to\infty$.
Consequently $B(s)+C_1s\le2B(s)$ for all sufficiently small $s$,
and
\[
 \int_0^z\frac{ds}{B(s)}\le2I(z)<\infty.
\]
This is \eqref{ener:absorption}.
The argument also includes $n=1$, when $C_1=0$.

For sufficiency in dimensions $n\ge2$, fix any height $\eta>a$.
Theorem~\ref{ener:sharp-radius} supplies a finite critical radius
whose solution converges uniformly to a nonzero compact radial
nonincreasing stationary function. Its hypotheses are exactly the strict bistable signs, positive
weighted area, and the assumed integral condition.

For $n=1$, a direct quadrature gives the same conclusion.
Let $b\in(a,1)$ be the unique positive zero of $F$ from
\eqref{ener:potential-root}, and put $H=b^m$.
The function $G(z)=F(z^{1/m})$ is negative for $0<z<H$, and
$G(H)=0$, $G'(H)=f(b)>0$.
Hence
\[
 R=\int_0^H\frac{dz}{\sqrt{-2G(z)}}<\infty.
\]
Finiteness at zero is the assumed integral condition.
At $H$, it follows from
$-2G(z)\sim2f(b)(H-z)$.
Define $W$ on $[0,R]$ by inverting
\[
 r=\int_{W(r)}^H\frac{dz}{\sqrt{-2G(z)}}.
\]
Then $W(0)=H$, $W(R)=0$, and
$W'=-\sqrt{-2G(W)}$ on $(0,R)$.
In particular, $W'(0)=W'(R)=0$ and
$W''=-g(W)$ there.
The endpoint limits of this second derivative give a $C^2$ even
extension at zero and a $C^2$ zero extension at $R$.
Thus $x\mapsto W(|x|)^{1/m}$ is the required stationary density.

Finally, $B$ is continuous and positive on every closed subinterval
of $(0,a^m]$. Changing $\delta_0$ within $(0,a)$ adds or removes
only a finite integral away from zero. 
\end{proof}

\begin{proposition}\label{intnec:decaying-radial}
Assume \eqref{ener:bistable} and \eqref{ener:absorption}.
Every bounded nonnegative radial weak stationary function satisfying
$U(r)\to0$ as $r\to\infty$ has compact support.
\end{proposition}

\begin{proof}
The zero solution is immediate. As before, its flux $W=U^m$ is
$C^2$ by Poisson regularity. Choose $R_0>0$ so that
$0\le U(r)<\delta_0<a$ for every $r\ge R_0$.
If $W(r_0)=0$ at some $r_0\ge R_0$, then $W$ vanishes for every
$r\ge r_0$. Indeed, if it were positive at a later radius, its
positive maximum on $[r_0,\infty)$ would be attained at an interior
point, since $W(r_0)=0$ and $W(r)\to0$. At that maximum,
$W'=0$ and $W''\le0$, whereas the equation gives
$W''=-g(W)>0$. This is impossible.

It remains to exclude a strictly positive tail.
On that tail,
\[
 (r^{n-1}W')'=-r^{n-1}g(W)>0.
\]
If $W'\ge0$ at one radius, the strict increase of the weighted radial derivative gives $W'>0$ at every larger radius, contradicting $W\to0$.
Thus $W'<0$ throughout the tail, and
\[
 W''=-g(W)-\frac{n-1}{r}W'>0.
\]
The increasing negative derivative tends to zero; a negative limit
would force $W$ below zero.
The radial energy
$\frac12(W')^2+G(W)$ therefore tends to zero, and its nonpositive
derivative makes it nonnegative at every preceding tail radius.
Consequently,
\[
 -W'(r)\ge B(W(r)).
\]
For $T>R_0$, integration gives
\[
 T-R_0\le
 \int_{W(T)}^{W(R_0)}\frac{dz}{B(z)}
 \le J(W(R_0))<\infty.
\]
The right side is independent of $T$, a contradiction as
$T\to\infty$. A finite zero must therefore occur, and the first
part of the proof makes the later tail identically zero.
\end{proof}

\section{Decaying stationary solutions and symmetry}\label{sec:stationary-symmetry}
\subsection{Classification of compact and decaying bistable equilibria}
\label{classstat:section}

Continuity at zero suffices for the stationary regularity and support arguments below. The component classification uses local Lipschitz continuity at positive values. Each statement specifies its regularity hypotheses.

\begin{lemma}\label{r5ell:weak-regularity}
Let $n\ge2$, $m>1$, and $f\in C([0,\infty))$. If $U$ is a bounded
nonnegative weak stationary solution, then $w=U^m$ has a representative
in $W^{2,p}_{\mathrm{loc}}(\mathbb R^n)$ for every finite $p>1$,
and hence in $C^{1,\alpha}_{\mathrm{loc}}(\mathbb R^n)$ for every
$0<\alpha<1$. If $f$ is locally Lipschitz on $(0,\infty)$,
then $w\in C^2(\{w>0\})$.
\end{lemma}

\begin{proof}
The weak equation reads $\Delta w=-f(w^{1/m})$. Its right-hand
side is locally bounded. Interior Poisson estimates therefore give
$w\in W^{2,p}_{\mathrm{loc}}$ for every finite $p>1$; see
\cite[Sections 9.4--9.5]{GilbargTrudinger2001}. Sobolev embedding,
with $p$ arbitrarily large, gives the asserted $C^{1,\alpha}$
regularity. On each compact subset of $\{w>0\}$, the function
$s\mapsto f(s^{1/m})$ is Lipschitz on the range of $w$.
The right-hand side is consequently locally H\"older continuous
there, and the interior Schauder estimate gives $w\in C^2$.
\end{proof}

\begin{lemma}
\label{classstat:convex}
Let $h\in C([0,d])$, where $d>0$, satisfy $h(0)=0$ and
$h(s)>0$ for $0<s\le d$. Set
\[
 H(s)=\int_0^s h(t)\,dt,\qquad
 K(s)=\int_0^s\frac{dt}{\sqrt{2H(t)}}.
\]
Suppose $K(d)<\infty$. Let $z\in C([a,\infty))$ be nonnegative
and nonincreasing, with $z\le d$, $z(r)\to0$, and
\begin{equation}\label{classstat:convex-ineq}
 z''\ge h(z)\qquad\text{in distributions on }(a,\infty).
\end{equation}
Then
\begin{equation}\label{classstat:extinction-bound}
 z(r)=0\qquad\text{for }r\ge a+K(z(a)).
\end{equation}
\end{lemma}

\begin{proof}
Since $h(z)\ge0$, the function $z$ is convex. In particular it is
locally Lipschitz on $(a,\infty)$, its right derivative
$p=z'_+$ is nondecreasing, and $p\le0$. Moreover $p(r)\to0$ as
$r\to\infty$: a strictly negative limiting derivative is incompatible
with nonnegativity of $z$.

We show that, at every point of differentiability of $z$,
\begin{equation}\label{classstat:convex-energy}
 \frac12z'(r)^2\ge H(z(r)).
\end{equation}
To account for possible jumps of the derivative, convolve $z$
on a compact subinterval of
$(a,\infty)$ with a nonnegative smooth approximate identity. The
resulting functions $z_\varepsilon$ satisfy
\[
 z'_\varepsilon\le0,\qquad
 z''_\varepsilon\ge (h(z))*\rho_\varepsilon.
\]
Thus, if $a<r<s$ are points of differentiability, multiplication by
$z'_\varepsilon$ and integration give
\[
 \frac12z'_\varepsilon(s)^2-
 \frac12z'_\varepsilon(r)^2
 \le\int_r^s z'_\varepsilon(t)
               ((h(z))*\rho_\varepsilon)(t)\,dt.
\]
For every $a<r<s<\infty$, the convexity of $z$ bounds $z'$ almost everywhere on a compact neighbourhood of $[r,s]$ in $(a,\infty)$, and hence bounds $z'_\varepsilon$ there uniformly for small $\varepsilon$. Hence, as $\varepsilon\downarrow0$, dominated
convergence and the chain rule for locally Lipschitz functions give
\[
 \frac12z'(s)^2-\frac12z'(r)^2
 \le H(z(s))-H(z(r)).
\]
Choose differentiability points $s\to\infty$. Since $z(s)\to0$ and
$z'(s)\to0$, this proves \eqref{classstat:convex-energy}.

On every compact interval on which $z>0$, the composition $K(z)$
is absolutely continuous and satisfies
\[
 \frac{d}{dr}K(z(r))
 =\frac{z'(r)}{\sqrt{2H(z(r))}}\le-1
 \qquad\text{for almost every }r.
\]
Consequently, if $a<r_0<r$ and $z(r)>0$, then
$r-r_0\le K(z(r_0))-K(z(r))<K(z(r_0))$.
Letting $r_0\downarrow a$ yields $r<a+K(z(a))$.
Consequently $z(r)>0$ implies $r<a+K(z(a))$, which is \eqref{classstat:extinction-bound}. If $z(a)=0$, then $0\le z(r)\le z(a)=0$ for $r\ge a$.
\end{proof}

\begin{theorem}
\label{classstat:compact}
Let $n\ge2$, $R_0>0$, and let $h,H,K,d$ be as in
Lemma~\ref{classstat:convex}. Suppose
$w\in C(\{x:|x|\ge R_0\})$, $0\le w\le d$, and
\begin{equation}\label{classstat:exterior-ineq}
 \begin{aligned}
  \Delta w&\ge h(w)\quad\text{in distributions on }\{|x|>R_0\},\\
  w(x)&\to0\quad\text{as }|x|\to\infty.
 \end{aligned}
\end{equation}
Put $M_0=\max_{|x|=R_0}w(x)$. Then
\[
 w(x)=0\qquad\text{if }|x|\ge R_0+K(M_0).
\]
\end{theorem}

\begin{proof}
Define $M(r)=\max_{|x|=r}w(x)$ for $r\ge R_0$.
This is a continuous function tending to zero. Since $\Delta w\ge0$
in distributions, $w$ satisfies the subharmonic mean-value inequality.
To justify the mean-value inequality, convolve with a nonnegative smooth approximate identity and pass to the limit by continuity.
The corresponding maximum principle on annuli gives, for
$R_0\le r<s<T$,
\[
 M(s)\le\max\{M(r),M(T)\}.
\]
Letting $T\to\infty$ shows that $M$ is nonincreasing.

We next establish $M''\ge h(M)$ in distributions. Suppose a
$C^2$ function $\phi$ touches $M$ from above at $r>R_0$.
Choose $x_r$ on $\{|x|=r\}$ with $w(x_r)=M(r)$.
The function $x\mapsto w(x)-\phi(|x|)$ then has a local maximum
at $x_r$. We claim that
\[
 \phi''(r)+\frac{n-1}{r}\phi'(r)\ge h(M(r)).
\]
Otherwise, continuity gives a number $C_1>0$ and a ball about
$x_r$ on which $v(x)=w(x)-\phi(|x|)$ satisfies
$\Delta v\ge C_1$ in distributions. Applying the subharmonic
mean-value inequality to
$v(x)-C_1|x-x_r|^2/(2n)$ contradicts the local maximum of $v$
at $x_r$. This proves the claim.
The nonincrease of $M$ forces $\phi'(r)\le0$, whence
\begin{equation}\label{classstat:upper-test}
 \phi''(r)\ge h(M(r)).
\end{equation}
To obtain the distributional inequality, choose on a compact interval
$P\in C^2$ with $P''=h(M)$ and set $N=M-P$.
Every $C^2$ upper touching test for $N$ has nonnegative second
derivative, by \eqref{classstat:upper-test}. The nonnegativity of these second derivatives implies that $N$ is convex. Indeed, if its graph lay strictly above a chord, then
subtracting that chord and a sufficiently small positive multiple
of $(r-a_1)(a_2-r)$, where $a_1<a_2$ are the chord endpoints,
would give a positive interior maximum. At that point the chord
plus this concave quadratic, shifted by the maximum, would be an
upper touching test with negative second derivative. This is
impossible. Thus $N''\ge0$ in distributions and
$M''\ge h(M)$. Lemma~\ref{classstat:convex} now applies.
\end{proof}

\begin{lemma}\label{classstat:smp}
Let $h\in C([0,d])$ satisfy $h(0)=0$ and $h(s)>0$ for
$0<s\le d$, and put $H(s)=\int_0^s h(t)\,dt$. Suppose
\[
 \int_0^d\frac{ds}{\sqrt{H(s)}}=\infty.
\]
If $\Omega\subset\mathbb R^n$ is open and connected and
$u\in C^1(\Omega)$ satisfies
\[
 0\le u\le d,\qquad
 \Delta u\le h(u)\quad\text{in distributions on }\Omega,
\]
then either $u\equiv0$ or $u>0$ in $\Omega$.
\end{lemma}

\begin{proof}
Suppose that $u$ has both a positive point and an interior zero.
Choose a ball $B_R(y)\Subset\Omega$ such that $u>0$ in $B_R(y)$
and $u(x_0)=0$ at some $x_0\in\partial B_R(y)$.
Such a ball is obtained by taking a point of $\{u>0\}$ sufficiently
close to its relative boundary in $\Omega$ and using its distance
to that boundary. Translate its centre to the origin and set
\[
 A=B_R\setminus\overline B_{R/2},\qquad
 \mu=\min_{|x|=R/2}u(x)>0.
\]
Extend $h$ continuously to $\mathbb R$. For the Dirichlet problem
\[
 \Delta v=h(v)\ \text{in }A,\qquad
 v=\mu\ \text{on }\partial B_{R/2},\qquad
 v=0\ \text{on }\partial B_R,
\]
the constant functions $0$ and $\mu$ are a subsolution and a
supersolution, respectively. The minimality principle of Dumont,
Dupaigne, Goubet, and R\u adulescu
\cite[Proposition~2.1 and Corollary~2.2]{DumontEtAl2007}
therefore gives a minimal nonnegative solution $v$, with
$0\le v\le\mu$. That principle requires continuity of $h$ and
applies to the present smooth annulus. Applied to the supersolution
$u$, it also gives $v\le u$ in $A$.
Rotating $v$ produces another nonnegative solution with the same
boundary values. Minimality, first for a rotation and then for its
inverse, implies that $v(x)=V(|x|)$.
Poisson boundary estimates give $v\in C^1(\overline A)$;
the radial equation then gives $V\in C^2([R/2,R])$ and
\[
 V''+\frac{n-1}{r}V'=h(V),\qquad
 V(R/2)=\mu,\qquad V(R)=0.
\]

We claim that $V'(R)<0$. Nonnegativity gives $V'(R)\le0$.
If $V'(R)=0$, integration of the radial equation shows that
$V'\le0$. Hence there is $\alpha\in(R/2,R]$ such that
$V>0$ on $[R/2,\alpha)$, $V=0$ on $[\alpha,R]$, and
$V(\alpha)=V'(\alpha)=0$.
On $[R/2,\alpha)$ the function $P=-V'$ is positive and
decreasing, since $V''=h(V)-(n-1)V'/r>0$.
The energy identity gives
\[
 \frac12P(r)^2-H(V(r))
 =\int_r^\alpha\frac{n-1}{t}P(t)^2\,dt
 \le C_1(\alpha-r)P(r)^2,
\]
where $C_1=2(n-1)/R$.
For $r$ sufficiently close to $\alpha$, this implies
$P(r)\le2\sqrt{H(V(r))}$. Integrating first to a point below
$\alpha$ and then taking the limit gives
\[
 \int_0^{V(r)}\frac{ds}{\sqrt{H(s)}}
 =\int_r^\alpha\frac{P(t)}{\sqrt{H(V(t))}}\,dt
 \le2(\alpha-r)<\infty,
\]
contrary to the assumed divergence. Thus $V'(R)<0$.
Since $u\ge v$ in $A$ and $u(x_0)=v(x_0)=0$, the inward
directional derivative of $u$ at $x_0$ is at least $-V'(R)>0$.
This contradicts $\nabla u(x_0)=0$ at an interior minimum.
\end{proof}

\begin{proposition}
\label{classstat:compact-balls}
Let $n\ge2$, $m>1$, and let
$f\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfy $f(0)=0$. Suppose $U$ is a nonzero, nonnegative,
bounded, compactly supported weak stationary solution.
Then there are pairwise disjoint open balls $B_{R_j}(x_j)$,
with a finite or countable index set, and functions
$W_j\in C^2([0,R_j])$ such that
\begin{align}
 \{U>0\}&=\bigcup_j B_{R_j}(x_j),
 \label{classstat:balls}\\
 U(x)^m&=W_j(|x-x_j|)
       \quad\text{for }x\in B_{R_j}(x_j),
 \label{classstat:component-flux}\\
 W_j'(r)&<0\quad\text{for }0<r<R_j,\qquad
 W_j'(0)=0,\qquad W_j(R_j)=W_j'(R_j)=0.
 \label{classstat:component-boundary}
\end{align}
Each zero-extended component is itself a weak stationary solution.
If, in addition, $f<0$ on $(0,s_0)$ for some $s_0>0$, then
only finitely many balls occur.
\end{proposition}

\begin{proof}
Set $w=U^m$ and $g(s)=f(s^{1/m})$. By
Lemma~\ref{r5ell:weak-regularity}, $w\in C^1(\mathbb R^n)$.
The function $g$ is continuous on $[0,\infty)$ and locally
Lipschitz on $(0,\infty)$.

Choose a ball whose interior contains the support of $w$.
We apply the ball-decomposition result of Brock and Tak\'a\v c
\cite{BrockTakac2019}, with the diffusion coefficient
equal to one and the source reaction equal to $g$.
At each positive zero $\tau$ of $g$, the decomposition result requires an
upper bound below $\tau$ by a comparison function satisfying the
strong maximum principle. Local Lipschitz continuity of $g$ on
$(0,\infty)$ and $g(\tau)=0$ give constants $C_2>0$ and
$\varepsilon_\tau\in(0,\tau)$, depending on $\tau$, such that
\[
 g(s)\le C_2(\tau-s)
 \quad\text{for }\tau-\varepsilon_\tau\le s\le\tau.
\]
The choice $\varphi(t)=C_2t$ gives
$\int_0^\varepsilon(\int_0^t\varphi(s)\,ds)^{-1/2}dt=\infty$.
The decomposition result gives \eqref{classstat:balls},
\eqref{classstat:component-flux}, and strict decrease.
The cited decomposition gives $W_j(R_j)=0$. Since $w\ge0$,
every point of a component boundary is a minimum of $w$.
Its global $C^1$ regularity therefore gives $W'_j(R_j)=0$,
while radial differentiability gives
$W'_j(0)=0$. The radial equation and continuity of $g$ give
\[
 W_j'(r)=-r^{1-n}\int_0^r t^{n-1}g(W_j(t))\,dt,
 \qquad W_j''(0)=-\frac{g(W_j(0))}{n}.
\]
At the outer endpoint, the equation
$W_j''=-(n-1)W_j'/r-g(W_j)$ gives $W_j''(r)\to0$ as
$r\uparrow R_j$. Thus $W_j\in C^2([0,R_j])$, and its radial
extension by zero belongs to $C^2(\mathbb R^n)$. Its equation
holds on both sides of the boundary and on the boundary itself.

Assume now $f<0$ on $(0,s_0)$. At the maximum of any component,
the elliptic equation gives $g(W_j(0))\ge0$, so
$W_j(0)\ge s_0^m$. Let
\[
 C_3=\max_{0\le s\le\|w\|_\infty}\max\{g(s),0\}.
\]
The existence of a nonzero component implies $C_3>0$.
Integrating its radial equation gives
\[
 -W'_j(r)=r^{1-n}\int_0^r t^{n-1}g(W_j(t))\,dt
 \le\frac{C_3}n r.
\]
Consequently
\[
 s_0^m\le W_j(0)
 =\int_0^{R_j}-W'_j(r)\,dr
 \le\frac{C_3 R_j^2}{2n},
 \qquad R_j\ge\sqrt{\frac{2ns_0^m}{C_3}}.
\]
Pairwise disjoint balls with this common positive lower bound
on their radii cannot all lie in a fixed bounded set unless their
number is finite.
\end{proof}

\begin{lemma}\label{classstat:component-cut}
Let $n\ge2$, $m>1$, and let $f\in\Lip_{\mathrm{loc}}([0,\infty))$
satisfy $f(0)=0$. Let $U$ be any bounded nonnegative weak
stationary solution, and let $D$ be a connected
component of $\{U>0\}$. Then
\[
 w_D(x)=\begin{cases}U(x)^m,&x\in D,\\0,&x\notin D\end{cases}
\]
belongs to $C^2(\mathbb R^n)$ and satisfies
$\Delta w_D+f(w_D^{1/m})=0$ pointwise.
Every bounded component $D$ is a ball, and the flux is strictly
decreasing in its radius about the centre of that ball.
If $f<0$ on $(0,s_0)$ for some $s_0>0$, the family of bounded
positive components is locally finite.
\end{lemma}

\begin{proof}
Lemma~\ref{r5ell:weak-regularity} gives $w=U^m\in C^1$.
Since $f$ is locally Lipschitz on $[0,\infty)$, the function
$s\mapsto f(s^{1/m})$ is locally H\"older continuous, including
at zero. Interior Schauder estimates therefore give
$w\in C^2(\mathbb R^n)$. At a zero $x_0$ of $w$,
nonnegativity implies $\nabla w(x_0)=0$ and
$D^2w(x_0)\ge0$. Since
$\operatorname{tr}D^2w(x_0)=-f(0)=0$, we have $D^2w(x_0)=0$.
In particular, at every $x_0\in\partial D$,
\[
 w(x)=o(|x-x_0|^2),\qquad
 \nabla w(x)=o(|x-x_0|),\qquad
 D^2w(x)\to0\quad\text{as }x\to x_0.
\]
The estimates at the boundary point show successively that $w_D$ is differentiable at $x_0$ with derivative zero, that its gradient is differentiable there with derivative zero, and that its second derivatives are
continuous there. Thus $w_D\in C^2$, with zero gradient and
Hessian on $\partial D$. Its equation holds in $D$, in the
interior of its complement, and on $\partial D$.
If $D$ is bounded, Proposition~\ref{classstat:compact-balls}
applies to $w_D^{1/m}$; connectedness of $D$ leaves one ball.

Under the additional sign condition, the radius estimate in that proposition gives a common lower bound $r_*>0$ on the radii of all bounded positive components. Every such ball meeting a fixed ball
$B_M$ contains a ball of radius $r_*/2$ whose centre lies in
$B_{M+r_*/2}$. Those smaller balls are disjoint and lie in
$B_{M+r_*}$. Volume comparison therefore shows that only finitely
many bounded components meet $B_M$.
\end{proof}

\begin{proposition}\label{r6stat:bounded-components}
Let $n\ge2$, $m>1$, and let
$f\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfy \eqref{intro:bistable}.
Every bounded nonnegative weak stationary function $U$ whose
positive components are bounded has a representation
\begin{equation}\label{r6stat:component-sum}
 U(x)=\sum_{j\in J}Q_j(x-x_j),
\end{equation}
where $J$ is empty, finite or countably infinite, each $Q_j$ is
a nonzero compact radial stationary function centred at the origin,
and its positive set is a ball $B_{R_j}$.
The balls $B_{R_j}(x_j)$ are pairwise disjoint.
Conversely, every such collection defines a bounded weak stationary
function by \eqref{r6stat:component-sum}.
In either direction, each compact set meets only finitely many
closed balls $\overline B_{R_j}(x_j)$, and
\[
 0\le U<1,\qquad b<Q_j(0)<1\quad\text{for every }j\in J.
\]
If $J$ is infinite, then
\begin{equation}\label{r6stat:infinite-limits}
 \liminf_{|x|\to\infty}U(x)=0,\qquad
 \limsup_{|x|\to\infty}U(x)\ge b.
\end{equation}
\end{proposition}

\begin{proof}
Put $w=U^m$ and $g(s)=f(s^{1/m})$.
Lemma~\ref{r5ell:weak-regularity} gives
$w\in C^1\cap W^{2,p}_{\mathrm{loc}}(\mathbb R^n)$ for every
finite $p>1$. Fix a bounded component $D$ of $\{w>0\}$, and define
$w_D=w$ on $D$ and $w_D=0$ elsewhere.
Nonnegativity gives $w=\nabla w=0$ on $\partial D$.
Consequently $w_D\in C^1(\mathbb R^n)$ and
$\partial_iw_D=\mathbf1_D\partial_iw$.

We verify that $\partial_{ij}w_D=\mathbf1_D\partial_{ij}w$ in distributions, so extension by zero across $\partial D$ introduces no boundary measure in the second derivatives.
For $z=\partial_iw$ and $\varepsilon>0$, define
\[
 z_\varepsilon(x)=
 \begin{cases}
 \operatorname{sgn}(z(x))(|z(x)|-\varepsilon)_+,&x\in D,\\
 0,&x\notin D.
 \end{cases}
\]
Continuity and the boundary value $z=0$ make
$\operatorname{supp}z_\varepsilon$ a compact subset of $D$.
The Sobolev truncation rule therefore gives
\[
 z_\varepsilon\in W^{1,p}(\mathbb R^n),\qquad
 \nabla z_\varepsilon
   =\mathbf1_D\mathbf1_{\{|z|>\varepsilon\}}\nabla z.
\]
Since $\nabla z=0$ almost everywhere on $\{z=0\}$,
dominated convergence gives
$z_\varepsilon\to\mathbf1_Dz$ in $W^{1,p}(\mathbb R^n)$.
Repeating the weak-derivative calculation for every $i$ proves
\[
 w_D\in W^{2,p}(\mathbb R^n),\qquad
 \Delta w_D=\mathbf1_D\Delta w=-g(w_D)
       \quad\text{almost everywhere}.
\]
Here $g(0)=0$ identifies the equation outside $D$.
Thus $w_D^{1/m}$ is a compact weak stationary function.

By Proposition~\ref{classstat:compact-balls} and the connectedness
of $D$, the set $D$ is one ball and its profile is strictly
decreasing about its centre.
The equation at its maximum gives $Q_j(0)\le1$.
Equality would force the flux to remain one by positive-range
uniqueness for the radial integral equation
\eqref{rstat:radial-integral}.
Since the flux vanishes at $R_j$, one has $Q_j(0)<1$.
The radial integral equation gives $(Q_j^m)'(r)=O(r)$ at zero.
The integrand in the energy identity is therefore integrable there.
Integrating \eqref{rstat:energy-loss} gives
\[
 F(Q_j(0))=(n-1)\int_0^{R_j}
             \frac{|(Q_j^m)'(r)|^2}{r}\,dr>0.
\]
The signs in \eqref{intro:bistable} therefore give $Q_j(0)>b$.
The positive components are at most countable, since each contains
a distinct point of $\mathbb Q^n$. Their zero extensions give
\eqref{r6stat:component-sum} pointwise.

For completeness, let
\[
 C_1=\max_{0\le s\le1}\max\{g(s),0\}>0,\qquad
 r_0=\left(\frac{2na^m}{C_1}\right)^{1/2}.
\]
The radial integral identity gives
$-(Q_j^m)'(r)\le C_1r/n$ for $0<r<R_j$.
Since $Q_j(0)>a$, integration yields $R_j\ge r_0$.
Every closed ball $\overline B_{R_j}(x_j)$ meeting
$\overline B_M$ contains an open ball of radius $r_0/2$ whose
centre lies in $\overline B_{M+r_0/2}$.
The disjoint balls of radius $r_0/2$ are contained in $B_{M+r_0}$. Their number is at most $|B_{M+r_0}|/|B_{r_0/2}|$, which bounds the number of closed positive balls meeting $\overline B_M$.

The same radius estimate applies to every collection in the
converse statement. Hence only finitely many terms meet the
support of any compactly supported test function.
Each profile has zero-extended $C^2$ flux by
Proposition~\ref{classstat:compact-balls}.
Because the positive balls are disjoint and $f(0)=0$,
the flux and reaction of the sum equal the corresponding sums
pointwise. Adding the weak equations proves stationarity.
The bound $Q_j<1$ gives $0\le U<1$.

If $J$ is infinite, local finiteness allows us to choose a sequence of centres with $|x_j|\to\infty$. At those centres $U(x_j)=Q_j(0)>b$,
which gives the second assertion in
\eqref{r6stat:infinite-limits}.
Choose $y_j\in\partial B_{R_j}(x_j)$ with
$|y_j|=|x_j|+R_j$. Pairwise disjointness of the open balls
implies $U(y_j)=0$. Since $|y_j|\to\infty$ and $U\ge0$,
the first assertion follows.
\end{proof}

\begin{theorem}
\label{classstat:decaying}
Let $n\ge2$, $m>1$, and let
$f\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfy \eqref{intro:bistable} and \eqref{intro:finite-integral}.
Every bounded nonnegative weak stationary
solution $U$ satisfying $U(x)\to0$ as $|x|\to\infty$ is either
zero or a finite sum
\begin{equation}\label{classstat:finite-sum}
 U(x)=\sum_{j=1}^k W_j(|x-x_j|)^{1/m},
\end{equation}
where each $W_j$ is extended by zero outside $[0,R_j]$ and satisfies
\eqref{classstat:component-boundary} and
\[
 W_j''+\frac{n-1}{r}W_j'+f(W_j^{1/m})=0
 \quad\text{for }0<r<R_j,
\]
and the balls $B_{R_j}(x_j)$ are pairwise disjoint.
Conversely, every such finite collection gives a weak stationary
solution through \eqref{classstat:finite-sum}.

If $b\in(a,1)$ is the unique zero in $(a,1)$ of
$F(s)=m\int_0^s t^{m-1}f(t)\,dt$, then
\begin{equation}\label{classstat:peak}
 b<W_j(0)^{1/m}<1
 \qquad\text{for }j=1,\ldots,k.
\end{equation}
\end{theorem}

\begin{proof}
Set $w=U^m$, $g(s)=f(s^{1/m})$, and $G(s)=\int_0^s g(t)\,dt$.
By Lemma~\ref{r5ell:weak-regularity}, $w\in C^1$ and
$\Delta w=-g(w)$ in distributions. Choose
$\delta_0\in(0,a)$
so that the integral in \eqref{intro:finite-integral}, with upper
limit $\delta_0^m$, is finite. For all sufficiently large $|x|$,
the flux $w=U^m$ satisfies $0\le w\le\delta_0^m$, where
\[
 h(s)=-f(s^{1/m})>0\quad\text{for }0<s\le\delta_0^m,
 \qquad H(s)=-G(s)=-F(s^{1/m}).
\]
The integral $K(\delta_0^m)$ in
Theorem~\ref{classstat:compact} is precisely the stationary-width
integral in \eqref{intro:finite-integral}. That theorem gives compact
support. Proposition~\ref{classstat:compact-balls} gives the finite
decomposition. Each zero-extended component has a $C^2$ flux, by the proposition.
The finite sum therefore also satisfies $U^m\in C^2(\mathbb R^n)$.
The converse follows by summing the weak equations, since the positive
sets are disjoint and $f(0)=0$.

For each component, the equation at its maximum and the sign
$f<0$ on $(1,\infty)$ give $W_j(0)\le1$.
If $W_j(0)=1$, choose a Lipschitz constant $C_4$ for $g$ on a
positive interval containing one. The radial integral identity gives
\[
 \sup_{0\le s\le r}|W_j(s)-1|
 \le\frac{C_4r^2}{2n}\sup_{0\le s\le r}|W_j(s)-1|.
\]
For sufficiently small $r$ this forces $W_j=1$. Positive-range
ODE uniqueness continues this equality, contradicting $W_j(R_j)=0$.
Hence $W_j(0)<1$. The radial energy identity gives
\[
 G(W_j(0))=(n-1)\int_0^{R_j}\frac{W_j'(r)^2}{r}\,dr>0.
\]
The bistable signs therefore imply \eqref{classstat:peak}.
\end{proof}

\begin{corollary}\label{classstat:infinite-positive}
Let $n\ge2$, $m>1$, and let $f\in C([0,\infty))$
satisfy \eqref{intro:bistable}. Suppose that the integral in
\eqref{intro:finite-integral} diverges. Every bounded nonnegative weak
stationary solution is either zero or positive throughout
$\mathbb R^n$.
\end{corollary}

\begin{proof}
Let $w=U^m$, $g(s)=f(s^{1/m})$, and $G(s)=\int_0^s g(t)\,dt$.
By Lemma~\ref{r5ell:weak-regularity}, $w\in C^1$.
Fix $\delta\in(0,a^m)$ and put $C_4=-g(\delta)>0$.
Define $\widehat h\in C([0,\infty))$ by
\[
 \widehat h(s)=
 \begin{cases}
  -g(s),&0\le s\le\delta,\\
  \max\{-g(s),C_4/2\},&s\ge\delta.
 \end{cases}
\]
Then $\widehat h(0)=0$, $\widehat h>0$ on $(0,\infty)$, and
$\Delta w=-g(w)\le\widehat h(w)$.
The primitive of $\widehat h$ equals $-G$ on $[0,\delta]$.
Thus the integral in Lemma~\ref{classstat:smp} diverges.
Apply that lemma with
$d\ge\max\{\delta,\|w\|_\infty\}$.
\end{proof}

\begin{theorem}\label{classstat:positive-symmetry}
Let $n\ge2$ and let
$g\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
be nonincreasing on $[0,\delta]$ for some $\delta>0$.
Every positive $C^2$ solution of
\[
 \Delta w+g(w)=0\quad\text{in }\mathbb R^n,\qquad
 w(x)\to0\quad\text{as }|x|\to\infty,
\]
is radially symmetric about a point $x_*$ and strictly decreasing
in $|x-x_*|$ away from that point.
\end{theorem}

\begin{proof}
We give the moving-plane argument in a form using local Lipschitz
continuity only at positive values. It is the semilinear version
of the continuation argument in Li and Ni
\cite{LiNi1993}.
For $\lambda\in\mathbb R$, set
\[
 \Sigma_\lambda=\{x_1>\lambda\},\qquad
 x^\lambda=(2\lambda-x_1,x'),\qquad
 z_\lambda(x)=w(x^\lambda)-w(x).
\]
The function $z_\lambda$ vanishes on $\partial\Sigma_\lambda$
and tends to zero at infinity. On every compact set it satisfies
\[
 \Delta z_\lambda+c_\lambda(x)z_\lambda=0
\]
with a bounded divided-difference coefficient, because both
arguments of $g$ remain in a compact positive interval there.

We shall repeatedly use the following elementary observation.
If $z_\lambda<0$ at a point where $w(x)\le\delta$, then
$0<w(x^\lambda)<w(x)\le\delta$, and monotonicity gives
\[
 \Delta z_\lambda=g(w(x))-g(w(x^\lambda))\le0.
\]
Thus a negative component contained in a region where
$w(x)\le\delta$ is impossible if its finite boundary values are
nonnegative: a negative minimum is attained because
$z_\lambda\to0$ at infinity, and the strong minimum principle
for superharmonic functions contradicts that minimum and the
boundary values. In particular, $z_\lambda\ge0$ throughout
$\Sigma_\lambda$ for every sufficiently large $\lambda$.

Let $\lambda_*$ be the infimum of the numbers $\lambda$ for
which $z_\mu\ge0$ in $\Sigma_\mu$ for every $\mu\ge\lambda$.
This infimum is finite. Indeed, if the comparisons held for every
plane, then for each fixed $x'$ the function $w(x_1,x')$ would be
nonincreasing in $x_1$, contrary to positivity and its limit zero
as $x_1\to-\infty$.
Continuity gives $z_{\lambda_*}\ge0$.
The strong maximum principle on bounded subdomains yields either
$z_{\lambda_*}\equiv0$ or $z_{\lambda_*}>0$ in the half-space.

Suppose the reflected difference is strictly positive in the half-space. The Hopf boundary lemma implies
$\partial_{x_1}w<0$ on the plane $x_1=\lambda_*$.
Choose $R>1$ so large that $w\le\delta$ outside $B_R$ and
that $B_R$ meets this plane. On the compact part of the plane
with $|x'|\le R+1$, continuity makes this derivative uniformly
negative. It remains negative on a strip of fixed positive width
about that compact part. For planes $\lambda$ sufficiently close
to $\lambda_*$, integration of $\partial_{x_1}w$ between $x$
and $x^\lambda$ therefore gives $z_\lambda>0$ in
$B_R\cap\Sigma_\lambda$ near the limiting plane.
On the remaining compact part of $B_R\cap\Sigma_{\lambda_*}$,
the strict positivity of $z_{\lambda_*}$ and continuity in $\lambda$ give $z_\lambda>0$ for $\lambda$ sufficiently close to $\lambda_*$.
Consequently $z_\lambda\ge0$ on $B_R\cap\Sigma_\lambda$
for every $\lambda$ in a whole neighbourhood of $\lambda_*$.
The exterior comparison excludes a negative component of $z_\lambda$ outside $B_R$. Hence $z_\lambda\ge0$ on $\Sigma_\lambda$ also for planes just below $\lambda_*$, contradicting the definition of $\lambda_*$. Hence $z_{\lambda_*}\equiv0$.

For every $\lambda>\lambda_*$, the comparison is strict.
Otherwise symmetry about two distinct parallel planes would
make $w$ periodic in $x_1$, which is incompatible with decay.
The Hopf lemma then gives $\partial_{x_1}w<0$ on every such
plane. Repeating the moving-plane argument in every direction yields a symmetry plane in each direction and strict decrease on its outer side. The planes in the coordinate directions have a common
point $x_*$, and the resulting separate strict monotonicity makes
$x_*$ the unique maximum of $w$. Every other reflection plane
must contain that maximum. Thus $w$ is invariant under every
reflection through $x_*$, which gives radial symmetry and strict
radial decrease.
\end{proof}

\begin{corollary}\label{classstat:infinite-radial}
Let $n\ge2$, $m>1$, and let
$f\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfy \eqref{intro:bistable}. Suppose that the integral in
\eqref{intro:finite-integral} diverges and that $f$ is
nonincreasing on some interval $[0,\delta_1]$ with $\delta_1>0$.
Every nonzero bounded nonnegative decaying weak stationary
solution is a translate of a positive strictly decreasing radial
ground state.
\end{corollary}

\begin{proof}
Corollary~\ref{classstat:infinite-positive} gives positivity,
and Lemma~\ref{r5ell:weak-regularity} then gives $w=U^m\in C^2$.
The map $g(s)=f(s^{1/m})$ is locally Lipschitz at positive values
and nonincreasing near zero. Theorem~\ref{classstat:positive-symmetry}
therefore applies to $w=U^m$.
\end{proof}

\subsection{Continuous bistable reactions}
\label{r5ell:continuous-bistable-section}

For continuous bistable reactions, a one-sided condition near the upper zero yields the finite decomposition. Each statement specifies the required reaction regularity.
Retain $F$ from \eqref{intro:bistable}, let $b\in(a,1)$ be its
unique zero in that interval, and put
\[
 g(z)=f(z^{1/m}),\qquad G(z)=F(z^{1/m})\quad\text{for }z\ge0.
\]
For $d\in(0,1-a^m)$ and $h\in C([0,d])$, define
\[
 H(s)=\int_0^s h(t)\,dt\quad\text{for }0\le s\le d.
\]
The condition used near the upper zero is
\begin{equation}\label{r5ell:upper-zero-condition}
 \begin{gathered}
 h(0)=0,\qquad h(s)>0\text{ for }0<s\le d,\qquad
 \int_0^d\frac{ds}{\sqrt{H(s)}}=\infty,\\
 g(z)\le h(1-z)\quad\text{for }1-d\le z\le1.
 \end{gathered}
\end{equation}

\begin{theorem}\label{r5ell:continuous-classification}
Let $n\ge2$, $m>1$, and let $f\in C([0,\infty))$ satisfy
\eqref{intro:bistable} and \eqref{intro:finite-integral}.
Suppose that some $d\in(0,1-a^m)$ and $h\in C([0,d])$
satisfy \eqref{r5ell:upper-zero-condition}.
Every bounded nonnegative weak stationary solution $U$ tending
to zero at infinity has $U^m\in C_c^2(\mathbb R^n)$.
It is either zero or of the form
\begin{equation}\label{r5ell:continuous-decomposition}
 U(x)=\sum_{j=1}^k W_j(|x-x_j|)^{1/m},
\end{equation}
where $k$ is a positive integer, the balls $B_{R_j}(x_j)$ are
pairwise disjoint, and each $W_j\in C^2([0,R_j])$ is extended
by zero outside that interval and satisfies
\begin{align}
 W_j''+\frac{n-1}{r}W_j'+g(W_j)&=0
       \quad\text{for }0<r<R_j,
       \label{r5ell:continuous-profile}\\
 W_j'(r)&<0\quad\text{for }0<r<R_j,
       \label{r5ell:continuous-decrease}\\
 W_j'(0)&=0,\qquad W_j(R_j)=W_j'(R_j)=0,
       \label{r5ell:continuous-endpoints}\\
 b<W_j(0)^{1/m}&<1.
       \label{r5ell:continuous-peaks}
\end{align}
Conversely, every finite collection on pairwise disjoint balls satisfying \eqref{r5ell:continuous-profile}--\eqref{r5ell:continuous-peaks} gives a weak stationary solution through \eqref{r5ell:continuous-decomposition}.
\end{theorem}

\begin{proof}
Put $w=U^m$. By Lemma~\ref{r5ell:weak-regularity},
$w\in C^1(\mathbb R^n)$ and $\Delta w=-g(w)$ in distributions.
Choose $\delta_0\in(0,a^m)$. Outside a sufficiently large ball,
we have $0\le w\le\delta_0$, and the continuous function
$-g$ is positive on $(0,\delta_0]$.
Its primitive is $-G$. Hence \eqref{intro:finite-integral}
and Theorem~\ref{classstat:compact} give compact support for $w$.

Assume $w\not\equiv0$ and choose a ball whose interior contains
its support. We apply the decomposition result of Brock and Tak\'a\v c
\cite{BrockTakac2019} to this
$C^1$ distributional solution of $-\Delta w=g(w)$.
The positive zeros of $g$ are $a^m$ and one.
Immediately below $a^m$, the source is negative, so the
comparison function $s\mapsto s$ satisfies the one-sided
bound required by that lemma. Near the upper equilibrium, the condition \eqref{r5ell:upper-zero-condition} gives the comparison function $h$. Extend it continuously and positively beyond $d$.
Divergence of the integral in \eqref{r5ell:upper-zero-condition} supplies the hypothesis of the strong maximum principle for the Laplacian in the cited lemma.
Thus the positive set of $w$ is a finite or countable union of
pairwise disjoint balls, and $w$ is radial and strictly decreasing
on each of them.

Write its profile on one such ball as $W_j$.
Global $C^1$ regularity gives $W_j'(0)=0$.
The cited decomposition gives $W_j(R_j)=0$. Each point of $\partial B_{R_j}(x_j)$ is therefore a minimum point of the nonnegative $C^1$ function $w$, so $\nabla w=0$ there and $W_j'(R_j)=0$.
The weak radial equation and continuity of $g$ yield
\begin{equation}\label{r5ell:continuous-radial-integral}
 W_j'(r)=-r^{1-n}\int_0^r s^{n-1}g(W_j(s))\,ds.
\end{equation}
In particular, $W_j''(0)=-g(W_j(0))/n$.
At the outer endpoint, \eqref{r5ell:continuous-profile}
gives $W_j''(r)\to0$ as $r\uparrow R_j$.
Thus $W_j\in C^2([0,R_j])$, and its radial extension by zero
belongs to $C_c^2(\mathbb R^n)$ and satisfies the stationary
equation everywhere.

At the maximum of each component, the equation gives
$g(W_j(0))\ge0$. The strict bistable signs therefore imply
$a^m\le W_j(0)\le1$, and hence $0\le w\le1$.
Suppose $W_j(0)=1$, and let $D$ be the connected component of
$\{w>1-d\}$ containing $x_j$.
The function $v=1-w$ satisfies
\[
 0\le v<d,\qquad \Delta v=g(w)\le h(v)\quad\text{in }D,
 \qquad v(x_j)=0.
\]
Lemma~\ref{classstat:smp}, using
\eqref{r5ell:upper-zero-condition}, gives $v=0$ in $D$.
This contradicts the strict radial decrease of $W_j$ on its
positive ball. Consequently $W_j(0)<1$.

Set $C_1=\max_{0\le z\le1}\max\{g(z),0\}>0$.
By \eqref{r5ell:continuous-radial-integral},
\[
 -W_j'(r)\le\frac{C_1r}{n},\qquad
 a^m\le W_j(0)\le\frac{C_1R_j^2}{2n}.
\]
Every positive ball consequently has radius at least
$\sqrt{2na^m/C_1}$. All these disjoint balls lie in a fixed
bounded set, so their number is finite. Their $C^2$ zero
extensions then give $w\in C_c^2(\mathbb R^n)$.

Multiplying \eqref{r5ell:continuous-profile} by $W_j'$
and integrating from zero to $R_j$ gives
\[
 G(W_j(0))=(n-1)\int_0^{R_j}\frac{W_j'(r)^2}{r}\,dr>0.
\]
The integral is finite because $W_j'(r)=O(r)$ at zero.
Since $W_j(0)<1$ and $G(z)=F(z^{1/m})$, the sign of $F$
gives \eqref{r5ell:continuous-peaks}.
Finally, for any finite collection in the statement, disjointness
of the positive balls gives $U^m=\sum_jW_j$ and
$f(U)=\sum_j f(W_j^{1/m})$. Each zero-extended profile has zero
normal derivative at its boundary. Adding their weak equations
proves the converse.
\end{proof}

\begin{corollary}\label{r5ell:continuous-linear-bound}
Let $n\ge2$, $m>1$, and let $f\in C([0,\infty))$ satisfy
\eqref{intro:bistable} and \eqref{intro:finite-integral}.
Suppose that for some $C_2>0$ and $\delta_1\in(0,1-a)$,
\begin{equation}\label{r5ell:continuous-upper-linear}
 f(s)\le C_2(1-s)\quad\text{for }1-\delta_1\le s\le1.
\end{equation}
Then every bounded nonnegative decaying weak stationary solution
has the classification in Theorem~\ref{r5ell:continuous-classification}.
\end{corollary}

\begin{proof}
Choose $d>0$ so small that
$d<1-a^m$ and $(1-d)^{1/m}\ge1-\delta_1$.
For $1-d\le z\le1$, \eqref{r5ell:continuous-upper-linear}
and $z\le z^{1/m}$ give
\[
 g(z)\le C_2(1-z^{1/m})\le C_2(1-z).
\]
Thus $h(s)=C_2s$ satisfies \eqref{r5ell:upper-zero-condition},
and Theorem~\ref{r5ell:continuous-classification} applies.
\end{proof}

\subsection{Energy of decaying stationary solutions}
\label{r5ell:decaying-energy-section}

Spherical averages and a local Pohozaev identity give finite energy for decaying stationary solutions under the absorption sign near zero. The individual statements specify the reaction regularity.
For $g\in C([0,\infty))$ with $g(0)=0$, put
\[
 G(s)=\int_0^s g(t)\,dt\quad\text{for }s\ge0.
\]

\begin{theorem}\label{r5ell:decaying-energy}
Let $n\ge2$. Suppose that $g\le0$ on $[0,\delta]$ for some
$\delta>0$, and let $w\in L^\infty(\mathbb R^n)$ be nonnegative
and satisfy
\begin{equation}\label{r5ell:energy-equation}
 \Delta w+g(w)=0\quad\text{in distributions on }\mathbb R^n,
 \qquad
 \lim_{R\to\infty}\operatorname*{ess\,sup}_{|x|>R}w(x)=0.
\end{equation}
Then $w$ has a representative in
$W^{2,p}_{\mathrm{loc}}(\mathbb R^n)\cap
C^{1,\alpha}_{\mathrm{loc}}(\mathbb R^n)$ for every
$1<p<\infty$ and $0<\alpha<1$. Moreover,
\begin{equation}\label{r5ell:energy-integrability}
 g(w)\in L^1(\mathbb R^n),\qquad
 \nabla w\in L^2(\mathbb R^n),\qquad
 G(w)\in L^1(\mathbb R^n),
\end{equation}
and
\begin{align}
 \int_{\mathbb R^n}|\nabla w|^2\,dx
   &=\int_{\mathbb R^n}g(w)w\,dx,
       \label{r5ell:stationary-testing}\\
 \frac{n-2}{2}\int_{\mathbb R^n}|\nabla w|^2\,dx
   &=n\int_{\mathbb R^n}G(w)\,dx.
       \label{r5ell:stationary-pohozaev}
\end{align}
If $w\not\equiv0$, then
\begin{equation}\label{r5ell:stationary-positive-energy}
 \int_{\mathbb R^n}
       \left(\frac12|\nabla w|^2-G(w)\right)\,dx
       =\frac1n\int_{\mathbb R^n}|\nabla w|^2\,dx>0.
\end{equation}
\end{theorem}

\begin{proof}
The right-hand side of $\Delta w=-g(w)$ is locally bounded.
Interior Poisson estimates give $w\in W^{2,p}_{\mathrm{loc}}(\R^n)$ for every finite $p>1$, and Sobolev embedding with $p>n/(1-\alpha)$ gives $w\in C^{1,\alpha}_{\mathrm{loc}}(\R^n)$ for $0<\alpha<1$; see \cite[Sections 9.4--9.5]{GilbargTrudinger2001}.
We use the resulting $C^1$ representative. By continuity and the
essential-supremum limit in \eqref{r5ell:energy-equation}, this
representative tends uniformly to zero at spatial infinity.
Choose $R_0>1$ so that $w\le\delta$ outside $B_{R_0}$.
For $r>0$, define
\[
 a(r)=\frac1{|\mathbb S^{n-1}|}
              \int_{\mathbb S^{n-1}}w(r\omega)\,d\omega,
 \qquad q(r)=r^{n-1}a'(r).
\]
The function $a$ is $C^1$. Testing
\eqref{r5ell:energy-equation} against radial functions gives,
in distributions on $(0,\infty)$,
\begin{equation}\label{r5ell:spherical-flux}
 q'(r)=-\frac{r^{n-1}}{|\mathbb S^{n-1}|}
              \int_{\mathbb S^{n-1}}g(w(r\omega))\,d\omega.
\end{equation}
Continuity of the right-hand side gives $q\in C^1((0,\infty))$, and the differential identity holds at every positive radius. In particular,
$q'\ge0$ on $[R_0,\infty)$.
If $q(r_1)>0$ at some $r_1\ge R_0$, then $q$ stays positive
thereafter, making $a$ strictly increasing. This contradicts
$a\ge0$ and $a(r)\to0$. Hence $q\le0$ on
$[R_0,\infty)$, and $q$ has a finite limit there.
Integrating \eqref{r5ell:spherical-flux} therefore gives
\[
 \int_{|x|>R_0}|g(w(x))|\,dx
   =|\mathbb S^{n-1}|\left(
        \lim_{r\to\infty}q(r)-q(R_0)\right)<\infty.
\]
Boundedness of the integrand on $B_{R_0}$ proves
$g(w)\in L^1$. Since $w$ is bounded, $g(w)w\in L^1$ as well.

For $n\ge3$, the distributional inequality $\Delta w\ge0$
outside $B_{R_0}$ and the exterior maximum principle give
\begin{equation}\label{r5ell:energy-harmonic-bound}
 w(x)\le C_1|x|^{2-n}\quad\text{for }|x|\ge R_0.
\end{equation}
Choose $C_1$ so that $w(x)\le C_1 R_0^{2-n}$ on $\partial B_{R_0}$. The function $w(x)-C_1|x|^{2-n}$ is continuous and subharmonic for $|x|>R_0$, is nonpositive on $\partial B_{R_0}$ and tends to zero at infinity. The exterior maximum principle gives \eqref{r5ell:energy-harmonic-bound}.
The subharmonic maximum principle applies to continuous
distributional subsolutions by convolution and the mean-value
inequality.
Choose smooth functions $0\le\chi_R\le1$ that equal one on
$B_R$, vanish outside $B_{2R}$, and satisfy
$|\nabla\chi_R|\le C_2/R$.
By \eqref{r5ell:energy-harmonic-bound},
\[
 \int_{\mathbb R^n}w^2|\nabla\chi_R|^2\,dx\to0
        \quad\text{as }R\to\infty
\]
for $n\ge3$. For $n=2$, the integral is bounded by $3\pi C_2^2\sup_{|x|\ge R}w(x)^2$, which tends to zero as $R\to\infty$.
The weak equation permits the compactly supported $H^1$ test
$w\chi_R^2$, and gives
\begin{align*}
 \int_{\mathbb R^n}\chi_R^2|\nabla w|^2\,dx
   &=\int_{\mathbb R^n}g(w)w\chi_R^2\,dx\\
   &\quad-2\int_{\mathbb R^n}
       \chi_Rw\nabla w\cdot\nabla\chi_R\,dx.
\end{align*}
By Young's inequality, $\int\chi_R^2|\nabla w|^2\le2\int|g(w)w|+4\int w^2|\nabla\chi_R|^2$, where all integrals are over $\R^n$. This bound is independent of large $R$. Since $\chi_R=1$ on $B_R$, we obtain $\nabla w\in L^2(\R^n)$. The Cauchy--Schwarz bound $|\int\chi_Rw\nabla w\cdot\nabla\chi_R|\le\|\nabla w\|_2\|w\nabla\chi_R\|_2\to0$ and dominated convergence in the other two integrals give \eqref{r5ell:stationary-testing}.

For $R\ge R_0$, set
\[
 \begin{split}
 A(R)&=\int_{B_R}|\nabla w|^2\,dx,\qquad
 H(R)=-\int_{B_R\setminus B_{R_0}}G(w)\,dx,\\
 B(R)&=\int_{\partial B_R}
           \left(\frac12|\nabla w|^2-(\partial_rw)^2\right)\,dS.
 \end{split}
\]
Put $C_3=n\int_{B_{R_0}}G(w)\,dx$.
The sign of $g$ gives $G(w)\le0$ outside $B_{R_0}$, so $H$
is nonnegative and nondecreasing. Uniform decay also gives
\begin{equation}\label{r5ell:potential-average}
 \frac{H(R)}{R^n}\to0\quad\text{as }R\to\infty.
\end{equation}
To justify the local Pohozaev identity, define
\[
 P=(x\cdot\nabla w)\nabla w
       -\frac{x}{2}|\nabla w|^2+xG(w).
\]
Since $w\in W^{2,p}_{\mathrm{loc}}\cap C^1$ and $G\in C^1$,
the Sobolev product and chain rules give
$P\in W^{1,p}_{\mathrm{loc}}$ for every finite $p>1$, with
\[
 \operatorname{div}P
   =-\frac{n-2}{2}|\nabla w|^2+nG(w)
       \quad\text{almost everywhere}.
\]
The weak divergence theorem on balls therefore yields, for almost
every $R>R_0$, the local Pohozaev identity
\cite{Pohozaev1965}
\begin{equation}\label{r5ell:potential-identity}
 nH(R)-RH'(R)=C_3-\frac{n-2}{2}A(R)+RB(R).
\end{equation}
All volume terms are locally absolutely continuous in $R$.
This is sufficient for the integration that follows.

Write $A_\infty=\int_{\mathbb R^n}|\nabla w|^2\,dx$.
Since
\[
 |B(R)|\le\frac12\int_{\partial B_R}|\nabla w|^2\,dS,
 \qquad
 \int_{R_0}^\infty\int_{\partial B_R}|\nabla w|^2\,dS\,dR
       \le A_\infty,
\]
the right-hand side of \eqref{r5ell:potential-identity}, divided
by $R^{n+1}$, is absolutely integrable at infinity.
Integrating the identity for $H(R)/R^n$ and using
\eqref{r5ell:potential-average} gives
\[
 H(R)=R^n\int_R^\infty
       \frac{C_3-(n-2)A(s)/2+sB(s)}{s^{n+1}}\,ds.
\]
Consequently,
\[
 0\le H(R)\le\frac{|C_3|}{n}
       +\frac{n-2}{2n}A_\infty
       +\frac12\int_{|x|>R}|\nabla w|^2\,dx.
\]
Thus $H$ has a finite limit. Boundedness of $G(w)$ on $B_{R_0}$ then gives $G(w)\in L^1$.

By \eqref{r5ell:energy-integrability}, one can choose radii
$R_j\to\infty$ at which the local Pohozaev identity holds and
\[
 R_j\int_{\partial B_{R_j}}
          \left(|\nabla w|^2+|G(w)|\right)\,dS\to0.
\]
Indeed, a positive lower bound for this product at almost every
sufficiently large radius would contradict radial integration.
The boundary terms vanish along these radii. Passing to the
limit in the local identity proves
\eqref{r5ell:stationary-pohozaev}, and then
\eqref{r5ell:stationary-positive-energy} follows by subtraction.
If the Dirichlet integral is zero, the $C^1$ representative of $w$
is constant; its limit at infinity makes it zero. Thus the energy
is strictly positive for a nonzero solution.
\end{proof}

\begin{corollary}\label{r5ell:bistable-decaying-energy}
Let $n\ge2$, $m>1$, and let $f\in C([0,\infty))$ satisfy
\eqref{intro:bistable}. Every nonzero bounded nonnegative weak
stationary function $U$ tending to zero at infinity satisfies
\begin{equation}\label{r5ell:bistable-energy-formula}
 f(U)\in L^1(\mathbb R^n),\qquad
 \mathcal E(U)=\frac1n\int_{\mathbb R^n}|\nabla U^m|^2\,dx>0.
\end{equation}
Here $\mathcal E$ is defined by \eqref{eq:conv:energy}, and its
integral is absolutely convergent.
\end{corollary}

\begin{proof}
Set $w=U^m$ and $g(s)=f(s^{1/m})$. Then
$\Delta w+g(w)=0$ in distributions, $g<0$ near zero, and
$G(w)=F(U)$. Theorem~\ref{r5ell:decaying-energy} therefore
gives \eqref{r5ell:bistable-energy-formula} and the absolute
convergence of the energy.
\end{proof}

\subsection{An interior positive eigenvalue for decaying stationary functions}
\label{r5ell:general-instability-section}

Let $n\ge1$, let $g\in\Lip_{\mathrm{loc}}((0,\infty))$, and let
$h:(0,\infty)\to\mathbb R$ be any locally bounded Borel
representative of its almost everywhere derivative. Thus
$h(s)=g'(s)$ for almost every $s>0$.
For a positive $W\in C^2(\mathbb R^n)$, put
$c_W(x)=h(W(x))$ and define
\begin{equation}\label{r5ell:general-quadratic-form}
 Q_W(\psi)=\int_{\mathbb R^n}
             \left(|\nabla\psi|^2-c_W\psi^2\right)\,dx
       \quad\text{for }\psi\in C_c^\infty(\mathbb R^n).
\end{equation}

\begin{lemma}\label{r5ell:general-interior-eigenvalue}
Let $n\ge1$ and let $W\in C^2(\mathbb R^n)$ satisfy
\begin{equation}\label{r5ell:general-stationary-assumptions}
 \begin{gathered}
 W>0,\qquad \Delta W+g(W)=0\text{ in }\mathbb R^n,\\
 W(x)\to0\text{ as }|x|\to\infty,
 \qquad \nabla W\in L^2(\mathbb R^n).
 \end{gathered}
\end{equation}
There exist $R>0$, $\lambda>0$, and
$\varphi\in H_0^1(B_R)\cap C^1(\overline B_R)$ such that
\begin{equation}\label{r5ell:general-interior-eigenfunction}
 \begin{gathered}
 \Delta\varphi+c_W\varphi=\lambda\varphi\text{ in }B_R,\\
 \varphi>0\text{ in }B_R,
 \qquad \varphi=0\text{ on }\partial B_R,
 \qquad \|\varphi\|_\infty=1.
 \end{gathered}
\end{equation}
The equation holds almost everywhere and in distributions.
\end{lemma}

\begin{proof}
On every compact set, $W$ takes values in a compact subinterval
of $(0,\infty)$. Thus $c_W$ is locally bounded and $g(W)$
is locally Lipschitz.
We first justify the chain rule with the specified representative
$h$. Let $N\subset(0,\infty)$ be the null set on which $g$
is not differentiable or $h$ differs from its derivative.
On $\{\nabla W\ne0\}$, the inverse function theorem allows us to use $W$ as one of the local coordinates.
A countable cover by these coordinate neighbourhoods, Fubini's
theorem, and local Lipschitz continuity of the inverse changes
of variable give
\[
 \bigl|\{x:\nabla W(x)\ne0,\ W(x)\in N\}\bigr|=0.
\]
At every point where $\nabla W=0$, differentiability of $W$
and local Lipschitz continuity of $g$ give differentiability
of $g(W)$ with derivative zero. Consequently the classical
chain rule holds almost everywhere, and therefore also for
weak derivatives:
\begin{equation}\label{r5ell:general-chain-rule}
 \partial_i(g(W))=h(W)\partial_iW
       \quad\text{almost everywhere and in distributions}.
\end{equation}
Differentiating the stationary equation by virtue of
\eqref{r5ell:general-chain-rule}, we obtain
\begin{equation}\label{r5ell:translation-equation}
 \Delta V+c_WV=0\quad\text{in distributions on }\mathbb R^n,
       \qquad V=\partial_1W.
\end{equation}
Here $V\in C^1\cap H^1_{\mathrm{loc}}$, and
$V\in L^2(\mathbb R^n)$ by
\eqref{r5ell:general-stationary-assumptions}.

For $e_1=(1,0,\ldots,0)$, the function $t\mapsto W(te_1)$ is positive and tends to zero as $t\to\pm\infty$.
The mean-value theorem therefore gives a point where $V>0$
and another point where $V<0$.
Set $V_+=\max\{V,0\}$.
Suppose that $Q_W(\psi)\ge0$ for every compactly supported
smooth $\psi$.
Since $c_W$ is locally bounded, approximation extends the quadratic-form inequality to every compactly supported $H^1$ function.
Choose smooth cutoffs $\chi_R$, equal to one on $B_R$ and
zero outside $B_{2R}$, with $0\le\chi_R\le1$ and
$|\nabla\chi_R|\le C_1/R$.
The function $\chi_R^2V_+$ is an admissible test in
\eqref{r5ell:translation-equation}.
By the Sobolev truncation identity
$\nabla V_+=\mathbf1_{\{V>0\}}\nabla V$, this test gives
\begin{equation}\label{r5ell:truncated-derivative-form}
 Q_W(\chi_RV_+)
       =\int_{\mathbb R^n}V_+^2|\nabla\chi_R|^2\,dx
       \le\frac{C_1^2}{R^2}
                 \int_{B_{2R}\setminus B_R}V_+^2\,dx
       \to0.
\end{equation}

For compactly supported $H^1$ functions $p,q$, define
\[
 B_W(p,q)=\int_{\mathbb R^n}
                 (\nabla p\cdot\nabla q-c_Wpq)\,dx.
\]
Nonnegativity of $Q_W(p+tq)$ for all real $t$ gives
\begin{equation}\label{r5ell:quadratic-cauchy-schwarz}
 |B_W(p,q)|^2\le Q_W(p)Q_W(q).
\end{equation}
Fix $\phi\in C_c^\infty(\mathbb R^n)$.
For all sufficiently large $R$, the cutoff is one on a
neighbourhood of its support. Hence
\[
 B_W(\chi_RV_+,\phi)
       =\int_{\mathbb R^n}
                 (\nabla V_+\cdot\nabla\phi-c_WV_+\phi)\,dx.
\]
The integral $\int_{\R^n}(\nabla V_+\cdot\nabla\phi-c_WV_+\phi)\,dx$ is independent of $R$. By \eqref{r5ell:quadratic-cauchy-schwarz} and \eqref{r5ell:truncated-derivative-form}, its square is bounded by $Q_W(\chi_RV_+)Q_W(\phi)\to0$ as $R\to\infty$.
Thus $V_+$ is a nonnegative weak solution of
$\Delta V_++c_WV_+=0$ in the connected whole space.
The strong maximum principle for a locally bounded potential
gives either $V_+>0$ everywhere or $V_+=0$ everywhere.
The alternative $V_+>0$ everywhere contradicts the existence of a point where $V<0$, and $V_+\equiv0$ contradicts the existence of a point where $V>0$. Therefore $Q_W$ has a negative value on a compactly
supported smooth test function.

Choose a ball $B_R$ containing the support of such a test in
its interior. On this ball $c_W\in L^\infty$, and the minimum
of $Q_W$ over $H_0^1(B_R)$ under the constraint
$\|\psi\|_{L^2(B_R)}=1$ is attained.
Indeed, the bounded potential gives a uniform $H_0^1$ bound
for a minimizing sequence, and compact embedding into $L^2$
passes the constraint and the potential term to the limit.
Write $\mu=\min\{Q_W(\psi):\psi\in H_0^1(B_R),\ \|\psi\|_2=1\}<0$, with $Q_W$ evaluated on zero extensions. Replacing a minimiser by its absolute value preserves $Q_W$ and the constraint. The Euler equation for the nonnegative minimiser is $-\Delta\varphi-c_W\varphi=\mu\varphi$, so $\lambda=-\mu>0$.
Elliptic regularity gives $W^{2,p}(B_R)$ for every finite
$p>1$, and hence $C^1(\overline B_R)$; the strong maximum
principle gives positivity in the ball.
Normalisation by the maximum gives
\eqref{r5ell:general-interior-eigenfunction}.
\end{proof}

\subsection{Divided differences near a positive stationary function}
\label{phgen:secant-section}

Let $n\ge2$, $m>1$, and let
$f\in\Lip_{\mathrm{loc}}([0,\infty))$ satisfy
\eqref{intro:bistable}. Put
\[
 g(s)=f(s^{1/m})\quad\text{for }s\ge0,\qquad q=a^m.
\]
Choose $\delta_1>0$ with
$[q-2\delta_1,q+2\delta_1]\subset(0,1)$, and let $C_1$ be
a Lipschitz constant of $g$ on $[q-2\delta_1,q+2\delta_1]$.
Define a Borel function $h$ on $(0,\infty)$ as follows:
\begin{equation}\label{phgen:derivative-representative}
 h(s)=
 \begin{cases}
  g'(s),&s\ne q\text{ and }g'(s)\text{ exists},\\
  -C_1,&s=q,\\
  0,&s\ne q\text{ and }g'(s)\text{ does not exist}.
 \end{cases}
\end{equation}
The representative $h$ is bounded on every compact subinterval of $(0,\infty)$ and agrees with $g'$ almost everywhere.

For a positive function $W\in C^2(\mathbb R^n)$, set
\begin{equation}\label{phgen:critical-set-definition}
 E=\{x\in\mathbb R^n:\nabla W(x)=0\}.
\end{equation}

\begin{lemma}\label{phgen:critical-set}
Let $W$ be a positive $C^2$ solution of
$\Delta W+g(W)=0$ on $\mathbb R^n$, tending to zero at infinity.
Then $0<W<1$ and $W=q$ almost everywhere on $E$.
\end{lemma}

\begin{proof}
Decay makes the positive maximum of $W$ attained.
At a maximum point, the equation gives $g(W)\ge0$.
The signs of $g$ therefore imply $W\le1$.
If equality held at a point, the nonnegative function $1-W$
would satisfy a linear elliptic equation with a locally bounded
coefficient, obtained from the divided difference of $g$
between $W$ and $1$. The strong maximum principle would give
$W=1$ throughout $\mathbb R^n$, contrary to decay.
Thus $0<W<1$.

At almost every point $x$ of $E$, the set $E$ has density one.
Each $\partial_iW$ is continuously differentiable and vanishes
on $E$. At each density-one point $x$ of $E$, differentiability of $\partial_iW$ forces $\nabla(\partial_iW)(x)=0$.
Indeed, a nonzero derivative would give a cone of directions
and a small ball in which $\partial_iW$ has a fixed nonzero
sign away from a set of strictly smaller density. This
contradicts density one of its zero set at $x$.
Consequently $D^2W=0$ almost everywhere on $E$.
The stationary equation gives $g(W)=0$ there.
Since the only zero of $g$ in $(0,1)$ is $q$, we obtain
$W=q$ almost everywhere on $E$.
\end{proof}

For a bounded open set $\Omega\Subset\mathbb R^n$, let
$Y_{1,j},Y_{2,j}\in C^1(\overline\Omega)$ be positive,
with $Y_{1,j}\le Y_{2,j}$, and define
\begin{equation}\label{phgen:secant-definition}
 c_j(x)=\int_0^1 h\bigl((1-\theta)Y_{1,j}(x)
                              +\theta Y_{2,j}(x)\bigr)\,d\theta.
\end{equation}

\begin{lemma}\label{phgen:secant-lower-limit}
Let $W$ satisfy the hypotheses of Lemma~\ref{phgen:critical-set}.
If $Y_{i,j}\to W$ in $C^1(\overline\Omega)$ for $i=1,2$,
then the coefficients in \eqref{phgen:secant-definition} are
uniformly bounded for all sufficiently large $j$ and satisfy
\begin{equation}\label{phgen:exact-secant}
 g(Y_{2,j})-g(Y_{1,j})=c_j(Y_{2,j}-Y_{1,j}).
\end{equation}
Furthermore,
\begin{equation}\label{phgen:secants-off-critical}
 \begin{gathered}
 \int_{\Omega\setminus E}|c_j-h(W)|\,dx\to0,
 \\
 c_j\ge h(W)\quad\text{almost everywhere on }E\cap\Omega
       \text{ for all sufficiently large }j.
 \end{gathered}
\end{equation}
In particular, for every nonnegative $\zeta\in L^1(\Omega)$,
\begin{equation}\label{phgen:secant-integral-lower-limit}
 \liminf_{j\to\infty}\int_\Omega c_j\zeta\,dx
       \ge\int_\Omega h(W)\zeta\,dx.
\end{equation}
If the $C^1$ convergence is uniform over a compact time
interval, the first convergence in
\eqref{phgen:secants-off-critical} is uniform in time and
the second inequality holds uniformly in time.
Every weak-star limit $c_*$ of these coefficients in the
corresponding $L^\infty$ space then satisfies
\begin{equation}\label{phgen:weak-star-lower-bound}
 c_*(x,t)\ge h(W(x))\quad\text{almost everywhere}.
\end{equation}
\end{lemma}

\begin{proof}
Because $W>0$ on $\overline\Omega$ and $Y_{i,j}\to W$ uniformly there, all $Y_{\theta,j}=(1-\theta)Y_{1,j}+\theta Y_{2,j}$ take values in one compact interval $K\Subset(0,\infty)$ for sufficiently large $j$ and every $\theta\in[0,1]$. In particular, $|c_j(x)|\le\sup_K|h|$ by \eqref{phgen:secant-definition}.
Absolute continuity of $g$ gives \eqref{phgen:exact-secant}
when the two arguments differ; at equality both sides vanish.

Fix a rectangular box $D\Subset\Omega\setminus E$ so small
that, for some coordinate $k$, $\partial_kW$ has one sign
and $|\partial_kW|\ge C_2>0$ throughout $D$.
For every $\theta\in[0,1]$, $Y_{\theta,j}$ satisfies $|\partial_kY_{\theta,j}|\ge C_2/2$ on $D$, and $\partial_kY_{\theta,j}$ has the sign of $\partial_kW$, for all sufficiently large $j$.
On the compact interval $K$ fixed at the start of the proof, choose continuous $h_\varepsilon$ with
$\|h-h_\varepsilon\|_{L^1(K)}<\varepsilon$.
For each fixed choice of the other $n-1$ coordinates, change
the $k$th coordinate to $Y_{\theta,j}$. The inverse derivative
is bounded by $2/C_2$. Integrating over the other coordinates
gives
\[
 \int_D |h(Y_{\theta,j})-h_\varepsilon(Y_{\theta,j})|\,dx
       \le C_3\varepsilon,
\]
uniformly in $j$ and $\theta$ for all sufficiently large $j$. The change of variable using $W$ gives $\int_D|h(W)-h_\varepsilon(W)|\,dx\le C_3\varepsilon$.
Uniform continuity of $h_\varepsilon$ and uniform convergence
$Y_{\theta,j}\to W$ imply
\[
 \sup_{0\le\theta\le1}
       \int_D|h_\varepsilon(Y_{\theta,j})-h_\varepsilon(W)|\,dx
       \to0.
\]
Letting first $j\to\infty$ and then $\varepsilon\downarrow0$
proves $c_j\to h(W)$ in $L^1(D)$.

Such boxes cover the open set $\Omega\setminus E$.
A finite subcollection covers a compact subset whose complement
in that open set has arbitrarily small measure.
If $D_1,\ldots,D_k$ are the chosen boxes, the integral of $|c_j-h(W)|$ over $(\Omega\setminus E)\setminus\bigcup_{i=1}^kD_i$ is bounded by $2\sup_K|h|$ times the measure of that set. Combining this bound with $L^1(D_i)$ convergence and taking the measure of the remainder to zero gives the first limit in \eqref{phgen:secants-off-critical}.
By Lemma~\ref{phgen:critical-set}, $W=q$ almost everywhere
on $E$. Uniform convergence places both $Y_{i,j}$ in
$[q-\delta_1,q+\delta_1]$ at these points for all large $j$.
The definition \eqref{phgen:derivative-representative} and the Lipschitz bound on $[q-2\delta_1,q+2\delta_1]$ give $h\ge-C_1$ throughout $[q-\delta_1,q+\delta_1]$.
Thus $c_j\ge-C_1=h(W)$ almost everywhere on $E$.

For bounded nonnegative $\zeta$, the preceding $L^1$
convergence and pointwise lower bound give
\eqref{phgen:secant-integral-lower-limit}.
Approximation of an arbitrary nonnegative $L^1$ function by
its bounded truncations, using the common coefficient bound,
gives the general case.
Every box estimate is uniform whenever the $C^1$ convergence
is uniform over a compact time interval.
Integrating against nonnegative space-time test functions and
passing to a weak-star subsequence therefore gives
\eqref{phgen:weak-star-lower-bound}.
\end{proof}

\subsection{Symmetry under bounds on the positive part of the derivative}
\label{r5ell:section}

Let $n\ge2$ and let
$g\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$ satisfy
$g(0)=0$. The derivative $g'$ is defined almost everywhere on
$(0,\infty)$. For $r\in\mathbb R$, set $[r]_+=\max\{r,0\}$.
For $\lambda\in\mathbb R$, write
\[
 \Sigma_\lambda=\{x\in\mathbb R^n:x_1>\lambda\},\qquad
 x^\lambda=(2\lambda-x_1,x_2,\ldots,x_n).
\]
We first apply the Hardy inequality on a half-space.

\begin{lemma}\label{r5ell:halfspace}
Let $z\in C^2(\Sigma_\lambda)\cap C^1(\overline{\Sigma_\lambda})$
satisfy
\[
 \Delta z+c(x)z=0\ \text{in }\Sigma_\lambda,\qquad
 z=0\ \text{on }\partial\Sigma_\lambda,
\]
where $c$ is bounded on every bounded subset of
$\overline{\Sigma_\lambda}$. Suppose there are $C_1>0$ and
$\alpha>(n-2)/2$ such that
\[
 [ -z(x)]_+\le C_1(1+|x|)^{-\alpha}
 \quad\text{for }x\in\Sigma_\lambda.
\]
If
\[
 c(x)\le\frac{1}{8(x_1-\lambda)^2}
 \quad\text{whenever }x\in\Sigma_\lambda\text{ and }z(x)<0,
\]
then $z\ge0$ in $\Sigma_\lambda$.
\end{lemma}

\begin{proof}
Put $d(x)=x_1-\lambda$. For
$\psi\in C_c^\infty(\Sigma_\lambda)$, integration in the $x_1$
direction gives
\[
 0\le\int_{\Sigma_\lambda}
       \left|\partial_{x_1}\psi-\frac{\psi}{2d}\right|^2\,dx
 =\int_{\Sigma_\lambda}|\partial_{x_1}\psi|^2\,dx
       -\frac14\int_{\Sigma_\lambda}\frac{\psi^2}{d^2}\,dx.
\]
By density, it follows that
\begin{equation}\label{r5ell:hardy}
 \int_{\Sigma_\lambda}\frac{\psi^2}{d^2}\,dx
 \le4\int_{\Sigma_\lambda}|\nabla\psi|^2\,dx
 \quad\text{for }\psi\in H_0^1(\Sigma_\lambda).
\end{equation}
Set $\eta=[-z]_+$. Choose $\chi_R\in C_c^\infty(\mathbb R^n)$
equal to one on $B_R$, equal to zero outside $B_{2R}$, with
$0\le\chi_R\le1$ and $|\nabla\chi_R|\le C_2/R$.
The zero boundary values of $z$ give
$\eta\chi_R\in H_0^1(\Sigma_\lambda)$. Testing the equation for
$z$ with $-\eta\chi_R^2$ yields
\[
 \int_{\Sigma_\lambda}|\nabla(\eta\chi_R)|^2\,dx
 =\int_{\Sigma_\lambda}c\eta^2\chi_R^2\,dx
       +\int_{\Sigma_\lambda}\eta^2|\nabla\chi_R|^2\,dx.
\]
The bound on $c$ and \eqref{r5ell:hardy} therefore give
\[
 \frac12\int_{\Sigma_\lambda}|\nabla(\eta\chi_R)|^2\,dx
 \le\frac{C_2^2}{R^2}
       \int_{B_{2R}\setminus B_R}\eta^2\,dx
 \le C_3R^{n-2-2\alpha}.
\]
Since $n-2-2\alpha<0$, the right-hand side tends to zero.
On each fixed bounded subset, $\chi_R=1$ for all sufficiently
large $R$. Thus $\nabla\eta=0$ almost everywhere in the half-space.
The decay of $\eta$ gives $\eta=0$, as required.
\end{proof}

\begin{lemma}\label{r5ell:tail}
Let $w\in C^2(\mathbb R^n)$ be positive and satisfy
\[
 \Delta w+g(w)=0\quad\text{in }\mathbb R^n,\qquad
 \lim_{|x|\to\infty}w(x)=0.
\]
The following bounds hold.
\begin{enumerate}
\item If $n\ge3$ and $g\le0$ on $[0,\delta]$ for some
$\delta>0$, then there is $C_4>0$ such that
\begin{equation}\label{r5ell:harmonic-bound}
 w(x)\le C_4(1+|x|)^{2-n}
 \quad\text{for }x\in\mathbb R^n.
\end{equation}
\item If there are $p>1$, $C_5>0$, and $\delta>0$ such that
$-g(s)\ge C_5s^p$ for $0<s\le\delta$, then there is $C_6>0$
such that
\begin{equation}\label{r5ell:power-bound}
 w(x)\le C_6(1+|x|)^{-2/(p-1)}
 \quad\text{for }x\in\mathbb R^n.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $R_0>1$ so that $w\le\delta$ on
$\mathbb R^n\setminus B_{R_0}$. In the first case, the equation
gives $\Delta w\ge0$ there. Put
$M_0=\max_{|x|=R_0}w(x)$. Comparison on
$B_T\setminus\overline B_{R_0}$ with the harmonic function
$M_0R_0^{n-2}|x|^{2-n}$ gives
\[
 w(x)-M_0R_0^{n-2}|x|^{2-n}
 \le\max_{|y|=T}w(y).
\]
For each fixed $|x|>R_0$, let $T\to\infty$. The prescribed decay
proves the exterior bound in \eqref{r5ell:harmonic-bound}; increasing
$C_4$ covers $B_{R_0}$.

In the second case, put $\beta=2/(p-1)$ and choose $C_7>0$ with
$C_5C_7^{p-1}\ge\beta(\beta+1)$. For $r>R_0$, define
$V(r)=C_7(r-R_0)^{-\beta}$. Direct differentiation gives
\[
 V''+\frac{n-1}{r}V'
 \le\beta(\beta+1)C_7(r-R_0)^{-\beta-2}
 \le C_5V^p.
\]
If $w-V$ had a positive maximum in the exterior domain, then
$0<V<w\le\delta$ at that point. The equation for $w$ and the last
inequality would give
$\Delta(w-V)\ge C_5(w^p-V^p)>0$, contradicting the second derivative
test. Such a maximum would be attained because $V\to\infty$ as
$r\downarrow R_0$ and $w-V\to0$ as $|x|\to\infty$.
Consequently $w\le V$ outside $B_{R_0}$. For $|x|\ge2R_0$ this
yields \eqref{r5ell:power-bound}, and a larger $C_6$ covers the
remaining ball.
\end{proof}

We consider two assumptions on $g$ near zero. The first is
\begin{equation}\label{r5ell:condition-n}
 \begin{gathered}
 n\ge3,\qquad
 g(s)\le0\text{ for }0\le s\le\delta,\\
 \lim_{\rho\downarrow0}\esssup_{0<s<\rho}
       \frac{[g'(s)]_+}{s^{2/(n-2)}}=0,
 \end{gathered}
\end{equation}
where $\delta>0$. The second is
\begin{equation}\label{r5ell:condition-p}
 \begin{gathered}
 n\ge2,\qquad p>1,\qquad C_8>0,\qquad
 -g(s)\ge C_8s^p\text{ for }0<s\le\delta,\\
 \lim_{\rho\downarrow0}\esssup_{0<s<\rho}
       \frac{[g'(s)]_+}{s^{p-1}}=0,
 \end{gathered}
\end{equation}
where $p,C_8,\delta$ are fixed constants. The essential suprema
are with respect to one-dimensional Lebesgue measure. Each limit
means that, for every $\varepsilon>0$, the corresponding derivative
bound with coefficient $\varepsilon$ holds almost everywhere on
some interval $(0,\delta_\varepsilon)$.
The moving-plane argument for locally nonincreasing reactions is
established by Li and Ni \cite{LiNi1993}. The exterior
comparison used here is provided by Lemma~\ref{r5ell:halfspace}.

\begin{theorem}\label{r5ell:symmetry}
Assume \eqref{r5ell:condition-n} or
\eqref{r5ell:condition-p}. Every positive $C^2$ solution of
\[
 \Delta w+g(w)=0\quad\text{in }\mathbb R^n,\qquad
 \lim_{|x|\to\infty}w(x)=0,
\]
is radially symmetric about one point and strictly decreasing in
the distance from that point.
\end{theorem}

\begin{proof}
For $x\in\Sigma_\lambda$, define
\[
 z_\lambda(x)=w(x^\lambda)-w(x).
\]
On every bounded set, positivity of $w$ and local Lipschitz
continuity of $g$ give a bounded coefficient $c_\lambda$ such that
\begin{equation}\label{r5ell:reflection-equation}
 \Delta z_\lambda+c_\lambda z_\lambda=0.
\end{equation}
Where $z_\lambda\ne0$, this coefficient is the divided difference
\[
 c_\lambda(x)=
 \frac{g(w(x^\lambda))-g(w(x))}{w(x^\lambda)-w(x)}.
\]
Set it equal to zero where $z_\lambda=0$. If $z_\lambda(x)<0$,
then $0<w(x^\lambda)<w(x)$. By the derivative assumption and
absolute continuity of $g$ on the interval between these two
positive values, for every $\varepsilon>0$,
\begin{equation}\label{r5ell:coefficient-estimate}
 c_\lambda(x)\le\varepsilon w(x)^q
 \quad\text{if }w(x)<\delta_\varepsilon
 \text{ and }z_\lambda(x)<0,
\end{equation}
where $q=2/(n-2)$ under \eqref{r5ell:condition-n}, and
$q=p-1$ under \eqref{r5ell:condition-p}.

By \eqref{r5ell:harmonic-bound} or
\eqref{r5ell:power-bound}, respectively, $w(x)^q\le C_9|x|^{-2}$
for all sufficiently large $|x|$. Since $\varepsilon$ in
\eqref{r5ell:coefficient-estimate} is arbitrary, there is $R_1>1$,
independent of $\lambda$, such that
\begin{equation}\label{r5ell:small-coefficient}
 c_\lambda(x)\le\frac{1}{32|x|^2}
 \quad\text{if }|x|>R_1\text{ and }z_\lambda(x)<0.
\end{equation}
Moreover $[-z_\lambda]_+\le w$. If $n\ge3$, the harmonic bound
applies under either hypothesis and gives the decay exponent
$\alpha=n-2>(n-2)/2$ required in Lemma~\ref{r5ell:halfspace}.
If $n=2$, \eqref{r5ell:power-bound} gives the exponent
$\alpha=2/(p-1)>0$. These bounds hold uniformly in $\lambda$.

For $\lambda\ge R_1$, every $x\in\Sigma_\lambda$ satisfies
$|x|>R_1$ and $0<x_1-\lambda\le|x|$. Hence
\eqref{r5ell:small-coefficient} implies the coefficient bound in
Lemma~\ref{r5ell:halfspace}. Applying that lemma to
\eqref{r5ell:reflection-equation} gives $z_\lambda\ge0$.
Define
\[
 \lambda_*=\inf\{\lambda\in\mathbb R:
       z_\mu\ge0\text{ in }\Sigma_\mu
       \text{ for every }\mu\ge\lambda\}.
\]
The set is nonempty because $z_\mu\ge0$ on $\Sigma_\mu$ for every $\mu\ge R_1$. Its infimum is
finite: if all planes admitted comparison, then for each fixed
$(x_2,\ldots,x_n)$ the function of $x_1$ would be nonincreasing
on the whole real line. Positivity and the limit zero as
$x_1\to-\infty$ exclude this possibility. Thus continuity gives
$z_{\lambda_*}\ge0$ in $\Sigma_{\lambda_*}$.

The strong maximum principle, applied on bounded subsets with the
locally bounded coefficient in \eqref{r5ell:reflection-equation},
gives either $z_{\lambda_*}\equiv0$ or
$z_{\lambda_*}>0$ in the half-space. Suppose that the second
alternative holds. The Hopf boundary lemma then gives
$\partial_{x_1}w<0$ on the plane $x_1=\lambda_*$. Fix
$L>1+|\lambda_*|$ and then choose
$R_2>\max\{R_1,2L\}$. On the compact portion of that plane with
$|(x_2,\ldots,x_n)|\le R_2+1$, the derivative is uniformly
negative. Continuity keeps it negative in a strip of fixed
positive width about this compact portion. For planes
$\lambda$ sufficiently close to $\lambda_*$, integration of
$\partial_{x_1}w$ across the reflected segment therefore gives
$z_\lambda>0$ in $B_{R_2}\cap\Sigma_\lambda$ within a smaller
strip. Away from the strip about $x_1=\lambda_*$, the strict positivity of $z_{\lambda_*}$ on compact subsets of $\Sigma_{\lambda_*}$ and uniform continuity of the reflected values give $z_\lambda\ge0$ on the rest of $B_{R_2}\cap\Sigma_\lambda$ for $\lambda$ sufficiently close to $\lambda_*$. We conclude that
\begin{equation}\label{r5ell:inner-comparison}
 z_\lambda\ge0\quad\text{on }B_{R_2}\cap\Sigma_\lambda
 \text{for all }\lambda\text{ in a neighbourhood of }\lambda_*.
\end{equation}

Take this neighbourhood small enough that $|\lambda|<L$.
If $z_\lambda(x)<0$, then \eqref{r5ell:inner-comparison} gives
$|x|>R_2$, and consequently
$x_1-\lambda\le|x|+L<2|x|$. By
\eqref{r5ell:small-coefficient},
\[
 c_\lambda(x)\le\frac{1}{32|x|^2}
 \le\frac{1}{8(x_1-\lambda)^2}.
\]
Lemma~\ref{r5ell:halfspace} now gives $z_\lambda\ge0$ on $\Sigma_\lambda$ for every $\lambda$ in this neighbourhood. Together with the inequalities for $\lambda\ge\lambda_*$, this yields some $\varepsilon>0$ for which $z_\lambda\ge0$ on $\Sigma_\lambda$ for every $\lambda\ge\lambda_*-\varepsilon$, contradicting the definition of $\lambda_*$.
Hence $z_{\lambda_*}\equiv0$.

For every $\lambda>\lambda_*$ the comparison is strict.
Otherwise two parallel reflection symmetries would make $w$
periodic in the $x_1$ direction, whereas $w$ is positive and tends
to zero. The Hopf lemma therefore gives
$\partial_{x_1}w<0$ on every such plane. Repeating the moving-plane argument in each direction gives a plane of symmetry and strict decrease in the outward normal direction. The coordinate symmetry planes meet at a
point $x_*$, which is the unique maximum by strict monotonicity
in each coordinate. Every other symmetry plane contains this
maximum. Invariance under all reflections through $x_*$ gives
radial symmetry, and the directional strict decrease gives
$\partial_rw<0$ for $r=|x-x_*|>0$.
\end{proof}

\begin{corollary}\label{r5ell:bistable-classification}
Let $n\ge2$, $m>1$, and let
$f\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfy \eqref{intro:bistable}. Suppose that the integral in
\eqref{intro:finite-integral} diverges and that
$g(s)=f(s^{1/m})$ satisfies \eqref{r5ell:condition-n} or
\eqref{r5ell:condition-p}. Every nonzero bounded nonnegative weak
stationary solution tending to zero at spatial infinity is a
translate of a positive strictly decreasing radial ground state.
\end{corollary}

\begin{proof}
Corollary~\ref{classstat:infinite-positive} gives $U>0$ throughout
$\mathbb R^n$. Lemma~\ref{r5ell:weak-regularity} then gives
$w=U^m\in C^2$, and the stationary equation is
$\Delta w+g(w)=0$.
Theorem~\ref{r5ell:symmetry} applies. Taking the positive $m$-th
root preserves radial symmetry and strict radial decrease.
\end{proof}

\begin{proposition}\label{r5ell:example}
For every $m>1$, there is a locally Lipschitz bistable reaction
$f$ with $F(1)>0$ for which the integral in
\eqref{intro:finite-integral} diverges, both
\eqref{r5ell:condition-n} in every dimension $n\ge3$ and
\eqref{r5ell:condition-p} in every dimension $n\ge2$ hold, and
$f'(s_j)>0$ along a sequence $s_j\downarrow0$.
\end{proposition}

\begin{proof}
For $z>0$, define
\begin{equation}\label{r5ell:example-g}
 g_0(z)=-\frac{z^2}{2}
       -\frac{z^2}{5}\left(2\sin\log\frac1z+\cos\log\frac1z\right)
       +\frac{z^4}{4},\qquad g_0(0)=0.
\end{equation}
Direct differentiation gives
\begin{equation}\label{r5ell:example-derivative}
 g_0'(z)=-z\left(1+\sin\log\frac1z\right)+z^3.
\end{equation}
Since $1/2-1/\sqrt5>0$, there are $\delta_0>0$ and
$C_{10},C_{11}>0$ such that
\begin{equation}\label{r5ell:example-bounds}
 C_{10}z^2\le-g_0(z)\le C_{11}z^2
 \quad\text{for }0<z\le\delta_0.
\end{equation}
In view of \eqref{r5ell:example-derivative},
$[g_0'(z)]_+\le z^3$. Thus
\eqref{r5ell:condition-p} holds with $p=2$, and
\eqref{r5ell:condition-n} holds for every $n\ge3$, because
$2/(n-2)\le2<3$.

Choose $\varepsilon_0\in(0,1/4)$ with
$(2\varepsilon_0)^m<\delta_0$, and choose a smooth function
$\chi:[0,\infty)\to[0,1]$ equal to one on
$[0,\varepsilon_0]$ and equal to zero on
$[2\varepsilon_0,\infty)$. Put
\[
 P(s)=s\left(s-\frac12\right)(1-s),\qquad
 f(s)=\chi(s)g_0(s^m)+C_{12}(1-\chi(s))P(s),
\]
where $C_{12}>0$ will be fixed below. Both summands are negative on
$(0,1/2)$ whenever their coefficients are positive. Above
$2\varepsilon_0$, the reaction is $C_{12}P$. Hence $f$ has precisely
the required zeros and signs with $a=1/2$.
The derivative bound in \eqref{r5ell:example-derivative} shows
that $f$ is continuously differentiable at zero and locally
Lipschitz on $[0,\infty)$.

Set
\[
 A=m\int_0^1s^{m-1}\chi(s)g_0(s^m)\,ds,\qquad
 B=m\int_0^1s^{m-1}(1-\chi(s))P(s)\,ds.
\]
The support of $\chi$ lies below $1/2$, where $P<0$, so
\[
 B\ge m\int_0^1s^{m-1}P(s)\,ds
   =\frac{m(m-1)}{2(m+1)(m+2)(m+3)}>0.
\]
Choosing $C_{12}>\max\{0,-A/B\}$ gives $F(1)=A+C_{12}B>0$.
For sufficiently small $z$, $f(z^{1/m})=g_0(z)$, and
\eqref{r5ell:example-bounds} gives
\[
 C_{13}z^3\le-\int_0^zg_0(t)\,dt\le C_{14}z^3.
\]
The integral in \eqref{intro:finite-integral} therefore diverges.
Finally, take
\[
 z_j=\exp\left(-\frac{3\pi}{2}-2\pi j\right),\qquad
 s_j=z_j^{1/m}.
\]
For all sufficiently large $j$, $\chi(s_j)=1$ and
\eqref{r5ell:example-derivative} gives
$f'(s_j)=m s_j^{m-1}z_j^3>0$. 
\end{proof}

\subsection{Symmetry from an integral condition near zero}
\label{r5ell:integral-section}

Let $n\ge2$ and let
$g\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfy $g(0)=0$. Suppose $d>0$ is chosen so that
$g(s)<0$ for $0<s\le d$. Define
\begin{equation}\label{r5ell:integral-definitions}
 h(s)=-g(s),\qquad H(s)=\int_0^s h(t)\,dt,\qquad
 \Psi(s)=\int_s^d\frac{dt}{\sqrt{2H(t)}}
       \quad\text{for }0<s\le d.
\end{equation}
The following condition relates the positive part of $g'$ to
the primitive of $-g$:
\begin{equation}\label{r5ell:integral-condition}
 \int_0^d\frac{ds}{\sqrt{H(s)}}=\infty,\qquad
 \lim_{\rho\downarrow0}\esssup_{0<s<\rho}
       \Psi(s)^2[g'(s)]_+<\frac{n^2}{4}.
\end{equation}
The essential supremum is taken with respect to one-dimensional
Lebesgue measure.
For $\lambda\in\mathbb R$, put
$a_\lambda=(\lambda,0,\ldots,0)$, a point on
$\partial\Sigma_\lambda$.

The estimate used below is the Hardy inequality on a half-space
with a point singularity at its boundary; see Filippas, Tertikas,
and Tidblom \cite[Lemma~2.1 and Corollary~2.4]{FilippasTertikasTidblom2009}.
The following proof derives the estimate by an integral identity.

\begin{lemma}\label{r5ell:halfspace-integral}
Let $\lambda\in\mathbb R$ and
$z\in C^2(\Sigma_\lambda)\cap C^1(\overline{\Sigma_\lambda})$
satisfy $\Delta z+cz=0$ in $\Sigma_\lambda$ and $z=0$ on its
boundary. Suppose $c$ is bounded on every bounded subset of
$\overline{\Sigma_\lambda}$, and for some
$C_1\in[0,n^2/4)$,
\begin{align}
 c(x)&\le\frac{C_1}{|x-a_\lambda|^2}
       \quad\text{where }z(x)<0,
       \label{r5ell:halfspace-integral-coefficient}\\
 \lim_{R\to\infty}\frac1{R^2}
   \int_{\Sigma_\lambda\cap(B_{2R}\setminus B_R)}
            [-z]_+^2\,dx&=0.
       \label{r5ell:halfspace-integral-tail}
\end{align}
Then $z\ge0$ in $\Sigma_\lambda$.
\end{lemma}

\begin{proof}
For $x\in\Sigma_\lambda$, define
\[
 v_\lambda(x)=(x_1-\lambda)|x-a_\lambda|^{-n/2}.
\]
Since $x_1>\lambda$ in $\Sigma_\lambda$, we have $v_\lambda>0$ there. Direct differentiation gives
\[
 -\frac{\Delta v_\lambda}{v_\lambda}
       =\frac{n^2}{4|x-a_\lambda|^2}.
\]
For $\psi\in C_c^\infty(\Sigma_\lambda)$, expand
$\nabla\psi=v_\lambda\nabla(\psi/v_\lambda)
+(\psi/v_\lambda)\nabla v_\lambda$ and integrate the cross
terms by parts. The compact support lies strictly inside the
half-space, so this gives the identity
\begin{equation}\label{r5ell:hardy-boundary-point}
 \begin{split}
 \int_{\Sigma_\lambda}|\nabla\psi|^2\,dx
       -\frac{n^2}{4}\int_{\Sigma_\lambda}
                \frac{\psi^2}{|x-a_\lambda|^2}\,dx
 &=\int_{\Sigma_\lambda}v_\lambda^2
                \left|\nabla\left(\frac{\psi}{v_\lambda}\right)\right|^2\,dx\\
 &\ge0.
 \end{split}
\end{equation}
The resulting inequality extends to
$H_0^1(\Sigma_\lambda)$ by density and Fatou's lemma.

Set $\eta=[-z]_+$ and choose a smooth cutoff $\chi_R$, equal
to one on $B_R$ and zero outside $B_{2R}$, with
$0\le\chi_R\le1$ and $|\nabla\chi_R|\le C_2/R$.
The zero trace of $z$ gives
$\eta\chi_R\in H_0^1(\Sigma_\lambda)$.
Testing the equation by $-\eta\chi_R^2$ yields
\[
 \int_{\Sigma_\lambda}|\nabla(\eta\chi_R)|^2\,dx
 =\int_{\Sigma_\lambda}c\eta^2\chi_R^2\,dx
       +\int_{\Sigma_\lambda}\eta^2|\nabla\chi_R|^2\,dx.
\]
By \eqref{r5ell:halfspace-integral-coefficient} and
\eqref{r5ell:hardy-boundary-point}, it follows that
\[
 \left(1-\frac{4C_1}{n^2}\right)
       \int_{\Sigma_\lambda}
          |\nabla(\eta\chi_R)|^2\,dx
 \le\frac{C_2^2}{R^2}
       \int_{\Sigma_\lambda\cap(B_{2R}\setminus B_R)}\eta^2\,dx.
\]
By \eqref{r5ell:halfspace-integral-tail}, the right-hand side
tends to zero. Since $\chi_R=1$ on each fixed ball for large
$R$, it follows that $\nabla\eta=0$ almost everywhere in the
half-space. Its zero trace on the plane then gives $\eta=0$.
\end{proof}

\begin{lemma}\label{r5ell:integral-tail}
Let $w\in C^2(\mathbb R^n)$ be positive, satisfy
$\Delta w+g(w)=0$, and tend to zero at infinity. If
\eqref{r5ell:integral-condition} holds, there exists $R_0>1$
such that
\begin{equation}\label{r5ell:integral-tail-bound}
 \Psi(w(x))\ge |x|-R_0
       \quad\text{for }|x|\ge R_0.
\end{equation}
\end{lemma}

\begin{proof}
Choose $R_0>1$ with $w\le d/2$ outside $B_{R_0}$, and set
$M(r)=\max_{|x|=r}w(x)$ for $r\ge R_0$.
Since $\Delta w=h(w)>0$ there, comparison on annuli and decay
at infinity imply that $M$ is nonincreasing.
If a $C^2$ function $\phi$ touches $M$ from above at $r>R_0$,
choose $x_r$ on that sphere with $w(x_r)=M(r)$.
The second derivative test for $w(x)-\phi(|x|)$ gives
\[
 \phi''(r)+\frac{n-1}{r}\phi'(r)\ge h(M(r)).
\]
The nonincrease of $M$ gives $\phi'(r)\le0$, so
$\phi''(r)\ge h(M(r))$.
Subtracting a $C^2$ function with second derivative $h(M)$
and using the chord argument in the proof of
Theorem~\ref{classstat:compact} yields
\begin{equation}\label{r5ell:integral-convex}
 M''\ge h(M)\quad\text{in distributions on }(R_0,\infty).
\end{equation}
Thus $M$ is convex and locally Lipschitz, its a.e. derivative
is nonpositive, and its one-sided derivatives tend to zero
as $r\to\infty$.

For completeness, convolve $M$ with a nonnegative smooth
approximate identity on a compact interval. The resulting
$M_\varepsilon$ satisfies
$M_\varepsilon'\le0$ and
$M_\varepsilon''\ge(h(M))*\rho_\varepsilon$.
For differentiability points $R_0<r<s$, multiplication by
$M_\varepsilon'$ and integration therefore give
\[
 \frac12M_\varepsilon'(s)^2-
 \frac12M_\varepsilon'(r)^2
 \le\int_r^s M_\varepsilon'(t)
                  ((h(M))*\rho_\varepsilon)(t)\,dt.
\]
Local boundedness of the derivatives of a convex function and
continuity of $h(M)$ allow passage to the limit:
\[
 \frac12M'(s)^2-\frac12M'(r)^2
       \le H(M(s))-H(M(r)).
\]
Along differentiability points $s\to\infty$, both $M(s)$ and
$M'(s)$ tend to zero. Consequently
\begin{equation}\label{r5ell:integral-energy}
 \frac12M'(r)^2\ge H(M(r))
       \quad\text{for almost every }r>R_0.
\end{equation}
On each compact interval, $M>0$, and hence $\Psi(M)$ is
absolutely continuous. By \eqref{r5ell:integral-energy},
\[
 \frac{d}{dr}\Psi(M(r))
       =-\frac{M'(r)}{\sqrt{2H(M(r))}}\ge1
       \quad\text{for almost every }r>R_0.
\]
Integration from $R_0$ gives
$\Psi(M(r))\ge\Psi(M(R_0))+r-R_0\ge r-R_0$.
Since $\Psi$ is decreasing and $w(x)\le M(|x|)$,
this proves \eqref{r5ell:integral-tail-bound}.
\end{proof}

\begin{theorem}\label{r5ell:integral-symmetry}
Assume \eqref{r5ell:integral-condition}. Every positive $C^2$
solution of
\[
 \Delta w+g(w)=0\quad\text{in }\mathbb R^n,\qquad
 \lim_{|x|\to\infty}w(x)=0,
\]
is radially symmetric about one point and strictly decreasing
in the distance from that point.
\end{theorem}

\begin{proof}
For $\lambda\in\mathbb R$, put
$z_\lambda(x)=w(x^\lambda)-w(x)$ on $\Sigma_\lambda$.
As in \eqref{r5ell:reflection-equation},
$\Delta z_\lambda+c_\lambda z_\lambda=0$, where
$c_\lambda$ is the divided difference of $g$ when
$z_\lambda\ne0$ and is zero otherwise.
Positivity of $w$ and local Lipschitz continuity of $g$ make
this coefficient locally bounded, including at the plane.

Choose constants $C_5,C_6,C_7$ such that
\[
 \lim_{\rho\downarrow0}\esssup_{0<s<\rho}
       \Psi(s)^2[g'(s)]_+
       <C_5<C_6<C_7<\frac{n^2}{4}.
\]
By \eqref{r5ell:integral-condition}, there is
$d_0\in(0,d)$ such that
$[g'(s)]_+\le C_5\Psi(s)^{-2}$ for almost every
$s\in(0,d_0)$.
If $z_\lambda(x)<0$ and $w(x)<d_0$, then every
value $s$ between $w(x^\lambda)$ and $w(x)$ satisfies
$\Psi(s)\ge\Psi(w(x))$. Absolute continuity of $g$ on
this positive interval therefore gives
\begin{equation}\label{r5ell:integral-secants}
 c_\lambda(x)\le\frac{C_5}{\Psi(w(x))^2}
       \quad\text{if }z_\lambda(x)<0
       \text{ and }w(x)<d_0.
\end{equation}
Since $C_5<C_6$, Lemma~\ref{r5ell:integral-tail} gives
$R_1>R_0$,
independent of $\lambda$, such that
\begin{equation}\label{r5ell:integral-coefficient}
 c_\lambda(x)\le\frac{C_6}{|x|^2}
       \quad\text{if }|x|>R_1\text{ and }z_\lambda(x)<0.
\end{equation}

On the negative set, $[-z_\lambda]_+\le w$.
If $n\ge3$, the harmonic bound
\eqref{r5ell:harmonic-bound} gives
\[
 \frac1{R^2}\int_{\Sigma_\lambda\cap(B_{2R}\setminus B_R)}
                 [-z_\lambda]_+^2\,dx
       \le C_3R^{2-n}\to0.
\]
If $n=2$, decay of $w$ gives instead
\[
 \frac1{R^2}\int_{\Sigma_\lambda\cap(B_{2R}\setminus B_R)}
                 [-z_\lambda]_+^2\,dx
       \le C_4\sup_{|x|\ge R}w(x)^2\to0.
\]
Thus \eqref{r5ell:halfspace-integral-tail} holds in every
dimension under consideration.

For $\lambda\ge R_1>0$ and $x\in\Sigma_\lambda$, one has
\[
 |x-a_\lambda|^2
       =|x|^2-2\lambda x_1+\lambda^2\le|x|^2.
\]
Consequently \eqref{r5ell:integral-coefficient} and
Lemma~\ref{r5ell:halfspace-integral}, with its coefficient
constant equal to $C_6$, give $z_\lambda\ge0$.
Define
\[
 \lambda_*=\inf\{\lambda\in\mathbb R:
       z_\mu\ge0\text{ in }\Sigma_\mu
       \text{ for every }\mu\ge\lambda\}.
\]
Positivity and decay show that $\lambda_*$ is finite, by the
same one-dimensional monotonicity argument used in
Theorem~\ref{r5ell:symmetry}. Continuity gives
$z_{\lambda_*}\ge0$.
The strong maximum principle then gives either equality
throughout the half-space or strict positivity there.
If the reflected difference is strictly positive, the Hopf lemma gives a strict derivative sign, uniformly on each compact portion of the plane.
Put $C_8=|\lambda_*|+1$ and choose $R_2>R_1$ so large that
$C_6(1+C_8/R_2)^2<C_7$.
The compact-strip argument proving
\eqref{r5ell:inner-comparison} then gives
$z_\lambda\ge0$ in $B_{R_2}\cap\Sigma_\lambda$
for all $\lambda$ in a neighbourhood of $\lambda_*$.
Shrink this neighbourhood so that $|\lambda|<C_8$.
At every negative point, $|x|>R_2$ and
$|x-a_\lambda|\le|x|+C_8$. Therefore
\eqref{r5ell:integral-coefficient} gives
\[
 c_\lambda(x)
       \le\frac{C_6(1+C_8/|x|)^2}{|x-a_\lambda|^2}
       \le\frac{C_7}{|x-a_\lambda|^2}.
\]
Lemma~\ref{r5ell:halfspace-integral}, now with coefficient
constant $C_7$, extends comparison to the
whole half-space and to planes below $\lambda_*$, contradicting
its definition. Thus $z_{\lambda_*}=0$.

For every $\lambda>\lambda_*$, the strong maximum principle
and the exclusion of two parallel symmetry planes give strict
comparison. The Hopf lemma gives strict decrease on the outer
side. Applying the moving-plane argument in every direction gives symmetry planes through the unique maximum, as in the final paragraph
of the proof of Theorem~\ref{r5ell:symmetry}.
Their reflections yield the asserted radial symmetry and
strict radial decrease.
\end{proof}

\begin{corollary}\label{r5ell:integral-bistable}
Let $n\ge2$, $m>1$, and let
$f\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfy \eqref{intro:bistable}.
Suppose $g(s)=f(s^{1/m})$ satisfies
\eqref{r5ell:integral-condition} for some $d\in(0,a^m)$.
Every nonzero bounded nonnegative weak stationary solution
tending to zero at infinity is positive and radially symmetric
about one point, with a strictly decreasing radial profile.
\end{corollary}

\begin{proof}
Since $H(s)=-F(s^{1/m})$ on $[0,d]$, the first condition in
\eqref{r5ell:integral-condition} is the divergent integral in
Corollary~\ref{classstat:infinite-positive}.
That corollary gives positivity of $U$.
By Lemma~\ref{r5ell:weak-regularity}, $w=U^m$ belongs to
$C^2(\mathbb R^n)$. Theorem~\ref{r5ell:integral-symmetry}
applies to $w$, and taking its positive $m$th root proves
the conclusion.
\end{proof}

\begin{proposition}\label{r5ell:integral-example}
For every $m>1$, there is $f\in C^1([0,\infty))$ with the
strict bistable signs in \eqref{intro:bistable}, $a=1/2$, and
$F(1)>0$, such that $g(z)=f(z^{1/m})$ satisfies
\eqref{r5ell:integral-condition} for some $d\in(0,2^{-m})$.
Moreover,
\[
 \lim_{u\downarrow0}\frac{-f(u)}{u^p}=0
       \quad\text{for every }p>0,
\]
and there is a sequence $u_j\downarrow0$ with $f'(u_j)>0$.
\end{proposition}

\begin{proof}
For $z>0$, define
\begin{equation}\label{r5ell:flat-definition}
 g_0(z)=-\int_0^z
       \left[e^{-1/s}(1+\sin(1/s))-e^{-2/s}\right]ds,
       \qquad g_0(0)=0.
\end{equation}
For sufficiently small $d>0$, $g_0(z)<0$ for $0<z\le d$. To verify the sign and the integral condition, put
$q=1/z$ and write
\[
 I_1(z)=\int_q^\infty e^{-y}(1+\sin y)y^{-2}\,dy,
 \qquad
 I_2(z)=\int_q^\infty e^{-2y}y^{-2}\,dy.
\]
Then $-g_0=I_1-I_2$. For $q\ge2\pi$, integration over
$[q,q+2\pi]$ gives
\[
 \frac{\pi}{2}e^{-2\pi}z^2e^{-1/z}
       \le I_1(z)\le2z^2e^{-1/z},
 \qquad I_2(z)\le\frac12z^2e^{-2/z}.
\]
After decreasing $d$, there are $C_6,C_7>0$ with
\begin{equation}\label{r5ell:flat-source-bounds}
 C_6z^2e^{-1/z}\le-g_0(z)\le C_7z^2e^{-1/z}
       \quad\text{for }0<z\le d.
\end{equation}
Set $H_0(z)=-\int_0^z g_0(s)\,ds$.
The change of variable $y=1/s$ gives
\[
 \int_0^z s^2e^{-1/s}\,ds
       =\int_{1/z}^\infty e^{-y}y^{-4}\,dy.
\]
Bounding $\int_{1/z}^\infty e^{-y}y^{-4}\,dy$ above by $z^4e^{-1/z}$ and below by $\int_{1/z}^{1/z+1}e^{-y}y^{-4}\,dy$, we obtain
\begin{equation}\label{r5ell:flat-primitive-bounds}
 C_8z^4e^{-1/z}\le H_0(z)\le C_9z^4e^{-1/z}
       \quad\text{for }0<z\le d,
\end{equation}
where $C_8,C_9>0$.
Define $\Psi_0(z)=\int_z^d(2H_0(s))^{-1/2}\,ds$.
Since
\[
 \int_z^d s^{-2}e^{1/(2s)}\,ds
       =2e^{1/(2z)}-2e^{1/(2d)},
\]
\eqref{r5ell:flat-primitive-bounds} gives
$\Psi_0(z)\to\infty$ and
$\Psi_0(z)\le C_{10}e^{1/(2z)}$ near zero.
On the other hand, differentiation of
\eqref{r5ell:flat-definition} yields
\[
 g_0'(z)=-e^{-1/z}(1+\sin(1/z))+e^{-2/z},
 \qquad [g_0'(z)]_+\le e^{-2/z}.
\]
Consequently
\[
 \Psi_0(z)^2[g_0'(z)]_+
       \le C_{10}^2e^{-1/z}\to0.
\]
At $z_j=(3\pi/2+2\pi j)^{-1}$, one has
$g_0'(z_j)=e^{-2/z_j}>0$.

For any $m>1$, choose $\varepsilon_0>0$ so that
$2\varepsilon_0<1/2$ and $(2\varepsilon_0)^m<d$.
Let $\chi\in C^\infty([0,\infty))$ satisfy
$0\le\chi\le1$, $\chi=1$ on $[0,\varepsilon_0]$, and
$\chi=0$ on $[2\varepsilon_0,\infty)$.
For a constant $C_{11}>0$ to be chosen below, put
\[
 P(u)=u(u-1/2)(1-u),\qquad
 f(u)=\chi(u)g_0(u^m)+C_{11}(1-\chi(u))P(u).
\]
The function $f$ belongs to $C^1([0,\infty))$ and has the
strict bistable signs with $a=1/2$.
Furthermore,
\[
 m\int_0^1u^{m-1}P(u)\,du
       =\frac{m(m-1)}{2(m+1)(m+2)(m+3)}>0.
\]
The support of $\chi$ lies where $P<0$.
Thus the weighted integral of $(1-\chi)P$ is positive, and
choosing $C_{11}>0$ sufficiently large gives $F(1)>0$.
Choose $d_1\in(0,\varepsilon_0^m)$. Then $d_1<2^{-m}$ and
$f(z^{1/m})=g_0(z)$ for $0\le z\le d_1$.
Replacing the upper limit $d$ by $d_1$ subtracts the constant
$\Psi_0(d_1)$ from $\Psi_0$. The divergence and derivative
limit in \eqref{r5ell:integral-condition} therefore hold with
this upper limit, and Corollary~\ref{r5ell:integral-bistable}
applies to the reaction.
Formula \eqref{r5ell:flat-source-bounds} also gives
\[
 \lim_{u\downarrow0}\frac{-f(u)}{u^p}=0
       \quad\text{for every }p>0,
 \qquad f'(z_j^{1/m})>0\quad\text{for all sufficiently large }j.
\]
\end{proof}

\subsection{Order of positive stationary functions under a derivative bound}
\label{phhardy:section}

Let $n\ge3$ and let
$g\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfy $g(0)=0$ and $g(s)<0$ for $0<s\le d$, where $d>0$.
Use $H$ and $\Psi$ from \eqref{r5ell:integral-definitions}.
The condition in this subsection is
\begin{equation}\label{phhardy:condition}
 \int_0^d\frac{ds}{\sqrt{H(s)}}=\infty,\qquad
 \lim_{\rho\downarrow0}\esssup_{0<s<\rho}
       \Psi(s)^2[g'(s)]_+<\frac{(n-2)^2}{4}.
\end{equation}

\begin{lemma}\label{phhardy:exterior-comparison}
Let $R_0>0$, $C_1<(n-2)^2/4$, and
$z\in C^2(\mathbb R^n\setminus\overline B_{R_0})
\cap C^1(\mathbb R^n\setminus B_{R_0})$.
Suppose $\Delta z+cz=0$ outside $\overline B_{R_0}$,
$z\ge0$ on $\partial B_{R_0}$, and $c$ is locally bounded
up to that boundary. Assume
\[
 c(x)\le\frac{C_1}{|x|^2}\quad\text{where }z(x)<0,
 \qquad
 \lim_{R\to\infty}R^{-2}
       \int_{B_{2R}\setminus B_R}[-z]_+^2\,dx=0.
\]
Then $z\ge0$ outside $B_{R_0}$.
\end{lemma}

\begin{proof}
For $\psi\in C_c^\infty(\mathbb R^n\setminus\{0\})$,
integration of the cross term in a square gives
\begin{equation}\label{phhardy:hardy}
 \int_{\mathbb R^n}|\nabla\psi|^2\,dx
       -\frac{(n-2)^2}{4}
           \int_{\mathbb R^n}\frac{\psi^2}{|x|^2}\,dx
 =\int_{\mathbb R^n}
      \left|\nabla\psi+\frac{n-2}{2}
                         \frac{x}{|x|^2}\psi\right|^2\,dx
 \ge0.
\end{equation}
Approximation extends the quadratic-form inequality to $H^1$ functions of compact support that vanish in $B_{R_0}$.
Put $\eta=[-z]_+$ outside $B_{R_0}$ and extend it by zero
inside that ball. Its boundary trace is zero.
Choose $\chi_R\in C_c^\infty(B_{2R})$ with $\chi_R=1$
on $B_R$, $0\le\chi_R\le1$, and
$|\nabla\chi_R|\le C_2/R$.
Testing the equation by $-\eta\chi_R^2$ gives
\[
 \int|\nabla(\eta\chi_R)|^2
       =\int c\eta^2\chi_R^2+\int\eta^2|\nabla\chi_R|^2.
\]
By the coefficient bound and \eqref{phhardy:hardy},
\[
 \left(1-\frac{4\max\{C_1,0\}}{(n-2)^2}\right)
       \int|\nabla(\eta\chi_R)|^2
 \le\frac{C_2^2}{R^2}
       \int_{B_{2R}\setminus B_R}\eta^2.
\]
The factor on the left is positive. Letting $R\to\infty$
shows that $\eta$ has zero gradient on every bounded set.
Since $\eta=0$ in $B_{R_0}$, it vanishes everywhere.
\end{proof}

\begin{proposition}\label{phhardy:ordered-equality}
Assume \eqref{phhardy:condition}. If $w_1,w_2$ are positive
$C^2$ solutions of $\Delta w+g(w)=0$ in $\mathbb R^n$,
both tend to zero at infinity, and $w_1\le w_2$, then
$w_1=w_2$.
\end{proposition}

\begin{proof}
Choose constants $C_1,C_2$ satisfying
\[
 \lim_{\rho\downarrow0}\esssup_{0<s<\rho}
        \Psi(s)^2[g'(s)]_+<C_1<C_2<\frac{(n-2)^2}{4}.
\]
For all sufficiently small positive $s$, the a.e. inequality
$[g'(s)]_+\le C_1\Psi(s)^{-2}$ holds.
Lemma~\ref{r5ell:integral-tail} gives
\begin{equation}\label{phhardy:translated-tail}
 \Psi(w_1(x-a))\ge|x-a|-R_1
       \quad\text{if }|x-a|\ge R_1
\end{equation}
for some $R_1>0$. In addition, the harmonic comparison
\eqref{r5ell:harmonic-bound} gives
$w_1(x)\le C_3|x|^{2-n}$ outside a fixed ball.

Suppose $w_1\ne w_2$ and set
\[
 A=\{a\in\mathbb R^n:w_1(x-a)\le w_2(x)
                         \text{ for every }x\in\mathbb R^n\}.
\]
The set contains zero and is closed, by continuity of translations
in $C_0(\mathbb R^n)$. Fix $a_0\in A$.
For every $a$ near $a_0$, put
$z_a(x)=w_2(x)-w_1(x-a)$.
The divided difference of $g$ gives
$\Delta z_a+c_a z_a=0$, with locally bounded $c_a$.
On $\{x:z_a(x)<0\}$, the arguments of the divided difference $c_a$ satisfy $0<w_2(x)<w_1(x-a)$. By
\eqref{phhardy:translated-tail} and the monotonicity of $\Psi$,
there is $R_2>0$, uniform for $|a-a_0|\le1$, such that
\begin{equation}\label{phhardy:translated-coefficient}
 c_a(x)\le\frac{C_1}{\Psi(w_1(x-a))^2}
       \le\frac{C_2}{|x|^2}
 \quad\text{if }|x|\ge R_2\text{ and }z_a(x)<0.
\end{equation}
Here $R_2$ is also chosen so that both arguments lie in the
interval where the derivative bound holds.
The harmonic estimate gives, for these same translations,
\[
 R^{-2}\int_{B_{2R}\setminus B_R}[-z_a]_+^2\,dx
       \le C_4R^{2-n}\to0.
\]

The strong maximum principle gives $z_{a_0}>0$ everywhere
or $z_{a_0}=0$ everywhere. If the difference vanishes identically, then $w_2(x)=w_1(x-a_0)$ and the original order implies
$w_1(x)\le w_1(x-ka_0)$ for every positive integer $k$.
If $a_0\ne0$, letting $k\to\infty$ contradicts positivity
of $w_1$. If $a_0=0$, equality contradicts $w_1\ne w_2$.
Consequently $z_{a_0}>0$ everywhere.
Its positive minimum on $\overline B_{R_2}$ preserves
$z_a\ge0$ there for all sufficiently small changes of $a$.
By \eqref{phhardy:translated-coefficient} and
Lemma~\ref{phhardy:exterior-comparison}, $z_a\ge0$ also holds on $\R^n\setminus B_{R_2}$. Thus $A$ is open.
Connectedness of $\mathbb R^n$ now gives $A=\mathbb R^n$.
For each $x$, choose $a$ with $w_1(x-a)=\max w_1$.
Then $w_2(x)\ge\max w_1>0$ for every $x$, contrary
to its decay. 
\end{proof}

\subsection{Order of positive stationary functions in the plane}
\label{r5ell:planar-order-section}

Let $g\in C([0,\infty))\cap\Lip_{\mathrm{loc}}((0,\infty))$
satisfy $g(0)=0$ and $g(s)<0$ for $0<s\le d$, where $d>0$.
Use $H$ and $\Psi$ from \eqref{r5ell:integral-definitions}.
The condition in this subsection is
\begin{equation}\label{r5ell:planar-order-condition}
 \begin{gathered}
 \int_0^d\frac{ds}{\sqrt{H(s)}}=\infty,\\
 \lim_{\rho\downarrow0}\esssup_{0<s<\rho}
       \Psi(s)^2\bigl(\log(2+\Psi(s))\bigr)^2[g'(s)]_+
       <\frac14.
 \end{gathered}
\end{equation}

\begin{lemma}\label{r5ell:planar-exterior-comparison}
Let $R_0>1$, $C_1\in[0,1/4)$, and
$z\in C^2(\mathbb R^2\setminus\overline B_{R_0})
\cap C^1(\mathbb R^2\setminus B_{R_0})$.
Suppose $\Delta z+cz=0$ outside $\overline B_{R_0}$,
$z\ge0$ on $\partial B_{R_0}$, and $c$ is locally bounded
up to that boundary. If
\begin{align}
 c(x)&\le\frac{C_1}{|x|^2(\log|x|)^2}
       \quad\text{where }z(x)<0,
       \label{r5ell:planar-coefficient}\\
 \lim_{R\to\infty}R^{-2}
       \int_{B_{2R}\setminus B_R}[-z]_+^2\,dx&=0,
       \label{r5ell:planar-cutoff-tail}
\end{align}
then $z\ge0$ outside $B_{R_0}$.
\end{lemma}

\begin{proof}
For $|x|>1$, define $v(x)=\sqrt{\log|x|}$.
The radial Laplacian in two dimensions gives
\[
 -\frac{\Delta v}{v}
       =\frac{1}{4|x|^2(\log|x|)^2}.
\]
For $\psi\in C_c^\infty(\mathbb R^2\setminus\overline B_1)$,
expansion of $\nabla\psi=v\nabla(\psi/v)+(\psi/v)\nabla v$
and integration by parts yield
\begin{equation}\label{r5ell:planar-hardy}
 \begin{split}
 \int_{|x|>1}|\nabla\psi|^2\,dx
       -\frac14\int_{|x|>1}
           \frac{\psi^2}{|x|^2(\log|x|)^2}\,dx
 &=\int_{|x|>1}v^2
           \left|\nabla\left(\frac\psi v\right)\right|^2\,dx\\
 &\ge0.
 \end{split}
\end{equation}
The inequality extends by approximation to compactly supported
$H^1(\mathbb R^2)$ functions that vanish in $B_{R_0}$.

Put $\eta=[-z]_+$ outside $B_{R_0}$ and extend it by zero
inside the ball. Since its boundary trace is zero, this
extension belongs to $H^1$ on every bounded set.
Choose smooth cutoffs $\chi_R$, equal to one on $B_R$ and
zero outside $B_{2R}$, with $0\le\chi_R\le1$ and
$|\nabla\chi_R|\le C_2/R$.
Testing the equation by $-\eta\chi_R^2$ gives
\[
 \int_{\mathbb R^2}|\nabla(\eta\chi_R)|^2\,dx
       =\int_{|x|>R_0}c\eta^2\chi_R^2\,dx
         +\int_{\mathbb R^2}\eta^2|\nabla\chi_R|^2\,dx.
\]
By \eqref{r5ell:planar-coefficient} and
\eqref{r5ell:planar-hardy},
\[
 (1-4C_1)\int_{\mathbb R^2}|\nabla(\eta\chi_R)|^2\,dx
       \le\frac{C_2^2}{R^2}
              \int_{B_{2R}\setminus B_R}\eta^2\,dx.
\]
The factor on the left is positive. Sending $R\to\infty$
and using \eqref{r5ell:planar-cutoff-tail} gives
$\nabla\eta=0$ on every bounded set.
Since $\eta=0$ in $B_{R_0}$, it follows that $\eta=0$
everywhere. 
\end{proof}

\begin{corollary}\label{r5ell:planar-ordered-equality}
Assume \eqref{r5ell:planar-order-condition}. If $w_1,w_2$ are
positive $C^2$ solutions of $\Delta w+g(w)=0$ in $\mathbb R^2$,
both tend to zero at infinity, and $w_1\le w_2$, then
$w_1=w_2$.
\end{corollary}

\begin{proof}
Choose constants $C_3,C_4$ such that
\[
 \lim_{\rho\downarrow0}\esssup_{0<s<\rho}
       \Psi(s)^2\bigl(\log(2+\Psi(s))\bigr)^2[g'(s)]_+
       <C_3<C_4<\frac14.
\]
Since $\Psi(s)\to\infty$, condition
\eqref{r5ell:planar-order-condition} implies the derivative
condition in \eqref{r5ell:integral-condition} with $n=2$.
Lemma~\ref{r5ell:integral-tail} consequently gives $R_1>0$
such that
\begin{equation}\label{r5ell:planar-translated-tail}
 \Psi(w_1(x-\xi))\ge |x-\xi|-R_1
       \quad\text{if }|x-\xi|\ge R_1.
\end{equation}

Suppose $w_1\ne w_2$, and define
\[
 A=\{\xi\in\mathbb R^2:
          w_1(x-\xi)\le w_2(x)\text{ for every }x\in\mathbb R^2\}.
\]
The order $w_1\le w_2$ gives $0\in A$, and continuity of translations in $C_0(\mathbb R^2)$ gives closedness of $A$.
Fix $\xi_0\in A$ and put
$z_\xi(x)=w_2(x)-w_1(x-\xi)$.
Then $\Delta z_\xi+c_\xi z_\xi=0$, with locally bounded
$c_\xi$ given by the divided difference of $g$.
On its negative set, the larger argument is $w_1(x-\xi)$.
The function $t\mapsto t\log(2+t)$ is increasing for $t>0$.
Since $\Psi$ is decreasing, absolute continuity of $g$ on
the interval between the two arguments gives, whenever the
larger argument is sufficiently small,
\begin{equation}\label{r5ell:planar-secants}
 c_\xi(x)\le
 \frac{C_3}{\Psi(w_1(x-\xi))^2
                 (\log(2+\Psi(w_1(x-\xi))))^2}.
\end{equation}
For $|\xi-\xi_0|\le1$, the right-hand side of
\eqref{r5ell:planar-translated-tail} is at least
$|x|-|\xi_0|-1-R_1$.
Moreover,
\[
 \frac{r^2(\log r)^2}
      {(r-|\xi_0|-1-R_1)^2
       (\log(2+r-|\xi_0|-1-R_1))^2}\to1
       \quad\text{as }r\to\infty.
\]
Since $C_3<C_4$, the coefficient estimates and decay of $w_1$ give
$R_2>1$, uniform for $|\xi-\xi_0|\le1$, such that
\begin{equation}\label{r5ell:planar-uniform-coefficient}
 c_\xi(x)\le\frac{C_4}{|x|^2(\log|x|)^2}
       \quad\text{if }|x|\ge R_2\text{ and }z_\xi(x)<0.
\end{equation}
The negative part is bounded by $w_1(x-\xi)$.
Since $w_1(x)\to0$ as $|x|\to\infty$ and $|\xi-\xi_0|\le1$, we have $\sup_{|\xi-\xi_0|\le1}\sup_{|x|\ge R}w_1(x-\xi)\to0$ as $R\to\infty$. Hence
\[
 R^{-2}\int_{B_{2R}\setminus B_R}[-z_\xi]_+^2\,dx
       \le3\pi\sup_{|x|\ge R}w_1(x-\xi)^2
       \to0.
\]

The strong maximum principle gives either
$z_{\xi_0}>0$ everywhere or $z_{\xi_0}=0$ everywhere.
If equality holds, the original order gives
$w_1(x)\le w_1(x-k\xi_0)$ for every positive integer $k$.
For $\xi_0\ne0$, passage to $k\to\infty$ contradicts
positivity of $w_1$. For $\xi_0=0$, equality contradicts
$w_1\ne w_2$. Thus $z_{\xi_0}>0$ everywhere.
Since $\min_{\overline B_{R_2}}z_{\xi_0}>0$ and $z_\xi\to z_{\xi_0}$ uniformly on $\overline B_{R_2}$ as $\xi\to\xi_0$, we have $z_\xi>0$ on $\overline B_{R_2}$ whenever $|\xi-\xi_0|$ is sufficiently small.
By \eqref{r5ell:planar-uniform-coefficient} and
Lemma~\ref{r5ell:planar-exterior-comparison}, $z_\xi\ge0$ also holds on $\R^2\setminus B_{R_2}$. Hence $A$ is open.
Since $A$ contains zero and is both open and closed in the connected space $\mathbb R^2$, it equals $\mathbb R^2$.
For each $x$, choose $\xi$ so that
$w_1(x-\xi)=\max w_1>0$. Then
$w_2(x)\ge\max w_1$ at every point, contradicting its
decay at infinity. This proves equality.
\end{proof}

\subsection{Positive stationary solutions with limit at the intermediate zero}
\label{phosc:section}

Spherical integrals give stationary functions whose full spatial
limit is the intermediate zero of a bistable reaction. For every
real $m>1$, one fixed smooth reaction admits the construction
below in every dimension $n\ge2$.

For $n\ge2$, let $\mathbb S^{n-1}=\{\omega\in\R^n:|\omega|=1\}$,
and let $dS$ denote its surface measure.

\begin{lemma}\label{phosc:helmholtz}
Let $n\ge2$, and define
\begin{equation}\label{phosc:H-definition}
 \begin{gathered}
 H_n(x)=\frac1{|\mathbb S^{n-1}|}
       \int_{\mathbb S^{n-1}}\cos(x\cdot\omega)\,dS(\omega),\\
 \Psi_n(x)=\partial_{x_1}\partial_{x_2}H_n(x)
       \quad\text{for }x\in\R^n.
 \end{gathered}
\end{equation}
Then $\Psi_n$ is real analytic on $\R^n$,
\begin{equation}\label{phosc:helmholtz-properties}
 \Delta\Psi_n+\Psi_n=0,\qquad
 \|\Psi_n\|_{L^\infty(\R^n)}\le\frac12,\qquad
 \lim_{|x|\to\infty}\Psi_n(x)=0.
\end{equation}
Moreover, $\Psi_n$ is nonradial about every point of $\R^n$.
\end{lemma}

\begin{proof}
The power series for cosine and each of its derivatives converge
uniformly on bounded sets of $x$ and on the unit sphere.
Integration of these series in \eqref{phosc:H-definition}
therefore gives real analytic functions $H_n$ and $\Psi_n$.
Since $|\omega|=1$, differentiation under the integral gives
$\Delta H_n+H_n=0$ and
\begin{equation}\label{phosc:Psi-integral}
 \Psi_n(x)=-\frac1{|\mathbb S^{n-1}|}
       \int_{\mathbb S^{n-1}}
       \omega_1\omega_2\cos(x\cdot\omega)\,dS(\omega).
\end{equation}
The bound $|\omega_1\omega_2|\le1/2$ proves the norm estimate
in \eqref{phosc:helmholtz-properties}. Commuting derivatives
in the equation for $H_n$ proves the equation for $\Psi_n$.

Rotational invariance in \eqref{phosc:H-definition} makes $H_n$
radial. Set $h_n(r)=H_n(re_1)$, where $e_1$ is the first
coordinate vector. Spherical coordinates give
\begin{equation}\label{phosc:spherical-density}
 h_n(r)=\frac{|\mathbb S^{n-2}|}{|\mathbb S^{n-1}|}
       \int_{-1}^1\cos(rt)(1-t^2)^{(n-3)/2}\,dt.
\end{equation}
The spherical density formula includes $n=2$, with $|\mathbb S^0|=2$.
The density in \eqref{phosc:spherical-density} is integrable
because $(n-3)/2\ge-1/2$. Differentiating gives
\begin{equation}\label{phosc:radial-derivatives}
 \begin{aligned}
 h_n'(r)&=-\frac{|\mathbb S^{n-2}|}{|\mathbb S^{n-1}|}
       \int_{-1}^1t\sin(rt)(1-t^2)^{(n-3)/2}\,dt,\\
 h_n''(r)&=-\frac{|\mathbb S^{n-2}|}{|\mathbb S^{n-1}|}
       \int_{-1}^1t^2\cos(rt)(1-t^2)^{(n-3)/2}\,dt.
 \end{aligned}
\end{equation}
Both right-hand sides tend to zero as $r\to\infty$.
To verify this directly, approximate each integrable coefficient
of sine or cosine in $L^1(-1,1)$ by a step function. The integral
of that step function against sine or cosine tends to zero,
and the remaining integral is bounded by the approximation error.
Thus \eqref{phosc:radial-derivatives} gives
$h_n'(r)\to0$ and $h_n''(r)\to0$.

Radial differentiation now yields
\begin{equation}\label{phosc:mixed-radial-derivative}
 \Psi_n(x)=\frac{x_1x_2}{r^2}
        \left(h_n''(r)-\frac{h_n'(r)}r\right)
       \quad\text{for }r=|x|>0.
\end{equation}
Since $|x_1x_2|/r^2\le1/2$, the derivative limits just proved
imply the full spatial limit in
\eqref{phosc:helmholtz-properties}.

For the nonradiality assertion, first compute the coefficient
of the quadratic term in \eqref{phosc:Psi-integral}. Put
\[
 M_{22}=\frac1{|\mathbb S^{n-1}|}
       \int_{\mathbb S^{n-1}}\omega_1^2\omega_2^2\,dS,
 \qquad
 M_4=\frac1{|\mathbb S^{n-1}|}
       \int_{\mathbb S^{n-1}}\omega_1^4\,dS.
\]
Coordinate reflections make every odd mixed moment zero.
Rotational invariance applied to
$(\omega_1+\omega_2)/\sqrt2$ gives
$M_4=(2M_4+6M_{22})/4$, and hence $M_4=3M_{22}$.
Averaging $(\sum_{i=1}^n\omega_i^2)^2=1$ then gives
$nM_4+n(n-1)M_{22}=1$. Consequently
$M_{22}=1/[n(n+2)]$, and expansion of
\eqref{phosc:Psi-integral} gives
\begin{equation}\label{phosc:nonzero-Taylor}
 \Psi_n(x)=\frac{x_1x_2}{n(n+2)}+O(|x|^4)
       \quad\text{as }x\to0.
\end{equation}
In particular, $\Psi_n$ is nonzero.

By \eqref{phosc:mixed-radial-derivative} and continuity,
$\Psi_n$ vanishes on the plane $x_1=0$. Suppose
$\Psi_n(x)=q(|x-c|)$ for some $c\in\R^n$.
The distances from $c$ to $\{x:x_1=0\}$ fill $[|c_1|,\infty)$, so $q(r)=0$ for $r\ge|c_1|$. Hence $\Psi_n$ is supported in $\overline B_{|c_1|}(c)$. For any $y\in\R^n$, choose $z$ outside $\overline B_{|c_1|}(c)$. The real analytic function
$t\mapsto\Psi_n(z+t(y-z))$ vanishes for $t$ near zero.
The identity theorem in one real variable makes its value at
$t=1$ zero. Thus $\Psi_n(y)=0$ for every $y$, contradicting
\eqref{phosc:nonzero-Taylor}. 
\end{proof}

For the next lemma, fix
\begin{equation}\label{phosc:fixed-values}
 a=\frac12,\qquad \delta=\frac1{16}.
\end{equation}

\begin{lemma}\label{phosc:reaction}
For every real $m>1$, there is a globally Lipschitz function
$f\in C^\infty([0,\infty))$ with precisely the zeros $0,a,1$
and the signs
\begin{equation}\label{phosc:reaction-signs}
 f<0\text{ on }(0,a)\cup(1,\infty),\qquad
 f>0\text{ on }(a,1).
\end{equation}
It satisfies
\begin{equation}\label{phosc:reaction-areas}
 f'(0)=-a,\qquad f'(1)=-\frac{1-a}{2},\qquad
 \int_0^1 f(s)\,ds>0,\qquad
 \int_0^1 s^{m-1}f(s)\,ds>0,
\end{equation}
and
\begin{equation}\label{phosc:local-reaction}
 f(s)=s^m-a^m\quad\text{for }a-\delta\le s\le a+\delta.
\end{equation}
For $F(s)=m\int_0^s r^{m-1}f(r)\,dr$, the integral in
\eqref{intro:finite-integral} is finite.
\end{lemma}

\begin{proof}
Define
\begin{equation}\label{phosc:base-reaction}
 b_0(s)=\frac{s(s-a)(1-s)}{1+s^2}
       \quad\text{for }s\ge0.
\end{equation}
The identity
\[
 b_0(s)=-s+(1+a)+\frac{(1-a)s-(1+a)}{1+s^2}
\]
shows that $b_0$ is smooth with bounded derivative on
$[0,\infty)$. By \eqref{phosc:base-reaction}, it has the
zeros and signs in \eqref{phosc:reaction-signs}, and
$b_0'(0)=-a$, $b_0'(1)=-(1-a)/2$.

For $0<s<1$, put
\begin{equation}\label{phosc:K-definition}
 K(s)=\frac{s^m-a^m}{s-a}\frac{1+s^2}{s(1-s)},
\end{equation}
where the first factor at $s=a$ is defined as $ma^{m-1}$.
The identity
\[
 \frac{s^m-a^m}{s-a}
   =m\int_0^1\bigl(a+t(s-a)\bigr)^{m-1}\,dt
\]
proves that $K$ is positive and smooth on $(0,1)$ for
every real $m>1$. In view of \eqref{phosc:base-reaction},
\begin{equation}\label{phosc:K-identity}
 K(s)b_0(s)=s^m-a^m\quad\text{for }0<s<1.
\end{equation}

Define smooth functions on $\R$ by
\begin{equation}\label{phosc:cutoff-functions}
 \begin{gathered}
 \rho(t)=
 \begin{cases}e^{-1/t},&t>0,\\0,&t\le0,\end{cases}
 \qquad
 L(t)=\frac{\rho(t)}{\rho(t)+\rho(1-t)},\\
 \chi(s)=L\!\left(\frac{s-a+2\delta}{\delta}\right)
          L\!\left(\frac{a+2\delta-s}{\delta}\right),\qquad
 \zeta(s)=\rho(s-a-3\delta)\rho(1-\delta-s).
 \end{gathered}
\end{equation}
The denominator defining $L$ is positive at every real argument.
The function $\chi$ takes values in $[0,1]$, equals one on
$[a-\delta,a+\delta]$, and vanishes outside
$[a-2\delta,a+2\delta]$. The function $\zeta$ is
nonnegative, supported in $[a+3\delta,1-\delta]$, and
positive in its interior. Set
\begin{equation}\label{phosc:k-definition}
 k(s)=
 \begin{cases}
 1+\chi(s)(K(s)-1),&0<s<1,\\
 1,&s=0\text{ or }s\ge1.
 \end{cases}
\end{equation}
Since $\chi$ vanishes near zero and one, the piecewise definition gives a smooth function on $[0,\infty)$. The identity
$k=(1-\chi)+\chi K$ proves $k>0$.

For $j\in\{0,1\}$, define
\[
 I_j=\int_0^1s^{j(m-1)}k(s)b_0(s)\,ds,
 \qquad
 D_j=\int_0^1s^{j(m-1)}\zeta(s)b_0(s)\,ds.
\]
The support and positivity of $\zeta$ give $D_j>0$.
We may therefore set
\begin{equation}\label{phosc:reaction-definition}
 C_1=1+\max_{j\in\{0,1\}}\frac{|I_j|}{D_j},
 \qquad
 f(s)=\bigl(k(s)+C_1\zeta(s)\bigr)b_0(s)
       \quad\text{for }s\ge0.
\end{equation}
The multiplier is positive and equals one near zero, near one,
and for all sufficiently large $s$. Thus the zeros, signs, and
endpoint derivatives asserted in
\eqref{phosc:reaction-signs}--\eqref{phosc:reaction-areas}
follow from \eqref{phosc:base-reaction}.
Moreover, $f-b_0$ is smooth with compact support in $(0,1)$,
so $f$ is smooth and globally Lipschitz.
For each $j\in\{0,1\}$, \eqref{phosc:reaction-definition}
gives
\[
 \int_0^1s^{j(m-1)}f(s)\,ds
   =I_j+C_1D_j\ge D_j>0.
\]
These are the two strict area inequalities in
\eqref{phosc:reaction-areas}.

On $[a-\delta,a+\delta]$, the cutoff identities give
$\chi=1$ and $\zeta=0$. Equations
\eqref{phosc:K-identity} and \eqref{phosc:reaction-definition}
therefore prove \eqref{phosc:local-reaction}.
Finally, the identity $f'(0)=-a$ yields
\begin{equation}\label{phosc:F-asymptotic}
 F(s)=-\frac{ma}{m+1}s^{m+1}+o(s^{m+1})
       \quad\text{as }s\downarrow0.
\end{equation}
By the substitution $z=s^m$ in
\eqref{intro:finite-integral}, its integrand times $dz$
becomes
\[
 \frac{m s^{m-1}}{\sqrt{-2F(s)}}\,ds
   \sim\sqrt{\frac{m(m+1)}{2a}}\,
             s^{(m-3)/2}\,ds
       \quad\text{as }s\downarrow0.
\]
The exponent exceeds $-1$ since $m>1$, so the integral is finite.
\end{proof}

\begin{proposition}\label{phosc:nonradial-stationary}
For every real $m>1$, let $f$ be the reaction in
Lemma~\ref{phosc:reaction}. There is $\varepsilon_0>0$ such
that, for every integer $n\ge2$, this reaction admits a family
of pairwise distinct functions
$U_{\varepsilon,n}\in C^\infty(\R^n)$, indexed by
$0<\varepsilon<\varepsilon_0$, satisfying
\begin{equation}\label{phosc:stationary-conclusions}
 \begin{gathered}
 a-\delta<U_{\varepsilon,n}<a+\delta,\qquad
 \Delta(U_{\varepsilon,n}^m)+f(U_{\varepsilon,n})=0
        \quad\text{in }\R^n,\\
 \lim_{|x|\to\infty}U_{\varepsilon,n}(x)=a.
 \end{gathered}
\end{equation}
Every $U_{\varepsilon,n}$ is nonradial about every point of $\R^n$.
\end{proposition}

\begin{proof}
Let $\Psi_n$ be the function in Lemma~\ref{phosc:helmholtz}, and
put
\begin{equation}\label{phosc:U-definition}
 \begin{gathered}
 \varepsilon_0=
  \min\{a^m-(a-\delta)^m,(a+\delta)^m-a^m\}>0,\\
 U_{\varepsilon,n}(x)=\bigl(a^m+\varepsilon\Psi_n(x)\bigr)^{1/m}
       \quad\text{for }0<\varepsilon<\varepsilon_0.
 \end{gathered}
\end{equation}
The bound $|\Psi_n|\le1/2$ in
\eqref{phosc:helmholtz-properties} is independent of $n$ and
implies
\[
 (a-\delta)^m<a^m+\varepsilon\Psi_n(x)<(a+\delta)^m
       \quad\text{for }x\in\R^n.
\]
Consequently $U_{\varepsilon,n}$ is smooth and positive, with
the range stated in \eqref{phosc:stationary-conclusions}.
By \eqref{phosc:local-reaction} and
\eqref{phosc:U-definition},
\[
 \Delta(U_{\varepsilon,n}^m)+f(U_{\varepsilon,n})
   =\varepsilon\Delta\Psi_n+\varepsilon\Psi_n=0.
\]
The spatial decay in \eqref{phosc:helmholtz-properties}
also gives the limit in \eqref{phosc:stationary-conclusions}.
For each fixed $n$, the nonzero coefficient in
\eqref{phosc:nonzero-Taylor} shows that distinct parameters
yield distinct functions. Finally, radial symmetry of
$U_{\varepsilon,n}$ about any centre would, by
\eqref{phosc:U-definition}, give the same symmetry for $\Psi_n$.
Lemma~\ref{phosc:helmholtz} proves the asserted nonradiality.
\end{proof}

Let $f$ be the reaction in Lemma~\ref{phosc:reaction}, let
$\varepsilon_0$ be the number in \eqref{phosc:U-definition},
and set $A=a^m$.
For $n\ge2$, define
\begin{equation}\label{r6stat:sphere-data}
 \mathcal R_n=
 \left\{\rho\in L^1(\mathbb S^{n-1};\mathbb R):
 \begin{array}{l}
 \rho(-\omega)=\rho(\omega)\text{ for almost every }\omega,\\
 |\mathbb S^{n-1}|^{-1}\|\rho\|_{L^1}<\varepsilon_0
 \end{array}\right\}.
\end{equation}
For $\rho\in\mathcal R_n$, put
\begin{equation}\label{r6stat:sphere-functions}
 v_\rho(x)=\frac1{|\mathbb S^{n-1}|}
       \int_{\mathbb S^{n-1}}\rho(\omega)\cos(x\cdot\omega)\,dS(\omega),
 \qquad U_\rho(x)=(A+v_\rho(x))^{1/m}.
\end{equation}
The bound
$|v_\rho|\le|\mathbb S^{n-1}|^{-1}\|\rho\|_{L^1}<\varepsilon_0$
and \eqref{phosc:U-definition} make $U_\rho$ well defined.

\begin{proposition}\label{r6stat:sphere-family}
For every $n\ge2$ and $\rho\in\mathcal R_n$, one has
$U_\rho\in C^\infty(\mathbb R^n)$ and
\begin{equation}\label{r6stat:sphere-conclusions}
 \begin{gathered}
 a-\delta<U_\rho<a+\delta,\qquad
 \Delta(U_\rho^m)+f(U_\rho)=0\quad\text{in }\mathbb R^n,\\
 \lim_{|x|\to\infty}U_\rho(x)=a.
 \end{gathered}
\end{equation}
The map $\rho\mapsto U_\rho$ is injective on the $L^1$ classes
in $\mathcal R_n$.
Moreover, $U_\rho$ is radial about some point if and only if
$\rho$ is constant almost everywhere.
\end{proposition}

\begin{proof}
Since the sphere is compact and $|\omega_i|\le1$,
differentiation of every order under the integral in
\eqref{r6stat:sphere-functions} is justified by dominated
convergence. Thus $v_\rho$ is smooth and
$\Delta v_\rho+v_\rho=0$.
By \eqref{r6stat:sphere-data} and \eqref{r6stat:sphere-functions}, $|v_\rho|<\varepsilon_0$, so \eqref{phosc:U-definition} gives $a-\delta<U_\rho<a+\delta$. By \eqref{phosc:local-reaction},
\[
 \Delta(U_\rho^m)+f(U_\rho)=\Delta v_\rho+v_\rho=0.
\]

To prove the full spatial limit, first let $P$ be an even
polynomial on the sphere. For every monomial $\omega^\alpha$
of even total degree $|\alpha|=2k$, differentiation in
\eqref{phosc:H-definition} gives
\[
 \frac1{|\mathbb S^{n-1}|}
       \int_{\mathbb S^{n-1}}\omega^\alpha
                 \cos(x\cdot\omega)\,dS
       =(-1)^k\partial^\alpha H_n(x).
\]
Every derivative $h_n^{(j)}(r)$ of the radial profile
$h_n(r)=H_n(re_1)$ is a sine or cosine transform of
$t^j(1-t^2)^{(n-3)/2}$ on $[-1,1]$.
The function $t^j(1-t^2)^{(n-3)/2}$ belongs to $L^1(-1,1)$ for every $j\ge0$ and $n\ge2$.
The step-function approximation used in
Lemma~\ref{phosc:helmholtz} therefore gives
$h_n^{(j)}(r)\to0$ as $r\to\infty$.
For $r=|x|\ge1$, repeated radial differentiation expresses
$\partial^\alpha H_n(x)$ as a finite sum of
$r^{j-|\alpha|}h_n^{(j)}(r)$ multiplied by bounded functions
of $x/r$, with $0\le j\le|\alpha|$.
It follows that $v_P(x)\to0$ uniformly in direction as
$|x|\to\infty$.

Polynomials restricted to the sphere are dense in its continuous
functions by the Stone--Weierstrass theorem. Continuous functions
are dense in $L^1$ for surface measure, and symmetrisation
$P(\omega)\mapsto(P(\omega)+P(-\omega))/2$ preserves approximation
to an even function. Thus, for every $\rho\in\mathcal R_n$, there
are even polynomials $P_j$ such that
$\|\rho-P_j\|_{L^1}\to0$.
By \eqref{r6stat:sphere-functions},
\[
 \|v_\rho-v_{P_j}\|_\infty
       \le|\mathbb S^{n-1}|^{-1}\|\rho-P_j\|_{L^1}.
\]
The already proved decay of each $v_{P_j}$ implies
$v_\rho(x)\to0$ as $|x|\to\infty$, and hence proves
the limit in \eqref{r6stat:sphere-conclusions}.

We next prove injectivity for all even $L^1$ functions.
If $v_\rho=0$, its derivatives at zero show that the integral
of $\rho$ against every coordinate monomial of even total
degree is zero. Since $\rho(-\omega)=\rho(\omega)$ almost everywhere, $\int_{\mathbb S^{n-1}}\rho(\omega)\omega^\alpha\,dS(\omega)=0$ also holds when $|\alpha|$ is odd. Polynomial density therefore gives
\[
 \int_{\mathbb S^{n-1}}\rho(\omega)\zeta(\omega)\,dS(\omega)=0
       \quad\text{for every }\zeta\in C(\mathbb S^{n-1}).
\]
The finite signed measure $\rho\,dS$ is consequently zero,
so $\rho=0$ almost everywhere.
Applying the measure argument to the difference of two even densities, and then using $U_\rho^m=A+v_\rho$, proves injectivity of the map from the density to the stationary function.

Finally, $v_\rho(-x)=v_\rho(x)$.
If $v_\rho$ is radial about a point $c\ne0$, symmetry about
$c$ and about zero gives $v_\rho(x+2c)=v_\rho(x)$.
Iteration and the spatial decay just proved yield $v_\rho=0$,
and injectivity then gives $\rho=0$.
If $v_\rho$ is radial about zero, its smooth radial profile
solves the Helmholtz equation with derivative zero at the origin.
For two such radial solutions with the same central value,
their difference $d$ satisfies
\[
 d(r)=-\int_0^r s^{1-n}\int_0^s t^{n-1}d(t)\,dt\,ds.
\]
Hence $\max_{[0,r]}|d|\le r^2(2n)^{-1}\max_{[0,r]}|d|$.
The integral bound forces $d=0$ near zero; uniqueness for the radial Helmholtz equation at positive radii then gives $d=0$ everywhere.
Consequently $v_\rho=v_\rho(0)H_n$.
The constant function $\rho=v_\rho(0)$ has this same integral
representation, so injectivity makes $\rho$ constant almost
everywhere. Conversely, a constant $\rho$ gives a multiple of
$H_n$ and hence a radial $U_\rho$.
Taking the positive $m$th power preserves every radial symmetry, giving the last assertion.
\end{proof}

\section{Evolution estimates and comparison}\label{sec:weak}\label{sec:barriers}\label{sec:reactions}

We define the weak solution class and prove the comparison inequalities.
The Cauchy theory for degenerate diffusion was developed by Ole\u\i nik,
Kalashnikov and Chzhou \cite{Oleinik1958}; Sacks \cite{Sacks1983} treats a
class that includes locally Lipschitz reactions. The energy estimates for $u^m$ and the continuity of $u$ in the weak solution theory are also presented in V\'azquez \cite{Vazquez2007}.
We prove comparison using smooth strictly positive approximations
of the nonnegative diffusion coefficient in the linear difference
equation of Lemma~\ref{lem:weak:duality}.

Throughout this section, $m>1$, $n\ge1$, and
\begin{equation}\label{eq:weak:f}
 f\in\Lip_{\loc}([0,\infty)),\qquad f(0)=0,\qquad
 f(s)\le0\text{ for }s\ge M_*,
\end{equation}
where $M_*>0$ is fixed. The initial function $u_0$ belongs to $L^1(\R^n)\cap L^\infty(\R^n)$ and
is nonnegative almost everywhere. Put
\begin{equation}\label{eq:weak:M}
 M=\max\{M_*,\|u_0\|_{L^\infty(\R^n)}\}.
\end{equation}
The notation $H^1(\R^n)$ denotes the Sobolev space of square integrable
functions with square integrable first weak derivatives. The subscript $\loc$ denotes the corresponding local space.

\begin{definition}\label{def:weak}
A bounded nonnegative energy solution of \eqref{eq:model} satisfies
\[
 u\in C([0,T];L^1(\R^n)),\qquad
 u\in L^\infty(\R^n\times(0,T)),\qquad
 u^m\in L^2((0,T);H^1(\R^n))
\]
for every $T>0$, and
\begin{equation}\label{eq:weak:identity}
 \int_0^T\!\int_{\R^n}
 \bigl(u\varphi_t+u^m\Delta\varphi+f(u)\varphi\bigr)\,dx\,dt
 +\int_{\R^n}u_0(x)\varphi(x,0)\,dx=0
\end{equation}
for every smooth $\varphi$ with compact support in
$\R^n\times[0,T)$. For a subsolution the left side of
\eqref{eq:weak:identity} is nonnegative for nonnegative tests; for a
supersolution it is nonpositive. Inequalities between the $L^1(\R^n)$ initial traces hold almost everywhere in $\R^n$.
\end{definition}

To obtain the subsolution inequality in Definition~\ref{def:weak}, multiply $u_t-\Delta u^m-f(u)\le0$ by a nonnegative test function and integrate by parts in space and time.
For the explicit subsolutions and supersolutions below, we check the
local integrability of $u_t$ and $\Delta u^m$ in $\{u>0\}$ and the
boundary contributions in \eqref{eq:weak:identity} after extension by zero.

\subsection{An \texorpdfstring{$L^1$}{L1} estimate}

\begin{lemma}\label{lem:weak:duality}
Let $w\in C([0,T];L^1(\R^n))\cap L^\infty(\R^n\times(0,T))$, let $a$ be
bounded and measurable with $a\ge0$, and let
$r\in L^1(\R^n\times(0,T))$. Suppose that
\begin{equation}\label{eq:weak:linear}
 w_t=\Delta(aw)+r
\end{equation}
in distributions. Then, for every $t\in[0,T]$,
\begin{equation}\label{eq:weak:duality-bound}
 \|w(\cdot,t)\|_{L^1}
 \le\|w(\cdot,0)\|_{L^1}
       +\int_0^t\|r(\cdot,s)\|_{L^1}\,ds.
\end{equation}
Moreover,
\begin{equation}\label{eq:weak:mass-difference}
 \int_{\R^n}w(x,t)\,dx
 =\int_{\R^n}w(x,0)\,dx
   +\int_0^t\!\int_{\R^n}r(x,s)\,dx\,ds.
\end{equation}
If instead $w_t\le\Delta(aw)+r$ in distributions, then
\begin{equation}\label{eq:weak:linear-one-sided}
 \|w_+(\cdot,t)\|_{L^1}
 \le\|w_+(\cdot,0)\|_{L^1}
       +\int_0^t\|r_+(\cdot,s)\|_{L^1}\,ds.
\end{equation}
\end{lemma}

\begin{proof}
Fix $t>0$ and $\psi\in C_c^\infty(\R^n)$ with $|\psi|\le1$.
Choose smooth functions $a_j$ such that
\[
 j^{-1}\le a_j\le\|a\|_{L^\infty}+1,
 \qquad
 \int_0^t\!\int_{\R^n}
 \frac{|a-a_j|^2}{a_j}|w|^2\,dx\,ds\to0.
\]
To construct the approximating coefficients, extend $a$ as a bounded nonnegative function outside the time interval and mollify it in space and time. Denote the mollified coefficient by $\widetilde a_j$. Choose the smoothing scale so that $\int_0^t\int_{\R^n}|a-\widetilde a_j|^2|w|^2\,dx\,ds\le j^{-3}$, and set $a_j=\widetilde a_j+j^{-1}$.
The measure $|w|^2\,dx\,ds$ is finite on $\R^n\times(0,t)$ because
$w\in L^\infty(\R^n\times(0,T))\cap C([0,T];L^1(\R^n))$.
Each $a_j$ is smooth, with bounded derivatives for fixed $j$,
and, since $a_j\ge j^{-1}$ and $|a-a_j|^2\le2|a-\widetilde a_j|^2+2j^{-2}$, the weighted integral $\int_0^t\int_{\R^n}|a-a_j|^2|w|^2/a_j\,dx\,ds$ is at most $2j^{-2}+2j^{-1}\int_0^t\int_{\R^n}|w|^2\,dx\,ds$.

Let $\varphi_j$ solve the backward problem
\[
 (\varphi_j)_s+a_j\Delta\varphi_j=0,
 \qquad \varphi_j(\cdot,t)=\psi.
\]
The maximum principle gives $|\varphi_j|\le1$. Testing $(\varphi_j)_s+a_j\Delta\varphi_j=0$ by $-\Delta\varphi_j$ gives
\begin{equation}\label{eq:weak:dual-energy}
 \int_0^t\!\int_{\R^n}a_j|\Delta\varphi_j|^2\,dx\,ds
 \le\frac12\int_{\R^n}|\nabla\psi|^2\,dx.
\end{equation}
The same test $-\Delta\varphi_j$, integrated from $s$ to $t$, also gives
$\sup_{0\le s\le t}\|\nabla\varphi_j(\cdot,s)\|_{L^2}
\le\|\nabla\psi\|_{L^2}$.
One can construct $\varphi_j$ first in balls with zero lateral values
and then let the radii tend to infinity. The bound $|\varphi_j|\le1$ and the integral bound \eqref{eq:weak:dual-energy} are independent of the radius. For fixed $j$, the bound $a_j\ge j^{-1}$, the uniform bound $|\varphi_j|\le1$ and the radius-independent gradient and Laplacian estimates give local weak compactness as the ball radii tend to infinity. The adjoint equation and its terminal condition pass to the limit by linear parabolic regularity. We use spatial cutoffs of the resulting whole-space function $\varphi_j$ to test \eqref{eq:weak:linear}. To remove the compact-support restriction, test with $\chi_R\varphi_j$,
where $\chi_R(x)=\chi(x/R)$ and $\chi\in C_c^\infty(\R^n)$ satisfies
$0\le\chi\le1$, $\chi=1$ on $B_1$ and $\chi=0$ outside $B_2$. The terms arising from $2\nabla\chi_R\cdot\nabla\varphi_j$ and
$\varphi_j\Delta\chi_R$ in $\Delta(\chi_R\varphi_j)$ have absolute
integrals against $aw$ bounded, respectively, by
\[
 \frac{C_1}{R}\|aw\|_{L^2(\R^n\times(0,t))}
              \sqrt t\,\|\nabla\psi\|_{L^2},
 \qquad
 \frac{C_1}{R^2}\|aw\|_{L^1(\R^n\times(0,t))}.
\]
Here $C_1$ depends only on $\chi$. Since $aw$ is bounded and belongs
to $L^1(\R^n\times(0,t))$, it also belongs to $L^2(\R^n\times(0,t))$.
The two integrals against $2aw\nabla\chi_R\cdot\nabla\varphi_j$ and $aw\varphi_j\Delta\chi_R$ therefore tend to zero as $R\to\infty$. Since $r\in L^1$ and $|\varphi_j|\le1$, dominated convergence applies
to $r\chi_R\varphi_j$. Temporal cutoffs, together with $w\in C([0,T];L^1)$, give the endpoint terms $\int_{\R^n}w(x,t)\psi(x)\,dx$ and $\int_{\R^n}w(x,0)\varphi_j(x,0)\,dx$.

Using $\varphi_j$ in \eqref{eq:weak:linear}, we obtain
\[
 \begin{split}
 \int_{\R^n}w(x,t)\psi(x)\,dx
 ={}&\int_{\R^n}w(x,0)\varphi_j(x,0)\,dx
    +\int_0^t\!\int_{\R^n}r\varphi_j\,dx\,ds\\
 &+\int_0^t\!\int_{\R^n}(a-a_j)w\Delta\varphi_j\,dx\,ds.
 \end{split}
\]
By the Cauchy--Schwarz inequality, the absolute value of the last
integral is at most
\[
 \left(\int_0^t\!\int_{\R^n}\frac{|a-a_j|^2}{a_j}|w|^2\,dx\,ds\right)^{1/2}
 \left(\int_0^t\!\int_{\R^n}a_j|\Delta\varphi_j|^2\,dx\,ds\right)^{1/2}.
\]
The weighted coefficient error tends to zero by the choice of $a_j$, whereas \eqref{eq:weak:dual-energy} bounds $\|\sqrt{a_j}\Delta\varphi_j\|_{L^2(\R^n\times(0,t))}$ by $2^{-1/2}\|\nabla\psi\|_{L^2}$. The initial-value and reaction integrals are bounded above by the right-hand side of \eqref{eq:weak:duality-bound}. Taking the supremum over the terminal tests $\psi$ proves \eqref{eq:weak:duality-bound}. For \eqref{eq:weak:mass-difference}, test with a cutoff
$\chi(x/R)$ that equals one on $B_R$. The diffusion contribution is at
most $C_1R^{-2}\|aw\|_{L^1(\R^n\times(0,t))}$ in absolute value. Thus $\int_0^t\int_{\R^n}aw\Delta\chi_R\,dx\,ds\to0$ as $R\to\infty$. Dominated convergence in the initial, terminal and source integrals yields \eqref{eq:weak:mass-difference}.

For the distributional inequality, choose a terminal test
$0\le\psi\le1$. The adjoint satisfies $0\le\varphi_j\le1$, so the
weak inequality gives
\[
 \int_{\R^n}w(x,t)\psi(x)\,dx
 \le \|w_+(\cdot,0)\|_{L^1}
      +\int_0^t\|r_+(\cdot,s)\|_{L^1}\,ds+o(1).
\]
The term $o(1)$ denotes an upper bound for the absolute value of $\int_0^t\int_{\R^n}(a-a_j)w\Delta\varphi_j\,dx\,ds$, which tends to zero as $j\to\infty$ by the weighted coefficient estimate and \eqref{eq:weak:dual-energy}. The residual $w_t-\Delta(aw)-r$ is a nonpositive distribution.
Its pairing with the nonnegative adjoint test is nonpositive, so
it may be dropped before passing to the limit.
Taking the supremum over nonnegative terminal tests proves
\eqref{eq:weak:linear-one-sided}, also when $w_t-\Delta(aw)-r$ is a nonpositive measure.
\end{proof}

\begin{lemma}\label{lem:weak:comparison}
Let $u$ and $v$ be bounded nonnegative energy solutions on $[0,T]$.
Let $C_1$ be a Lipschitz constant for $f$ on an interval containing their
ranges. Then
\begin{align}
 \|u(\cdot,t)-v(\cdot,t)\|_{L^1}
 &\le e^{C_1t}\|u(\cdot,0)-v(\cdot,0)\|_{L^1},
 \label{eq:weak:contraction}\\
 \|(u(\cdot,t)-v(\cdot,t))_+\|_{L^1}
 &\le e^{C_1t}\|(u(\cdot,0)-v(\cdot,0))_+\|_{L^1}.
 \label{eq:weak:order}
\end{align}
The order conclusion also holds for a subsolution $u$ and a
supersolution $v$ in the class of Definition~\ref{def:weak} with
$u(\cdot,0)\le v(\cdot,0)$ almost everywhere.
\end{lemma}

\begin{proof}
Set $w=u-v$ and define
\[
 a(x,t)=
 \begin{cases}
 \dfrac{u(x,t)^m-v(x,t)^m}{u(x,t)-v(x,t)},&u(x,t)\ne v(x,t),\\[2mm]
 mu(x,t)^{m-1},&u(x,t)=v(x,t).
 \end{cases}
\]
If $0\le u,v\le M_1$ on $\R^n\times(0,T)$, then $0\le a\le mM_1^{m-1}$ and $aw=u^m-v^m$. Subtracting the two weak equations gives $w_t=\Delta(aw)+f(u)-f(v)$. In view of
$\|f(u)-f(v)\|_{L^1}\le C_1\|u-v\|_{L^1}$,
Lemma~\ref{lem:weak:duality} and Gronwall's inequality give
\eqref{eq:weak:contraction}.

For the one-sided estimate put $U=e^{C_1t}u$, $V=e^{C_1t}v$, and
\[
 F(t,s)=C_1s+e^{C_1t}f(e^{-C_1t}s).
\]
The function $s\mapsto F(t,s)$ is nondecreasing and has Lipschitz
constant $2C_1$ on the interval of values taken by $U(\cdot,t)$ and $V(\cdot,t)$.
The difference $W=U-V$
satisfies
\[
 W_t=\Delta\bigl(e^{-(m-1)C_1t}(U^m-V^m)\bigr)
       +F(t,U)-F(t,V).
\]
Apply \eqref{eq:weak:duality-bound} and \eqref{eq:weak:mass-difference}
to $W$ and use
$2\int W_+=\|W\|_{L^1}+\int W$. Since $F(t,\cdot)$ is nondecreasing,
\[
 \|W_+(\cdot,t)\|_{L^1}
 \le\|W_+(\cdot,0)\|_{L^1}
       +2C_1\int_0^t\|W_+(\cdot,s)\|_{L^1}\,ds.
\]
Gronwall's inequality and $W_+=e^{C_1t}(u-v)_+$ yield
\eqref{eq:weak:order}. For a subsolution $u$ and a supersolution $v$, subtraction of their weak inequalities gives $W_t\le\Delta(e^{-(m-1)C_1t}(U^m-V^m))+F(t,U)-F(t,V)$ in distributions. Apply \eqref{eq:weak:linear-one-sided} directly. Since $(F(t,U)-F(t,V))_+\le2C_1W_+$, Gronwall's inequality gives $\|W_+(\cdot,t)\|_{L^1}\le e^{2C_1t}\|W_+(\cdot,0)\|_{L^1}$. Dividing by $e^{C_1t}$ yields \eqref{eq:weak:order}.

The estimates \eqref{eq:weak:contraction} and \eqref{eq:weak:order} also hold, with the Lipschitz constant $C_1$ of $f$ unchanged, when the power
$s^m$ is replaced by any nondecreasing locally Lipschitz diffusion
function $A(s)$: one uses the nonnegative bounded secant slope of $A$
in place of $a$. In particular, \eqref{eq:weak:contraction} and \eqref{eq:weak:order}
apply to the regularised diffusion $A_\varepsilon$ introduced in the
proof of Proposition~\ref{prop:weak:existence}.
\end{proof}

\subsection{Existence and the estimates needed below}

\begin{proposition}\label{prop:weak:existence}
Under \eqref{eq:weak:f}, there is a unique energy solution with initial
value $u_0$. It satisfies
\begin{equation}\label{eq:weak:bound}
 0\le u(x,t)\le M
 \quad\text{for almost every }x\in\R^n\text{ and every }t\ge0.
\end{equation}
For positive times it has a locally H\"older continuous representative.
It is classical on every open subset of $\R^n\times(0,\infty)$ where it is positive, with the
regularity corresponding to that of $f$. If $f\in C^1((0,\infty))$, then
$u\in C^{2,1}_{\loc}(\{u>0\})$.
If $a$ solves the scalar initial-value problem
\begin{equation}\label{eq:weak:scalar-upper}
 a'=f(a),\qquad a(0)=M,
\end{equation}
then the sharper bound $u(x,t)\le a(t)$ also holds.
\end{proposition}

\begin{proof}
We construct $u$ by uniformly parabolic approximation and obtain bounds
independent of the regularisation parameter $\varepsilon$. Extend $f$ from $[0,M]$ to a globally Lipschitz function while
keeping $f(0)=0$ and $f(M)\le0$. Replace $s^m$ by
\[
 A_\varepsilon(s)=(s+\varepsilon)^m-\varepsilon^m
 \quad\text{for }s\ge0,
\]
where $0<\varepsilon\le1$, and approximate the initial function in
$L^1$ by functions $u_{0,\varepsilon}\in C_c^\infty(\R^n)$ satisfying
$0\le u_{0,\varepsilon}\le M$, along a sequence $\varepsilon\downarrow0$. Outside the interval $[0,M]$, extend the diffusion smoothly so
that the regularised equation is uniformly parabolic. Let $u_\varepsilon$ be the bounded solution of
$(u_\varepsilon)_t=\Delta A_\varepsilon(u_\varepsilon)+f(u_\varepsilon)$
with initial value $u_{0,\varepsilon}$. The inequalities $f(0)=0$
and $f(M)\le0$ allow comparison with the constants $0$ and $M$,
giving $0\le u_\varepsilon\le M$.
In particular, for $0\le s\le M$ and $0<\varepsilon\le1$,
\begin{equation}\label{eq:weak:diffusion-linear-bound}
 0\le A_\varepsilon(s)\le C_1s,\qquad
 C_1=m(M+1)^{m-1}.
\end{equation}

Let $L$ be a Lipschitz bound for the extended reaction. To prove $u_\varepsilon(\cdot,t)\in L^1(\R^n)$ before testing with cutoffs tending to one, fix $\ell>n/2$ and use
$\vartheta_R(x)=(1+|x|^2/R^2)^{-\ell}$. Since $\ell>n/2$, one has $\vartheta_R\in L^1(\R^n)$, and
$|\Delta\vartheta_R|\le C_2R^{-2}\vartheta_R$. Equation
\eqref{eq:weak:diffusion-linear-bound} and $f(s)\le Ls$ give
\[
 \frac{d}{dt}\int_{\R^n}u_\varepsilon\vartheta_R
 \le (L+C_1C_2R^{-2})
       \int_{\R^n}u_\varepsilon\vartheta_R.
\]
To justify testing with $\vartheta_R$, first multiply it by a compact cutoff. With the additional cutoff $\chi_S$, the diffusion errors contain $A_\varepsilon(u_\varepsilon)(2\nabla\vartheta_R\cdot\nabla\chi_S+\vartheta_R\Delta\chi_S)$. For fixed $R$, they tend to zero in the space-time integral as $S\to\infty$, since $A_\varepsilon(u_\varepsilon)\le C_1M$, $\vartheta_R\in L^1$ and $|\nabla\vartheta_R|\le 2\ell R^{-1}\vartheta_R$.
Gronwall's inequality and monotone convergence as $R\to\infty$ yield
\begin{equation}\label{eq:weak:approx-mass}
 \|u_\varepsilon(\cdot,t)\|_{L^1}
 \le e^{Lt}\|u_{0,\varepsilon}\|_{L^1}.
\end{equation}
We next bound the mass of $u_\varepsilon(\cdot,t)$ outside $B_{2R}$,
uniformly in $\varepsilon$ and $t\in[0,T]$. Choose $0\le\chi_R\le1$ equal to
one on $B_R$ and zero outside $B_{2R}$, with
$|\Delta\chi_R|\le C_3R^{-2}$. Testing with $1-\chi_R$ and using
\eqref{eq:weak:approx-mass}, we obtain, for each fixed $T$,
\begin{equation}\label{eq:weak:approx-tail}
 \sup_{0\le t\le T}\int_{|x|\ge2R}u_\varepsilon(x,t)\,dx
 \le e^{LT}\left(
       \int_{\R^n}u_{0,\varepsilon}(1-\chi_R)\,dx
       +\frac{C_4T}{R^2}\right),
\end{equation}
where $C_4$ is independent of $\varepsilon$. The convergence $u_{0,\varepsilon}\to u_0$ in $L^1(\R^n)$ implies that $\sup_\varepsilon\int_{|x|>R}u_{0,\varepsilon}\,dx$ tends to zero along the approximating sequence as $R\to\infty$. Consequently, by \eqref{eq:weak:approx-tail}, the integral $\int_{|x|\ge2R}u_\varepsilon(x,t)\,dx$ tends to zero as $R\to\infty$, uniformly in $\varepsilon$ and $t\in[0,T]$. For each fixed regularised problem, local classical continuity up to $u_{0,\varepsilon}$ and
\eqref{eq:weak:approx-tail} imply $u_\varepsilon\in C([0,T];L^1)$. Consequently Lemma~\ref{lem:weak:duality} applies to the regularised solutions $u_\varepsilon$ before the time trace of the degenerate limit has been established.

Define $\Psi_\varepsilon(s)=\int_0^sA_\varepsilon(r)\,dr$ for $s\ge0$. Multiplying the regularised equation by $A_\varepsilon(u_\varepsilon)$ and integrating in space gives
\[
 \frac{d}{dt}\int_{\R^n}\Psi_\varepsilon(u_\varepsilon)\,dx
 +\int_{\R^n}|\nabla A_\varepsilon(u_\varepsilon)|^2\,dx
 =\int_{\R^n}f(u_\varepsilon)A_\varepsilon(u_\varepsilon)\,dx.
\]
By \eqref{eq:weak:diffusion-linear-bound}, $0\le\Psi_\varepsilon(s)\le C_1s^2/2$ on $[0,M]$. Also $|f(u_\varepsilon)A_\varepsilon(u_\varepsilon)|\le LC_1M u_\varepsilon$. Integrating the energy identity in time and using \eqref{eq:weak:approx-mass} gives, for each fixed $T$,
\begin{equation}\label{eq:weak:approx-energy}
 \sup_{0\le t\le T}\int_{\R^n}\Psi_\varepsilon(u_\varepsilon)\,dx
 +\int_0^T\!\int_{\R^n}|\nabla A_\varepsilon(u_\varepsilon)|^2\,dx\,dt
 \le C_5.
\end{equation}
Here $C_5$ depends on $m,M,T,f$ and an upper bound for the initial
$L^1$ norms, and is independent of $\varepsilon$.

We next obtain a common modulus of time continuity in $L^1$ before
taking a limit. Fix a nonnegative $\phi\in C_c^\infty(\R^n)$ bounded
by $M$, and let $v_\varepsilon$ solve
$(v_\varepsilon)_t=\Delta A_\varepsilon(v_\varepsilon)+f(v_\varepsilon)$
with $v_\varepsilon(\cdot,0)=\phi$. Define
\[
 K_\phi=\sup_{0<\varepsilon\le1}
    \|\Delta A_\varepsilon(\phi)+f(\phi)\|_{L^1}.
\]
To prove $K_\phi<\infty$, observe that
\[
 \Delta A_\varepsilon(\phi)
 =m(\phi+\varepsilon)^{m-1}\Delta\phi
  +m(m-1)(\phi+\varepsilon)^{m-2}|\nabla\phi|^2.
\]
If $1<m<2$, the inequality $|\nabla\phi|^2\le C_6\phi$, valid for a
nonnegative smooth function with bounded Hessian, bounds the second
term uniformly by a constant times $\phi^{m-1}$. If $m\ge2$, the coefficient $(\phi+\varepsilon)^{m-2}$ is uniformly
bounded for $0<\varepsilon\le1$. The terms in $\Delta A_\varepsilon(\phi)$ are supported in $\supp\phi$, and $|f(\phi)|\le L\phi$.

Apply Lemma~\ref{lem:weak:duality} to $w=v_\varepsilon-\phi$,
whose equation is
\[
 \begin{split}
 w_t={}&\Delta\bigl(A_\varepsilon(v_\varepsilon)-A_\varepsilon(\phi)\bigr)\\
 &+f(v_\varepsilon)-f(\phi)+\Delta A_\varepsilon(\phi)+f(\phi).
 \end{split}
\]
The difference $A_\varepsilon(v_\varepsilon)-A_\varepsilon(\phi)$ equals $a_\varepsilon w$, where $a_\varepsilon=\int_0^1 A_\varepsilon'(\phi+\xi(v_\varepsilon-\phi))\,d\xi$ satisfies $0\le a_\varepsilon\le C_1$. The $L^1$ norm of
$\Delta A_\varepsilon(\phi)+f(\phi)$ is at most $K_\phi$, and
$\|f(v_\varepsilon)-f(\phi)\|_{L^1}\le L\|w\|_{L^1}$. Gronwall's inequality gives
\[
 \|v_\varepsilon(\cdot,t)-\phi\|_{L^1}
 \le K_\phi t e^{Lt}.
\]
For $0\le s\le t\le T$, apply \eqref{eq:weak:contraction} at time $s$ to the solutions with initial functions $v_\varepsilon(\cdot,t-s)$ and $\phi$. The preceding estimate at time $t-s$ then gives
\[
 \|v_\varepsilon(\cdot,t)-v_\varepsilon(\cdot,s)\|_{L^1}
 \le K_\phi e^{LT}|t-s|\quad\text{ for }0\le s,t\le T.
\]
By \eqref{eq:weak:contraction} at times $s$ and $t$ and the time
estimate for $v_\varepsilon$, the triangle inequality gives
\begin{equation}\label{eq:weak:approx-time}
 \|u_\varepsilon(\cdot,t)-u_\varepsilon(\cdot,s)\|_{L^1}
 \le2e^{LT}\|u_{0,\varepsilon}-\phi\|_{L^1}
       +K_\phi e^{LT}|t-s|.
\end{equation}
Approximate $u_0$ in $L^1(\R^n)$ by nonnegative functions
$\phi\in C_c^\infty(\R^n)$ with $\phi\le M$. Given a tolerance in
\eqref{eq:weak:approx-time}, first make $\|u_0-\phi\|_{L^1}$ small,
then use $u_{0,\varepsilon}\to u_0$ in $L^1$ and choose $|t-s|$
small. This gives a common $L^1$ modulus of time continuity along
the approximating sequence, with the finitely many remaining
members controlled by their individual time continuity.

For each bounded ball $B$, the equation for $u_\varepsilon$ gives $\|(u_\varepsilon)_t\|_{H^{-1}(B)}\le\|\nabla A_\varepsilon(u_\varepsilon)\|_{L^2(B)}+\|f(u_\varepsilon)\|_{L^2(B)}$, with the dual norm of $H^1_0(B)$ endowed with its $H^1$ norm. By \eqref{eq:weak:approx-energy} and $|f(u_\varepsilon)|\le LM$, the time derivatives are bounded in $L^2((0,T);H^{-1}(B))$, independently of $\varepsilon$.
To check compactness of $u_\varepsilon$ itself, use
\[
 |s-r|^m\le|A_\varepsilon(s)-A_\varepsilon(r)|
 \quad\text{for }s,r\ge0.
\]
By the gradient bound \eqref{eq:weak:approx-energy}, for $h\in\R^n$,
\[
 \int_0^T\!\int_{\R^n}|u_\varepsilon(x+h,t)-u_\varepsilon(x,t)|^{2m}\,dx\,dt
 \le C_5|h|^2.
\]
For a bounded ball $B$, H\"older's inequality gives $\|u_\varepsilon(\cdot+h,\cdot)-u_\varepsilon\|_{L^2(B\times(0,T))}^2\le (T|B|)^{1-1/m}C_5^{1/m}|h|^{2/m}$. For a fixed spatial mollification
scale, the $H^{-1}(B)$ estimate on $(u_\varepsilon)_t$ gives time
compactness in $L^2$ on smaller cylinders. The mollification error
in $L^2$ tends to zero uniformly in $\varepsilon$ by the translation
estimate. The Fr\'echet--Kolmogorov criterion gives a subsequence
converging strongly in $L^2_{\loc}(\R^n\times(0,T))$.

The estimate \eqref{eq:weak:approx-tail} controls the integrals of
$u_\varepsilon$ outside large balls, while \eqref{eq:weak:approx-mass}
controls the space-time integrals on the short intervals adjoining
$0$ and $T$. Combining strong local $L^2$ convergence with the uniform spatial tail bound and the mass bound near the time endpoints gives strong convergence of the subsequence in $L^1(\R^n\times(0,T))$. To upgrade this convergence using \eqref{eq:weak:approx-time},
compare two members
of the convergent subsequence at a fixed time and average their $L^1$
difference over a neighboring time interval of length $h$. If $\omega(h)$ denotes the common $L^1$ time modulus and $I_h(t)\subset[0,T]$ is an interval of length $h$ containing $t$, the triangle inequality gives $\|u_\varepsilon(\cdot,t)-u_{\varepsilon'}(\cdot,t)\|_{L^1}\le h^{-1}\|u_\varepsilon-u_{\varepsilon'}\|_{L^1(\R^n\times(0,T))}+2\omega(h)$. Here $0<h\le T$ and $\varepsilon,\varepsilon'$ are indices of the convergent subsequence. Let the subsequence indices tend to infinity and then
let $h\downarrow0$. The Cauchy estimate for the two members is uniform in the fixed time,
using one-sided averaging intervals at $0$ and $T$. Thus the
subsequence converges in $C([0,T];L^1(\R^n))$ to a function $u$ with
$u(\cdot,0)=u_0$ in $L^1(\R^n)$.

The uniform bound $0\le u_\varepsilon\le M$ and strong $L^1$
convergence give local $L^1$ convergence of $A_\varepsilon(u_\varepsilon)$
and $f(u_\varepsilon)$ to $u^m$ and $f(u)$, respectively. Passing to the limit in the integrals of $u_\varepsilon\varphi_t$, $A_\varepsilon(u_\varepsilon)\Delta\varphi$ and $f(u_\varepsilon)\varphi$ gives \eqref{eq:weak:identity},
with the initial integral converging by
$\|u_{0,\varepsilon}-u_0\|_{L^1}\to0$. Moreover,
\eqref{eq:weak:diffusion-linear-bound}, \eqref{eq:weak:approx-mass}
and \eqref{eq:weak:approx-energy} give a global $L^2((0,T);H^1)$ bound on
$A_\varepsilon(u_\varepsilon)$; its weak limit is $u^m$.
The limit satisfies $0\le u\le M$, $u\in C([0,T];L^1(\R^n))$ and $u^m\in L^2((0,T);H^1(\R^n))$, as required by Definition~\ref{def:weak}.
The contraction estimate \eqref{eq:weak:contraction} gives uniqueness and continuous dependence. Since $u\in C([0,T];L^1(\R^n))$, the hypotheses of
Lemma~\ref{lem:weak:comparison} apply to the limit.

The scalar solution in \eqref{eq:weak:scalar-upper} stays in $[0,M]$,
because $f(0)=0$ and $f(M)\le0$. For each $\varepsilon>0$, the function $(x,t)\mapsto a(t)$ solves
the regularised equation, since $\Delta A_\varepsilon(a(t))=0$. The classical maximum
principle for bounded uniformly parabolic solutions on the whole space
therefore gives $u_\varepsilon\le a$ for this spatially constant
upper solution. Indeed, the classical difference
$d=u_\varepsilon-a$ satisfies a linear equation
\[
 d_t=\mathfrak a\Delta d+\mathfrak b\cdot\nabla d+\mathfrak c d,
 \qquad
 \mathfrak a=A'_\varepsilon(u_\varepsilon),\quad
 \mathfrak b=A''_\varepsilon(u_\varepsilon)\nabla u_\varepsilon,
 \quad |\mathfrak c|\le L.
\]
For fixed $\varepsilon>0$ on a finite time interval, classical
derivative estimates bound $\mathfrak a$ and $\mathfrak b$, and
$|\mathfrak c|\le L$. On the fixed finite time interval, choose $C_7>2n\|\mathfrak a\|_\infty+\|\mathfrak b\|_\infty+L$. Since $2|x|\le1+|x|^2$, the function $e^{C_7t}(1+|x|^2)$ is a strict supersolution of the displayed equation for $d$.
Subtract $\eta e^{C_7t}(1+|x|^2)$ from $d$ with $\eta>0$.
Apply the maximum principle on sufficiently large balls and let
$\eta\downarrow0$. It follows that $u_\varepsilon(x,t)\le a(t)$. Passing to the limit as $\varepsilon\downarrow0$ yields $u(x,t)\le a(t)$. Comparison on bounded domains also permits spatially constant functions, regardless of their total mass.

To obtain $u^{(m+1)/2}\in L^2((0,T);H^1(\R^n))$ for the local
H\"older estimate below, multiply the regularised equation by
$u_\varepsilon$ to obtain
\[
 \frac12\frac{d}{dt}\|u_\varepsilon(\cdot,t)\|_{L^2}^2
 +\int_{\R^n}A'_\varepsilon(u_\varepsilon)
                          |\nabla u_\varepsilon|^2\,dx
 =\int_{\R^n}f(u_\varepsilon)u_\varepsilon\,dx.
\]
Since $A'_\varepsilon(s)\ge ms^{m-1}$,
\eqref{eq:weak:approx-mass} and $0\le u_\varepsilon\le M$ imply
\[
 \int_0^T\!\int_{\R^n}
  |\nabla(u_\varepsilon^{(m+1)/2})|^2\,dx\,dt\le C_{10}.
\]
Strong local $L^2$ convergence and $0\le u_\varepsilon\le M$
identify the weak gradient limit as $\nabla(u^{(m+1)/2})$, giving
$u^{(m+1)/2}\in L^2((0,T);H^1(\R^n))$.
Also, boundedness and strong $L^1$ time continuity imply strong $L^2$
time continuity, since
$\|u(\cdot,t)-u(\cdot,s)\|_2^2\le2M\|u(\cdot,t)-u(\cdot,s)\|_1$.
The conditions $u^{(m+1)/2}\in L^2((0,T);H^1(\R^n))$ and $u\in C([0,T];L^2(\R^n))$ give the energy and time-continuity requirements used by Ara\'ujo, Maia, and
Urbano \cite[Theorem 6]{AraujoMaiaUrbano2020}.

The local H\"older estimates for bounded degenerate parabolic solutions
apply since $f(u)$ is bounded and $f(0)=0$; see
\cite[Theorem 6]{AraujoMaiaUrbano2020} and
\cite{DiBenedettoFriedman1985,Vazquez2007}. In a compact subset of
$\{u>0\}$, continuity gives a positive lower bound for $u$. On each such compact subset the coefficient $mu^{m-1}$ is bounded
away from zero, and interior regularity gives the asserted
regularity of $u$ on $\{u>0\}$.
\end{proof}

\begin{lemma}\label{lem:weak:uniform-holder}
Let $R,\tau,M_1,M_2>0$. Suppose that a nonnegative bounded energy
solution satisfies $u\le M_1$ and $|f(u)|\le M_2$ on
\[
 B_{2R}(x_0)\times(t_0-4\tau,t_0+4\tau),\qquad t_0>4\tau.
\]
There exist $C_1>0$ and $\gamma\in(0,1)$, depending only on
$n,m,R,\tau,M_1,M_2$, such that
\begin{equation}\label{eq:weak:uniform-holder}
 |u(x,t)-u(y,s)|
 \le C_1\bigl(|x-y|^\gamma+|t-s|^{\gamma/2}\bigr)
\end{equation}
for $(x,t),(y,s)\in B_R(x_0)\times[t_0-\tau,t_0+\tau]$.
The constants are independent of $x_0$ and $t_0$.
\end{lemma}

\begin{proof}
Testing the regularised equation by $u_\varepsilon$, with and without a spatial cutoff, gives
$u^{(m+1)/2}\in L^2_tH^1_x$ on the cylinder. Boundedness and
$C_tL^1_x$ continuity give $C_tL^2_x$ continuity there.
On the stated cylinder, write the equation as $u_t-\Delta u^m=f(u)$ and use $f(u)$ as the source term. Choose the spatial exponent $a=2(n+1)$ and time exponent
$b=4$; then $1/b+n/(2a)<1$. On $B_{2R}(x_0)\times(t_0-4\tau,t_0+4\tau)$, the mixed norm of
$f(u)$ is at most $M_2(8\tau)^{1/b}|B_{2R}|^{1/a}$.
The interior estimate of Ara\'ujo, Maia, and Urbano
\cite[Theorem 6]{AraujoMaiaUrbano2020}, after translation and scaling
of the cylinders, gives \eqref{eq:weak:uniform-holder}.
The time exponent in the cited H\"older estimate can be reduced to $\gamma/2$ on $[t_0-\tau,t_0+\tau]$ by changing $C_1$. The constants in \eqref{eq:weak:uniform-holder} depend only on $n,m,R,\tau,M_1,M_2$, not on $x_0,t_0$.
\end{proof}

\begin{lemma}\label{lem:weak:mass}
Let $C_1$ be a Lipschitz constant for $f$ on $[0,M]$. Then
\begin{equation}\label{eq:weak:mass-bounds}
 e^{-C_1t}\|u_0\|_{L^1}
 \le\|u(\cdot,t)\|_{L^1}
 \le e^{C_1t}\|u_0\|_{L^1}
 \quad\text{for }t\ge0.
\end{equation}
In particular, a nontrivial datum gives a nontrivial solution at every
finite time.
\end{lemma}

\begin{proof}
Apply \eqref{eq:weak:mass-difference} with $w=u$,
$a=u^{m-1}$ and $r=f(u)$ to obtain
\[
 \int_{\R^n}u(x,t)\,dx
 =\int_{\R^n}u_0(x)\,dx
   +\int_0^t\!\int_{\R^n}f(u(x,s))\,dx\,ds.
\]
Define $\mathcal M(t)=\int_{\R^n}u(x,t)\,dx$. The mass identity and $-C_1u\le f(u)\le C_1u$ for $0\le u\le M$ give $-C_1\mathcal M(t)\le\mathcal M'(t)\le C_1\mathcal M(t)$ for almost every $t>0$. Integrating these inequalities yields \eqref{eq:weak:mass-bounds}.
\end{proof}

\begin{lemma}\label{lem:weak:positive-time-continuity}
Suppose that $u_{0,j}$ and $u_0$ are nonnegative, bounded by a common constant, and supported in a common compact set. Let $u_j$ and $u$ be the corresponding solutions of \eqref{eq:model}, respectively. If
$\|u_{0,j}-u_0\|_{L^1}\to0$, then, for every $T>0$,
\[
 \|u_j(\cdot,T)-u(\cdot,T)\|_{L^\infty(\R^n)}\to0.
\]
\end{lemma}

\begin{proof}
By \eqref{eq:weak:contraction},
$\|u_j(\cdot,T)-u(\cdot,T)\|_{L^1}\to0$ as $j\to\infty$. Lemma~\ref{lem:weak:uniform-holder} gives constants
$C_1>0$ and $\gamma\in(0,1)$, independent of $j$, such that
\[
 |u_j(x,T)-u_j(y,T)|+|u(x,T)-u(y,T)|
 \le C_1|x-y|^\gamma
 \quad\text{for }|x-y|\le1.
\]
The positive-time regularity estimates are uniform under spatial translations because the equation and the common bounds are translation invariant. If $\|u_j(\cdot,T)-u(\cdot,T)\|_\infty$ failed to tend to zero,
then for some $\varepsilon>0$ and a subsequence there would be points
$x_j$ with $|u_j(x_j,T)-u(x_j,T)|\ge\varepsilon$. The H\"older bound
above gives $|u_j(x,T)-u(x,T)|\ge\varepsilon/2$ on a ball centred
at $x_j$ of radius $\min\{1,(\varepsilon/(2C_1))^{1/\gamma}\}$. Integrating over the ball gives $\|u_j(\cdot,T)-u(\cdot,T)\|_{L^1}\ge (\varepsilon/2)|B_1|\min\{1,(\varepsilon/(2C_1))^{n/\gamma}\}>0$ along the subsequence, contradicting \eqref{eq:weak:contraction}.
\end{proof}

\label{sec:comparison}

Bounds of the form $f(s)\le\lambda s$ or $f(s)\ge\lambda s$
allow comparison with solutions of $w_t=\Delta w^m+\lambda w$.
Lemma~\ref{lem:bar:linear-reaction} constructs $w$ from a solution $v$ of
$v_s=\Delta v^m$ by the time substitution in \eqref{eq:bar:linear-solution}.

\subsection{The Barenblatt solution and a change of time}

Fix $m>1$ and $n\ge1$, and define
\begin{equation}\label{eq:bar:constants}
 D=n(m-1)+2,\qquad \alpha=\frac nD,\qquad
 \beta=\frac1D,\qquad C_1=\frac{m-1}{2mD}.
\end{equation}
For $A>0$ and $s>0$, put
\begin{equation}\label{eq:bar:profile}
 B_A(x,s)=s^{-\alpha}
       \bigl(A-C_1|x|^2s^{-2\beta}\bigr)_+^{1/(m-1)}.
\end{equation}
Here $z_+=\max\{z,0\}$ for $z\in\R$. The support radius and maximum of $B_A(\cdot,s)$ are
\begin{equation}\label{eq:bar:radius-height}
 R_A(s)=\left(\frac A{C_1}\right)^{1/2}s^\beta,
 \qquad Q_A(s)=A^{1/(m-1)}s^{-\alpha}.
\end{equation}
Formula \eqref{eq:bar:profile} is the standard source-type solution of
the porous medium equation; see \cite[Chapters 4 and 17]{Vazquez2007}.
The mass formula in Lemma~\ref{lem:bar:solution} specifies the normalisation for each $A>0$.

\begin{lemma}\label{lem:bar:solution}
The function $B_A$ is a weak solution of $B_s=\Delta B^m$ on
$\R^n\times(0,\infty)$. Its mass is independent of $s$ and equals
\begin{equation}\label{eq:bar:mass}
 \int_{\R^n}B_A(x,s)\,dx
 =\frac{|\mathbb S^{n-1}|}{2C_1^{n/2}}
 A^{1/(m-1)+n/2}
 \int_0^1 z^{n/2-1}(1-z)^{1/(m-1)}\,dz.
\end{equation}
At every point of $\partial B_{R_A(s)}$, the interior normal derivative
of $B_A^m(\cdot,s)$ tends to zero.
\end{lemma}

\begin{proof}
For a positive function $w$, define its pressure by
\begin{equation}\label{eq:bar:pressure-definition}
 p=\frac m{m-1}w^{m-1}.
\end{equation}
Direct differentiation gives
\begin{equation}\label{eq:bar:pressure-identity}
 p_t-(m-1)p\Delta p-|\nabla p|^2
 =m w^{m-2}(w_t-\Delta w^m).
\end{equation}
For $|x|<R_A(s)$, the pressure $p=mB_A^{m-1}/(m-1)$ is
\[
 p(x,s)=\frac m{m-1}A s^{-\alpha(m-1)}
              -\frac{|x|^2}{2Ds}.
\]
In view of $\alpha(m-1)+2\beta=1$, substitution into
\eqref{eq:bar:pressure-identity} gives
$p_s-(m-1)p\Delta p-|\nabla p|^2=0$ for $|x|<R_A(s)$.
Consequently $(B_A)_s=\Delta B_A^m$ for $|x|<R_A(s)$ and $s>0$.

On the interior side of $|x|=R_A(s)$, with $s>0$, $B_A^m$ is a smooth positive factor times
$(R_A(s)-|x|)^{m/(m-1)}$. Hence $\partial_\nu B_A^m\to0$ as $|x|\uparrow R_A(s)$. The time derivative of $B_A$ and the second spatial
derivatives of $B_A^m$ are locally integrable: the possible singular factor in these derivatives is
$(R_A(s)-|x|)^{1/(m-1)-1}$, with exponent $1/(m-1)-1>-1$. Integrating on $|x|<R_A(s)$ and passing to the boundary from inside gives
the weak equation on $\R^n\times(0,\infty)$: the spatial boundary terms
vanish because $B_A^m=0$ and $\partial_\nu B_A^m=0$ on $|x|=R_A(s)$.
The moving-boundary term from time integration vanishes because $B_A=0$
on the same sphere.
Finally, the changes of variables $x=s^\beta y$ and
$z=C_1|y|^2/A$ give \eqref{eq:bar:mass}; the time factor cancels since
$\alpha=n\beta$.
\end{proof}

For $\lambda\in\R$, define
\begin{equation}\label{eq:bar:time}
 \tau_\lambda(t)=
 \begin{cases}
 \dfrac{e^{(m-1)\lambda t}-1}{(m-1)\lambda},&\lambda\ne0,\\[2mm]
 t,&\lambda=0.
 \end{cases}
\end{equation}
In particular, $\tau_\lambda'(t)=e^{(m-1)\lambda t}>0$.

\begin{lemma}\label{lem:bar:linear-reaction}
Let $v$ be a bounded weak solution of $v_s=\Delta v^m$ on a time
interval containing $[s_0,s_0+\tau_\lambda(T)]$, where $s_0>0$.
Then
\begin{equation}\label{eq:bar:linear-solution}
 w(x,t)=e^{\lambda t}v(x,s_0+\tau_\lambda(t))
\end{equation}
solves $w_t=\Delta w^m+\lambda w$ on $[0,T]$.
\end{lemma}

\begin{proof}
For smooth $v$, differentiation and \eqref{eq:bar:time} give
\[
 w_t=\lambda w+e^{\lambda t}\tau_\lambda'(t)v_s
     =\lambda w+e^{m\lambda t}\Delta v^m
     =\lambda w+\Delta w^m.
\]
For a weak solution $v$, the equation $w_t=\Delta w^m+\lambda w$
follows from the weak formulation of $v_s=\Delta v^m$ by the
substitution $s=s_0+\tau_\lambda(t)$. On $[0,T]$, the derivative
$\tau_\lambda'$ is bounded above and away from zero. The bounds on $\tau_\lambda'$ and $e^{\lambda t}$ preserve integrability
of $v$ and $v^m$ against the transformed test functions and their derivatives.
\end{proof}

\subsection{Propagation of the support and persistence of positivity}

We use the continuous representative of a solution at positive times
and write
\begin{equation}\label{eq:bar:positive-set}
 P(t)=\{x\in\R^n:u(x,t)>0\}.
\end{equation}
For $t>0$, $\supp u(\cdot,t)=\overline{P(t)}$.

\begin{proposition}\label{prop:bar:finite-propagation}
Suppose that $f$ is locally Lipschitz, $f(0)=0$, and
$f(s)\le C_2s$ for $s\ge0$, where $C_2\ge0$. Let $u_0$ be bounded,
nonnegative, and supported in $\overline B_{R_0}(x_0)$. On every
interval where a bounded solution exists, there are $A>0$ and $s_0>0$
such that
\begin{equation}\label{eq:bar:upper-bound}
 u(x,t)\le e^{C_2t}B_A(x-x_0,s_0+\tau_{C_2}(t)).
\end{equation}
Consequently,
\begin{equation}\label{eq:bar:support-upper}
 P(t)\subset B_{R_A(s_0+\tau_{C_2}(t))}(x_0)
 \quad\text{for }t>0.
\end{equation}
\end{proposition}

\begin{proof}
Fix $s_0>0$ and put $M_0=\|u_0\|_\infty$. Choose $A$ with
\[
 A>C_1R_0^2s_0^{-2\beta}
                  +(M_0s_0^\alpha)^{m-1}.
\]
By \eqref{eq:bar:profile}, $B_A(x-x_0,s_0)\ge u_0(x)$ everywhere.
Set $w(x,t)=e^{C_2t}B_A(x-x_0,s_0+\tau_{C_2}(t))$.
By Lemma~\ref{lem:bar:linear-reaction}, $w_t=\Delta w^m+C_2w$.
Since $f(w)\le C_2w$, we have $w_t-\Delta w^m-f(w)\ge0$
in the weak sense.
Lemma~\ref{lem:weak:comparison} gives $u\le w$. Since
$w(x,t)=0$ for $|x-x_0|\ge R_A(s_0+\tau_{C_2}(t))$ by
\eqref{eq:bar:radius-height}, \eqref{eq:bar:support-upper} follows.
\end{proof}

\begin{proposition}\label{prop:bar:persistence}
Let $u$ be a bounded nonnegative solution with a locally Lipschitz
reaction satisfying $f(0)=0$. If $x_0\in P(t_0)$ for some $t_0>0$,
then $x_0\in P(t)$ for every $t>t_0$. Hence
\begin{equation}\label{eq:bar:increasing-positive-sets}
 P(t_0)\subset P(t)\quad\text{for }0<t_0<t.
\end{equation}
\end{proposition}

\begin{proof}
Fix a finite $T>t_0$ and a bound $M$ for $u$ on $[t_0,T]$.
Since $u(x_0,t_0)>0$ and $u(\cdot,t_0)$ is continuous, there is $r>0$
with $\min_{\overline B_r(x_0)}u(\cdot,t_0)>0$. Fix $s_0>0$ and choose $A>0$ sufficiently small that
$R_A(s_0)<r$ and
$Q_A(s_0)\le\min_{\overline B_r(x_0)}u(\cdot,t_0)$, using
\eqref{eq:bar:radius-height}.

There is $C_3\ge0$ such that $f(s)\ge-C_3s$ on $[0,M]$.
The function
\[
 w(x,t)=e^{-C_3(t-t_0)}
 B_A(x-x_0,s_0+\tau_{-C_3}(t-t_0))
\]
satisfies $0\le w\le Q_A(s_0)\le M$ and, by
Lemma~\ref{lem:bar:linear-reaction},
$w_t-\Delta w^m=-C_3w\le f(w)$ on $[t_0,T]$ in the weak sense. Comparison yields $u\ge w$ on
$[t_0,T]$. By \eqref{eq:bar:profile},
$w(x_0,t)=e^{-C_3(t-t_0)}Q_A(s_0+\tau_{-C_3}(t-t_0))>0$
for $t_0\le t\le T$.
As $T$ was arbitrary, \eqref{eq:bar:increasing-positive-sets} follows.
\end{proof}

\begin{corollary}\label{cor:bar:below-ignition}
Suppose that $f(s)\le0$ for $0\le s\le\theta$, where $\theta>0$.
If $u(\cdot,T)$ is compactly supported and
$\|u(\cdot,T)\|_\infty\le\theta$, then
\begin{equation}\label{eq:bar:decay}
 \|u(\cdot,T+t)\|_\infty\le C_4(1+t)^{-n/[n(m-1)+2]}
 \quad\text{for }t\ge0,
\end{equation}
where $C_4$ depends on $u(\cdot,T)$, $m$, and $n$.
\end{corollary}

\begin{proof}
Since $f(\theta)\le0$, the constant function $\theta$ is a supersolution
of \eqref{eq:model}. Comparison gives
$0\le u(\cdot,T+t)\le\theta$. Let $v$ solve $v_t=\Delta v^m$ with
$v(\cdot,0)=u(\cdot,T)$. Then $0\le v\le\theta$ by comparison, and
$v_t-\Delta v^m-f(v)=-f(v)\ge0$. Thus $u(\cdot,T+t)\le v(\cdot,t)$.
Applying Proposition~\ref{prop:bar:finite-propagation} to $v$ with
$C_2=0$ gives an upper bound by $B_A(x-x_0,s_0+t)$. The bound $Q_A(s_0+t)=A^{1/(m-1)}(s_0+t)^{-\alpha}$ from
\eqref{eq:bar:radius-height} gives \eqref{eq:bar:decay} with $C_4=A^{1/(m-1)}\max\{1,s_0^{-\alpha}\}$.
\end{proof}

\subsection{Reflection outside the initial support}

The autonomous reaction and the rotational invariance of the Laplacian
allow comparison with a reflected solution. We first prove comparison on a half-space for two solutions $u,v$
whose powers $u^m,v^m$ have equal Sobolev traces on the boundary.

\begin{lemma}\label{lem:bar:halfspace-comparison}
Let $H$ be an open halfspace. Suppose that $u$ and $v$ are bounded
nonnegative weak solutions on $H\times(0,T)$, belong to
$C([0,T];L^1(H))$, and have $u^m,v^m\in L^2((0,T);H^1(H))$.
Assume the Sobolev traces of $u^m$ and $v^m$ agree for positive times and their
initial values satisfy $u(\cdot,0)\le v(\cdot,0)$. Then
$u\le v$ on $H\times[0,T]$.
\end{lemma}

\begin{proof}
The trace of $u^m-v^m$ on $\partial H$ is zero. Apply the duality
argument of Lemma~\ref{lem:weak:duality} in $H$, choosing adjoint
functions with zero Dirichlet values on $\partial H$.
For $w=u-v$, set $a=(u^m-v^m)/(u-v)$ where $u\ne v$ and $a=mu^{m-1}$
where $u=v$, as in the proof of Lemma~\ref{lem:weak:comparison}.
Then $a$ is bounded and nonnegative, and $aw=u^m-v^m$. Fix $0<t\le T$. Extend $a$ evenly across $\partial H$,
mollify with a reflection-symmetric kernel, and add $j^{-1}$ as in
the proof of Lemma~\ref{lem:weak:duality}. For a terminal test
$\psi\in C_c^\infty(H)$ with $0\le\psi\le1$, extend $\psi$ oddly
across $\partial H$ to construct the adjoint $\varphi_j$ on $\R^n$.
Uniqueness for $(\varphi_j)_s+a_j\Delta\varphi_j=0$, with terminal
value the odd extension of $\psi$ and even coefficient $a_j$, preserves
oddness across $\partial H$. Hence $\varphi_j=(\varphi_j)_s=0$ on $\partial H$.
Testing $(\varphi_j)_s+a_j\Delta\varphi_j=0$ by
$-\Delta\varphi_j$ gives \eqref{eq:weak:dual-energy} with integrals
over $H$, since both $\varphi_j$ and $(\varphi_j)_s$ vanish on
$\partial H$.
In the weak difference equation, the zero trace of $u^m-v^m$
also removes the boundary term when passing from the gradient form
to the Laplacian form. For the spatial cutoff $\chi_R$ used in Lemma~\ref{lem:weak:duality},
the terms containing $2aw\nabla\chi_R\cdot\nabla\varphi_j$ and
$aw\varphi_j\Delta\chi_R$ have integrals bounded, for fixed $j$, by a constant times
$R^{-1}\|aw\|_{L^2(H\times(0,t))}$ and
$R^{-2}\|aw\|_{L^1(H\times(0,t))}$, as in the proof of
Lemma~\ref{lem:weak:duality}.
Consequently the one-sided estimate
\eqref{eq:weak:linear-one-sided} holds with integrals over $H$.
Let $C_1$ be a Lipschitz constant of $f$ on the range of $u$ and $v$.
The change $(u,v)\mapsto(e^{C_1t}u,e^{C_1t}v)$ in
Lemma~\ref{lem:weak:comparison} makes the rescaled reaction
nondecreasing in its second argument. Gronwall's inequality gives
\[
 \|(u(\cdot,t)-v(\cdot,t))_+\|_{L^1(H)}
 \le e^{C_1t}
       \|(u(\cdot,0)-v(\cdot,0))_+\|_{L^1(H)}=0.
\]
Continuity at positive times gives the pointwise inequality there,
and the initial order is already assumed.
\end{proof}

\begin{proposition}\label{prop:bar:reflection}
Suppose that $u_0$ is supported in $\overline B_{R_0}$.
Let $e\in\mathbb S^{n-1}$, $\lambda\ge R_0$, and define
\begin{equation}\label{eq:bar:reflection}
 x^\lambda=x-2(x\cdot e-\lambda)e.
\end{equation}
Then
\begin{equation}\label{eq:bar:reflection-order}
 u(x,t)\le u(x^\lambda,t)
 \quad\text{for }x\cdot e>\lambda,\ t>0.
\end{equation}
In particular,
\begin{equation}\label{eq:bar:ray-order}
 u(r_2e,t)\le u(r_1e,t)
 \quad\text{for }r_2\ge r_1\ge R_0,\ t>0.
\end{equation}
\end{proposition}

\begin{proof}
Reflection preserves the Laplacian and leaves the reaction $f(u)$ unchanged
under composition. Thus $v(x,t)=u(x^\lambda,t)$ satisfies
$v_t=\Delta v^m+f(v)$ in the halfspace $H=\{x:x\cdot e>\lambda\}$.
On $\partial H=\{x:x\cdot e=\lambda\}$, $x^\lambda=x$, so
$u^m$ and $v^m$ have equal traces.
For almost every $x\in H$, $|x|>R_0$, giving
$u_0(x)=0\le u_0(x^\lambda)$. The restrictions of $u,v$ belong to $C([0,T];L^1(H))$ and their
$m$-th powers to $L^2((0,T);H^1(H))$. With the equal boundary
traces and initial order, Lemma~\ref{lem:bar:halfspace-comparison}
gives \eqref{eq:bar:reflection-order}.
For $r_2>r_1\ge R_0$, choose
$\lambda=(r_1+r_2)/2$ and $x=r_2e$. Then
$x^\lambda=r_1e$, proving \eqref{eq:bar:ray-order}.
The case $r_1=r_2$ is equality.
\end{proof}

\begin{corollary}\label{cor:bar:uniform-from-local}
Let $u_0$ be compactly supported. Suppose that
$u(\cdot,t)\to U$ locally uniformly in $\R^n$, where $U$ is
continuous and $U(x)\to0$ as $|x|\to\infty$. Then
\begin{equation}\label{eq:bar:uniform-from-local}
 \|u(\cdot,t)-U\|_{L^\infty(\R^n)}\to0.
\end{equation}
\end{corollary}

\begin{proof}
Choose $R_0$ with $\supp u_0\subset\overline B_{R_0}$.
Given $\varepsilon>0$, choose $R>R_0$ such that
$0\le U(x)<\varepsilon$ for $|x|\ge R$.
Local uniform convergence gives $T>0$ such that
$|u(x,t)-U(x)|<\varepsilon$ on $\overline B_R$ for $t\ge T$.
If $x=re$ with $r\ge R$, \eqref{eq:bar:ray-order} gives
\[
 0\le u(re,t)\le u(Re,t)
             <U(Re)+\varepsilon<2\varepsilon.
\]
Since $0\le U(re)<\varepsilon$, one has
$|u(x,t)-U(x)|\le2\varepsilon$ for $|x|\ge R$ and $t\ge T$.
Combining the exterior estimate with $|u(x,t)-U(x)|<\varepsilon$
on $\overline B_R$ gives $\|u(\cdot,t)-U\|_\infty\le2\varepsilon$
for $t\ge T$. Since $\varepsilon>0$ was arbitrary, \eqref{eq:bar:uniform-from-local} follows.
\end{proof}

\subsection{Invasion from a positive value on a ball}
\label{finite:section}

For the threshold argument in Section~\ref{sec:convergence}, we need a criterion of the form $u_0\ge\eta\mathbf1_{B_{R_1}(x_0)}$ for invasion. We construct $R_1$ for every $\eta\in(0,1)$ with $\int_0^\eta s^{m-1}f(s)\,ds>0$, under the reaction assumptions below. Related propagation criteria are
given by G\'arriz \cite[Theorem~1.1]{Garriz2020}. The construction
below uses a decreasing ordinary differential equation profile and an
expanding radial subsolution.

Throughout this subsection, let $n\ge1$, $m>1$, and
$f\in\Lip_{\loc}([0,\infty))$. Assume that, for some $a\in[0,1)$,
\begin{equation}\label{finite:reaction}
 \begin{gathered}
 f(0)=f(1)=0,\qquad f(s)\le0\quad\text{ for }0\le s\le a,\\
 f(s)>0\quad\text{ for }a<s<1,\qquad f(s)<0\quad\text{ for }s>1,\\
 \int_0^1s^{m-1}f(s)\,ds>0.
 \end{gathered}
\end{equation}
Put
\begin{equation}\label{finite:primitive}
 g(w)=f(w^{1/m}),\qquad
 G(w)=\int_0^w g(\zeta)\,d\zeta
      =m\int_0^{w^{1/m}}s^{m-1}f(s)\,ds.
\end{equation}
Then $G(1)>0$. Fix any $\eta\in(a,1)$ with
$G(\eta^m)>0$, and set $H=\eta^m$. Such a choice exists by
continuity at one.

\subsubsection{A decreasing profile with nonzero terminal flux}

Define
\begin{equation}\label{finite:segment-constants}
 C_1=\left[2\left(G(H)-\min_{0\le w\le H}G(w)\right)\right]^{1/2},
 \qquad c=\frac{G(H)}{4C_1\eta}>0.
\end{equation}
The inequality $\min_{0\le w\le H}G(w)\le G(0)=0<G(H)$ gives $C_1>0$.
There is a unique $H_1\in(a^m,H)$ with
$G(H_1)=G(H)/4$, since $G(a^m)\le0$ and $G$ is strictly increasing
on $(a^m,H)$. Define
\begin{equation}\label{finite:hitting-constants}
 \begin{aligned}
 g_*&=\min_{H_1\le w\le H}g(w)>0,
 &d_*&=\frac cm H_1^{1/m-1},\\
 C_2&=\sqrt{\frac{G(H)}2},
 &L_*&=\frac1{d_*}+\frac{d_*(H-H_1)}{g_*}+\frac{H_1}{C_2}.
 \end{aligned}
\end{equation}

\begin{lemma}\label{finite:segment}
There exist $L\in(0,L_*]$ and
$w\in C^1([0,L])\cap C^2([0,L))$ such that
\begin{equation}\label{finite:ode}
 w''+\frac cm w^{1/m-1}w'+g(w)=0\quad\text{ for }0<s<L,
 \qquad w(0)=H,\quad w'(0)=0,
\end{equation}
and
\begin{equation}\label{finite:profile-properties}
 w>0,\quad w'<0\quad\text{ for }0<s<L,\qquad
 w(L)=0,\quad -w'(L)=j>0.
\end{equation}
The density $q=w^{1/m}$ belongs to $W^{1,1}(0,L)$ and satisfies
\begin{equation}\label{finite:edge-asymptotic}
 q(s)\sim j^{1/m}(L-s)^{1/m},\qquad
 q'(s)\sim-\frac{j^{1/m}}m(L-s)^{1/m-1}
 \quad\text{ as }s\uparrow L.
\end{equation}
In particular, $w''\in L^1(0,L)$.
\end{lemma}

\begin{proof}
Writing $Y=-w'$, the system $w'=-Y$, $Y'=g(w)-(c/m)w^{1/m-1}Y$ associated with \eqref{finite:ode} has locally Lipschitz right-hand side for $w>0$, $Y\in\mathbb R$. Thus the initial conditions $w(0)=H>0$ and $w'(0)=0$ determine a unique local solution.
Since $w''(0)=-g(H)<0$, the solution is initially decreasing.
On the maximal interval where $w>0$ and $Y>0$, define
\[
 E(s)=\frac12w'(s)^2+G(w(s)).
\]
Differentiation gives
\begin{equation}\label{finite:energy}
 E'(s)=-\frac cm w(s)^{1/m-1}Y(s)^2\le0.
\end{equation}
Since $E(0)=G(H)$, \eqref{finite:energy} gives $Y(s)^2/2=E(s)-G(w(s))\le G(H)-\min_{0\le z\le H}G(z)$. Hence $Y\le C_1$ by \eqref{finite:segment-constants}. Integrating \eqref{finite:energy} and substituting $\zeta=w(r)$, with $d\zeta=-Y(r)\,dr$, we obtain
\begin{align}
 G(H)-E(s)
 &=\frac cm\int_{w(s)}^H
                  \zeta^{1/m-1}Y(\zeta)\,d\zeta \notag\\
 &\le cC_1\bigl(\eta-w(s)^{1/m}\bigr)
 \le cC_1\eta=\frac{G(H)}4.
 \label{finite:energy-loss}
\end{align}
In the integral, $Y(\zeta)$ denotes $-w'(s)$ at the unique $s$ with $w(s)=\zeta$. In particular,
\begin{equation}\label{finite:energy-lower}
 E(s)\ge\frac34G(H)>\frac12G(H).
\end{equation}

Suppose that the interval on which $w>0$ and $Y>0$ ends at a finite $s_*$ with $w(s_*)>0$ and $Y(s_*)=0$. If $w(s_*)>H_1$, the equation for $Y$ gives $Y'(s_*)=g(w(s_*))>0$, whereas $Y(s)>0$ for $s<s_*$ implies $Y'(s_*)\le0$. For $0<w\le H_1$, one has
\[
 G(w)\le G(H_1)=\frac14G(H).
\]
Indeed, $G\le0$ on $[0,a^m]$ and is increasing on $[a^m,H_1]$.
For $0<w\le H_1$, \eqref{finite:energy-lower} gives $Y^2/2=E-G(w)\ge G(H)/2$, so in particular $Y\ge C_2$. This excludes $Y(s_*)=0$ also when $0<w(s_*)\le H_1$.
Since $0<w\le H$ and $0\le Y\le C_1$, the first-order system can be continued past every finite endpoint at which $w$ remains bounded away from zero. The preceding exclusion of an endpoint with $w>0$ and $Y=0$ gives strict decrease throughout the positive interval.

We next bound the first zero of $w$. On the interval where $H_1\le w\le H$, the equation for $Y=-w'$ gives
\[
 Y'=g(w)-\frac cm w^{1/m-1}Y\ge g_*-d_*Y.
\]
Since $Y(0)=0$, scalar comparison yields
\[
 Y(s)\ge\frac{g_*}{d_*}(1-e^{-d_*s}).
\]
If the profile were to stay above $H_1$, integration would give
\[
 H-w(s)\ge
 \frac{g_*}{d_*}\left(s-\frac{1-e^{-d_*s}}{d_*}\right).
\]
Let $s_1$ be the first time with $w(s_1)=H_1$. The integral lower bound for $H-w(s)$ gives $s_1\le d_*^{-1}+d_*(H-H_1)/g_*$. For $s\ge s_1$ in the positive interval, $-w'(s)=Y(s)\ge C_2$, so $w(s)\le H_1-C_2(s-s_1)$. Consequently the first zero $L$ satisfies $L\le s_1+H_1/C_2\le L_*$.

By \eqref{finite:energy} and \eqref{finite:energy-lower}, $E_L:=\lim_{s\uparrow L}E(s)$ exists and satisfies $E_L\ge3G(H)/4$. Since $w(s)\to0$ and $G(0)=0$, the identity $Y(s)^2=2(E(s)-G(w(s)))$ gives $Y(s)\to j:=\sqrt{2E_L}>0$ as $s\uparrow L$. Thus $w$ extends in $C^1$ to $s=L$,
with $w'(L)=-j$, and
$w(s)\sim j(L-s)$. Differentiating $q=w^{1/m}$ on $(0,L)$ gives
the second asymptotic in \eqref{finite:edge-asymptotic}.
Since $1/m-1>-1$, the asymptotic bound for $|q'(s)|$ in \eqref{finite:edge-asymptotic} is integrable at $s=L$. The continuity of $q'$ on $[0,L)$ then gives $q'\in L^1(0,L)$.
Finally, rewriting \eqref{finite:ode} as $w''=-cq'-f(q)$ gives $w''\in L^1(0,L)$.
\end{proof}

Extend the density profile to all real $s$ by
\begin{equation}\label{finite:extended-profile}
 q(s)=
 \begin{cases}
 \eta,&s\le0,\\
 w(s)^{1/m},&0<s<L,\\
 0,&s\ge L.
 \end{cases}
\end{equation}
It is continuous and nonincreasing. At $s=0$, the one-sided derivatives of $q$ are both zero, since $w'(0)=0$ and $w(0)=H>0$.

\subsubsection{Expansion of the positive plateau}

Set
\begin{equation}\label{finite:radial-constants}
 v=\frac c2,\qquad
 R=1+\frac{2m(n-1)\eta^{m-1}}c.
\end{equation}

\begin{lemma}\label{finite:radial-subsolution}
The function
\begin{equation}\label{finite:radial-profile}
 \Phi(x,t)=q(|x|-R-vt)\quad\text{ for }x\in\R^n,\ t\ge0
\end{equation}
is a weak subsolution of \eqref{eq:model}.
It equals $\eta$ on $\overline B_{R+vt}$ and is zero outside
$B_{R+vt+L}$. In addition, $\Phi(\cdot,0)$ is a stationary weak
subsolution.
\end{lemma}

\begin{proof}
In the annulus $R+vt<r=|x|<R+vt+L$, put $s=r-R-vt$.
The profile equation $w''+cq'+f(q)=0$ gives
\begin{equation}\label{finite:radial-residual}
 \Phi_t-\Delta\Phi^m-f(\Phi)
 =\left(c-v-\frac{m(n-1)}r q(s)^{m-1}\right)q'(s)\le0.
\end{equation}
Indeed, $q'\le0$, $q\le\eta$, and
$m(n-1)\eta^{m-1}/R<c/2$ when $n>1$; for $n=1$ the curvature
term vanishes. In the central ball the residual is $-f(\eta)<0$.
Outside the support it is zero.

At $r=R+vt$, the interior and exterior traces of $\Phi^m$ both equal $H$, and both traces of $\partial_r(\Phi^m)$ equal zero by $w'(0)=0$. Thus $\Delta\Phi^m$ has no surface measure on $\partial B_{R+vt}$.
At $r=R+vt+L$, the outward derivative of the flux changes from
$-j$ to zero. Its Laplacian therefore contains the positive surface
measure $j\,\mathcal H^{n-1}$ on this sphere. The surface contribution to $\Phi_t-\Delta\Phi^m-f(\Phi)$ is therefore $-j\mathcal H^{n-1}\lfloor_{\partial B_{R+vt+L}}$ at time $t$.
For $n=1$, surface measure means counting measure at the two
endpoints.

The two traces of $\Phi$ equal $\eta$ at $r=R+vt$ and zero at $r=R+vt+L$. Hence the distribution $\Phi_t$ has no surface measure on either moving sphere. The asymptotics
\eqref{finite:edge-asymptotic} show that $\Phi_t$ and the interior
second derivatives of $\Phi^m$ are locally integrable up to the
outer surface. The flux has bounded spatial gradient and bounded
support on every finite time interval. Thus
$\Phi^m\in L^2((0,T);H^1(\R^n))$ for every $T>0$.
The density is continuous in time into $L^1$, by uniform continuity
of $q$, the common support bound on each bounded time interval, and
dominated convergence.
Integrate by parts in $B_{R+vt}$, in $B_{R+vt+L}\setminus\overline B_{R+vt}$ and in $\mathbb R^n\setminus\overline B_{R+vt+L}$. The interior inequality \eqref{finite:radial-residual}, the residual $-f(\eta)$ on the inner ball and the nonpositive surface measure at $r=R+vt+L$ give $\Phi_t-\Delta\Phi^m-f(\Phi)\le0$ in distributions.

For the stationary function $\Phi(\cdot,0)$, the annular residual
is instead
\[
 -\Delta\Phi(\cdot,0)^m-f(\Phi(\cdot,0))
 =\left(c-\frac{m(n-1)}r q(r-R)^{m-1}\right)q'(r-R)\le0.
\]
In $B_R$ the residual equals $-f(\eta)<0$; outside $\overline B_{R+L}$ it is zero. There is no surface contribution on $\partial B_R$, and the contribution on $\partial B_{R+L}$ is nonpositive because the radial derivative of $\Phi(\cdot,0)^m$ jumps from $-j$ to zero. Thus $-\Delta\Phi(\cdot,0)^m-f(\Phi(\cdot,0))\le0$ in distributions.
\end{proof}

\begin{lemma}\label{finite:stationary-infimum}
Let $\eta\in(a,1)$. If a bounded continuous stationary solution $W$ satisfies
$\eta\le W\le1$ on $\R^n$, then $W\equiv1$.
\end{lemma}

\begin{proof}
Put $Z=W^m$. The stationary equation gives $\Delta Z=-f(W)$ in distributions, and $|f(W)|\le\max_{s\in[\eta,1]}|f(s)|$.
Interior Poisson estimates with an exponent greater than $n$,
followed by Sobolev embedding, give local $C^{1,\gamma}$ bounds
for $Z$. Since $Z\ge\eta^m>0$ and $W=Z^{1/m}$, the $C^{1,\gamma}$ bounds for $Z$ give corresponding bounds for $W$.
Local Lipschitz continuity of $f$ then makes $f(W)$ locally
H\"older continuous, and Schauder estimates give local
$C^{2,\gamma}$ bounds. The local H\"older and Schauder bounds are uniform under spatial translations, since $\eta\le W\le1$.

Let $\mu=\inf_{\R^n}W$ and choose $x_k$ with $W(x_k)\to\mu$.
A subsequence of $W(\cdot+x_k)$ converges in $C^2_{\loc}$ to a
stationary function $W_\infty$ satisfying
$W_\infty\ge\mu$ and $W_\infty(0)=\mu$.
Since $W_\infty^m$ attains its minimum $\mu^m$ at the origin,
\[
 0\le\Delta(W_\infty^m)(0)=-f(\mu).
\]
But $f>0$ on $[\eta,1)$ and $\mu\in[\eta,1]$, so $\mu=1$.
The upper bound $W\le1$ proves the claim.
\end{proof}

\subsubsection{The finite-ball invasion criterion}

\begin{theorem}\label{finite:invasion}
Assume \eqref{finite:reaction}. For every
$\eta\in(a,1)$ satisfying
\[
 \int_0^\eta s^{m-1}f(s)\,ds>0,
\]
there is $R_1>0$, depending on $n,m,f,\eta$, with the following
property. If a bounded nonnegative compactly supported initial
function satisfies
\begin{equation}\label{finite:datum}
 u_0\ge\eta\mathbf1_{B_{R_1}(x_0)}
 \quad\text{almost everywhere}
\end{equation}
for some $x_0\in\R^n$, then
\[
 u(\cdot,t)\to1\quad\text{locally uniformly in }\R^n.
\]
One may take $R_1=R+L_*$ with the constants in
\eqref{finite:hitting-constants} and
\eqref{finite:radial-constants}.
\end{theorem}

\begin{proof}
Translate the datum so that $x_0=0$. Let $V$ solve
\eqref{eq:model} with initial function $\Phi(\cdot,0)$ from
Lemma~\ref{finite:radial-subsolution}.
Comparison with the stationary subsolution and with the constant
solution one gives
$\Phi(\cdot,0)\le V(\cdot,t)\le1$.
Autonomy and comparison imply
$V(x,t+s)\ge V(x,t)$ for $s,t\ge0$.
Comparison with the moving subsolution also gives
\begin{equation}\label{finite:plateau-bound}
 V(x,t)\ge\Phi(x,t)=\eta
 \quad\text{ for }|x|\le R+vt.
\end{equation}

The inequalities $0\le V\le1$ and $V(x,t+s)\ge V(x,t)$ define the pointwise limit $W(x)=\lim_{t\to\infty}V(x,t)$. By Lemma~\ref{lem:weak:uniform-holder}, the bounded family $V(\cdot,t)$, $t\ge1$, is locally uniformly precompact. Every subsequential limit equals $W$, so the convergence is locally uniform and $W$ is continuous; \eqref{finite:plateau-bound} gives $\eta\le W\le1$
everywhere.
For $\psi\in C_c^\infty(\R^n)$, the weak equation integrated over
$[t,t+1]$ is
\[
 \int_{\R^n}(V(x,t+1)-V(x,t))\psi(x)\,dx
 =\int_t^{t+1}\!\int_{\R^n}
       \bigl(V^m\Delta\psi+f(V)\psi\bigr)\,dx\,ds.
\]
The left-hand side tends to zero as $t\to\infty$. On $\supp\psi$, the local uniform convergence $V(\cdot,s)\to W$ and $0\le V\le1$ allow us to pass to the limit in $V^m$ and $f(V)$ in the integral over $[t,t+1]$. Hence $\int_{\mathbb R^n}(W^m\Delta\psi+f(W)\psi)\,dx=0$, which gives $\Delta W^m+f(W)=0$ in distributions.
Lemma~\ref{finite:stationary-infimum} yields $W\equiv1$, and thus
$V(\cdot,t)\to1$ locally uniformly.

Since $\Phi(\cdot,0)\le\eta$ and its support is contained in
$\overline B_{R+L}\subset\overline B_{R_1}$, condition
\eqref{finite:datum} gives $u_0\ge\Phi(\cdot,0)$ almost everywhere.
Therefore $u\ge V$.
For the opposite asymptotic bound, let $A$ solve
$A'=f(A)$ with $A(0)=\max\{1,\|u_0\|_\infty\}$.
The inequalities $A(0)\ge1$ and $f(s)<0$ for $s>1$, together with uniqueness for $A'=f(A)$, give $A(t)\ge1$ and $A(t)\to1$ as $t\to\infty$. Since $A(t)$ is a spatially constant solution of \eqref{eq:model} and $u_0\le A(0)$, comparison gives $u(x,t)\le A(t)$.
Since $V(x,t)\le u(x,t)\le A(t)$, with $V(\cdot,t)\to1$ locally uniformly and $A(t)\to1$, the solution $u$ converges locally uniformly to one.
\end{proof}

\section{Stationary limits and radial convergence}\label{sec:limits}
\label{sec:convergence}

We first use energy dissipation to identify stationary limits. To obtain
uniform convergence along subsequences on the whole space, we need
control at spatial infinity. For arbitrary compactly supported initial
functions, we derive this control by reflection across planes outside
the initial support and by estimating the potential term of the energy.
The order of compactly supported stationary components then determines the parameter
intervals and limiting energies. To establish uniqueness of a transition
parameter under strict increase on each positive component, we use an
interior Harnack inequality and a positive Dirichlet eigenfunction.
For radial solutions, the intersection argument determines the value at
the origin of every stationary limit. We begin with the energy inequality and the compactness it yields.

Let $u$ be a bounded nonnegative solution and set
\begin{equation}\label{eq:conv:q}
 q=u^{(m+1)/2},\qquad
 F(s)=m\int_0^s r^{m-1}f(r)\,dr.
\end{equation}
We use the energy $\mathcal E$ defined in
\eqref{eq:conv:energy}, with $F$ given by \eqref{eq:conv:q} for each reaction $f$ considered below.
For smooth positive solutions on a bounded domain, with boundary values
independent of time, multiplication by $m u^{m-1}u_t$ gives
\begin{equation}\label{eq:conv:energy-identity}
 \frac{d}{dt}\mathcal E(u(t))
 =-m\int u^{m-1}u_t^2\,dx
 =-\frac{4m}{(m+1)^2}\int q_t^2\,dx.
\end{equation}
Indeed, the derivative of the gradient term is
$-\int\Delta u^m\,(u^m)_t$, and the derivative of the potential term
is $-\int f(u)(u^m)_t$. Substituting $u_t=\Delta u^m+f(u)$ gives $-\int u_t(u^m)_t\,dx=-m\int u^{m-1}u_t^2\,dx$. Since $q_t=(m+1)u^{(m-1)/2}u_t/2$, the second equality in \eqref{eq:conv:energy-identity} follows.
The regularised equations below give the time-derivative estimate
for bounded weak solutions with fixed support.

\subsection{Finite dissipation for solutions with fixed support}
\label{auto:section}

When $\supp u(\cdot,t)$ remains in one fixed ball, the approximation can be carried out in a bounded domain $\Omega$ containing that ball. For $0\le u\le M$, the potential term is bounded in absolute value by $|\Omega|\max_{0\le s\le M}|F(s)|$, independently of time. We first establish the Dirichlet comparison and approximation results needed to obtain this energy bound for rough initial data.

Let $\Omega$ be a bounded smooth domain. A bounded Dirichlet energy
solution with diffusion $A$ belongs to $C([0,T];L^1(\Omega))$ and
satisfies $A(v)\in L^2((0,T);H^1_0(\Omega))$, together with the weak
equation and its initial trace. Tests may have zero trace on
$\partial\Omega$ without vanishing in a neighbourhood of that boundary.
The condition $A(v)\in H^1_0(\Omega)$ is the homogeneous Dirichlet
condition used below.

\begin{lemma}\label{auto:dirichlet-comparison}
Let $A$ be nondecreasing and locally Lipschitz on $[0,\infty)$, with
$A(0)=0$, and let $g$ be Lipschitz on an interval containing the ranges
of two bounded nonnegative Dirichlet energy solutions $v$ and $w$.
If $L$ is a Lipschitz bound for $g$ on that interval, then
\begin{align}
 \|(v(t)-w(t))_+\|_{L^1(\Omega)}
 &\le e^{Lt}\|(v(0)-w(0))_+\|_{L^1(\Omega)},
 \label{auto:dirichlet-order}\\
 \|v(t)-w(t)\|_{L^1(\Omega)}
 &\le e^{Lt}\|v(0)-w(0)\|_{L^1(\Omega)}.
 \label{auto:dirichlet-contraction}
\end{align}
If the equation for $v$ has an additional term
$h\in L^1(\Omega\times(0,T))$, the right side of
\eqref{auto:dirichlet-order} has the additional term
$\int_0^t e^{L(t-s)}\|h_+(s)\|_{L^1(\Omega)}\,ds$.
The analogous term with $\|h(s)\|_{L^1(\Omega)}$ applies to
\eqref{auto:dirichlet-contraction}.
\end{lemma}

\begin{proof}
We give the boundary part of the duality argument explicitly.
Suppose that $z\in C([0,T];L^1(\Omega))$ is bounded,
$az\in L^2((0,T);H^1_0(\Omega))$, $a$ is bounded and nonnegative,
and
\[
 z_t\le\Delta(az)+r.
\]
For a terminal test $0\le\psi\le1$ with compact support in $\Omega$,
choose smooth strictly positive coefficients $a_j$ such that
\[
 \int_0^t\!\int_\Omega
       \frac{|a-a_j|^2}{a_j}|z|^2\,dx\,ds\to0.
\]
The mollification and addition of $j^{-1}$ used in
Lemma~\ref{lem:weak:duality} give such coefficients on this finite
cylinder. Solve
\[
 (\varphi_j)_s+a_j\Delta\varphi_j=0,\qquad
 \varphi_j|_{\partial\Omega}=0,\qquad
 \varphi_j(\cdot,t)=\psi.
\]
The maximum principle gives $0\le\varphi_j\le1$, and integration
against $-\Delta\varphi_j$ gives
\[
 \int_0^t\!\int_\Omega a_j|\Delta\varphi_j|^2\,dx\,ds
 \le\frac12\int_\Omega|\nabla\psi|^2\,dx.
\]
The boundary term in testing $(\varphi_j)_s+a_j\Delta\varphi_j=0$ vanishes because $(\varphi_j)_s=0$ on $\partial\Omega$. When the weak equation for $z$ is tested with $\varphi_j$,
the trace $az=0$ gives
$-\int_\Omega\nabla(az)\cdot\nabla\varphi_j
=\int_\Omega az\Delta\varphi_j$.
Thus the only coefficient error is
$\int(a-a_j)z\Delta\varphi_j$, which tends to zero by Cauchy--Schwarz, the convergence of $\int_0^t\int_\Omega |a-a_j|^2|z|^2/a_j$, and the uniform bound on $\int_0^t\int_\Omega a_j|\Delta\varphi_j|^2$. Discarding the signed residual before passing to the limit
and taking the supremum over $\psi$ gives
\begin{equation}\label{auto:linear-positive}
 \|z_+(t)\|_{L^1(\Omega)}
 \le\|z_+(0)\|_{L^1(\Omega)}
       +\int_0^t\|r_+(s)\|_{L^1(\Omega)}\,ds.
\end{equation}

Set $V=e^{Lt}v$, $W=e^{Lt}w$, and
\[
 \mathcal G(t,s)=Ls+e^{Lt}g(e^{-Lt}s),\qquad
 \mathcal B(t,s)=e^{Lt}A(e^{-Lt}s).
\]
The map $s\mapsto\mathcal G(t,s)$ is nondecreasing and has Lipschitz constant at most $2L$. The map $s\mapsto\mathcal B(t,s)$ is nondecreasing, vanishes at zero, and has bounded secant slopes on the ranges of $V$ and $W$.
The difference $V-W$ therefore satisfies the preceding linear
inequality with
$r=\mathcal G(t,V)-\mathcal G(t,W)+e^{Lt}h$.
In particular,
$r_+\le2L(V-W)_++e^{Lt}h_+$.
Gronwall's inequality in \eqref{auto:linear-positive}, followed by
multiplication by $e^{-Lt}$, gives the one-sided estimate. Applying
it in both orders and adding proves the absolute-value estimate.
\end{proof}

\begin{lemma}\label{auto:regularized-bounds}
Let $M_1>0$, and suppose that $g\in\Lip([0,M_1])$ satisfies
$g(0)=0$ and $g(M_1)\le0$. Let $L\ge0$ be a Lipschitz bound for
$g$, and, for $0<\varepsilon\le1$, define
\begin{align}
 A_\varepsilon(s)&=(s+\varepsilon)^m-\varepsilon^m,
 &
 \Psi_\varepsilon(s)&=\int_0^s A_\varepsilon(r)\,dr,
 \label{auto:diffusion}\\
 F_\varepsilon(s)&=\int_0^s A_\varepsilon'(r)g(r)\,dr,
 &
 Q_\varepsilon(s)&=\int_0^s\sqrt{A_\varepsilon'(r)}\,dr.
 \label{auto:primitives}
\end{align}
Let $v_\varepsilon$ solve
\[
 (v_\varepsilon)_t
 =\Delta A_\varepsilon(v_\varepsilon)+g(v_\varepsilon)
 \quad\text{in }\Omega,\qquad
 v_\varepsilon|_{\partial\Omega}=0,
\]
with smooth compactly supported initial data between $0$ and $M_1$.
Put
\begin{equation}\label{auto:constants}
 C_1=m(M_1+1)^{m-1},\qquad
 C_2=|\Omega|C_1M_1^2,\qquad
 C_3(\delta)=C_2\left(\frac1{2\delta}+2L\right)
 \quad\text{ for }\delta>0.
\end{equation}
Then $0\le v_\varepsilon\le M_1$ and
\begin{align}
 \int_0^T\!\int_\Omega
          |\nabla A_\varepsilon(v_\varepsilon)|^2\,dx\,dt
 &\le C_2\left(\frac12+LT\right),
 \label{auto:basic-gradient}\\
 \int_\delta^\infty\!\int_\Omega
       |\partial_t Q_\varepsilon(v_\varepsilon)|^2\,dx\,dt
 &\le C_3(\delta),
 \label{auto:regularized-dissipation}\\
 \sup_{t\ge\delta}
       \int_\Omega|\nabla A_\varepsilon(v_\varepsilon(t))|^2\,dx
 &\le2C_3(\delta).
 \label{auto:regularized-slice}
\end{align}
The bounds \eqref{auto:basic-gradient}--\eqref{auto:regularized-slice} are independent of the derivatives of the initial datum and of $\varepsilon$.
\end{lemma}

\begin{proof}
For each fixed $\varepsilon$, extend the diffusion smoothly outside
$[0,M_1]$ with a strictly positive derivative. The resulting
uniformly parabolic Dirichlet problem is global, since comparison
with the constant subsolution $0$ and supersolution $M_1$ gives $0\le v_\varepsilon\le M_1$. For $0\le s\le M_1$,
\[
 0<A_\varepsilon'(s)\le C_1,\qquad
 0\le A_\varepsilon(s)\le C_1s,\qquad
 |g(s)|\le Ls.
\]
Multiplication by $A_\varepsilon(v_\varepsilon)$ gives
\[
 \frac{d}{dt}\int_\Omega\Psi_\varepsilon(v_\varepsilon)\,dx
 +\int_\Omega|\nabla A_\varepsilon(v_\varepsilon)|^2\,dx
 =\int_\Omega g(v_\varepsilon)A_\varepsilon(v_\varepsilon)\,dx.
\]
The initial value of $\int_\Omega\Psi_\varepsilon(v_\varepsilon)\,dx$ is at most $C_2/2$. Since $\Psi_\varepsilon\ge0$ and $g(v_\varepsilon)A_\varepsilon(v_\varepsilon)\le LC_1M_1^2$, the reaction integral is at most $LC_2$. This proves \eqref{auto:basic-gradient}.

Define
\[
 E_\varepsilon(t)=
 \int_\Omega
 \left(\frac12|\nabla A_\varepsilon(v_\varepsilon(t))|^2
              -F_\varepsilon(v_\varepsilon(t))\right)\,dx.
\]
Multiplication by
$\partial_t A_\varepsilon(v_\varepsilon)$ gives
\begin{equation}\label{auto:regularized-energy}
 E_\varepsilon(t)
 +\int_s^t\!\int_\Omega
       |\partial_t Q_\varepsilon(v_\varepsilon)|^2\,dx\,dr
 =E_\varepsilon(s)
 \quad\text{ for }0<s<t.
\end{equation}
Indeed, the squared time derivative is
$A_\varepsilon'(v_\varepsilon)|(v_\varepsilon)_t|^2$,
and
$F_\varepsilon'(v_\varepsilon)(v_\varepsilon)_t
=g(v_\varepsilon)\partial_t A_\varepsilon(v_\varepsilon)$.
The boundary value of $A_\varepsilon(v_\varepsilon)$ is zero for
every time, so its time derivative produces no boundary term.
For a locally Lipschitz $g$, the identity follows by time difference
quotients: on each positive compact time interval the uniformly
parabolic solution has
$A_\varepsilon(v_\varepsilon)\in L^2(H^2(\Omega)\cap H^1_0(\Omega))$
and $\partial_t A_\varepsilon(v_\varepsilon)\in L^2(L^2(\Omega))$.
The Dirichlet gradient norm and the $C^1$ primitive
$F_\varepsilon$ therefore satisfy the usual Hilbert-space and
scalar chain rules.

The elementary bound
\begin{equation}\label{auto:potential-bound}
 \int_\Omega|F_\varepsilon(v_\varepsilon(t))|\,dx
 \le\frac{LC_2}{2}
\end{equation}
holds at every time. Hence $E_\varepsilon$ is nonincreasing and
bounded below by $-LC_2/2$. Averaging its upper bound over
$(\delta/2,\delta)$ and using \eqref{auto:basic-gradient}, we obtain
\begin{align}
 E_\varepsilon(\delta)
 &\le\frac2\delta\int_{\delta/2}^{\delta}E_\varepsilon(s)\,ds
 \notag\\
 &\le\frac1\delta
       \int_0^\delta\!\int_\Omega
          |\nabla A_\varepsilon(v_\varepsilon)|^2\,dx\,ds
        +\frac{LC_2}{2}
 \notag\\
 &\le\frac{C_2}{2\delta}+\frac{3LC_2}{2}.
 \label{auto:averaged-energy}
\end{align}
The identity \eqref{auto:regularized-energy} and the lower bound
for $E_\varepsilon(t)$ now give a bound $C_3(\delta)$ for the time
integral from $\delta$ to any finite terminal time. Letting that
time tend to infinity proves
\eqref{auto:regularized-dissipation}. Finally,
\[
 \frac12\|\nabla A_\varepsilon(v_\varepsilon(t))\|_2^2
 =E_\varepsilon(t)+\int_\Omega F_\varepsilon(v_\varepsilon(t))\,dx
 \le C_3(\delta)
 \quad\text{ for }t\ge\delta,
\]
which proves \eqref{auto:regularized-slice}.
\end{proof}

\begin{lemma}\label{auto:dirichlet-limit}
Under the hypotheses of Lemma~\ref{auto:regularized-bounds}, let
$v_{0,\varepsilon}\to v_0$ in $L^1(\Omega)$, where
$0\le v_{0,\varepsilon},v_0\le M_1$ and the approximate data are
smooth and compactly supported. There is a unique Dirichlet energy
solution $v$ of
\[
 v_t=\Delta v^m+g(v),\qquad v|_{\partial\Omega}=0,\qquad v(0)=v_0,
\]
and
\begin{equation}\label{auto:strong-traces}
 v_\varepsilon\to v
 \quad\text{in }C([0,T];L^1(\Omega))
 \quad\text{for every }T>0.
\end{equation}
Writing $q=v^{(m+1)/2}$, one has
\begin{align}
 q&\in H^1_{\loc}((0,\infty);L^2(\Omega)),
 \label{auto:time-regularity}\\
 \frac{4m}{(m+1)^2}
 \int_\delta^\infty\!\int_\Omega|q_t|^2\,dx\,dt
 &\le C_3(\delta)
 \quad\text{for every }\delta>0.
 \label{auto:limit-dissipation}
\end{align}
Moreover, $v(t)^m\in H^1_0(\Omega)$ for every $t>0$, and
$\|\nabla v(t)^m\|_2^2\le2C_3(\delta)$ for $t\ge\delta$.
\end{lemma}

\begin{proof}
We first identify the limit using only
\eqref{auto:basic-gradient}, the maximum bound, and Dirichlet
comparison.

The fluxes $A_\varepsilon(v_\varepsilon)$ are bounded in
$L^2((0,T);H^1_0(\Omega))$, and the equation bounds
$(v_\varepsilon)_t$ in $L^2((0,T);H^{-1}(\Omega))$.
For $s,r\ge0$,
\[
 |s-r|^m\le|A_\varepsilon(s)-A_\varepsilon(r)|.
\]
Zero extension of the fluxes therefore gives uniform spatial
translation bounds for $v_\varepsilon$. On compact subsets of
$\Omega$, spatial convolution and the negative-Sobolev time bound
give space-time compactness, exactly as in the proof of
Proposition~\ref{prop:weak:existence}. The boundary strip has arbitrarily
small measure and $v_\varepsilon$ is uniformly bounded there. Hence a
subsequence converges strongly in $L^2(\Omega\times(0,T))$.

For clarity, the initial trace and convergence at individual times
follow from an estimate independent of
\eqref{auto:regularized-dissipation}. Fix
$0\le\phi\le M_1$ in $C_c^\infty(\Omega)$, and let
$w_\varepsilon$ solve the same regularised equation with datum
$\phi$. The number
\[
 K_\phi=\sup_{0<\varepsilon\le1}
       \|\Delta A_\varepsilon(\phi)+g(\phi)\|_{L^1(\Omega)}
\]
is finite. To see this when $1<m<2$, use
$|\nabla\phi|^2\le C_4\phi$, where one may take
$C_4=2\|D^2\phi\|_{L^\infty(\R^n)}$ with the operator norm and
zero extension of $\phi$. In the formula for $\Delta A_\varepsilon(\phi)$, the inequality $|\nabla\phi|^2\le C_4\phi$ gives $(\phi+\varepsilon)^{m-2}|\nabla\phi|^2\le C_4\phi^{m-1}$ for $1<m<2$. For $m\ge2$ all coefficients are bounded
directly.
Apply Lemma~\ref{auto:dirichlet-comparison} to
$w_\varepsilon-\phi$ with the integrable additional term
$\Delta A_\varepsilon(\phi)+g(\phi)$.
Autonomy and a further application of contraction give
\[
 \|w_\varepsilon(t)-w_\varepsilon(s)\|_{L^1(\Omega)}
 \le K_\phi e^{LT}|t-s|\quad\text{ for }0\le s,t\le T.
\]
Comparison with $v_\varepsilon$ at the two times yields
\begin{equation}\label{auto:time-modulus}
 \|v_\varepsilon(t)-v_\varepsilon(s)\|_{L^1(\Omega)}
 \le2e^{LT}\|v_{0,\varepsilon}-\phi\|_{L^1(\Omega)}
       +K_\phi e^{LT}|t-s|.
\end{equation}
Approximation of $v_0$ by such $\phi$ gives a common time modulus
along the convergent sequence. Strong space-time convergence and
averaging over a neighboring time interval then give
\eqref{auto:strong-traces}, including at time zero; one-sided
averages apply at the endpoints.

The weak flux-gradient limit is $\nabla v^m$, since boundedness and
strong convergence identify the flux itself. Its zero trace passes
through the weakly closed space $H^1_0(\Omega)$.
The reaction converges strongly as well. Thus $v$ is a Dirichlet
energy solution with the stated trace. Uniqueness follows from
Lemma~\ref{auto:dirichlet-comparison}, so the limit is independent
of the extracted subsequence.

We now use the additional estimate. Direct integration gives
\begin{equation}\label{auto:Q-limit}
 Q_\varepsilon(s)=\frac{2\sqrt m}{m+1}
   \left((s+\varepsilon)^{(m+1)/2}
                       -\varepsilon^{(m+1)/2}\right)
 \to \frac{2\sqrt m}{m+1}s^{(m+1)/2}
\end{equation}
uniformly on $[0,M_1]$. Also,
$|Q_\varepsilon'(s)|\le\sqrt{C_1}$.
The convergence \eqref{auto:strong-traces} and boundedness imply
strong convergence in $C([0,T];L^2(\Omega))$ after composition with
$Q_\varepsilon$. On each interval $(\delta,T)$, the weak limit
of $\partial_t Q_\varepsilon(v_\varepsilon)$ is consequently the
distributional time derivative of
$2\sqrt m\,q/(m+1)$. Weak lower semicontinuity in
\eqref{auto:regularized-dissipation} gives
\[
 \frac{4m}{(m+1)^2}
 \int_\delta^T\!\int_\Omega|q_t|^2\,dx\,dt\le C_3(\delta).
\]
Since the bound is independent of $T$, monotone convergence as
$T\to\infty$ proves \eqref{auto:limit-dissipation}.
On each finite cylinder $\Omega\times(\delta,T)$, the boundedness of $q$ gives $q\in L^2$, while the preceding estimate gives $q_t\in L^2$. Hence \eqref{auto:time-regularity} holds.

Finally, fix $t\ge\delta$.
By \eqref{auto:strong-traces}, the common bound $M_1$, and uniform convergence of $A_\varepsilon(s)$ to $s^m$ on $[0,M_1]$, we have $A_\varepsilon(v_\varepsilon(\cdot,t))\to v(\cdot,t)^m$ strongly in $L^2(\Omega)$. The gradient bound \eqref{auto:regularized-slice} gives a weakly convergent subsequence in $H^1_0(\Omega)$ at this fixed $t$. Its limit is $v(\cdot,t)^m$ by the strong $L^2$ convergence, and weak lower semicontinuity bounds $\int_\Omega|\nabla v(\cdot,t)^m|^2\,dx$ by $2C_3(\delta)$.
\end{proof}

\begin{theorem}\label{auto:dissipation}
Let $f\in\Lip_{\loc}([0,\infty))$ with $f(0)=0$, and let $u$ be a
bounded nonnegative energy solution of \eqref{eq:model}.
Suppose that, for some $T_0\ge0$ and $M,R>0$,
\begin{equation}\label{auto:fixed-support}
 0\le u(x,t)\le M,\qquad
 \supp u(\cdot,t)\subset\overline B_R
 \quad\text{ for }t\ge T_0.
\end{equation}
Then $q=u^{(m+1)/2}$ belongs to
$H^1_{\loc}((T_0,\infty);L^2(\R^n))$, and, for every $\delta>0$,
\begin{equation}\label{auto:finite-dissipation}
 \int_{T_0+\delta}^{\infty}\!\int_{\R^n}|q_t|^2\,dx\,dt<\infty.
\end{equation}
Also, $u(t)^m\in H^1(\R^n)$ for every $t>T_0$.
\end{theorem}

\begin{proof}
Set $\Omega=B_{R+1}$ and restart the solution at $T_0$.
The restriction
$v(x,t)=u(x,T_0+t)$ has flux in
$L^2((0,T);H^1_0(\Omega))$: its flux vanishes throughout the
fixed collar $\Omega\setminus\overline B_R$.
It satisfies the Dirichlet weak formulation on $\Omega$.
Indeed, multiply a test with zero boundary values by a spatial
cutoff equal to one on a neighbourhood of $\overline B_R$.
Every additional term lies in the collar, where $v$, $v^m$, and
$f(v)$ vanish. Its initial trace is $u(\cdot,T_0)$ in $L^1(\Omega)$.

Put $M_1=M+1$, and extend the reaction from the range $[0,M]$
of the given orbit by
\[
 g(s)=
 \begin{cases}
  f(s),&0\le s\le M,\\
  (M+1-s)f(M),&M<s<M+1,\\
  0,&s\ge M+1.
 \end{cases}
\]
Then $g(0)=g(M_1)=0$, and $v$ satisfies the equation with reaction
$g$. Choose a Lipschitz bound $L$ for $g$ on $[0,M_1]$.
Approximate $u(\cdot,T_0)$ in $L^1(\Omega)$ by smooth
nonnegative compactly supported data bounded by $M_1$, and use the regularised
Dirichlet equations of Lemma~\ref{auto:regularized-bounds}.
Lemma~\ref{auto:dirichlet-limit} produces a Dirichlet energy
solution, and Lemma~\ref{auto:dirichlet-comparison} identifies it
with the restricted original solution $v$.
Thus
\[
 \frac{4m}{(m+1)^2}
 \int_{T_0+\delta}^{\infty}\!\int_{\R^n}|q_t|^2\,dx\,dt
 \le
 |B_{R+1}|\,m(M+2)^{m-1}(M+1)^2
       \left(\frac1{2\delta}+2L\right).
\]
Here zero extension from $\Omega$ preserves the time Sobolev class.
The last conclusion of Lemma~\ref{auto:dirichlet-limit}, followed
by the zero extension of an $H^1_0(\Omega)$ function, gives the
stated spatial regularity at every positive time after $T_0$.
\end{proof}

The time shift in \eqref{auto:finite-dissipation} allows rough data at
$T_0$. For a convergence argument one may replace $T_0$ by
$T_0+\delta$, so finite dissipation is a consequence of boundedness
and fixed support.

\subsection{Identification of stationary limits}

Fix $M,R>0$ and $T_0\ge0$, and assume
\begin{equation}\label{eq:conv:compact-support}
 0\le u(x,t)\le M,\qquad
 \supp u(\cdot,t)\subset\overline B_R
 \quad\text{for }t\ge T_0.
\end{equation}
Theorem~\ref{auto:dissipation}, with a time shift by one, gives
\begin{equation}\label{eq:conv:dissipation}
 q\in H^1_{\loc}((T_0,\infty);L^2(\R^n)),\qquad
 \int_{T_0+1}^{\infty}\!\int_{\R^n}|q_t|^2\,dx\,dt<\infty.
\end{equation}
Here $H^1$ in time means that the function and its distributional time
derivative are square integrable on every compact time interval.
We use the uniform norm on continuous functions supported in
$\overline B_R$.

\begin{lemma}\label{lem:conv:stationary-limit}
Assume \eqref{eq:conv:compact-support}. Every sequence $t_j\to\infty$ has a
subsequence for which $u(\cdot,t_j)$ converges uniformly to a
nonnegative stationary solution $U$, supported in $\overline B_R$.
The same subsequence satisfies
\begin{equation}\label{eq:conv:time-translates}
 u(x,t_j+s)\to U(x)
 \quad\text{uniformly on }\R^n\times[-1,1].
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:weak:uniform-holder}, applied after time translations,
gives a common modulus of continuity for $u$ on
$\overline B_{R+1}\times[t_j-1,t_j+1]$ once $t_j\ge T_0+5$.
The bounds in \eqref{eq:conv:compact-support} and the
Arzel\`a--Ascoli theorem therefore give a subsequence converging
uniformly on this cylinder to a continuous function $V(x,s)$.
Zero extension makes the convergence uniform on the whole space.

By Cauchy--Schwarz and \eqref{eq:conv:dissipation}, for
$-1\le s_1<s_2\le1$ we have
\[
 \|q(\cdot,t_j+s_2)-q(\cdot,t_j+s_1)\|_{L^2}^2
 \le(s_2-s_1)
    \int_{t_j-1}^{t_j+1}\!\int_{\R^n}|q_t|^2\,dx\,dt
 \to0.
\]
Uniform convergence and the common compact support allow passage to the limit in the time-dissipation estimate. Hence
$V(\cdot,s_2)^{(m+1)/2}=V(\cdot,s_1)^{(m+1)/2}$ in $L^2$.
The nonnegative power is injective, and continuity gives
$V(x,s)=U(x)$ for a continuous function $U$.

To identify the equation for $U$, let $\psi\in C_c^\infty(\R^n)$. Integrating the weak equation from $t_j-1/2$ to $t_j+1/2$ gives
\[
 \int_{\R^n}
 [u(x,t_j+1/2)-u(x,t_j-1/2)]\psi(x)\,dx
 =\int_{-1/2}^{1/2}\!\int_{\R^n}
 [u(x,t_j+s)^m\Delta\psi+f(u(x,t_j+s))\psi]\,dx\,ds.
\]
By \eqref{eq:conv:time-translates}, both $u(\cdot,t_j+1/2)$ and $u(\cdot,t_j-1/2)$ converge uniformly to $U$, so the integral of their difference against $\psi$ tends to zero. By bounded convergence, the right side tends to
$\int(U^m\Delta\psi+f(U)\psi)$. Therefore
$\Delta U^m+f(U)=0$ in distributions. The support and bounds pass to
the uniform limit, completing the proof.
\end{proof}

\subsection{A convergence criterion}

For an orbit satisfying \eqref{eq:conv:compact-support}, define
\begin{equation}\label{eq:conv:omega}
 \omega(u)=\bigcap_{T\ge T_0}
  \overline{\{u(\cdot,t):t\ge T\}}^{\,C(\R^n)}.
\end{equation}
This is the set of all uniform limits along times tending to infinity.
Let $\mathcal S$ denote a specified collection of continuous
stationary solutions supported in $\overline B_R$ and taking values
in $[0,M]$. We say that $\mathcal S$ is totally disconnected when
its only connected subsets, in the uniform topology, are singletons.

\begin{lemma}\label{lem:conv:connected}
Under \eqref{eq:conv:compact-support}, the set $\omega(u)$ is nonempty,
compact, and connected in the uniform norm.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:weak:uniform-holder} and the fixed support give
precompactness of the orbit in the uniform norm. The orbit map
$t\mapsto u(\cdot,t)$ is continuous in that norm for $t>T_0$:
local space-time continuity is uniform on the common compact support.
For each $T>T_0$, the set
$\{u(\cdot,t):t\ge T\}$ is therefore connected, and its closure
is compact and connected. These closures are nested and nonempty.
Their intersection is nonempty and compact by the finite intersection
property.

For completeness, suppose that the intersection were the union of two
nonempty disjoint relatively closed sets. Compactness would put these
sets in disjoint open neighbourhoods. A sufficiently late compact
closure of the orbit would lie in their union; otherwise a sequence
outside the union would have a limit in the intersection. That late
closure meets both neighbourhoods and is connected, a contradiction.
Thus the intersection is connected.
\end{proof}

\begin{theorem}\label{thm:conv:criterion}
Assume \eqref{eq:conv:compact-support}. If every stationary limit furnished by
Lemma~\ref{lem:conv:stationary-limit} belongs to a totally disconnected
set $\mathcal S$, then there is $U\in\mathcal S$ such that
\begin{equation}\label{eq:conv:uniform-convergence}
 \|u(\cdot,t)-U\|_{L^\infty(\R^n)}\to0.
\end{equation}
\end{theorem}

\begin{proof}
Lemma~\ref{lem:conv:stationary-limit} gives
$\omega(u)\subset\mathcal S$. By
Lemma~\ref{lem:conv:connected}, $\omega(u)$ is a nonempty connected
set. Total disconnectedness of $\mathcal S$ implies
$\omega(u)=\{U\}$ for some stationary solution $U$.
If \eqref{eq:conv:uniform-convergence} failed, there would be times
$t_j\to\infty$ with
$\|u(\cdot,t_j)-U\|_\infty\ge\varepsilon$ for a fixed
$\varepsilon>0$. Precompactness would give a subsequential limit in
$\omega(u)$ at distance at least $\varepsilon$ from $U$. This
contradicts $\omega(u)=\{U\}$ and proves convergence.
\end{proof}

The stationary-set condition has a concrete form for radial
nonincreasing functions. Let $\mathcal S_{\rm rad}$ be the set of
nonnegative continuous radial nonincreasing stationary solutions
supported in $\overline B_R$ and bounded by $M$, and define
\begin{equation}\label{eq:conv:central-values}
 \mathcal A=\{U(0):U\in\mathcal S_{\rm rad}\}\subset[0,M].
\end{equation}

\begin{lemma}\label{lem:conv:central-injectivity}
Two functions in $\mathcal S_{\rm rad}$ with the same value at the
origin coincide. If $\mathcal A$ is totally disconnected in $\R$,
then $\mathcal S_{\rm rad}$ is totally disconnected in the uniform
norm.
\end{lemma}

\begin{proof}
Write $U(x)=h(|x|)$ and $w=h^m$. If $h(0)=0$, radial monotonicity
and nonnegativity give $U=0$. Suppose $h(0)>0$. While $w>0$, the
radial stationary equation has the integral form
\begin{equation}\label{eq:conv:radial-integral}
 w(r)=w(0)-\int_0^r s^{1-n}
              \int_0^s \rho^{n-1}f(w(\rho)^{1/m})\,d\rho\,ds.
\end{equation}
Local Poisson regularity gives $w\in C^2$ near the origin while
$w$ is positive, which justifies \eqref{eq:conv:radial-integral}.
On a compact positive range containing both functions near zero, let
$C_1$ be a Lipschitz constant of $s\mapsto f(s^{1/m})$. For two functions with
the same central value, \eqref{eq:conv:radial-integral} gives
\[
 \max_{0\le r\le r_0}|w_1(r)-w_2(r)|
 \le\frac{C_1r_0^2}{2n}
       \max_{0\le r\le r_0}|w_1(r)-w_2(r)|.
\]
Choose $r_0>0$ so that $C_1r_0^2/(2n)<1$. The displayed estimate then gives $w_1=w_2$ on $[0,r_0]$. Ordinary differential equation uniqueness extends it
through their common positive interval. If either reaches zero,
continuity forces the other to reach zero at the same radius.
Nonnegativity and radial monotonicity force both functions to vanish thereafter. Hence $U\mapsto U(0)$ is injective.

Evaluation at the origin is continuous in the uniform norm. The image
of any connected subset of $\mathcal S_{\rm rad}$ is therefore a
connected subset of $\mathcal A$. When $\mathcal A$ is totally
disconnected, this image is a singleton. Injectivity makes the original
connected subset a singleton as well.
\end{proof}

\begin{corollary}\label{cor:conv:radial}
Let $u(\cdot,t)$ be radial and nonincreasing in $|x|$ for $t\ge T_0$.
Assume \eqref{eq:conv:compact-support}. If the set $\mathcal A$ in
\eqref{eq:conv:central-values} is totally disconnected, then
$u(\cdot,t)$ converges uniformly to one radial nonincreasing stationary
solution. In particular, uniform convergence to one radial nonincreasing stationary solution holds when $\mathcal A$ is finite or countable.
\end{corollary}

\begin{proof}
Uniform limits preserve radial symmetry and monotonicity. Thus every
stationary limit lies in $\mathcal S_{\rm rad}$.
Lemma~\ref{lem:conv:central-injectivity} and
Theorem~\ref{thm:conv:criterion} give convergence. A connected subset
of the real line containing two distinct points contains the interval
between them and is uncountable. Hence every countable subset of
$\R$ is totally disconnected, giving the last assertion.
\end{proof}

\subsection{A radial intersection lemma with locally Lipschitz reaction}
\label{r2lit:zero-section}

The zero-number theorem of Chen and Pol\'a\v cik
\cite[Theorem~2.1]{ChenPolacik1996} applies to a nonzero radial generalized solution of
$v_t=\Delta v+c(x,t)v$ on a ball, with homogeneous Dirichlet boundary
condition and a bounded measurable radial coefficient $c$. The number
of radial zeros, including the origin and the outer boundary, is finite
and nonincreasing at interior times. It strictly decreases across any
multiple zero, including one at the origin. We reduce the radial intersection problem to \cite[Theorem~2.1]{ChenPolacik1996}, using the flux formulation of
\cite[Proposition~4.1]{Zhou2026}. For a locally Lipschitz reaction
$f$ on $[0,\infty)$, write
\begin{equation}\label{r2lit:flux-functions}
 h(z)=f(z^{1/m}),\qquad \mathfrak a(z)=m z^{(m-1)/m}
 \quad\text{for }z\ge0.
\end{equation}
For $L>0$, an open interval $I$, a radial function
$u:B_L\times I\to[0,\infty)$, and a function
$V:[0,L]\to(0,\infty)$, define
\begin{equation}\label{r2lit:intersection-number}
 N(t)=\#\{r\in[0,L]:u(r,t)^m=V(r)\}.
\end{equation}

\begin{lemma}\label{r2lit:radial-zero}
Let $m>1$, $n\ge2$, and let $f$ be locally Lipschitz on
$[0,\infty)$. Let $I$ be an open time interval. Suppose that $u$ is a
bounded nonnegative radial weak solution on $B_L\times I$, continuous
up to $\partial B_L\times I$, and classical in its positive region.
Let $V>0$ be a regular radial solution of
\[
 V''+\frac{n-1}{r}V'+h(V)=0,
 \qquad V'(0)=0,
\]
on $[0,L]$. Assume that $u(L,t)^m\ne V(L)$ for every $t\in I$.
Then $N(t)$ is finite and nonincreasing on $I$. If
\[
 (u^m-V)(r_*,t_*)=\partial_r(u^m-V)(r_*,t_*)=0,
 \qquad 0\le r_*<L,\quad t_*\in I,
\]
then $N(t_1)>N(t_2)$ whenever $t_1<t_*<t_2$ are in $I$.
\end{lemma}

\begin{proof}
Fix a compact time interval $J\Subset I$, with a slightly larger
compact interval still contained in $I$ available for interior
estimates. Since $u(L,t)^m-V(L)$ never vanishes, it has one fixed sign
on $J$ and is bounded away from zero there. By continuity, there is a
collar of $r=L$ on which $u(r,t)^m-V(r)$ has that fixed sign and is bounded away from zero, uniformly for $t\in J$.
We may decrease the outer radius within this collar. Every zero under
consideration is then in a region where spatial interior estimates
apply.

Write $Y=u^m$ and $D=Y-V$. In the positive
region,
\[
 D_t=\mathfrak a(Y)\bigl(\Delta_rD+cD\bigr),\qquad
 c=\frac{h(Y)-h(V)}{Y-V},\qquad
 \Delta_rD=D_{rr}+\frac{n-1}{r}D_r.
\]
The quotient is assigned any bounded value where $Y=V$. On each
compact subset where $Y,V>0$, local Lipschitz continuity of $h$
and positive-region parabolic estimates give bounded coefficients in
\begin{equation}\label{r2lit:fixed-diffusion}
 D_t=A(r)\Delta_rD+C(r,t)D,
 \qquad A(r)=\mathfrak a(V(r)),\qquad
 C=\frac{\mathfrak a(Y)-\mathfrak a(V)}{Y-V}\Delta_rD+\mathfrak a(Y)c.
\end{equation}
Here the first quotient has its continuous value $\mathfrak a'(V)$ at equality.
The bound on $C$ in \eqref{r2lit:fixed-diffusion} uses the local Lipschitz constants of $h$ on positive intervals.

Choose $0<\delta<\frac14\min_{[0,L]}V$ and a smooth nondecreasing
function $\Psi$ such that
\[
 \Psi(s)=s\quad\text{for }s\ge-\delta/2,\qquad
 \Psi(s)=-\delta\quad\text{for }s\le-\delta,\qquad
 \operatorname{sgn}\Psi(s)=\operatorname{sgn}s.
\]
Set $Z=\Psi(D)$. It has exactly the same zeros as $D$ and agrees
with $D$ near them. Where $D\le-\delta$, it is constant. On the
transition region, $Y\ge V-\delta>0$ and $|Z|$ has a positive lower
bound. Thus $Z$ is classical throughout the ball, including a
neighbourhood of the zero set of $u$, and
\[
 Z_t=A(r)\Delta_rZ+C_1(r,t)Z
\]
with $C_1$ bounded and radial on the time slab. Where $-\delta<D<-\delta/2$, define $C_1$ as
$(Z_t-A\Delta_rZ)/Z$; near a zero of $Z$ it is the bounded
coefficient from \eqref{r2lit:fixed-diffusion}.

We next impose a homogeneous outer boundary without changing the
interior zeros. Choose two radii in the zero-free collar. A radial
cutoff is one before the first radius and zero after the second.
On this collar, interpolate between $Z$ and a fixed radial function
having its sign. Choose the fixed function positive in magnitude up
to a larger radius $L_1$, vanishing simply at $L_1$, and harmonic
near $L_1$. For example, near that radius its positive magnitude may
be $r^{2-n}-L_1^{2-n}$ if $n\ge3$, or $\log(L_1/r)$ if $n=2$.
The interpolation is allowed to depend on time through $Z$.
On the interpolation collar, $Z$ and the fixed radial function have the same sign and their absolute values have a common positive lower bound. The interpolated function is therefore bounded away from zero in absolute value. Its residual under $\partial_t-A\Delta_r$ is bounded by the interior estimates and the fixed smooth cutoff, so the residual divided by the interpolated function is bounded there. Near $L_1$, the
residual is zero. Extend $A$ as a positive radial $C^2$ function to
$[0,L_1]$. The resulting function, still denoted by $Z$, satisfies
the same type of equation with bounded potential and has exactly
one additional zero: the fixed simple zero at $L_1$.

The change of radial coordinate is
\[
 \rho(r)=\int_0^r A(s)^{-1/2}\,ds,
 \qquad \widehat Z(\rho,t)=Z(r(\rho),t).
\]
It gives
\[
 \widehat Z_t=\widehat Z_{\rho\rho}
 +\left(\frac{n-1}{\rho}+B(\rho)\right)\widehat Z_\rho
 +C_1(r(\rho),t)\widehat Z,
\]
where
\[
 B(\rho)=\frac{(n-1)\sqrt{A(r)}}r
          -\frac{A'(r)}{2\sqrt{A(r)}}-\frac{n-1}{\rho}.
\]
The stationary equation gives $V\in C^2$ and $V'(0)=0$.
Consequently $A\in C^2$, $A'(0)=0$, and Taylor's formula at zero
shows that
\[
 B(\rho)=O(\rho),\qquad B'(\rho)=O(1)
 \quad\text{as }\rho\downarrow0.
\]
The same bounds follow directly by differentiating the displayed
formula: the $\rho^{-2}$ terms cancel because
$\rho=r/\sqrt{A(0)}+O(r^3)$ and $A'(r)=O(r)$.
Set
\[
 \widehat Z(\rho,t)
 =\exp\left(-\frac12\int_0^\rho B(s)\,ds\right)v(\rho,t).
\]
Then
\[
 v_t=v_{\rho\rho}+\frac{n-1}{\rho}v_\rho+\widetilde C(\rho,t)v,
 \qquad
 \widetilde C=C_1-\frac12B'
 -\frac{n-1}{2\rho}B-\frac14B^2.
\]
The potential is bounded and measurable also at the origin. The
coordinate map and the positive gauge preserve zeros and their
multiplicities; they also give $v_\rho(0,t)=0$. The radial extension
of $v$ is a generalized solution on the whole transformed ball,
with no distribution at its centre. A constant parabolic rescaling
reduces the outer radius to one.

By \cite[Theorem~2.1]{ChenPolacik1996}, subtracting the one
fixed simple outer zero gives the required conclusions for $D$ on
$J$. Compact time intervals with overlapping interiors exhaust $I$;
hence finiteness, monotonicity, and the strict-drop statement hold
on $I$ as asserted.
\end{proof}

\begin{remark}\label{r2lit:positive-regularity}
The local classical regularity used in the lemma is available under
locally Lipschitz $f$. On a compact positive cylinder, the weak solution
is bounded away from zero. Local regularity for uniformly parabolic equations first gives H\"older continuity. The flux equation
$Y_t-\mathfrak a(Y)\Delta Y=\mathfrak a(Y)h(Y)$ then has H\"older coefficients and right
side, because $\mathfrak a$ is smooth and $h$ is locally Lipschitz on the positive
range. Interior Schauder estimates yield
$Y\in C^{2+\alpha,1+\alpha/2}$ on smaller cylinders. In particular,
$\Delta Y$ is bounded there. The stationary flux has the same spatial
regularity by elliptic estimates. Thus local Lipschitz continuity of $f$ suffices for these interior estimates on the positive set.
\end{remark}
\subsection{Energy and confinement for radial bistable solutions}
\label{ener:section}

The energy becomes useful for a radial threshold problem once the
positive part of $F(u)$ is confined to a fixed ball. A finite-ball
invasion criterion provides this confinement. The remaining, small
values of the solution are controlled
by absorption. We first justify the energy inequality at prescribed
times and extend the finite-ball criterion to every height above the
unstable zero.

\begin{proposition}\label{ener:actual-energy}
Let $f\in\Lip_{\loc}([0,\infty))$ with $f(0)=0$, and let $u$ be a
bounded nonnegative solution with bounded compactly supported initial
datum. Then $u(t)^m\in H^1(\R^n)$ for every $t>0$. With
$q=u^{(m+1)/2}$ and the energy defined in
\eqref{eq:conv:energy}, one has, for every $0<S<T$,
\begin{equation}\label{ener:energy-inequality}
 \mathcal E(u(T))
 +\frac{4m}{(m+1)^2}
 \int_S^T\!\int_{\R^n}|q_t|^2\,dx\,dt
 \le \mathcal E(u(S)).
\end{equation}
If $u_0^m\in H^1(\R^n)$, the same inequality holds with $S=0$.
\end{proposition}

\begin{proof}
Fix a finite time horizon. Extend the reaction above the bound of the
exact orbit, as in the proof of Theorem~\ref{auto:dissipation}, to
obtain a locally Lipschitz function with a constant upper barrier
and a global upper linear bound. The exact solution is unchanged.
Proposition~\ref{prop:bar:finite-propagation}, applied to this
extension, places its support in a ball with radius bounded on the
horizon. Choose a larger smooth ball $\Omega$ so that the flux
vanishes in a fixed collar of $\partial\Omega$. The restriction of
$u$ is a Dirichlet energy solution on $\Omega$, by the cutoff
argument in that same proof.
Lemmas~\ref{auto:dirichlet-limit} and
\ref{auto:dirichlet-comparison} identify the bounded-domain
regularised limit with this restriction. In particular, the last
assertion of Lemma~\ref{auto:dirichlet-limit} gives
$u(t)^m\in H^1(\R^n)$ at each positive time within the horizon.
Since the horizon is arbitrary, the first assertion follows.

Fix $S<T$ as in the statement, and choose $\Omega$ with a zero collar
for the exact solution throughout $[S,T]$. Write $w_0=u(S)^m$.
Extend $w_0$ by zero and mollify with a radius smaller than the distance from its support to the boundary to obtain functions $w_{0,\varepsilon}\in C_c^\infty(\Omega)$ such that, for a
bound $M$ of the exact solution,
\[
 0\le w_{0,\varepsilon}\le M^m,\qquad
 w_{0,\varepsilon}\to w_0
       \quad\text{strongly in }H^1(\Omega).
\]
Use the regularisation
$A_\varepsilon(s)=(s+\varepsilon)^m-\varepsilon^m$ and set
\begin{equation}\label{ener:initial-flux-approximation}
 v_{0,\varepsilon}
      =A_\varepsilon^{-1}(w_{0,\varepsilon}).
\end{equation}
For each fixed $\varepsilon$, this is smooth and compactly supported.
Since $A_\varepsilon(s)\ge s^m$ for $s\ge0$, it is bounded by $M$.
The uniform convergence of $A_\varepsilon$ on bounded intervals
implies $v_{0,\varepsilon}\to u(S)$ in $L^1(\Omega)$.
Moreover,
\[
 \nabla A_\varepsilon(v_{0,\varepsilon})
       =\nabla w_{0,\varepsilon}
       \to\nabla u(S)^m
       \quad\text{strongly in }L^2(\Omega).
\]

Let $g$ be the extension of $f$ constructed above, and let
$v_\varepsilon$ solve the regularised Dirichlet problem, with time
zero corresponding to $S$. Its potential is
\[
 F_\varepsilon(s)=\int_0^s A_\varepsilon'(r)g(r)\,dr.
\]
On the common bounded range, $F_\varepsilon$ converges uniformly to
$m\int_0^s r^{m-1}g(r)\,dr$. Thus the initial regularised energy
converges to $\mathcal E(u(S))$.
For these smooth compatible initial data, the regularised flux is
strongly continuous into $H^1_0(\Omega)$ at time zero. Consequently
\eqref{auto:regularized-energy} extends to its initial endpoint:
\begin{equation}\label{ener:initial-energy-identity}
 E_\varepsilon(T-S)
 +\int_0^{T-S}\!\int_\Omega
       |\partial_tQ_\varepsilon(v_\varepsilon)|^2\,dx\,dt
 =E_\varepsilon(0).
\end{equation}
The assertion about continuity follows either from the fixed
$\varepsilon$ uniformly parabolic problem with its smooth compatible
datum or by its Dirichlet gradient chain rule on $[0,T-S]$.

Lemma~\ref{auto:dirichlet-limit} gives convergence of the densities
in $C([0,T-S];L^1(\Omega))$. Boundedness then gives strong convergence
of the fluxes at the terminal time in $L^2(\Omega)$ and convergence
of the potential integrals. The identity
\eqref{ener:initial-energy-identity}, together with the uniform lower
bound for its potential on this finite domain, bounds the terminal
flux gradients and the time derivatives of
$Q_\varepsilon(v_\varepsilon)$. Their weak limits are
$\nabla u(T)^m$ and $2\sqrt m\,q_t/(m+1)$, respectively, by
\eqref{auto:Q-limit} and strong convergence of the densities.
Weak lower semicontinuity therefore gives
\eqref{ener:energy-inequality}. The extension $g$ agrees with $f$
at every value of the exact solution, so the limiting energies are
the original whole-space energies.
Every term in the limiting inequality belongs to the exact solution.
Its right side is $\mathcal E(u(S))$, independently of the chosen
outer domain.

When $S=0$ and $u_0^m\in H^1$, the same flux approximation and argument
apply directly. 
\end{proof}

\begin{lemma}\label{r6centre:entropy-orthogonality}
Let $m>1$, let $f\in\operatorname{Lip}_{\mathrm{loc}}([0,\infty))$
with $f(0)=0$, and let $u$ be a bounded nonnegative solution with
bounded compactly supported initial function. Put
$q=u^{(m+1)/2}$. For every $0<S<T$,
$q\in H^1((S,T);L^2(\mathbb R^n))\cap L^2((S,T);H^1(\mathbb R^n))$ and
\begin{equation}\label{r6centre:entropy}
 \frac12\|u(\cdot,T)\|_2^2
 +\frac{4m}{(m+1)^2}
       \int_S^T\|\nabla q(\cdot,t)\|_2^2\,dt
 =\frac12\|u(\cdot,S)\|_2^2
       +\int_S^T\!\int_{\mathbb R^n}f(u)u\,dx\,dt.
\end{equation}
Moreover, for each $1\le i\le n$,
\begin{equation}\label{r6centre:orthogonality}
 \int_{\mathbb R^n}q_t(x,t)\,\partial_iq(x,t)\,dx=0
       \quad\text{for almost every }t>0.
\end{equation}
\end{lemma}

\begin{proof}
Fix $0<S<T$. Finite propagation permits a smooth ball $\Omega$
whose boundary has a fixed zero collar for $u$ throughout $[S,T]$.
Write $W=u^m$. For $\delta>0$, define
\[
 \psi_\delta(z)=(z+\delta)^{1/m}-\delta^{1/m},
 \qquad
 B_\delta(s)=\int_0^s\psi_\delta(r^m)\,dr.
\]
The function $\psi_\delta(W)$ belongs to
$L^2((S,T);H^1_0(\Omega))$, and $B_\delta$ is convex.
The weak equation gives $u\in H^1((S,T);H^{-1}(\Omega))$.
For a positive time increment $h$, convexity gives
\[
 \psi_\delta(u(t)^m)\bigl(u(t+h)-u(t)\bigr)
 \le B_\delta(u(t+h))-B_\delta(u(t))
 \le\psi_\delta(u(t+h)^m)\bigl(u(t+h)-u(t)\bigr).
\]
Integrate these inequalities in space and time, divide by $h$,
and use time translations of $\psi_\delta(W)$ in
$L^2(H^1_0(\Omega))$ and difference quotients of $u$ in
$L^2(H^{-1}(\Omega))$. Their two bounds have the same limit.
The initial and terminal values follow from $L^1$ continuity
and boundedness of $u$. Testing the weak equation by
$\psi_\delta(W)$ consequently gives
\[
 \int_\Omega B_\delta(u(T))\,dx
 -\int_\Omega B_\delta(u(S))\,dx
 +\int_S^T\!\int_\Omega
       \psi_\delta'(W)|\nabla W|^2\,dx\,dt
 =\int_S^T\!\int_\Omega f(u)\psi_\delta(W)\,dx\,dt.
\]
As $\delta\downarrow0$, one has
$0\le\psi_\delta(W)\le u$,
$\psi_\delta(W)\to u$, and $B_\delta(u)\to u^2/2$.
Moreover,
$\psi_\delta'(W)=m^{-1}(W+\delta)^{(1-m)/m}$ increases.
Monotone convergence and the Sobolev chain rule, first applied to
$(W+\delta)^{(m+1)/(2m)}-\delta^{(m+1)/(2m)}$, show that
$q\in L^2((S,T);H^1_0(\Omega))$ and that the gradient term tends to
$4m(m+1)^{-2}\int_S^T\|\nabla q\|_2^2\,dt$.
The gradient of $W$ vanishes almost everywhere on $\{W=0\}$,
and the same is true of $q$ on $\{q=0\}$.
Thus the Sobolev chain rule identifies the entire limiting
gradient integral. Dominated convergence in the other terms proves
\eqref{r6centre:entropy}.

Proposition~\ref{ener:actual-energy} gives
$u(S)^m\in H^1_0(\Omega)$ at this prescribed time $S$.
Mollify this flux strongly in $H^1_0(\Omega)$ and use
\eqref{ener:initial-flux-approximation} for the initial densities.
Let $v_\varepsilon$ be the resulting regularised Dirichlet solutions,
with initial time $S$. Thus
\[
 A_\varepsilon(s)=(s+\varepsilon)^m-\varepsilon^m,\qquad
 W_\varepsilon=A_\varepsilon(v_\varepsilon),\qquad
 q_\varepsilon=(v_\varepsilon+\varepsilon)^{(m+1)/2}
                    -\varepsilon^{(m+1)/2}.
\]
The initial fluxes converge strongly in $H^1_0(\Omega)$.
The regularised energy identity bounds
$(q_\varepsilon)_t$ in $L^2(\Omega\times(S,T))$.
The densities converge in $C([S,T];L^1(\Omega))$ and remain
uniformly bounded. Consequently $q_\varepsilon\to q$ strongly
in $L^2$ and $(q_\varepsilon)_t\rightharpoonup q_t$ weakly in
$L^2$.

Testing the regularised equation by $v_\varepsilon$ gives
\[
 \frac12\|v_\varepsilon(T)\|_2^2
 +\frac{4m}{(m+1)^2}
       \int_S^T\|\nabla q_\varepsilon\|_2^2\,dt
 =\frac12\|v_\varepsilon(S)\|_2^2
       +\int_S^T\!\int_\Omega g(v_\varepsilon)v_\varepsilon\,dx\,dt,
\]
where $g$ is the bounded-range extension of $f$ used in that
regularisation. Strong convergence of the densities passes all
terms except the gradient integral to the corresponding terms of
\eqref{r6centre:entropy}. Hence
\[
 \nabla q_\varepsilon\to\nabla q
       \quad\text{strongly in }L^2(\Omega\times(S,T)).
\]
It follows also that $\nabla W_\varepsilon\to\nabla W$ strongly
in the same space, because
\[
 \nabla W_\varepsilon
 =\frac{2m}{m+1}(v_\varepsilon+\varepsilon)^{(m-1)/2}
                  \nabla q_\varepsilon,
\]
and, after passage to a subsequence, the bounded coefficient
converges almost everywhere.

Choose $\chi\in C_c^\infty(\Omega)$ equal to one on a
neighbourhood of all supports of $u(\cdot,t)$, $S\le t\le T$.
Put
$F_\varepsilon(s)=\int_0^s A_\varepsilon'(r)g(r)\,dr$.
Multiplication of the smooth equation by
$\chi\,\partial_iW_\varepsilon$ and integration by parts give
\begin{align*}
 \frac{4m}{(m+1)^2}
 \int_\Omega\chi(q_\varepsilon)_t\partial_iq_\varepsilon\,dx
 &=
 \frac12\int_\Omega|\nabla W_\varepsilon|^2\partial_i\chi\,dx\\
 &\quad-\int_\Omega
       (\nabla W_\varepsilon\cdot\nabla\chi)
                         \partial_iW_\varepsilon\,dx
       -\int_\Omega F_\varepsilon(v_\varepsilon)\partial_i\chi\,dx.
\end{align*}
Multiply the spatial identity for the regularised flux by an arbitrary smooth time test supported in $(S,T)$. On the support of $\nabla\chi$, the exact solution is
zero. Strong convergence of the flux gradients and of the
potential terms therefore makes the right side tend to zero.
On the left, weak convergence of the time derivatives and strong
convergence of the spatial derivatives give the limit
$4m(m+1)^{-2}\int\chi q_t\partial_iq$.
Since $\chi=1$ near the support of $q$, we obtain \eqref{r6centre:orthogonality} on $(S,T)$.
A countable exhaustion of $(0,\infty)$ by such intervals
proves the assertion for almost every positive time.
The time Sobolev regularity follows from
Proposition~\ref{ener:actual-energy}.
\end{proof}

\begin{lemma}\label{r6abs:local-exponential}
Let $n\ge1$, $m>1$, and $x_0\in\mathbb R^n$. Let
$f\in\operatorname{Lip}_{\mathrm{loc}}([0,\infty))$
with $f(0)=0$, and suppose that
\[
 f(s)\le-\kappa s\quad\text{for }0\le s\le\delta,
 \qquad \kappa>0,\quad\delta>0.
\]
Let $u$ be a bounded nonnegative weak solution of \eqref{eq:model}.
Suppose that $T>0$, $0<r<L$, and $0<\varepsilon\le\delta$ satisfy
\[
 u(x,t)\le\varepsilon\quad\text{for }x\in\overline B_L(x_0),\ t\ge T.
\]
Set
\[
 C_1=\frac{(m-1)\kappa}{8\{n(m-1)+2\}}.
\]
If
\[
 \frac{m}{m-1}\varepsilon^{m-1}\le C_1(L-r)^2,
\]
then
\[
 u(x,t)\le\varepsilon e^{-\kappa(t-T)/4}
 \quad\text{for }x\in\overline B_r(x_0),\ t\ge T.
\]
\end{lemma}

\begin{proof}
Translate $x_0$ to zero. Since $u\le\varepsilon\le\delta$,
the function $u$ is a weak subsolution of
$v_t=\Delta v^m-\kappa v$ in $B_L\times(T,\infty)$.
Define
\[
 S(x)=C_1(|x|-r)_+^2,\qquad
 h(t)=\frac{m}{m-1}\varepsilon^{m-1}
             e^{-(m-1)\kappa(t-T)/4},\qquad
 V(x,t)=S(x)+h(t),
\]
and put $\overline v=[(m-1)V/m]^{1/(m-1)}$.
For positive $\overline v$, its supersolution inequality for
the linear-absorption equation is equivalent to
\[
 V_t-(m-1)V\Delta V-|\nabla V|^2+(m-1)\kappa V\ge0.
\]
The function $S$ belongs to $C^{1,1}(\overline B_L)$ and satisfies
\[
 0\le\Delta S\le2C_1n,\qquad |\nabla S|^2=4C_1S
 \quad\text{almost everywhere in }B_L.
\]
Consequently the pressure supersolution residual equals
\[
 h\left(\frac34(m-1)\kappa-(m-1)\Delta S\right)
 +S\left((m-1)\kappa-(m-1)\Delta S-4C_1\right),
\]
which is nonnegative by the choice of $C_1$.
On each finite time interval, $V$ is bounded below by a positive
constant. Thus $\overline v^m$ has locally Lipschitz first
derivatives, and the almost-everywhere inequality gives the weak
supersolution inequality by integration by parts.

At time $T$, one has $\overline v\ge\varepsilon\ge u$.
On $\partial B_L$, the assumed inequality gives
$S\ge m\varepsilon^{m-1}/(m-1)$, and hence
$\overline v\ge\varepsilon\ge u$ for every later time.
Lemma~\ref{phsig:boundary-comparison}, applied to the
linear-absorption equation, therefore gives
$u\le\overline v$ on each finite cylinder.
Since $S=0$ on $\overline B_r$, the formula for $h$ gives the
asserted estimate. The upper time of the cylinder was arbitrary.
\end{proof}

\begin{lemma}\label{ener:all-plateaux}
Assume \eqref{finite:reaction}. For every $\eta\in(a,1)$ there is a
finite radius $R_\eta$ such that a solution whose datum dominates
$\eta\mathbf1_{B_{R_\eta}(x_0)}$ invades.
The radius can be chosen by the following explicit procedure.
Choose $\eta_1\in(\eta,1)$ with $F(\eta_1)>0$, let $r_1$ be the
radius in Theorem~\ref{finite:invasion} for $\eta_1$, and solve
\[
 A'=f(A),\qquad A(0)=\eta.
\]
Choose $T>0$ with $A(T)>\eta_1$, any $\rho>0$, and a Lipschitz
bound $L$ for $f$ on $[0,1]$. Put $K=L+2mn/\rho^2$.
One may take any $R_\eta>0$ satisfying
\begin{equation}\label{ener:plateau-radius}
 1+\frac{R_\eta^2}{\rho^2}
 \ge
 \frac{\eta e^{KT}(1+r_1^2/\rho^2)}{A(T)-\eta_1}.
\end{equation}
\end{lemma}

\begin{proof}
The scalar solution $A$ increases from $\eta$ to one, so the stated
choices are possible. Define
\[
 \delta_1=\frac{\eta}{1+R_\eta^2/\rho^2},\qquad
 d(t)=\delta_1e^{Kt},\qquad
 \Phi(x)=1+\frac{|x|^2}{\rho^2},
\]
and, for $0\le t\le T$, set
\[
 w(x,t)=[A(t)-d(t)\Phi(x)]_+.
\]
In its positive set, $0<w\le A\le1$ and
\[
 w_t-f(w)
 =f(A)-f(w)-Kd\Phi\le(L-K)d\Phi.
\]
Direct differentiation gives
\[
 \Delta w^m
 =-\frac{2mn d}{\rho^2}w^{m-1}
       +m(m-1)w^{m-2}|\nabla w|^2
 \ge-\frac{2mn d}{\rho^2}.
\]
Since $\Phi\ge1$, these two estimates prove
$w_t-\Delta w^m-f(w)\le0$ in the positive region.
The density and the normal derivative of its $m$-th power vanish
on its moving boundary. The only possibly unbounded second derivative
has a normal-distance factor with exponent $m-2>-1$ and is locally
integrable. The zero boundary values and vanishing normal flux
therefore make integration by parts valid for the zero extension,
which satisfies the weak subsolution inequality. Its flux lies in the required local energy class.
The function $A/d$ is nonincreasing, because
$f(A)\le LA\le KA$; positivity at $T$ therefore ensures that no
earlier collapse of this positive region occurs.

At time zero, $w(\cdot,0)\le\eta\mathbf1_{B_{R_\eta}}$.
Condition \eqref{ener:plateau-radius} gives
$w(x,T)\ge\eta_1$ for $|x|\le r_1$.
Two applications of comparison, followed by
Theorem~\ref{finite:invasion}, prove invasion.
Translation gives the statement with centre $x_0$.
\end{proof}

We now impose the strict bistable signs
\begin{equation}\label{ener:bistable}
 \begin{gathered}
 f\in\Lip_{\loc}([0,\infty)),\qquad 0<a<1,\qquad
 f(0)=f(a)=f(1)=0,\\
 f<0\ \text{on }(0,a),\qquad
 f>0\ \text{on }(a,1),\qquad
 f<0\ \text{on }(1,\infty),\qquad F(1)>0.
 \end{gathered}
\end{equation}
The small-value absorption assumption is the finite integral
\begin{equation}\label{ener:absorption}
 J(\delta_0^m)<\infty
 \quad\text{for some }0<\delta_0<a,\qquad
 J(z)=\int_0^z\frac{d\zeta}
              {\sqrt{-2F(\zeta^{1/m})}}
 \quad\text{for }0<z\le\delta_0^m.
\end{equation}
The denominator is positive by the negative sign of $f$ on $(0,a)$.
This integral is the width of a one-dimensional stationary absorption
profile whose maximum is $\delta_0$ and whose terminal flux is zero.
The primitive $F$ is strictly decreasing on $(0,a)$ and
strictly increasing on $(a,1)$. Hence there is exactly one
$b\in(a,1)$ such that
\begin{equation}\label{ener:potential-root}
 F(b)=0,\qquad F(s)<0\quad\text{for }0<s<b.
\end{equation}
Also $F(s)\le F(1)$ for every $s\ge0$.

\begin{lemma}\label{ener:integral-examples}
Either of the following local conditions implies
\eqref{ener:absorption}:
\begin{enumerate}
 \item for some $C_{11}>0$, $1\le\nu<m$, and $0<\delta_0<a$,
 \begin{equation}\label{ener:power-absorption}
  f(s)\le-C_{11}s^\nu\quad\text{for }0\le s\le\delta_0;
 \end{equation}
 \item for some $C_{11}>0$ and $\gamma>2$,
 \begin{equation}\label{ener:logarithmic-absorption}
  f(s)\sim-C_{11}s^m\bigl(\log(1/s)\bigr)^\gamma
       \qquad\text{as }s\downarrow0.
 \end{equation}
\end{enumerate}
Under \eqref{ener:power-absorption}, the width has the explicit bound
\begin{equation}\label{ener:power-width}
 J(\delta_0^m)
 \le\frac{\sqrt{2m(m+\nu)/C_{11}}}{m-\nu}
              \delta_0^{(m-\nu)/2}.
\end{equation}
For the local behavior in \eqref{ener:logarithmic-absorption}, the
integral is finite precisely when $\gamma>2$.
\end{lemma}

\begin{proof}
The power bound gives
$-F(s)\ge mC_{11}s^{m+\nu}/(m+\nu)$.
After the change of variable $\zeta=s^m$ in
\eqref{ener:absorption}, integration of
$s^{(m-\nu)/2-1}$ gives \eqref{ener:power-width}.
For the logarithmic behaviour, integration, or l'H\^opital's rule,
gives
\[
 -2F(s)\sim C_{11}s^{2m}\bigl(\log(1/s)\bigr)^\gamma.
\]
The integral in \eqref{ener:absorption} therefore has the same
convergence behaviour as
\[
 \frac m{\sqrt{C_{11}}}
       \int_0^{\delta_0}
       \frac{ds}{s(\log(1/s))^{\gamma/2}}.
\]
This is finite exactly for $\gamma>2$.
In particular, \eqref{ener:absorption} permits $f'(0)=0$.
For the logarithmic example and every $1\le\nu<m$,
$-f(s)/s^\nu\sim C_{11}s^{m-\nu}(\log(1/s))^\gamma\to0$
as $s\downarrow0$.
\end{proof}

\begin{theorem}\label{ener:confinement}
Assume \eqref{ener:bistable} and \eqref{ener:absorption}.
Let $u_0$ be nonnegative, bounded, compactly supported, radial, and
nonincreasing in the radius. If its solution does not invade, then,
for every $S>0$, there is $R_*>0$ such that
\begin{equation}\label{ener:fixed-support}
 \supp u(\cdot,t)\subset\overline B_{R_*}
             \quad\text{for }t\ge S.
\end{equation}
The radius may be chosen from the quantities in the proof, including
the finite value $\mathcal E(u(S))$.
\end{theorem}

\begin{proof}
Rotational invariance and uniqueness preserve radial symmetry.
Reflection comparison across every plane $\{x_1=\lambda\}$ with
$\lambda\ge0$ preserves radial nonincrease: on the outward halfspace,
the reflected point is no farther from the origin, and the initial
values have the required order. The halfspace comparison proof of
Lemma~\ref{lem:bar:halfspace-comparison} applies without alteration.
Thus $u(\cdot,t)$ is radial and nonincreasing for every positive time.
Scalar comparison bounds it by
$M=\max\{1,\|u_0\|_\infty\}$.

Choose $\eta\in(a,b)$, and let $R_\eta$ be supplied by
Lemma~\ref{ener:all-plateaux}. If $u(r,t)\ge\eta$ at some
$r\ge R_\eta$ and positive time, radial nonincrease gives
$u(\cdot,t)\ge\eta\mathbf1_{B_{R_\eta}}$, which forces invasion.
Consequently, for a noninvading solution,
\begin{equation}\label{ener:level-radius}
 u(r,t)<\eta\quad\text{for }r\ge R_\eta,\ t>0.
\end{equation}

Using \eqref{ener:level-radius}, the negativity of $F$ below $\eta$,
and $F\le F(1)$ inside the remaining ball, we obtain
\begin{equation}\label{ener:coercive-bound}
 \mathcal E(u(t))
 \ge\frac12\|\nabla u(t)^m\|_2^2
   +\int_{|x|>R_\eta}-F(u(x,t))\,dx
   -|B_{R_\eta}|F(1).
\end{equation}
Proposition~\ref{ener:actual-energy} now gives, for $t\ge S$,
\begin{equation}\label{ener:potential-tail}
 \int_{|x|>R_\eta}-F(u(x,t))\,dx\le C_2,\qquad
 C_2=\mathcal E(u(S))+|B_{R_\eta}|F(1)\ge0.
\end{equation}
By \eqref{ener:potential-root}, the constant
\begin{equation}\label{ener:potential-constant}
 C_1=\min_{\delta_0\le s\le\eta}(-F(s))
\end{equation}
is positive.

Let $\omega_n=|B_1|$. Choose $R_2>R_\eta$ beyond the support
radius of $u(S)$ and such that
\[
 \omega_n(R_2^n-R_\eta^n)>\frac{C_2}{C_1}.
\]
If $u(R_2,t)\ge\delta_0$, radial nonincrease and
\eqref{ener:level-radius} place every value on
$R_\eta\le r\le R_2$ in $[\delta_0,\eta]$. The left side of
\eqref{ener:potential-tail} is then at least
$C_1\omega_n(R_2^n-R_\eta^n)>C_2$, a contradiction. Thus
\begin{equation}\label{ener:radial-tail}
 u(R_2,t)<\delta_0\quad\text{for }t\ge S.
\end{equation}

Put $g(z)=f(z^{1/m})$, $B(z)=\sqrt{-2F(z^{1/m})}$, and
\begin{equation}\label{ener:exterior-constants}
 \ell=J(\delta_0^m)<\infty.
\end{equation}
The function $J$ is continuous and strictly increasing from zero
to $\ell$, so its inverse is defined on $[0,\ell]$. Define an
exterior flux and its density by
\begin{equation}\label{ener:exterior-profile}
 W(r)=
 \begin{cases}
  J^{-1}(R_2+\ell-r),&R_2\le r<R_2+\ell,\\
  0,&r\ge R_2+\ell,
 \end{cases}
 \qquad Z(r)=W(r)^{1/m}.
\end{equation}
In its positive annulus,
\[
 W'=-B(W),\qquad
 W''=B'(W)B(W)=-g(W).
\]
Consequently,
$\Delta Z^m+f(Z)=(n-1)W'/r\le0$.
At the outer endpoint, $W$, $W'$, and $W''$ tend to zero, since
$B(0)=g(0)=0$. Its zero extension is $C^2$ and has zero normal
flux. Thus $Z$ is a stationary weak supersolution on the exterior
domain, with $Z(R_2)=\delta_0$.

Comparison on this exterior domain follows from the
duality proof of Lemma~\ref{auto:dirichlet-comparison}, with ordered
boundary fluxes. On any finite time interval, finite propagation
permits a common outer truncation where both functions vanish.
The backward adjoint is nonnegative and has zero Dirichlet values.
On the inner boundary its outer normal derivative is nonpositive,
whereas $u^m-Z^m\le0$. Green's formula therefore contributes
\[
 -\int_{\partial B_{R_2}}
       (u^m-Z^m)\,\partial_\nu\varphi\le0
\]
with the exterior-domain normal. The coefficient approximation and
Gronwall estimate are unchanged. Approximation of traces gives the
same conclusion for the energy solutions used here.
At time $S$, the exterior initial value of $u$ is zero, and on the
inner boundary it is at most $Z(R_2)=\delta_0$ for every later time.
Thus $u\le Z$ for $r\ge R_2$ and $t\ge S$.
Taking $R_*=R_2+\ell$ proves \eqref{ener:fixed-support}.
\end{proof}

\begin{corollary}\label{ener:negative-energy}
Under \eqref{ener:bistable} and \eqref{ener:absorption}, let $u_0$
satisfy the radial hypotheses of Theorem~\ref{ener:confinement}.
If $\mathcal E(u(S))<0$ at one positive time $S$, then the solution
invades. The same conclusion holds if $u_0^m\in H^1(\R^n)$ and
$\mathcal E(u_0)<0$.
\end{corollary}

\begin{proof}
Suppose otherwise. Theorem~\ref{ener:confinement} gives fixed support
after any positive restart. The automatic dissipation theorem and
Lemma~\ref{lem:conv:stationary-limit} therefore give a sequence
$t_j\to\infty$ along which $u(t_j)$ converges uniformly to a compactly
supported stationary function $U$.
The energy inequality and the fixed support bound the flux gradients
in $L^2$. Uniform convergence on the common support makes the potential
integrals converge. Consequently,
\[
 \mathcal E(U)\le\liminf_{j\to\infty}\mathcal E(u(t_j))
                 \le\mathcal E(u(S))<0.
\]
The stationary flux $W=U^m$ belongs to $C_c^2(\R^n)$.
Indeed, its Poisson equation has bounded right side, so interior
estimates first give $W\in C^{1,\alpha}_{\loc}$.
The root $U=W^{1/m}$ is then locally H\"older continuous.
Local Lipschitz continuity of $f$ and Schauder estimates give
$W\in C^{2,\gamma}_{\loc}$ for some $\gamma>0$, including at
the boundary of its support.
The Pohozaev computation in Proposition~\ref{stat:pohozaev}
is valid also in dimension one and gives
\[
 \mathcal E(U)=\frac1n\int_{\R^n}|\nabla U^m|^2\,dx\ge0.
\]
The nonnegative stationary energy contradicts the negative energy of the solution. If the initial energy is negative, the dissipation inequality in Proposition~\ref{ener:actual-energy} with $S=0$ gives a negative energy at every positive time; the same contradiction applies.
\end{proof}

\subsection{Comparison of compact radial stationary solutions}
\label{ener:stationary-section}

The next argument uses the flux as an independent variable near a
stationary free boundary. It proves uniqueness when the support radius
is prescribed and an order property even when several radial stationary
solutions exist. Throughout this subsection, assume
\eqref{ener:bistable} and \eqref{ener:absorption}.

\begin{lemma}\label{ener:stationary-properties}
Let $U$ be a nonzero bounded, compactly supported, radial nonincreasing
weak stationary solution. There is $R>0$ such that
\[
 U>0\quad\text{in }B_R,\qquad U=0\quad\text{outside }B_R.
\]
Its radial flux $W=U^m$ belongs to $C_c^2(\R^n)$ and satisfies
\begin{equation}\label{ener:stationary-endpoints}
 W'(0)=0,\qquad W'(r)<0\quad\text{for }0<r<R,\qquad
 W(R)=W'(R)=0,\qquad a<U(0)<1.
\end{equation}
In dimension one, $U(0)=b$, where $b$ is defined in
\eqref{ener:potential-root}. In dimensions $n\ge2$, $U(0)>b$.
\end{lemma}

\begin{proof}
The Poisson regularity argument in the proof of
Corollary~\ref{ener:negative-energy} gives $W\in C_c^2(\R^n)$.
Continuity, radial nonincrease and compact support give $\{U>0\}=B_R$ for some $R>0$. Since $W=0$ for $r\ge R$ and $W\in C_c^2(\R^n)$, we have $W'(R)=0$.
At the central maximum, the equation gives $f(U(0))\ge0$.
The bistable signs therefore place the central value in $[a,1]$.
The endpoint values $a$ and one each produce a constant solution of
the regular radial ODE, by its positive-range uniqueness at the
origin. They cannot produce a nonzero compact solution. Thus
$a<U(0)<1$.

Radial nonincrease gives $W'\le0$. If $W'(r_0)=0$ at an interior
positive radius, the differentiable nonpositive function $W'$ has
$W''(r_0)=0$. The radial equation then gives $f(U(r_0))=0$.
Since $0<U(r_0)<1$, this value must be $a$.
Uniqueness for the positive-range ODE with data
$W(r_0)=a^m$, $W'(r_0)=0$ would make the profile constant,
again a contradiction. This proves strict decrease.

The radial energy identity, integrated from zero to $R$, yields
\[
 F(U(0))=(n-1)\int_0^R\frac{W'(r)^2}{r}\,dr.
\]
For $n=1$ the right side is zero, and the only zero of $F$ in
$(a,1)$ is $b$. For $n\ge2$ it is strictly positive, giving
$U(0)>b$.
\end{proof}

Write
\begin{equation}\label{ener:inverse-notation}
 g(z)=f(z^{1/m}),\qquad
 G(z)=\int_0^z g(s)\,ds=F(z^{1/m}),\qquad
 B(z)=\sqrt{-2G(z)}
\end{equation}
for sufficiently small positive $z$. In this range $g<0$, so $B$ is
positive and increasing. The absorption hypothesis gives
\begin{equation}\label{ener:B-bound}
 J(z):=\int_0^z\frac{ds}{B(s)}<\infty,\qquad
 J(z)\to0\quad\text{as }z\downarrow0.
\end{equation}
Monotonicity of $B$ implies the estimate
\begin{equation}\label{ener:inverse-integral-bound}
 \frac z{B(z)}\le J(z),\qquad
 \sup_{0<s\le z}\frac s{B(s)}\le J(z).
\end{equation}

\begin{lemma}\label{ener:inverse-identities}
Let $W$ be a stationary flux as in
Lemma~\ref{ener:stationary-properties}, with support radius $R$.
For small $z>0$, let $r(z)$ be the unique radius with $W(r(z))=z$
and set $Y(z)=-W'(r(z))$. Then
\begin{align}
 r(z)&=R-\int_0^z\frac{ds}{Y(s)},\label{ener:inverse-radius}\\
 Y(z)^2&=B(z)^2+
       2(n-1)\int_0^z\frac{Y(s)}{r(s)}\,ds.
       \label{ener:inverse-speed}
\end{align}
After reducing the positive interval of $z$, if necessary,
\begin{equation}\label{ener:speed-comparison}
 B(z)\le Y(z)\le2B(z),\qquad r(z)\ge R/2.
\end{equation}
\end{lemma}

\begin{proof}
Strict decrease makes the inverse well defined.
The equation for its speed is
\[
 Y'(z)=\frac{n-1}{r(z)}-\frac{g(z)}{Y(z)}>0.
\]
Indeed, $W''=YY'$ after using $W'=-Y$.
The endpoint conditions give $Y(z)\to0$ and $r(z)\to R$ as
$z\downarrow0$. Integration of the equation for $(Y^2)'$ gives
\eqref{ener:inverse-speed}, since $G(0)=0$.
In particular, $Y\ge B$, and
\eqref{ener:inverse-integral-bound} makes $Y^{-1}$ integrable at
zero. Integration of $r'=-1/Y$ therefore gives
\eqref{ener:inverse-radius}.

Choose the interval so that $r\ge R/2$. Since $Y$ is increasing,
\[
 Y(z)^2\le B(z)^2+\frac{4(n-1)}R zY(z).
\]
Solving this quadratic inequality gives
$Y(z)\le B(z)+4(n-1)z/R$.
By \eqref{ener:inverse-integral-bound}, $z/B(z)\to0$.
Thus $Y\le2B$ after decreasing the interval once more.
For $n=1$, \eqref{ener:inverse-speed} gives $Y=B$ directly.
\end{proof}

\begin{lemma}\label{ener:radius-uniqueness}
Two nonzero compact radial nonincreasing stationary solutions with
the same support radius coincide.
\end{lemma}

\begin{proof}
Let the common radius be $R$, and use $r_i,Y_i$ for their inverse
functions. Choose $z_0>0$ so that
\eqref{ener:speed-comparison} holds for both on $(0,z_0]$.
For $0<z\le z_0$, put
\[
 D(z)=\sup_{0<s\le z}\frac{|Y_1(s)-Y_2(s)|}{B(s)}.
\]
The bound $B\le Y_i\le2B$ gives $D(z)\le1$.
Equation \eqref{ener:inverse-radius} gives, for $s\le z$,
\begin{equation}\label{ener:radius-difference}
 |r_1(s)-r_2(s)|
 \le D(z)\int_0^s\frac{d\tau}{B(\tau)}
 =D(z)J(s).
\end{equation}
For $0<s\le z\le z_0$, the inverse radii satisfy $r_i(s)\ge R/2$, and hence
\[
 \left|\frac{Y_1(s)}{r_1(s)}
             -\frac{Y_2(s)}{r_2(s)}\right|
 \le \frac2R D(z)B(s)
        +\frac8{R^2}D(z)B(s)J(s).
\]
Subtracting \eqref{ener:inverse-speed} for the two profiles,
and using $Y_1+Y_2\ge2B$, gives, for $0<s\le z$,
\[
 \frac{|Y_1(s)-Y_2(s)|}{B(s)}
 \le (n-1)D(z)\frac{s}{B(s)}
             \left(\frac2R+\frac8{R^2}J(s)\right).
\]
Here we used that $B$ and $J$ are increasing to bound their
integrals over $(0,s)$. By
\eqref{ener:inverse-integral-bound}, $s/B(s)\le J(z)$ for every
$s\le z$.
Taking the supremum therefore yields
\[
 D(z)\le
 (n-1)J(z)\left(\frac2R+\frac8{R^2}J(z)\right)D(z).
\]
Since $J(z)\to0$ as $z\downarrow0$, $(n-1)J(z)(2/R+8J(z)/R^2)<1$ for sufficiently small $z$.
Thus $D(z)=0$, so both inverse branches agree near the outer
boundary. Ordinary ODE uniqueness at a positive flux value extends
this equality to every $0<r<R$, and continuity includes the origin.
In dimension one, equality follows already from $Y_i=B$ and
\eqref{ener:inverse-radius}.
\end{proof}

\begin{lemma}\label{ener:boundary-radius-order}
Suppose $n\ge2$ and two profiles in
Lemma~\ref{ener:stationary-properties} have support radii
$R_1<R_2$. At equal sufficiently small inward distances from their
outer boundaries, their fluxes satisfy
\begin{equation}\label{ener:inward-profile-order}
 W_1(R_1-d)>W_2(R_2-d)\quad\text{for }0<d<d_0
\end{equation}
for some $d_0>0$.
\end{lemma}

\begin{proof}
For sufficiently small $z$, both inverse radii are defined,
$r_i(z)\ge R_i/2$, and $r_2(z)>r_1(z)$, since their limits at zero
are the distinct numbers $R_2>R_1$.
Choose $z_0>0$ so that $r_i(z)\ge R_i/2$, $r_2(z)>r_1(z)$ and $B(z)\le Y_i(z)\le2B(z)$ for $0<z\le z_0$.
Set
\[
 D_+(z)=\sup_{0<s\le z}
           \frac{(Y_2(s)-Y_1(s))_+}{B(s)}.
\]
Subtracting \eqref{ener:inverse-speed} for $i=1,2$ and writing
\[
 \frac{Y_2}{r_2}-\frac{Y_1}{r_1}
 =\frac{Y_2-Y_1}{r_2}
       +Y_1\left(\frac1{r_2}-\frac1{r_1}\right)
\]
shows that
\[
 (Y_2(s)-Y_1(s))_+
 \le\frac{2(n-1)}{R_2B(s)}
         \int_0^s(Y_2(\tau)-Y_1(\tau))_+\,d\tau.
\]
After division by $B(s)$ and use of its increase, this gives
\[
 D_+(z)\le
       \frac{2(n-1)}{R_2}J(z)D_+(z).
\]
Choose $z_0$ smaller if necessary so that $2(n-1)J(z_0)/R_2<1$. Then $D_+(z)=0$ for $0<z\le z_0$. In the displayed decomposition of $Y_2/r_2-Y_1/r_1$, the first term is nonpositive and $Y_1(1/r_2-1/r_1)<0$. Equation \eqref{ener:inverse-speed} therefore gives $Y_2(z)<Y_1(z)$ on $(0,z_0]$.
Consequently,
\[
 \int_0^z\frac{ds}{Y_2(s)}
   >\int_0^z\frac{ds}{Y_1(s)}.
\]
By \eqref{ener:inverse-radius}, the two integrals equal $R_2-r_2(z)$ and $R_1-r_1(z)$, respectively. Both distances increase strictly from zero as $z$ increases. Inverting the distance functions proves
\eqref{ener:inward-profile-order}.
\end{proof}

\begin{theorem}\label{ener:ordered-radial}
Let $U_1,U_2$ be nonzero compact radial nonincreasing stationary
solutions centered at the origin. If $U_1\le U_2$ on $\R^n$, then
$U_1=U_2$.
\end{theorem}

\begin{proof}
For $n=1$, Lemma~\ref{ener:stationary-properties} gives the same
central value $b$ for both profiles. Positive-range uniqueness of
the regular radial ODE and continuation by zero then give equality.
Suppose $n\ge2$, and let their support radii be $R_1\le R_2$.
If $R_1=R_2$, apply Lemma~\ref{ener:radius-uniqueness}.

Suppose instead that $R_1<R_2$, and fix a unit vector $e$.
We show that
\begin{equation}\label{ener:sliding-order}
 U_2(x)\ge U_1(x-se)\quad\text{for }x\in\R^n,\ 0\le s\le R_2-R_1.
\end{equation}
Fix first $s_1<R_2-R_1$.
The set of $s\in[0,s_1]$ for which this order holds is nonempty
and closed. At one such value $s$, the translated support of $U_1$
is a compact subset of $B_{R_2}$.
For $W_i=U_i^m$, the nonnegative difference
$W_2-W_1(\cdot-se)$ solves a linear elliptic equation with locally
bounded zero-order coefficient in $B_{R_2}$.
On every compact subset of this ball, $W_2$ has a positive minimum. If the difference is small,
both arguments of $g$ lie in a common positive interval, where $g$
is Lipschitz. If the difference is not small, its denominator is
bounded away from zero and boundedness of $g$ bounds the quotient.
Thus the coefficient is locally bounded, and the strong minimum
principle applies.

The difference cannot be identically zero in $B_{R_2}$, since the
first profile has the smaller support. It is therefore strictly
positive there, and has a positive minimum on a compact neighbourhood
of the translated smaller support.
Uniform continuity of $W_1$ preserves the order for all nearby
translation parameters. Outside this neighbourhood the slightly
translated first profile is zero. Hence the parameter set is also
relatively open, and it is all of $[0,s_1]$.
Let $s_1\uparrow R_2-R_1$ and use continuity to prove
\eqref{ener:sliding-order}.

At the final translation the two support spheres are internally
tangent at $R_2e$. Evaluate \eqref{ener:sliding-order} at
$x=(R_2-d)e$ for sufficiently small $d>0$. It yields
\[
 W_2(R_2-d)\ge W_1(R_1-d),
\]
contrary to Lemma~\ref{ener:boundary-radius-order}.
Thus distinct radii are impossible, and equality follows.
\end{proof}

\subsection{Radial bistable convergence from uniform control at infinity}
\label{gbist:section}

The potential-energy estimate controls the tails of the solutions even when the stationary absorption profile has infinite width. It gives the convergence result under the strict bistable signs and the standing reaction hypotheses.
Throughout this subsection, assume \eqref{ener:bistable}, with
$m>1$ and $n\ge2$. Write $C_0(\R^n)$ for the continuous functions
that tend to zero at infinity, equipped with the uniform norm.
For a nonnegative bounded compactly supported radial nonincreasing
datum, let $u$ denote its solution, and put
$M=\max\{1,\|u_0\|_\infty\}$.

\begin{lemma}\label{gbist:tails}
Suppose that $u$ does not invade. Fix $S>0$, choose
$\eta\in(a,b)$, with $b$ as in \eqref{ener:potential-root}, and let
$R_\eta$ be an invasion radius from Lemma~\ref{ener:all-plateaux}.
Define
\begin{equation}\label{gbist:tail-constants}
 C_1=\mathcal E(u(S))+|B_{R_\eta}|F(1).
\end{equation}
Then $C_1\ge0$, and for every $t\ge S$,
\begin{equation}\label{gbist:energy-tail-bound}
 \frac12\|\nabla u(t)^m\|_2^2
       +\int_{|x|>R_\eta}-F(u(x,t))\,dx\le C_1.
\end{equation}
For every $\delta\in(0,\eta)$, set
\begin{equation}\label{gbist:tail-radius}
 \kappa_\delta=\min_{\delta\le s\le\eta}(-F(s))>0,
 \qquad
 R_\delta=
 \left(R_\eta^n+\frac{C_1+1}{\omega_n\kappa_\delta}\right)^{1/n},
 \qquad \omega_n=|B_1|.
\end{equation}
One has
\begin{equation}\label{gbist:uniform-tail}
 u(x,t)<\delta\quad\text{for }|x|\ge R_\delta,\ t\ge S.
\end{equation}
Moreover, with $q=u^{(m+1)/2}$,
\begin{equation}\label{gbist:total-dissipation}
 \int_S^\infty\!\int_{\R^n}|q_t|^2\,dx\,dt
       \le\frac{(m+1)^2}{4m}\,C_1.
\end{equation}
\end{lemma}

\begin{proof}
Rotational invariance, reflection comparison, and scalar comparison
give radial nonincrease and the bound $0\le u\le M$, as in the
proof of Theorem~\ref{ener:confinement}. Noninvasion and
Lemma~\ref{ener:all-plateaux} imply
\[
 u(r,t)<\eta\quad\text{for }r\ge R_\eta,\ t>0.
\]
The potential is negative on $(0,\eta]$ and satisfies $F\le F(1)$
everywhere. Therefore
\[
 \mathcal E(u(t))
 \ge \frac12\|\nabla u(t)^m\|_2^2
     +\int_{|x|>R_\eta}-F(u(x,t))\,dx
     -|B_{R_\eta}|F(1).
\]
Proposition~\ref{ener:actual-energy} bounds the left side above by
$\mathcal E(u(S))$ for $t\ge S$. This proves
\eqref{gbist:energy-tail-bound}, including $C_1\ge0$.

If $u(R_\delta,t)\ge\delta$, radial nonincrease places the values
on $R_\eta\le r\le R_\delta$ in $[\delta,\eta]$. Hence the potential
integral in \eqref{gbist:energy-tail-bound} is at least
\[
 \kappa_\delta\omega_n(R_\delta^n-R_\eta^n)=C_1+1,
\]
a contradiction. This proves \eqref{gbist:uniform-tail}.
Finally, the same lower bound for the energy and
\eqref{ener:energy-inequality} give
\[
 \frac{4m}{(m+1)^2}
 \int_S^T\!\int_{\R^n}|q_t|^2
 \le\mathcal E(u(S))-\mathcal E(u(T))\le C_1
 \quad\text{for }T>S.
\]
Monotone convergence as $T\to\infty$ proves
\eqref{gbist:total-dissipation}.
\end{proof}

\begin{lemma}\label{gbist:stationary-limits}
Under the assumptions of Lemma~\ref{gbist:tails}, every sequence
$t_j\to\infty$ has a subsequence for which
\begin{equation}\label{gbist:translate-convergence}
 u(x,t_j+s)\to U(x)
 \quad\text{uniformly on }\R^n\times[-1,1].
\end{equation}
The limit belongs to $C_0(\R^n)$ and is a bounded nonnegative radial
nonincreasing weak stationary solution. Its flux satisfies
\begin{equation}\label{gbist:limit-integrability}
 \nabla U^m\in L^2(\R^n),\qquad F(U)\in L^1(\R^n).
\end{equation}
\end{lemma}

\begin{proof}
The bound $0\le u\le M$ also bounds $f(u)$. The translation-uniform
estimate in Lemma~\ref{lem:weak:uniform-holder} gives a common
space-time modulus of continuity on each fixed cylinder after
translation by $t_j$. Arzel\`a--Ascoli and a diagonal subsequence
give local uniform convergence on $\R^n\times[-1,1]$ to a continuous
function $V(x,s)$. For every fixed $\delta>0$ sufficiently small,
\eqref{gbist:uniform-tail} holds throughout these translated
cylinders once $j$ is large. The same tail bound passes to $V$.
Local uniform convergence and these common tails give uniform
convergence on the entire cylinder. In particular, each time slice
of $V$ belongs to $C_0(\R^n)$.

For $-1\le s_1<s_2\le1$, the time-derivative estimate gives
\[
 \|q(t_j+s_2)-q(t_j+s_1)\|_{L^2(\R^n)}^2
 \le(s_2-s_1)
       \int_{t_j-1}^{t_j+1}\!\int_{\R^n}|q_t|^2
 \to0.
\]
At every finite time, $q$ has compact support, and its
$H^1_{\rm loc}$ time regularity follows from
Proposition~\ref{ener:actual-energy}. To pass to the limit in the
displayed estimate, restrict its left side to an arbitrary fixed
ball. Uniform convergence there gives
$V(x,s_2)^{(m+1)/2}=V(x,s_1)^{(m+1)/2}$ on that ball.
The nonnegative power is injective. Continuity and the arbitrariness
of the ball show that $V(x,s)=U(x)$, independently of $s$.

For $\psi\in C_c^\infty(\R^n)$, integrate the weak equation from
$t_j-1/2$ to $t_j+1/2$. Uniform convergence on the support of
$\psi$ gives
\[
 0=\int_{\R^n}\bigl(U^m\Delta\psi+f(U)\psi\bigr)\,dx.
\]
Thus $U$ is stationary. Radial symmetry, radial nonincrease,
nonnegativity, and the bound pass to the uniform limit.

By \eqref{gbist:energy-tail-bound}, the sequence $\nabla u(\cdot,t_j)^m$ is bounded in $L^2(\R^n;\R^n)$ and therefore has a weakly convergent subsequence in that space. Local uniform convergence of $u(t_j)^m$ to $U^m$ identifies the weak $L^2$ limit of $\nabla u(t_j)^m$ with $\nabla U^m$ by distributional testing.
This proves the first assertion in \eqref{gbist:limit-integrability}.
Outside $B_{R_\eta}$, the potential is nonpositive and Fatou's
lemma gives
\[
 \int_{|x|>R_\eta}-F(U)\,dx\le C_1.
\]
Inside the ball, $F(U)$ is bounded and the domain has finite volume.

\end{proof}

\begin{lemma}\label{gbist:pohozaev}
Let $U$ be a bounded nonnegative weak stationary solution with
$\nabla U^m\in L^2(\R^n)$ and $F(U)\in L^1(\R^n)$.
Then
\begin{equation}\label{gbist:stationary-energy}
 \mathcal E(U)=\frac1n
       \int_{\R^n}|\nabla U^m|^2\,dx\ge0.
\end{equation}
\end{lemma}

\begin{proof}
Put $W=U^m$, $g(z)=f(z^{1/m})$, and $G(z)=F(z^{1/m})$.
The local Poisson regularity argument in
Corollary~\ref{ener:negative-energy} gives $W\in C^2(\R^n)$.
The stationary equation implies the pointwise divergence identity
\[
 \operatorname{div}\left[
       (x\cdot\nabla W)\nabla W-\frac{x}{2}|\nabla W|^2+xG(W)
                    \right]
       =\frac{2-n}{2}|\nabla W|^2+nG(W).
\]
Choose a smooth cutoff $\chi_R$ equal to one on $B_R$, zero
outside $B_{2R}$, and satisfying
$0\le\chi_R\le1$ and $|\nabla\chi_R|\le C_2/R$, with $C_2$
independent of $R$.
Multiply the identity by $\chi_R$ and integrate. The resulting
boundary error has absolute value at most
\[
 C_3\int_{R<|x|<2R}
       \bigl(|\nabla W|^2+|G(W)|\bigr)\,dx,
\]
where one may take $C_3=3C_2$.
This tends to zero by the two integrability assumptions.
Dominated convergence on the other side gives
\[
 \frac{n-2}{2}\int_{\R^n}|\nabla W|^2\,dx
       =n\int_{\R^n}G(W)\,dx.
\]
Substitution in the energy proves \eqref{gbist:stationary-energy}.
\end{proof}

The integral
\begin{equation}\label{gbist:integral-value}
 \mathcal J=
 \int_0^{\delta_0^m}
       \frac{dz}{\sqrt{-2F(z^{1/m})}}\in(0,\infty],
 \qquad 0<\delta_0<a,
\end{equation}
has finite or infinite value independently of the choice of
$\delta_0$. It distinguishes the two possible geometries of a
nonzero decaying radial stationary limit.

\begin{theorem}\label{gbist:convergence}
Let $n\ge2$, $m>1$, and assume \eqref{ener:bistable}.
Every nonnegative bounded compactly supported radial nonincreasing
datum gives exactly one of the following alternatives:
\begin{enumerate}
 \item $u(\cdot,t)\to1$ locally uniformly on $\R^n$;
 \item $\|u(\cdot,t)\|_\infty\to0$;
 \item $u(\cdot,t)\to U$ uniformly on $\R^n$, where $U$ is one
       nonzero bounded radial nonincreasing stationary solution
       satisfying $U(r)\to0$.
\end{enumerate}
In the third alternative, $U$ has compact support if and only if
$\mathcal J<\infty$. If $\mathcal J=\infty$, then $U>0$ on
$\R^n$ and is strictly decreasing in the radius away from the
origin. In both noninvading alternatives, the conclusions of
Lemmas~\ref{gbist:tails} and \ref{gbist:stationary-limits} hold.
When $\mathcal J<\infty$, the support also remains in one fixed
ball after each positive restart.
\end{theorem}

\begin{proof}
If the solution invades, the first alternative holds. Suppose that
it does not. Lemma~\ref{gbist:stationary-limits} gives uniform
precompactness at large times and makes every subsequential limit
stationary and decaying. The zero datum gives the second alternative
directly, so assume that $u_0$ is nonzero. The mass lower bound in
Lemma~\ref{lem:weak:mass} keeps the solution nonzero at every finite
time. Radial nonincrease and positive-time continuity then give
$u(0,t)>0$.

If $\mathcal J<\infty$, Theorem~\ref{ener:radial-convergence}
already gives one stationary limit and the asserted fixed support.
It remains to consider $\mathcal J=\infty$.
By the necessity direction of
Theorem~\ref{intnec:characterization}, a nonzero radial
nonincreasing stationary limit cannot have compact support.
Nonnegativity, continuity, and radial nonincrease therefore make
it positive at every finite radius.

Suppose that the central value fails to converge. Scalar comparison
gives numbers
\[
 0\le\underline q:=\liminf_{t\to\infty}u(0,t)
 <\limsup_{t\to\infty}u(0,t)=:\overline q\le1.
\]
Choose any $q\in(\underline q,\overline q)$. Continuity in time
gives arbitrarily large times with $u(0,t)=q$.
Lemma~\ref{gbist:stationary-limits}, applied to a sequence of such
times, gives a stationary limit $U_q$ with $U_q(0)=q$.
The function $U_q$ is nonzero and positive everywhere. Its flux $W_q=U_q^m$ is a regular positive radial stationary solution.
Indeed, local Poisson regularity, followed by the positive-range
local Lipschitz regularity of $z\mapsto f(z^{1/m})$, gives the
classical equation on every finite ball.

For $t>0$, define the number of all radial intersections by
\[
 N_q(t)=\#\{r\ge0:u(r,t)^m=W_q(r)\}.
\]
Fix any compact positive time interval, with a slightly larger
one available for interior estimates. Finite propagation gives
one radius $L$ beyond the supports of $u$ throughout the larger
interval. At its boundary,
$u(L,t)^m-W_q(L)=-W_q(L)<0$, and there are no intersections
at any radius greater than $L$. Lemma~\ref{r2lit:radial-zero}
therefore makes $N_q$ finite and nonincreasing on the chosen
interval. At every time with $u(0,t)=q$, the difference has a
multiple zero at the origin, because both radial derivatives
vanish there. The same lemma gives a strict decrease across that
time.

Different time intervals count the same intersections on the
half-line: enlarging the cutoff only adds a region where $u=0$
and $W_q>0$. Overlapping compact intervals therefore give one
finite nonincreasing count on $(0,\infty)$. Its finite value at
one fixed positive time permits only finitely many later strict
decreases. This contradicts the arbitrarily late central
crossings of $q$.
Thus $u(0,t)\to q_*$ for some $q_*\in[0,1]$.

Every stationary subsequential limit has central value $q_*$.
If $q_*=0$, nonnegativity and radial nonincrease make every such
limit zero. If $q_*>0$, all limits are positive on every finite
ball. The regular radial integral equation
\eqref{eq:conv:radial-integral} gives local uniqueness at the
origin, and ordinary ODE uniqueness extends it across every
finite positive interval. Thus all subsequential limits coincide.
Uniform precompactness now proves convergence of the whole orbit
to a single decaying stationary function.

For a nonzero limit, compact support implies $\mathcal J<\infty$
by Theorem~\ref{intnec:characterization}, and
$\mathcal J<\infty$ gives compact support by the already proved
finite-width case. In the infinite-width case, positivity has
been established. Its central value lies strictly between $a$
and one: the equation at the maximum gives $f(U(0))\ge0$, and
the two endpoint values yield constant radial solutions by
positive-range uniqueness, contrary to decay.
If $W'=0$ at a positive radius, then the differentiable
nonpositive function $W'$ has $W''=0$ there. The equation gives
$f(U)=0$, hence $U=a$ at that radius; uniqueness would again
make the solution constant. Consequently $W'<0$ for every
positive radius, and the same strict decrease holds for $U$.
The three alternatives are mutually exclusive because their
limits differ.
\end{proof}

\begin{corollary}\label{gbist:negative-energy}
Under \eqref{ener:bistable}, let $u_0$ be nonnegative, bounded,
compactly supported, radial, and nonincreasing in the radius.
If $\mathcal E(u(S))<0$ at one positive time, then the solution
invades. The same conclusion holds if $u_0^m\in H^1(\R^n)$ and
$\mathcal E(u_0)<0$.
\end{corollary}

\begin{proof}
Suppose that the solution does not invade.
Lemma~\ref{gbist:stationary-limits} gives times $t_j\to\infty$
and uniform convergence to a stationary function $U$ with
\eqref{gbist:limit-integrability}. Take $t_j\ge S$.
Write $F_+=\max\{F,0\}$ and $F_-=\max\{-F,0\}$.
The level-radius estimate in the proof of Lemma~\ref{gbist:tails}
places the support of $F_+(u(t_j))$ in the fixed ball
$\overline B_{R_\eta}$. The same is true of $F_+(U)$.
Uniform convergence and boundedness on this ball give
\[
 \int_{\R^n}F_+(u(t_j))\,dx
       \to\int_{\R^n}F_+(U)\,dx.
\]
Fatou's lemma applies to $F_-$, and weak lower semicontinuity
applies to the globally bounded flux gradients. Consequently,
\[
 \mathcal E(U)
 \le\liminf_{j\to\infty}\mathcal E(u(t_j))
 \le\mathcal E(u(S))<0,
\]
where the last bound follows from
Proposition~\ref{ener:actual-energy}.
This contradicts Lemma~\ref{gbist:pohozaev}.
If the initial energy is negative and $u_0^m\in H^1$, the same
energy inequality with initial time zero makes the energy
negative at every positive time, so the negative-energy invasion argument applies.
\end{proof}

The negative-energy criterion gives an explicit invasion radius when
the prescribed height is above the positive zero $b$ of $F$.
For $\eta>b$, define
\begin{equation}\label{gbist:energy-radius-constants}
 \begin{gathered}
 \kappa=\min\{\eta,(1+b)/2\},\qquad P=-F(a)>0,\qquad
 \ell=\frac{\kappa^m}{\sqrt{2P}},\\
 \Lambda=\frac{n2^{n-1}\kappa^m\sqrt{2P}}{F(\kappa)},\qquad
 r_0=2\max\{\ell,\Lambda\},\qquad R_{\mathrm E}=r_0+\ell.
 \end{gathered}
\end{equation}
Here $b<\kappa<1$, so $F(\kappa)>0$ and all these constants are
finite and positive.

\begin{corollary}\label{gbist:energy-radius}
Assume \eqref{ener:bistable}. For every $\eta>b$, a bounded
nonnegative compactly supported datum satisfying
\[
 u_0\ge\eta\mathbf1_{B_{R_{\mathrm E}}(x_0)}
\]
gives invasion. Radial symmetry is required only for the comparison
function constructed in the proof.
\end{corollary}

\begin{proof}
It suffices to work with $x_0=0$.
Define a compact radial flux and its density by
\[
 W_0(r)=
 \begin{cases}
  \kappa^m,&0\le r\le r_0,\\
  \kappa^m\bigl(1-(r-r_0)/\ell\bigr),
       &r_0<r<r_0+\ell,\\
  0,&r\ge r_0+\ell,
 \end{cases}
 \qquad v_0=W_0^{1/m}.
\]
Then $W_0\in H^1(\R^n)$, $v_0$ is continuous and radial
nonincreasing, and
$0\le v_0\le\eta\mathbf1_{B_{R_{\mathrm E}}}$.
The contribution of $B_{r_0}$ to $\mathcal E(v_0)$ is
$-|B_{r_0}|F(\kappa)$.
On $B_{r_0+\ell}\setminus\overline B_{r_0}$,
\[
 \frac12|\nabla W_0|^2
       =\frac{\kappa^{2m}}{2\ell^2}=P,
 \qquad -F(v_0)\le P,
\]
because $F$ attains its minimum on $[0,\kappa]$ at $a$.
Since $r_0\ge\ell$, the mean value theorem gives
\[
 (r_0+\ell)^n-r_0^n
       \le n2^{n-1}\ell r_0^{n-1}.
\]
Consequently,
\begin{align*}
 \mathcal E(v_0)
 &\le-\omega_nF(\kappa)r_0^n
       +2P\omega_n n2^{n-1}\ell r_0^{n-1}\\
 &=\omega_nF(\kappa)r_0^{n-1}(-r_0+\Lambda)
 \le-\frac12\omega_nF(\kappa)r_0^n<0.
\end{align*}

For completeness, the initial energy is the limit of the
positive-time energies for this datum. Let $v$ be its solution.
Finite propagation gives one common compact support on $[0,1]$.
The $L^1$ initial trace, boundedness, and continuity of $F$ give
convergence of the potential integrals and strong $L^2$ convergence
$v(t)^m\to W_0$ as $t\downarrow0$.
Proposition~\ref{ener:actual-energy}, with initial time zero,
bounds the flux gradients and gives
$\mathcal E(v(t))\le\mathcal E(v_0)$.
Weak compactness of the gradients and lower semicontinuity then
give
$\mathcal E(v_0)\le\liminf_{t\downarrow0}\mathcal E(v(t))$.
Thus $\mathcal E(v(t))\to\mathcal E(v_0)$.
The corners of the tapered flux are covered by the strong
$H^1$ flux approximation in that proposition.

Corollary~\ref{gbist:negative-energy} makes $v$ invade.
Comparison gives $u\ge v$, while scalar comparison yields
$\limsup_{t\to\infty}\|u(t)\|_\infty\le1$.
Hence $u$ also converges locally uniformly to one.
Translation proves the statement for every $x_0$.
\end{proof}

\section{Critical thresholds for ordered initial functions}\label{sec:thresholds}
\subsection{Parameter sets for vanishing and invasion}

Let $I\subset\R$ be an interval, and let
$\sigma\mapsto u_{0,\sigma}$ be a pointwise nondecreasing family of
nonnegative compactly supported data. Assume that on each compact
subinterval of $I$ these data have a common bound and a common compact
support, and that the map is continuous into $L^1(\R^n)$.
Write $u_\sigma$ for the corresponding solution. Suppose that
$f(0)=f(1)=0$, $f(s)<0$ for $s>1$, and, for some $\theta\in(0,1)$,
\begin{equation}\label{eq:conv:low-reaction}
 f(s)\le0\quad\text{for }0\le s\le\theta.
\end{equation}
Define the parameter sets outside the statements below by
\begin{align}
 \mathcal V&=\{\sigma\in I:
       \|u_\sigma(\cdot,t)\|_\infty\to0\},
       \label{eq:conv:V}\\
 \mathcal P&=\{\sigma\in I:
       u_\sigma(\cdot,t)\to1
                  \text{ locally uniformly in }\R^n\}.
       \label{eq:conv:P}
\end{align}

\begin{lemma}\label{lem:conv:vanishing-parameter}
The set $\mathcal V$ is relatively open in $I$ and is downward closed:
if $\sigma_1<\sigma_2$ and $\sigma_2\in\mathcal V$, then
$\sigma_1\in\mathcal V$.
\end{lemma}

\begin{proof}
The downward property follows directly from comparison.
If $\sigma\in\mathcal V$, choose $T>0$ so that
$\|u_\sigma(\cdot,T)\|_\infty<\theta/2$.
Lemma~\ref{lem:weak:positive-time-continuity} and the hypotheses on the
family give $\|u_{\widetilde\sigma}(\cdot,T)\|_\infty<\theta$
for all $\widetilde\sigma$ in a neighbourhood of $\sigma$ within $I$.
Finite propagation makes each function at this time compactly supported.
Corollary~\ref{cor:bar:below-ignition} therefore gives uniform decay to zero for each such parameter, proving relative openness.
\end{proof}

For the corresponding statement about $\mathcal P$, the precise
comparison input is the following finite-ball condition: there are
$\eta\in(0,1)$ and $R_1>0$ such that the solution with datum
$\eta\mathbf1_{B_{R_1}}$ converges locally uniformly to one.
Here $\mathbf1_E$ denotes the indicator of a measurable set $E$.
Theorem~\ref{finite:invasion} proves the required invasion property under \eqref{finite:reaction}, for every $\eta\in(a,1)$ with positive
weighted partial integral. See also G\'arriz
\cite[Theorem 1.1]{Garriz2020}.

\begin{lemma}\label{lem:conv:spreading-parameter}
Assume the finite-ball condition just stated. Then $\mathcal P$ is
relatively open in $I$ and is upward closed. Moreover, a solution
belongs to $\mathcal P$ whenever it dominates
$\eta\mathbf1_{B_{R_1}(x_0)}$ at some positive time, for some
$x_0\in\R^n$.
\end{lemma}

\begin{proof}
The finite-ball condition, translation invariance, and comparison give
the lower limit one for every solution that dominates the prescribed
datum. A spatially constant solution of $a'=f(a)$, starting above
both one and the solution's initial maximum, decreases to one.
It gives the upper limit one. This proves the last assertion.

If $\sigma\in\mathcal P$, local convergence gives a time $T$ such
that $u_\sigma(x,T)>(1+\eta)/2$ on
$\overline B_{R_1}$. Positive-time continuous dependence preserves
the lower bound $\eta$ for all nearby parameters. The finite-ball invasion criterion then puts the nearby parameters in $\mathcal P$, proving that $\mathcal P$ is open. If $\widetilde\sigma>\sigma$, ordered data
and comparison give the same lower bound for
$u_{\widetilde\sigma}$; the scalar upper bound again gives convergence
to one. Thus $\mathcal P$ is upward closed.
\end{proof}

\begin{proposition}\label{prop:conv:parameter-intervals}
Assume that $\mathcal V$ and $\mathcal P$ are nonempty and that the
finite-ball condition holds. There exist numbers
$\sigma_-\le\sigma_+$ in the extended real line such that
\begin{equation}\label{eq:conv:parameter-intervals}
 \mathcal V=I\cap(-\infty,\sigma_-),\qquad
 \mathcal P=I\cap(\sigma_+,\infty).
\end{equation}
Every parameter in
$I\cap[\sigma_-,\sigma_+]$ has a solution with
\begin{equation}\label{eq:conv:middle-properties}
 \limsup_{t\to\infty}\|u_\sigma(\cdot,t)\|_\infty>0,
 \qquad
 \limsup_{t\to\infty}\sup_{|x|\le R_2}
       |u_\sigma(x,t)-1|>0
\end{equation}
for at least one finite radius $R_2>0$ depending on $\sigma$.
\end{proposition}

\begin{proof}
Let $\sigma_-=\sup\mathcal V$ and
$\sigma_+=\inf\mathcal P$. The downward and upward properties,
together with relative openness, give
\eqref{eq:conv:parameter-intervals}. A parameter cannot lie in both
sets because their two convergence conclusions give different limits
at the origin. The order properties consequently imply
$\sigma_-\le\sigma_+$. For a parameter between these endpoints,
the first inequality in \eqref{eq:conv:middle-properties} is the exact
negation of convergence to zero in the uniform norm, whose values are
nonnegative. The second follows from the definition of local uniform
convergence to one: failure on all compact balls would mean membership
in $\mathcal P$. This proves both quantitative statements.
\end{proof}

\subsection{Uniqueness of a transition parameter under stationary convergence}

We now add a condition on the ordered family that can be checked at
the initial time. In addition to the assumptions preceding
\eqref{eq:conv:V}, suppose that for every $\sigma_1<\sigma_2$ in
$I$ there is $\delta>0$ such that
\begin{equation}\label{eq:conv:translated-data-order}
 u_{0,\sigma_1}(x-y)\le u_{0,\sigma_2}(x)
 \quad\text{for all }x\in\R^n\text{ and }|y|\le\delta.
\end{equation}
The radius $\delta$ may depend on the two parameters.

\begin{lemma}\label{lem:conv:ordered-family-example}
Let $\phi\in C(\R^n)$ be radial, nonincreasing in $|x|$, positive
in $B_1$, and zero outside $B_1$. For $\sigma>0$, define
\begin{equation}\label{eq:conv:amplitude-radius-family}
 u_{0,\sigma}(x)=\sigma\phi(x/\sigma).
\end{equation}
This family is ordered, continuous into $L^1$, and satisfies
\eqref{eq:conv:translated-data-order}.
\end{lemma}

\begin{proof}
For $\sigma_1<\sigma_2$, radial monotonicity gives
$\phi(x/\sigma_1)\le\phi(x/\sigma_2)$, proving the order.
Continuity into $L^1$ follows by dominated convergence on a common
support ball when $\sigma$ varies in a compact positive interval.
Choose $r$ with $\sigma_1<r<\sigma_2$.
On $\overline B_{\sigma_1}$ the difference
$u_{0,\sigma_2}-u_{0,\sigma_1}$ is strictly positive, including
at the boundary, and has a positive minimum. On the compact annulus $\sigma_1\le|x|\le r$, $u_{0,\sigma_2}>0$ and $u_{0,\sigma_1}=0$. Thus the difference has a positive minimum on
$\overline B_r$.
Uniform continuity of $u_{0,\sigma_1}$ preserves the inequality
there for every sufficiently small translation $y$.
Taking $|y|<r-\sigma_1$ also places the translated support inside
$B_r$. Outside that ball the translated first function vanishes, so \eqref{eq:conv:translated-data-order} holds globally.
\end{proof}

\subsection{Radial bistable convergence and a unique critical radius}
\label{ener:convergence-section}

We combine confinement with the radial intersection lemma to identify
one stationary limit. Uniqueness at a prescribed radius suffices to compare the stationary profiles; the stationary equation at the origin then determines the entire profile.

\begin{theorem}\label{ener:radial-convergence}
Let $n\ge2$, $m>1$, and assume \eqref{ener:bistable} and
\eqref{ener:absorption}. Let $u_0$ be nonnegative, bounded, compactly
supported, radial, and nonincreasing in the radius. Exactly one of the
following alternatives holds:
\begin{enumerate}
 \item $u(\cdot,t)\to1$ locally uniformly in $\R^n$;
 \item $\|u(\cdot,t)\|_\infty\to0$;
 \item $u(\cdot,t)\to U$ uniformly on $\R^n$, where $U$ is one
       nonzero compact radial nonincreasing stationary solution.
\end{enumerate}
The last two alternatives have support contained in one fixed ball
after any positive restart. Bounded measurable initial data are
included.
\end{theorem}

\begin{proof}
Suppose that the first alternative fails. Then
Theorem~\ref{ener:confinement} gives a fixed support bound after a
positive restart. The orbit is therefore precompact in the uniform
norm, and every subsequential limit is stationary, by
Lemma~\ref{lem:conv:stationary-limit}.
Radial nonincrease is preserved by reflection comparison and passes
to each limit.

The zero datum gives the second alternative directly, so suppose
$u_0$ is nonzero. Its solution remains nonzero: on its bounded range
$f(s)\ge-C_1s$ for some $C_1$, and the mass identity gives
$\int u(t)\ge e^{-C_1t}\int u_0>0$.
Positive-time continuity and radial nonincrease imply that its
positive set is a ball $B_{\rho(t)}$, with $0<\rho(t)<\infty$.
Proposition~\ref{prop:bar:persistence} makes $\rho(t)$ nondecreasing.
The confinement bound then gives
\begin{equation}\label{ener:limiting-radius}
 \rho(t)\to\rho_\infty\in(0,\infty).
\end{equation}
Every stationary limit has support radius at most $\rho_\infty$.

We show that the central value has a limit. Suppose, to the contrary,
that
\[
 \underline q=\liminf_{t\to\infty}u(0,t)
 <\limsup_{t\to\infty}u(0,t)=\overline q.
\]
Scalar comparison gives $0\le\underline q<\overline q\le1$.
For every $q\in(\underline q,\overline q)$ there are arbitrarily
large times with $u(0,t)=q$, by continuity in time.
Uniform precompactness along such times gives a compact radial
stationary limit $U_q$ with central value $q$.
Since $U_q(0)=q>0$, $U_q$ is nonzero. Lemma~\ref{lem:conv:central-injectivity} determines $U_q$ uniquely from $q$.
Thus distinct choices of $q$ give distinct profiles.
By Lemma~\ref{ener:radius-uniqueness}, at most one of these profiles
has support radius $\rho_\infty$.
Choose one of the other values, and write $R_q<\rho_\infty$ for
the support radius of its profile.

Choose $T_q>0$ so that $\rho(t)>R_q$ for $t>T_q$.
Then $u(R_q,t)>0$ for all such times.
Let $W_q=U_q^m$, and consider the number of intersections
\[
 N_q(t)=\#\{r\in[0,R_q]:u(r,t)^m=W_q(r)\}.
\]
On any compact time interval $J\Subset(T_q,\infty)$,
the value $u(R_q,t)$ has a positive minimum.
Continuity and $W_q(R_q)=0$ therefore give an $L<R_q$ such that
\[
 u(r,t)^m-W_q(r)>0
       \quad\text{for }L\le r\le R_q,\ t\in J.
\]
The radius can be chosen with a slightly larger time interval
available for interior estimates.
Both functions are positive on the remaining closed ball
$\overline B_L$, and their boundary difference never vanishes there.
Lemma~\ref{r2lit:radial-zero} shows that $N_q(t)$ is finite and
nonincreasing on $J$. At every time when $u(0,t)=q$, the difference
has a multiple zero at the origin, since both radial derivatives
vanish there. Its intersection number strictly decreases across
that time.

Overlapping compact intervals give the same finite integer count
on $(T_q,\infty)$: the collars contain no intersections, so decreasing
the cutoff radius changes none of the numbers being counted.
Consequently there can be only finitely many late times with
$u(0,t)=q$. This contradicts the choice of $q$ between the lower and
upper central limits.
The central value therefore converges to one number $q_*$.

Every stationary subsequential limit has that same central value.
Positive-range radial ODE uniqueness and radial nonincrease identify
all such limits, as in Lemma~\ref{lem:conv:central-injectivity}.
The uniform precompactness then gives convergence of the whole orbit
to one compactly supported stationary function $U$.
If $q_*=0$, radial nonincrease makes $U=0$; otherwise $U$ is nonzero. Thus the solution either vanishes uniformly or converges uniformly to a nonzero compactly supported stationary function.
Their mutual exclusion, and their exclusion of invasion, follow
from their distinct limits.
\end{proof}

\begin{theorem}\label{ener:sharp-family}
Assume the hypotheses on $n,m,f$ in
Theorem~\ref{ener:radial-convergence}. Let $I$ be an interval, and
let $\sigma\mapsto u_{0,\sigma}$ be an ordered $L^1$-continuous
family of bounded nonnegative compactly supported radial
nonincreasing data. Assume common bounds and common compact supports
on compact parameter intervals, and assume the translated order
\eqref{eq:conv:translated-data-order}.
If the vanishing and invading parameter sets $\mathcal V$ and
$\mathcal P$ are nonempty, then there is exactly one
$\sigma_*\in I$ such that
\begin{equation}\label{ener:sharp-parameter}
 \mathcal V=I\cap(-\infty,\sigma_*),\qquad
 \mathcal P=I\cap(\sigma_*,\infty).
\end{equation}
At $\sigma_*$ the solution converges uniformly to one nonzero compact
radial nonincreasing stationary solution.
\end{theorem}

\begin{proof}
Lemma~\ref{ener:all-plateaux} gives invasion for an initial function that is constant on a sufficiently large ball and vanishes outside it. Proposition~\ref{prop:conv:parameter-intervals} gives
endpoints $\sigma_-\le\sigma_+$.
Every parameter between them has a solution which neither vanishes
nor invades. Theorem~\ref{ener:radial-convergence} therefore gives
uniform convergence to a nonzero compactly supported radial stationary function.

Suppose $\sigma_-<\sigma_+$, and choose
$\sigma_-<\sigma_1<\sigma_2<\sigma_+$.
Order and convergence give $U_{\sigma_1}\le U_{\sigma_2}$.
Theorem~\ref{ener:ordered-radial} makes these two stationary
functions equal to one function $U$.
The translated order of the initial data passes through comparison
and the uniform limits, giving
\[
 U(x-y)\le U(x)\quad\text{for }x\in\R^n,\ |y|\le\delta
\]
for some $\delta>0$.
Fix one nonzero vector with $|y|\le\delta$.
Replacing $x$ successively by $x+y,x+2y,\ldots$ gives
$U(x)\le U(x+ky)$ for every positive integer $k$.
For fixed $x$ and $y\ne0$, compact support gives $U(x+ky)=0$ for all sufficiently large $k$. Hence $U(x)=0$ for every $x$, contrary to $U\not\equiv0$.
Thus $\sigma_-=\sigma_+=\sigma_*$.

Nonemptiness and relative openness of the two parameter sets place
this common endpoint inside $I$ and exclude it from either open set.
The stationary alternative of
Theorem~\ref{ener:radial-convergence} applies there and gives the
asserted uniform limit.
\end{proof}

Fix $\eta>a$, and let $u_R$ be the solution with initial value
\begin{equation}\label{ener:ball-family}
 u_R(x,0)=\eta\mathbf1_{B_R}(x)\quad\text{for }R>0.
\end{equation}
Define
\begin{equation}\label{ener:radius-characterization}
 R_*(\eta)=\sup\{R>0:\|u_R(\cdot,t)\|_\infty\to0\}.
\end{equation}
For explicit bounds, choose $K>0$ with $f(s)\le Ks$ for every
$s\ge0$, and put
\begin{equation}\label{ener:radius-lower-constants}
 \begin{gathered}
 D=n(m-1)+2,\qquad \alpha=\frac nD,\qquad
 k=\frac{m-1}{2mD},\qquad H=2^{1/(m-1)}\eta,\\
 \tau_1=\frac{e^{(m-1)K}-1}{(m-1)K},\qquad
 \chi=\left(\frac{a}{2e^KH}\right)^{1/\alpha},\\
 R_{\mathrm v}
   =\left(\frac{\eta^{m-1}\tau_1}{k}
                       \frac{\chi}{1-\chi}\right)^{1/2}.
 \end{gathered}
\end{equation}
The upper linear bound follows from local Lipschitz continuity on
$[0,1]$ and negativity above one; also $0<\chi<1$.
Let $\bar\eta=\min\{\eta,(1+a)/2\}$, and choose
$R_{\bar\eta}$ by the explicit procedure in
Lemma~\ref{ener:all-plateaux}.

\begin{theorem}\label{ener:sharp-radius}
Let $n\ge2$, $m>1$, and assume \eqref{ener:bistable} and
\eqref{ener:absorption}. For every fixed $\eta>a$, the number
$R_*(\eta)$ in \eqref{ener:radius-characterization} is the unique
critical radius. It satisfies
\begin{equation}\label{ener:radius-bounds}
 0<R_{\mathrm v}<R_*(\eta)<R_{\bar\eta}<\infty.
\end{equation}
The solutions in \eqref{ener:ball-family} satisfy
\begin{align}
 \|u_R(\cdot,t)\|_\infty&\to0
       &&\text{if }R<R_*(\eta),\label{ener:radius-vanishing}\\
 u_R(\cdot,t)&\to1
       \quad\text{locally uniformly}
       &&\text{if }R>R_*(\eta).\label{ener:radius-invasion}
\end{align}
At $R=R_*(\eta)$, the solution converges uniformly to one nonzero
compact radial nonincreasing stationary solution. Moreover,
\[
 R_*(\eta)=\inf\{R>0:u_R(\cdot,t)\to1
                   \text{ locally uniformly}\}.
\]
For $0<\eta\le a$, the datum
$\eta\mathbf1_{B_R}$ gives uniform vanishing for every finite $R$.
\end{theorem}

\begin{proof}
The family is ordered and continuous in $L^1$ because
\[
 \|\eta\mathbf1_{B_R}-\eta\mathbf1_{B_S}\|_1
       =\eta\omega_n|R^n-S^n|.
\]
It has common bounds and supports on compact radius intervals.
If $R_1<R_2$ and $|y|\le R_2-R_1$, then
$B_{R_1}(y)\subset B_{R_2}$, which is exactly the translated order.

We verify nonemptiness of the two parameter sets and the claimed
bounds quantitatively.
For $R>0$, set
\[
 s_0=kR^2\eta^{1-m},\qquad
 C_2=H^{m-1}s_0^{\alpha(m-1)}.
\]
The Barenblatt profile \eqref{eq:bar:profile} with this parameter
$C_2$ has maximum $H$ and support radius $\sqrt2R$ at time $s_0$.
Its value at radius $R$ is exactly $\eta$.
It therefore dominates $\eta\mathbf1_{B_R}$ at that time.
Lemma~\ref{lem:bar:linear-reaction} gives the supersolution
\[
 v(x,t)=e^{Kt}B_{C_2}\!\left(
       x,s_0+\frac{e^{(m-1)Kt}-1}{(m-1)K}\right).
\]
Since $f(s)\le Ks$ globally, comparison gives $u_R\le v$.
At time one,
\[
 \|u_R(1)\|_\infty
 \le e^KH\left(\frac{s_0}{s_0+\tau_1}\right)^\alpha.
\]
For $R\le R_{\mathrm v}$, the definition
\eqref{ener:radius-lower-constants} makes the right side at most
$a/2$. Corollary~\ref{cor:bar:below-ignition}, with low-reaction
level $a$, then gives uniform vanishing.
Thus $R_{\mathrm v}$ belongs to the vanishing set.

On the other hand, $\bar\eta\in(a,1)$ and
$\eta\mathbf1_{B_R}\ge\bar\eta\mathbf1_{B_{R_{\bar\eta}}}$
whenever $R\ge R_{\bar\eta}$.
Lemma~\ref{ener:all-plateaux} gives invasion for all such radii,
including $R=R_{\bar\eta}$.
Theorem~\ref{ener:sharp-family} now proves the unique threshold and
its stationary behaviour. Relative openness of the two parameter
sets makes both comparisons with the explicitly certified radii
strict, proving \eqref{ener:radius-bounds}.

Finally, if $\eta\le a$, the solution remains below $a$ and is
bounded above by the pure porous-medium solution with the same
bounded compactly supported datum. Its uniform decay, or directly
Corollary~\ref{cor:bar:below-ignition}, proves vanishing for every
finite $R$.
\end{proof}

\subsection{Strictly ordered bistable families}
\label{spec:section}

Under the bistable sign and area assumptions \eqref{ener:bistable} and the finite-integral condition \eqref{ener:absorption}, every radial nonincreasing solution that neither vanishes nor invades converges to a compactly supported stationary function. We now assume additionally that
\begin{equation}\label{spec:reaction-regularity}
 f\in C^1((0,\infty)).
\end{equation}
We use an interior eigenfunction to rule out convergence of two strictly ordered solutions to the same stationary function. In this way we prove uniqueness of the critical amplitude.

For a nonzero compact radial nonincreasing stationary function $U$, let
$R$ be its support radius and put
\begin{equation}\label{spec:stationary-notation}
 W=U^m,\qquad g(z)=f(z^{1/m}),\qquad
 \mathfrak a(z)=mz^{(m-1)/m}\quad\text{for }z>0.
\end{equation}
For $0<L<R$ and $\zeta\in H^1_0(B_L)$, define
\begin{equation}\label{spec:quadratic-form}
 Q_L(\zeta)=\int_{B_L}
       \bigl(|\nabla\zeta|^2-g'(W)\zeta^2\bigr)\,dx.
\end{equation}
The potential $g'(W)$ is bounded and continuous on
$\overline B_L$, by \eqref{spec:reaction-regularity} and $W>0$ there.

\begin{lemma}\label{spec:positive-eigenvalue}
Let $n\ge2$. For every $U$ as above, there are $L\in(0,R)$,
$\lambda>0$, and a function $\varphi\in H^1_0(B_L)\cap C^1(\overline B_L)$,
positive in $B_L$, such that
\begin{equation}\label{spec:eigenfunction}
 \Delta\varphi+g'(W)\varphi=\lambda\varphi
       \quad\text{in }B_L,\qquad
 \varphi=0\quad\text{on }\partial B_L,
 \qquad \|\varphi\|_\infty=1.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{ener:stationary-properties}, the function
$\psi(r)=-W'(r)$ is positive on $(0,R)$ and vanishes at both
endpoints. Differentiating $W''+(n-1)W'/r+g(W)=0$ on $(0,R)$
gives
\begin{equation}\label{spec:derivative-equation}
 \psi''+\frac{n-1}{r}\psi'+g'(W)\psi
       =\frac{n-1}{r^2}\psi.
\end{equation}
The $C^2$ regularity of $W$, together with its zero endpoint
derivatives, gives
\begin{equation}\label{spec:endpoint-bounds}
 \psi(r)=O(r)\quad\text{as }r\downarrow0,\qquad
 \psi(r)=O(R-r)\quad\text{as }r\uparrow R.
\end{equation}
Choose smooth radial functions $\chi_\varepsilon$ that equal one
for $2\varepsilon\le r\le R-2\varepsilon$, vanish for
$r\le\varepsilon$ and $r\ge R-\varepsilon$, and satisfy
$|\chi_\varepsilon'|\le C_1/\varepsilon$, with $C_1$ independent
of $\varepsilon$. Multiplying \eqref{spec:derivative-equation} by
$\chi_\varepsilon^2\psi$ and integrating by parts yields
\begin{equation}\label{spec:cutoff-identity}
 \int_{B_R}\bigl(|\nabla(\chi_\varepsilon\psi)|^2
       -g'(W)(\chi_\varepsilon\psi)^2\bigr)\,dx
 =\int_{B_R}\psi^2|\nabla\chi_\varepsilon|^2\,dx
  -(n-1)\int_{B_R}
           \frac{\chi_\varepsilon^2\psi^2}{|x|^2}\,dx.
\end{equation}
All integrands in the quadratic-form calculation are supported strictly inside
$\{0<|x|<R\}$, where the coefficients are classical.

By \eqref{spec:endpoint-bounds}, the first integral on the right
of \eqref{spec:cutoff-identity} is bounded by
$C_2(\varepsilon^n+\varepsilon)$ and tends to zero.
The second integral tends to a finite strictly positive number.
Indeed, its integrand is bounded near the origin and integrable
near the outer boundary, while $\psi>0$ on $(0,R)$.
Since $n\ge2$, the right side of \eqref{spec:cutoff-identity}
is negative for all sufficiently small $\varepsilon$.
Fix such an $\varepsilon$ and choose $L<R$ containing the support
of $\chi_\varepsilon\psi$. Then $Q_L$ takes a negative value.

The minimum of $Q_L(\zeta)$ under $\|\zeta\|_{L^2(B_L)}=1$
is attained: the bounded potential gives a bound in $H^1_0(B_L)$,
and the compact embedding into $L^2$ gives the limit of the
constraint and potential term. Replacing a minimiser by its absolute
value preserves the quotient. Its Euler equation is
\[
 -\Delta\varphi-g'(W)\varphi=\mu\varphi,
 \qquad \mu<0.
\]
Elliptic regularity gives $\varphi\in W^{2,p}(B_L)$ for every
finite $p$, and the strong maximum principle gives strict positivity
in the ball. Taking $\lambda=-\mu>0$ and normalizing its maximum
proves \eqref{spec:eigenfunction}. The equation holds almost everywhere and in distributions;
its distributional Laplacian is the continuous function
$(\lambda-g'(W))\varphi$.
\end{proof}

\begin{lemma}\label{spec:strict-order}
Let $u_1,u_2$ be solutions from nonzero bounded compactly supported
radial nonincreasing data satisfying
$u_{0,1}\le u_{0,2}$ almost everywhere and
$\|u_{0,2}-u_{0,1}\|_1>0$. Suppose that both solutions converge
locally uniformly to the same positive function on a ball
$\overline B_L$. Then, for every sufficiently large $T$,
\begin{equation}\label{spec:core-strictness}
 \min_{\overline B_L}
       \bigl(u_2(x,T)^m-u_1(x,T)^m\bigr)>0.
\end{equation}
\end{lemma}

\begin{proof}
Comparison gives $u_2\ge u_1$. The common scalar bound places both
solutions in $[0,M]$ for some finite $M$. Let $C_3$ be a Lipschitz
constant of $f$ on that interval. Integrating the difference of the
weak equations, using finite propagation, gives
\[
 \frac{d}{dt}\int_{\R^n}(u_2-u_1)\,dx
 =\int_{\R^n}\bigl(f(u_2)-f(u_1)\bigr)\,dx
 \ge-C_3\int_{\R^n}(u_2-u_1)\,dx.
\]
Gronwall's inequality shows that the integral is strictly positive
at every finite time.

At positive times, radial nonincrease makes the two positive sets
nested balls, with radii $b_1(t)\le b_2(t)$.
There is a point of strict inequality inside $B_{b_1(t)}$.
Indeed, a point of strict inequality already in this ball suffices.
If all such points lay outside it, then $b_2(t)>b_1(t)$;
positivity and continuity of $u_2$ at the smaller boundary would
also give strict inequality just inside that boundary.

Choose a time $T_1$ so large that $\overline B_L$ lies strictly
inside $B_{b_1(T_1)}$. A slightly larger closed ball containing
both $\overline B_L$ and a point of strict inequality lies inside
$B_{b_1(T_1)}$. Persistence of positivity gives a positive lower
bound for $u_1$ on that closed ball throughout each compact later
time interval. The difference of the fluxes there satisfies a
uniformly parabolic linear equation with bounded coefficients,
as in \eqref{spec:difference-equation} below.
The strong maximum principle gives strict inequality at every
interior point for all times greater than $T_1$.
Continuity and compactness on $\overline B_L$ then give
\eqref{spec:core-strictness}.
\end{proof}

\begin{lemma}\label{spec:separation}
Let $n\ge2$, and let $u_1,u_2$ satisfy the data hypotheses of
Lemma~\ref{spec:strict-order}. They cannot both converge locally
uniformly to the same nonzero compact radial nonincreasing stationary
solution $U$.
\end{lemma}

\begin{proof}
Suppose both limits equal $U$, and choose $L,\lambda,\varphi$
from Lemma~\ref{spec:positive-eigenvalue}.
On a slightly larger ball still contained in $\{U>0\}$, both
solutions are bounded away from zero at all sufficiently large
times. Interior parabolic estimates and convergence to $U$ give
\begin{equation}\label{spec:positive-core-convergence}
 Y_i(\cdot,t):=u_i(\cdot,t)^m\to W
        \quad\text{in }C^2(\overline B_L),\qquad i=1,2.
\end{equation}
To justify convergence of the derivatives, translate any sequence
of times to a fixed positive cylinder. The uniformly parabolic
Schauder bounds give a convergent subsequence in $C^{2,1}$ on a
smaller cylinder, and its function limit is the stationary $W$.
Thus every such subsequence has the same derivative limits.

Set $D=Y_2-Y_1$. In view of
$\partial_tY_i=\mathfrak a(Y_i)(\Delta Y_i+g(Y_i))$, subtraction gives
\begin{equation}\label{spec:difference-equation}
 D_t=\mathfrak a(Y_2)\Delta D+c(x,t)D,
\end{equation}
where
\begin{equation}\label{spec:difference-coefficient}
 c=\frac{\mathfrak a(Y_2)-\mathfrak a(Y_1)}{Y_2-Y_1}
             \bigl(\Delta Y_1+g(Y_1)\bigr)
       +\mathfrak a(Y_2)\frac{g(Y_2)-g(Y_1)}{Y_2-Y_1}.
\end{equation}
At equality, the quotients have their continuous derivative values.
By \eqref{spec:positive-core-convergence},
\eqref{spec:reaction-regularity}, and the stationary equation,
\begin{equation}\label{spec:coefficient-limits}
 \mathfrak a(Y_2)\to \mathfrak a(W),\qquad
 c(\cdot,t)\to \mathfrak a(W)g'(W)
        \quad\text{uniformly on }\overline B_L.
\end{equation}
Let $C_4=\min_{\overline B_L}\mathfrak a(W)>0$ and
$\gamma=C_4\lambda/2>0$.
Using \eqref{spec:eigenfunction} in
\eqref{spec:coefficient-limits}, we find a time $T$ such that
\begin{equation}\label{spec:eigenfunction-growth}
 \mathfrak a(Y_2)\Delta\varphi+c\varphi\ge\gamma\varphi
       \quad\text{in }B_L\text{ for }t\ge T.
\end{equation}
The eigenfunction inequality holds uniformly up to the boundary because
$\Delta\varphi=(\lambda-g'(W))\varphi$; all errors therefore
have a bounded coefficient times $\varphi$.

Increase $T$ if necessary so that
Lemma~\ref{spec:strict-order} gives $D(x,T)>0$ on
$\overline B_L$. Choose $\varepsilon>0$ with
$D(x,T)\ge\varepsilon\varphi(x)$ there.
By \eqref{spec:eigenfunction-growth}, the function
$\varepsilon e^{\gamma(t-T)}\varphi(x)$ is a subsolution of
\eqref{spec:difference-equation}. It has zero boundary values,
whereas $D\ge0$ on the boundary. The parabolic comparison principle
therefore gives
\[
 D(x,t)\ge\varepsilon e^{\gamma(t-T)}\varphi(x)
       \quad\text{for }x\in B_L,\ t\ge T.
\]
At any interior point the right side grows without bound. This
contradicts the common boundedness of $u_1$ and $u_2$.
\end{proof}

Let $\{u_{0,\sigma}\}_{\sigma>0}$ be a family of nonzero bounded
compactly supported radial nonincreasing functions. Assume that
\begin{equation}\label{spec:family}
 \begin{gathered}
 \sigma\longmapsto u_{0,\sigma}
       \text{ is continuous into }L^1(\R^n),\qquad
 \lim_{\sigma\downarrow0}\|u_{0,\sigma}\|_\infty=0,\\
 u_{0,\sigma_1}\le u_{0,\sigma_2}\text{ almost everywhere},\qquad
 \|u_{0,\sigma_2}-u_{0,\sigma_1}\|_1>0
       \quad\text{for }0<\sigma_1<\sigma_2.
 \end{gathered}
\end{equation}
By the ordering in \eqref{spec:family}, the data on each compact
parameter interval share the bound and support of its largest member.
Define $\mathcal V$ and $\mathcal P$ by
\eqref{eq:conv:V}--\eqref{eq:conv:P}, with $I=(0,\infty)$, and put
\begin{equation}\label{spec:threshold-definition}
 \sigma_* =\sup\mathcal V\in[0,\infty].
\end{equation}

\begin{theorem}\label{spec:sharp-threshold}
Assume \eqref{ener:bistable}, \eqref{ener:absorption},
\eqref{spec:reaction-regularity}, and \eqref{spec:family}, with
$n\ge2$. Then $\sigma_*\in(0,\infty]$ and
\begin{equation}\label{spec:threshold-alternatives}
 \begin{aligned}
 \|u_\sigma(\cdot,t)\|_\infty&\to0
       &&\text{for }0<\sigma<\sigma_*,\\
 u_\sigma(\cdot,t)&\to1
       &&\text{locally uniformly for }\sigma>\sigma_*.
 \end{aligned}
\end{equation}
If $\sigma_*<\infty$, there is a nonzero compact radial
nonincreasing stationary solution $U_*$ such that
\begin{equation}\label{spec:critical-convergence}
 \|u_{\sigma_*}(\cdot,t)-U_*\|_\infty\to0.
\end{equation}
If $\sigma_*=\infty$, every solution with finite parameter vanishes.
\end{theorem}

\begin{proof}
The small-parameter condition in \eqref{spec:family} and
Corollary~\ref{cor:bar:below-ignition}, with $\theta=a$, show that
$\mathcal V$ contains an initial positive interval. It is open and
downward closed by Lemma~\ref{lem:conv:vanishing-parameter}.
Hence $\sigma_*>0$. If $\sigma_*<\infty$, then $\mathcal V=(0,\sigma_*)$; if $\sigma_*=\infty$, then $\mathcal V=(0,\infty)$.

Suppose $\sigma_*<\infty$. Openness excludes $\sigma_*$ from
$\mathcal V$. Lemmas~\ref{ener:all-plateaux} and
\ref{lem:conv:spreading-parameter} make $\mathcal P$ open.
If $\sigma_*$ belonged to $\mathcal P$, openness would put
smaller nearby parameters in both sets. Thus its solution neither
vanishes nor invades. Theorem~\ref{ener:radial-convergence} gives
\eqref{spec:critical-convergence}.

Let $\sigma>\sigma_*$. If $u_\sigma$ also failed to invade,
Theorem~\ref{ener:radial-convergence} would give uniform convergence
to a nonzero compact radial nonincreasing stationary solution
$U_\sigma$. Comparison and passage to the limit give
$U_*\le U_\sigma$. Theorem~\ref{ener:ordered-radial} yields
$U_*=U_\sigma$. Their initial data are strictly ordered in the
sense of Lemma~\ref{spec:strict-order}, so
Lemma~\ref{spec:separation} gives a contradiction.
Every parameter greater than $\sigma_*$ therefore lies in
$\mathcal P$, completing the proof.
\end{proof}

\subsection{Infinite critical amplitudes}
For a fixed bounded nonnegative compactly supported function $\phi$,
we also consider the family $u_{0,\sigma}=\sigma\phi$, with
$\sigma>0$. Set
\begin{equation}\label{quant:amplitude-endpoint}
 \sigma_{\mathrm v}(\phi)
 =\sup\{\sigma>0:\|u_\sigma(\cdot,t)\|_\infty\to0
                           \text{ as }t\to\infty\},
\end{equation}
with the supremum taken in $[0,\infty]$.

\begin{corollary}\label{quant:infinite-amplitude}
Assume \eqref{eq:intro:absorption} with $p\ge m+2/n$, and let
$b_*$ be the radius in Theorem~\ref{thm:intro:absorption}.
If $\supp\phi\subset\overline B_{b_*}(x_0)$, then
\begin{equation}\label{quant:infinite-endpoint}
 \sigma_{\mathrm v}(\phi)=\infty,\qquad
 \lim_{t\to\infty}\|u_\sigma(\cdot,t)\|_\infty=0
 \quad\text{for every finite }\sigma>0.
\end{equation}
\end{corollary}

\begin{proof}
For every fixed finite $\sigma$, the function $\sigma\phi$ is
bounded and has the same support as $\phi$. The radius in Theorem~\ref{thm:intro:absorption} is independent of the bound on the initial height.
Applying the theorem to each $\sigma\phi$ gives the second
assertion in \eqref{quant:infinite-endpoint}. Definition
\eqref{quant:amplitude-endpoint} then gives the first.
\end{proof}

\subsection{A finite amplitude under a lower bound for the reaction}
\label{quant:finite-amplitude-section}

Assume \eqref{finite:reaction}, and suppose that, for some $C_3>0$,
\begin{equation}\label{quant:lower-reaction}
 f(s)\ge-C_3(s+s^m)\quad\text{for every }s\ge0.
\end{equation}
Let $\phi\in C_c(\R^n)$ be nonnegative and nonzero, and write
$u_\sigma$ for the solution with initial value $\sigma\phi$.
Choose $x_0\in\R^n$, $A>0$, and $s_0>0$ so that
\begin{equation}\label{quant:lower-barenblatt}
 B_A(x-x_0,s_0)\le\phi(x)\quad\text{for all }x\in\R^n.
\end{equation}
Such a choice follows from continuity and positivity of $\phi$ on
one sufficiently small closed ball. Choose $\eta\in(a,1)$ and
$R_\eta$ as in Lemma~\ref{ener:all-plateaux}. Fix $S>s_0$ large
enough that $B_A(\cdot,S)>0$ on $\overline B_{R_\eta}$, and put
\begin{equation}\label{quant:finite-amplitude-constants}
 \begin{aligned}
 M_B&=\|B_A(\cdot,s_0)\|_\infty,
 &C_4&=C_3(1+M_B^{m-1}),\\
 c_B&=\min_{|x|\le R_\eta}B_A(x,S)>0,
 &\sigma_0&=e^{C_4(S-s_0)}\max\{1,\eta/c_B\}.
 \end{aligned}
\end{equation}
All choices in these formulas are made independently of $\sigma$.

\begin{proposition}\label{quant:finite-amplitude}
Under \eqref{finite:reaction} and \eqref{quant:lower-reaction},
the solution $u_\sigma$ invades for every $\sigma\ge\sigma_0$.
In particular, every fixed nonzero continuous compactly supported
function has a finite sufficient amplitude for invasion.
\end{proposition}

\begin{proof}
For $s_0\le s\le S$, define
\begin{equation}\label{quant:amplitude-clock}
 a_\sigma(s)=\sigma e^{-C_4(s-s_0)},\qquad
 t_\sigma(s)=\int_{s_0}^s a_\sigma(\zeta)^{1-m}\,d\zeta.
\end{equation}
Since $t_\sigma'(s)=a_\sigma(s)^{1-m}>0$, $t_\sigma$ is strictly increasing. If $\sigma\ge\sigma_0$,
then $a_\sigma(s)\ge a_\sigma(S)\ge1$ on the entire interval.
Define $w_\sigma$ by
\begin{equation}\label{quant:amplitude-subsolution}
 w_\sigma(x,t_\sigma(s))
      =a_\sigma(s)B_A(x-x_0,s).
\end{equation}
Since $ds/dt=a_\sigma^{m-1}$, the Barenblatt equation gives
\begin{align}
 (w_\sigma)_t-\Delta w_\sigma^m
 &=a_\sigma'(s)a_\sigma(s)^{m-1}B_A(x-x_0,s)\notag\\
 &=-C_4a_\sigma(s)^mB_A(x-x_0,s).
 \label{quant:amplitude-residual}
\end{align}
The maximum of $B_A(\cdot,s)$ decreases with $s$. Consequently,
$a_\sigma\ge1$ and \eqref{quant:finite-amplitude-constants} imply
\[
 C_4a_\sigma^mB_A
 \ge C_3\bigl(a_\sigma B_A+a_\sigma^mB_A^m\bigr).
\]
It follows from \eqref{quant:lower-reaction} and
\eqref{quant:amplitude-residual} that
$(w_\sigma)_t-\Delta w_\sigma^m\le f(w_\sigma)$.
This is a weak subsolution on $0\le t\le t_\sigma(S)$.
Indeed, the time change is continuously differentiable and strictly
increasing on this compact interval, and the Barenblatt flux has
zero normal derivative on its boundary. Changing time in the weak formulation of the Barenblatt solution therefore establishes \eqref{quant:amplitude-residual} also across the moving boundary of $\supp w_\sigma(\cdot,t)$.

By \eqref{quant:lower-barenblatt},
$w_\sigma(\cdot,0)\le\sigma\phi$, so comparison gives
$u_\sigma\ge w_\sigma$. At the finite time
\begin{equation}\label{quant:invasion-time}
 t_\sigma(S)=
 \frac{e^{(m-1)C_4(S-s_0)}-1}
      {(m-1)C_4\sigma^{m-1}},
\end{equation}
we have, by \eqref{quant:finite-amplitude-constants},
\[
 u_\sigma(x,t_\sigma(S))
 \ge a_\sigma(S)c_B\ge\eta
       \quad\text{for }|x-x_0|\le R_\eta.
\]
Lemma~\ref{ener:all-plateaux} gives invasion.
\end{proof}

\begin{corollary}\label{quant:bistable-amplitude-bounds}
Assume the hypotheses of Theorem~\ref{spec:sharp-threshold}, and let
$u_{0,\sigma}=\sigma\phi$ with a nonzero nonnegative continuous
compactly supported radial nonincreasing function $\phi$.
If \eqref{quant:lower-reaction} holds, then its critical amplitude
is finite and satisfies
\begin{equation}\label{quant:amplitude-bounds}
 \frac{a}{\|\phi\|_\infty}<\sigma_*<\sigma_0.
\end{equation}
If \eqref{eq:intro:absorption} holds with $p\ge m+2/n$ and
$\supp\phi\subset\overline B_{b_*}$, then $\sigma_*=\infty$.
\end{corollary}

\begin{proof}
At $\sigma=a/\|\phi\|_\infty$, the initial value is at most $a$,
so Corollary~\ref{cor:bar:below-ignition} gives vanishing.
At $\sigma=\sigma_0$, Proposition~\ref{quant:finite-amplitude}
gives invasion. Openness of both parameter sets yields the strict
bounds in \eqref{quant:amplitude-bounds}.
The last assertion follows from
Corollary~\ref{quant:infinite-amplitude} and
\eqref{spec:threshold-definition}.
\end{proof}

\subsection{Dependence of the critical radius on the height}
\label{ener:radius-curve-section}

The critical radius in Theorem~\ref{ener:sharp-radius} also describes
the height threshold for a fixed ball. The inverse of the critical-radius function distinguishes a finite threshold from the case in which every finite initial height gives vanishing.

Let $u_{\eta,R}$ denote the solution with datum
$\eta\mathbf1_{B_R}$. Comparison between two heights shows that
the critical radius $R_*(\eta)$ is nonincreasing for $\eta>a$.
We therefore define
\begin{equation}\label{ener:minimum-radius-definition}
 R_\infty=\lim_{\eta\to\infty}R_*(\eta)
          =\inf_{\eta>a}R_*(\eta)\in[0,\infty).
\end{equation}
For each $R>0$, set
\begin{equation}\label{ener:height-endpoint-definition}
 \eta_*(R)=
 \sup\{\eta>0:\|u_{\eta,R}(\cdot,t)\|_\infty\to0\}
       \in[a,\infty].
\end{equation}
These definitions use the bistable hypotheses and the critical radius
of Theorem~\ref{ener:sharp-radius}.

\begin{corollary}\label{ener:radius-curve}
Assume the hypotheses of Theorem~\ref{ener:sharp-radius}.
The function
\[
 \eta\longmapsto R_*(\eta),\qquad a<\eta<\infty,
\]
is continuous and nonincreasing, and
\begin{equation}\label{ener:radius-curve-endpoints}
 \lim_{\eta\downarrow a}R_*(\eta)=\infty.
\end{equation}
Under the additional regularity
$f\in C^1((0,\infty))$, $R_*(\eta)$ is strictly decreasing in $\eta$. Under this additional regularity, for each fixed $R>R_\infty$ there is exactly one
finite critical height $\eta_*(R)>a$, determined by
\begin{equation}\label{ener:inverse-threshold}
 R_*(\eta_*(R))=R.
\end{equation}
The solution with datum $\eta\mathbf1_{B_R}$ vanishes when
$0<\eta<\eta_*(R)$, invades when $\eta>\eta_*(R)$, and converges
uniformly to one nonzero compact radial stationary solution at
equality. If $0<R\le R_\infty$, then $\eta_*(R)=\infty$ and
every finite height vanishes.

The two tail assumptions below give conclusions about
$R_\infty$ under the original locally Lipschitz hypotheses:
\begin{enumerate}
 \item Under \eqref{quant:lower-reaction}, one has $R_\infty=0$.
 \item Under \eqref{eq:intro:absorption} with $p\ge m+2/n$,
       one has $R_\infty\ge b_*>0$, where $b_*$ is the
       height-independent vanishing radius in
       Theorem~\ref{thm:intro:absorption}.
\end{enumerate}
\end{corollary}

\begin{proof}
If $\eta_1<\eta_2$, comparison between the data
$\eta_i\mathbf1_{B_R}$ shows that every radius which invades at
height $\eta_1$ also invades at height $\eta_2$.
The characterisation \eqref{ener:radius-characterization} gives
$R_*(\eta_2)\le R_*(\eta_1)$.

Fix $\eta_0>a$ and
$0<\varepsilon<R_*(\eta_0)$.
At height $\eta_0$, the radii
$R_*(\eta_0)-\varepsilon$ and
$R_*(\eta_0)+\varepsilon$ respectively vanish and invade.
For either fixed radius, the map
$\eta\mapsto\eta\mathbf1_{B_R}$ is continuous in $L^1$ and has
common bounds and support near $\eta_0$.
The openness arguments in
Lemmas~\ref{lem:conv:vanishing-parameter} and
\ref{lem:conv:spreading-parameter} preserve these two alternatives
for all heights sufficiently close to $\eta_0$.
Their critical radii consequently lie between the two radii chosen above, which proves continuity.

For each fixed finite $R$, the datum $a\mathbf1_{B_R}$ is at most the unstable equilibrium. The small-height vanishing criterion in Corollary~\ref{cor:bar:below-ignition} therefore applies.
Openness in the height implies vanishing at that radius for every
$\eta>a$ sufficiently close to $a$.
Thus $R_*(\eta)>R$ for such heights.
Since $R$ was arbitrary, \eqref{ener:radius-curve-endpoints} follows.
The limit in \eqref{ener:minimum-radius-definition} exists by
monotonicity and is finite because
$R_*(\eta_0)<\infty$ at any one fixed height $\eta_0>a$.

Suppose now that $f\in C^1((0,\infty))$.
If two heights $\eta_1<\eta_2$ had the same critical radius, their
solutions on that ball would converge uniformly to two ordered
nonzero compactly supported radial stationary functions.
Theorem~\ref{ener:ordered-radial} would identify the limits.
The initial data have a strictly positive $L^1$ difference, so
Lemma~\ref{spec:separation} rules out this common limit.
Therefore $R_*(\eta)$ is strictly decreasing.
Together with continuity and
\eqref{ener:radius-curve-endpoints}, this identifies its range
as $(R_\infty,\infty)$ and proves the unique inverse relation
\eqref{ener:inverse-threshold}.
The alternatives at each height follow from
Theorem~\ref{ener:sharp-radius}; heights at most $a$ vanish
by that same theorem.
Strict decrease also gives $R_*(\eta)>R_\infty$ for every
finite $\eta>a$. Hence $R\le R_\infty$ lies below every such
critical radius and all finite heights vanish there. Definition
\eqref{ener:height-endpoint-definition} then gives $\eta_*(R)=\infty$.

For the first tail conclusion, fix an arbitrary radius $R>0$
and choose a nonzero continuous function
$0\le\phi\le\mathbf1_{B_R}$.
Proposition~\ref{quant:finite-amplitude} gives an invading datum
$\sigma_0\phi$. Every sufficiently large height satisfies
$\eta\mathbf1_{B_R}\ge\sigma_0\phi$, and hence also invades.
Thus $R_*(\eta)<R$ for all sufficiently large $\eta$.
Letting $R$ be arbitrary proves $R_\infty=0$.

For the second tail conclusion,
Theorem~\ref{thm:intro:absorption} gives uniform vanishing from
$\eta\mathbf1_{B_{b_*}}$ for every finite $\eta>0$.
For $\eta>a$, the unique-radius classification therefore gives
$b_*<R_*(\eta)$. Taking $\eta\to\infty$ yields
$R_\infty\ge b_*>0$.
\end{proof}

\subsection{A unique bistable threshold from ordered stationary limits}
\label{gsharp:section}

Throughout this subsection, assume $n\ge2$, $m>1$, and
\eqref{ener:bistable}.
Let $\mathcal G$ be the set of bounded nonzero nonnegative radial
nonincreasing weak stationary functions $U$ such that
\begin{equation}\label{gsharp:stationary-class}
 U(r)\to0\quad\text{as }r\to\infty,
 \qquad \nabla U^m\in L^2(\R^n).
\end{equation}
Theorem~\ref{gbist:convergence} and its energy estimates put every
nonzero stationary limit of a noninvading radial nonincreasing
orbit in $\mathcal G$.
For $U\in\mathcal G$, write
\[
 W=U^m,\qquad g(z)=f(z^{1/m})\quad\text{for }z>0.
\]
The Poisson regularity argument used in
Lemma~\ref{ener:stationary-properties} gives $W\in C^2(\R^n)$.
The same maximum and radial ODE arguments show that
$a<U(0)<1$ and $W'(r)<0$ at every positive radius where $W(r)>0$.
Define $c_U(x)=g'(W(x))$ wherever this derivative exists, and set
$c_U(x)=0$ elsewhere. On every closed ball contained in $\{U>0\}$,
this is a bounded measurable function. Indeed, $g$ is locally
Lipschitz on $(0,\infty)$, and the inverse of $r\mapsto W(r)$
is locally Lipschitz at every positive radius. The set of radii
whose values lie in the null set of nondifferentiability of $g$
therefore has measure zero. Its radial extension has measure zero
in $\R^n$ as well.

\begin{lemma}\label{gsharp:interior-eigenvalue}
For every $U\in\mathcal G$, there are $L>0$, $\lambda>0$,
and $\varphi\in H^1_0(B_L)\cap C^1(\overline B_L)$ such that
$\overline B_L\subset\{U>0\}$, $\varphi>0$ in $B_L$, and
\begin{equation}\label{gsharp:eigenfunction}
 \Delta\varphi+c_U\varphi=\lambda\varphi
       \quad\text{in }B_L,
 \qquad \varphi=0\quad\text{on }\partial B_L,
 \qquad \|\varphi\|_\infty=1.
\end{equation}
The equation holds almost everywhere and in distributions.
\end{lemma}

\begin{proof}
Put $\psi=-W'>0$ at positive radii in $\{U>0\}$.
The chain rule for locally Lipschitz functions differentiates the
radial stationary equation almost everywhere and gives
\[
 \psi''+\frac{n-1}{r}\psi'+c_U(r)\psi
       =\frac{n-1}{r^2}\psi
\]
in distributions on every compact positive radial interval.
Multiplication by a compactly supported $\chi^2\psi$ is justified
there in the weak formulation. It gives the cutoff identity
\eqref{spec:cutoff-identity}, with $c_U$ as its potential.

If $U$ has compact support with radius $R_0$, then $W\in C^2$ and $W'(R_0)=0$ by zero continuation. Thus $\psi(r)=-W'(r)=O(R_0-r)$ as $r\uparrow R_0$. At the origin, $\psi(r)=O(r)$. The endpoint cutoffs
in the proof of Lemma~\ref{spec:positive-eigenvalue} consequently
have error bounded by $C_1(\varepsilon^n+\varepsilon)$.
The second term in the cutoff identity has a strictly negative
limit. Thus one compactly supported test function has negative
quadratic form.

Suppose next that $U$ is positive everywhere. In this case,
\[
 \int_1^\infty\psi(r)^2r^{n-1}\,dr<\infty
\]
by \eqref{gsharp:stationary-class}.
Choose a smooth radial cutoff $\chi_{\varepsilon,R}$ that is one
on $[2\varepsilon,R]$, zero on $[0,\varepsilon]$ and
$[2R,\infty)$, and has derivative bounded by
$C_1/\varepsilon$ and $C_1/R$ on the respective transition
intervals. The identity \eqref{spec:cutoff-identity} remains valid,
with this compactly supported cutoff. Its first term satisfies
\begin{equation}\label{gsharp:cutoff-error}
 \int_{\R^n}\psi^2|\nabla\chi_{\varepsilon,R}|^2\,dx
 \le C_2\varepsilon^n+
       \frac{C_3}{R^2}\int_{R<|x|<2R}|\nabla W|^2\,dx.
\end{equation}
In \eqref{gsharp:cutoff-error}, $C_2\varepsilon^n\to0$ as $\varepsilon\downarrow0$, and the second summand tends to zero as $R\to\infty$ since $\nabla W\in L^2(\R^n)$. Moreover,
\[
 0<\int_{\R^n}\frac{\psi(|x|)^2}{|x|^2}\,dx<\infty.
\]
Finiteness near zero follows from $\psi(r)=O(r)$, and at infinity
from \eqref{gsharp:stationary-class}. Hence the second term in
\eqref{spec:cutoff-identity} has a strictly negative limit.
For one sufficiently small $\varepsilon$ and large finite $R$,
the associated quadratic form is negative.
In either case, choose a ball strictly inside $\{U>0\}$
containing the test function. The variational Dirichlet argument
in Lemma~\ref{spec:positive-eigenvalue}, with the bounded measurable
potential $c_U$, gives \eqref{gsharp:eigenfunction}.
The minimiser belongs to $W^{2,p}$ for every finite $p$, hence to
$C^1$ on the closed ball, by elliptic regularity.
\end{proof}

A subset $\mathcal H\subset\mathcal G$ is ordered pointwise if,
for each pair $U,V\in\mathcal H$, either $U\le V$ everywhere
or $V\le U$ everywhere. Define its central-value set by
\begin{equation}\label{gsharp:central-set}
 A_{\mathcal H}=\{U(0):U\in\mathcal H\}\subset(a,1).
\end{equation}

\begin{lemma}\label{gsharp:countable-ordered-profiles}
For every pointwise ordered $\mathcal H\subset\mathcal G$, each
point of $A_{\mathcal H}$ is isolated in that set.
Consequently, $\mathcal H$ is at most countable.
\end{lemma}

\begin{proof}
Fix $U\in\mathcal H$, and choose $L,\lambda,\varphi$ by
Lemma~\ref{gsharp:interior-eigenvalue}. Suppose that there were
profiles $U_j\in\mathcal H$ with distinct central values and
$U_j(0)\to U(0)$. The integral equation
\eqref{eq:conv:radial-integral} and continuous dependence for the
positive-range ODE give
\begin{equation}\label{gsharp:central-continuity}
 W_j:=U_j^m\to W=U^m
       \quad\text{uniformly on }\overline B_L.
\end{equation}
Indeed, the regular solution from $W(0)$ has a positive minimum
on a slightly larger ball, so nearby central values remain in one
compact positive range throughout that ball. The integral equation
gives continuous dependence near zero, followed by ordinary ODE
continuous dependence away from zero.

The pointwise order makes
$D_j=|W_j-W|$ a nonnegative solution of
\begin{equation}\label{gsharp:elliptic-difference}
 \Delta D_j+c_j(x)D_j=0\quad\text{in }B_L,
 \qquad
 c_j=\frac{g(W_j)-g(W)}{W_j-W},
\end{equation}
At points of equality, assign the bounded value $c_U$ to the quotient.
The distinct central values and the strong minimum principle give
$D_j>0$ in $B_L$. By \eqref{gsharp:central-continuity}, these divided differences
converge to $c_U$ at almost every point of $B_L$.
They are uniformly bounded, because all positive values belong
to one compact interval. Dominated convergence therefore gives
\begin{equation}\label{gsharp:elliptic-positive-residual}
 \int_{B_L}\bigl(|\nabla\varphi|^2-c_j\varphi^2\bigr)\,dx
 \to
 -\lambda\int_{B_L}\varphi^2\,dx<0.
\end{equation}
For all sufficiently large $j$, the variational Dirichlet argument
in Lemma~\ref{gsharp:interior-eigenvalue} supplies
$\lambda_j>0$ and a positive function
$\varphi_j\in H^1_0(B_L)\cap C^1(\overline B_L)$ with
$\Delta\varphi_j+c_j\varphi_j=\lambda_j\varphi_j$.
Green's identity and \eqref{gsharp:elliptic-difference} yield
\[
 \lambda_j\int_{B_L}D_j\varphi_j\,dx
 =\int_{\partial B_L}D_j\partial_\nu\varphi_j\,dS\le0.
\]
Here $\partial_\nu\varphi_j\le0$, because $\varphi_j$ is
nonnegative inside the ball and vanishes on its boundary.
Since $\lambda_j>0$, $D_j>0$ and $\varphi_j>0$ in $B_L$, the left-hand side is strictly positive, contradicting the boundary integral inequality. Thus $U(0)$ is isolated in $A_{\mathcal H}$.

For each central value, choose an open interval with rational
endpoints that contains it and contains no other point of
$A_{\mathcal H}$. There are only countably many such intervals,
so $A_{\mathcal H}$ is at most countable. Finally, a central
value determines a radial nonincreasing stationary profile uniquely:
positive-range ODE uniqueness continues the common regular solution
until its first zero, and radial nonincrease gives its zero
continuation thereafter. Thus $U\mapsto U(0)$ is injective on
$\mathcal H$, proving countability of the profiles themselves.
\end{proof}

\begin{lemma}\label{gsharp:parabolic-separation}
Assume also $f\in C^1((0,\infty))$.
Let $u_1,u_2$ have nonzero bounded compactly supported radial
nonincreasing initial functions with $u_{0,1}\le u_{0,2}$ and
$\|u_{0,2}-u_{0,1}\|_1>0$. If $u_1$ converges locally uniformly
to $U\in\mathcal G$, then $U$ is distinct from every locally
uniform limit of $u_2$ that is stationary and belongs to
$\mathcal G$.
\end{lemma}

\begin{proof}
Suppose that both solutions converge locally uniformly to $U$.
Choose an interior ball and its eigenfunction from
Lemma~\ref{gsharp:interior-eigenvalue}.
The strict comparison argument of Lemma~\ref{spec:strict-order}
gives a strictly positive flux difference on the closed ball at
all sufficiently large times. Positive-region parabolic estimates
give the convergence in \eqref{spec:positive-core-convergence}.
The exact difference equation
\eqref{spec:difference-equation}--\eqref{spec:difference-coefficient}
therefore has the coefficient limits
\eqref{spec:coefficient-limits}.
By \eqref{gsharp:eigenfunction}, a fixed positive multiple of
$e^{\gamma(t-T)}\varphi$ is a subsolution of that difference
equation for some $\gamma>0$ and all $t\ge T$.
It lies below the flux difference at time $T$ and has zero boundary
values. The comparison argument in Lemma~\ref{spec:separation}
then makes the bounded flux difference grow without bound at an
interior point, a contradiction.

If $u_2$ has a stationary limit in $\mathcal G$ along a sequence,
then it is outside the invading and vanishing alternatives.
Theorem~\ref{gbist:convergence} makes the subsequential limit the limit of the entire orbit. Hence the same argument applies to a subsequential limit.
\end{proof}

Let $I$ be an interval, and let $\{u_{0,\sigma}\}_{\sigma\in I}$
be a family of nonzero nonnegative bounded compactly supported radial
nonincreasing functions, continuous into $L^1(\R^n)$, with
\begin{equation}\label{gsharp:strict-family}
 u_{0,\sigma_1}\le u_{0,\sigma_2}\text{ almost everywhere},
 \qquad
 \|u_{0,\sigma_2}-u_{0,\sigma_1}\|_1>0
       \quad\text{for }\sigma_1<\sigma_2.
\end{equation}
Order supplies common bounds and common supports on compact
parameter intervals. Let $\mathcal V$ and $\mathcal P$ be the
sets in \eqref{eq:conv:V}--\eqref{eq:conv:P}, and define
\begin{equation}\label{gsharp:transition-set}
 \mathcal T=I\setminus(\mathcal V\cup\mathcal P).
\end{equation}

For later use, write the following condition on the family:
\begin{equation}\label{gsharp:translated-family}
 \begin{gathered}
 \text{for every }\sigma_1<\sigma_2\text{ in }I,
 \text{ there is }\varepsilon>0\text{ such that, for every }|y|\le\varepsilon,\\
 u_{0,\sigma_1}(x-y)\le u_{0,\sigma_2}(x)
 \quad\text{for almost every }x\in\R^n.
 \end{gathered}
\end{equation}

\begin{theorem}\label{gsharp:unique-transition}
Assume that either $f\in C^1((0,\infty))$ or
\eqref{gsharp:translated-family} holds. Then the set $\mathcal T$
contains at most one parameter. If $\mathcal V$ and $\mathcal P$
are both nonempty, there is exactly one $\sigma_*\in I$ such that
\[
 \mathcal V=I\cap(-\infty,\sigma_*),\qquad
 \mathcal P=I\cap(\sigma_*,\infty).
\]
At $\sigma_*$ the solution converges uniformly on $\R^n$ to one
function in $\mathcal G$.
\end{theorem}

\begin{proof}
By the order and openness results in
Lemmas~\ref{lem:conv:vanishing-parameter} and
\ref{lem:conv:spreading-parameter}, $\mathcal V$ is downward
closed and $\mathcal P$ is upward closed. The finite-ball hypothesis
in the second lemma follows from Lemma~\ref{ener:all-plateaux}.
Thus $\mathcal T$ is an interval relative to $I$.
For every $\sigma\in\mathcal T$,
Theorem~\ref{gbist:convergence} gives uniform convergence to a
function $U_\sigma\in\mathcal G$.
Comparison makes the collection
$\{U_\sigma:\sigma\in\mathcal T\}$ pointwise ordered.
Lemma~\ref{gsharp:countable-ordered-profiles} makes it at most
countable. If $f\in C^1((0,\infty))$, then
Lemma~\ref{gsharp:parabolic-separation} makes
$\sigma\mapsto U_\sigma$ injective.
Under \eqref{gsharp:translated-family}, comparison instead gives
\[
 U_{\sigma_1}(x-y)\le U_{\sigma_2}(x)
        \quad\text{for every }x\in\R^n,\ |y|\le\varepsilon.
\]
If the two limits were the same function $U$, choose a nonzero
such $y$. Substituting $x+y$ and iterating gives
$U(x)\le U(x+ky)$ for every positive integer $k$.
Decay at infinity would make $U(x)=0$ for every $x$, a contradiction.
Thus the parameter map is injective under either stated assumption.
Consequently $\mathcal T$ is at most countable.
An interval containing two distinct points is uncountable, so
$\mathcal T$ contains at most one parameter.

If both open parameter sets are nonempty, their boundary lies
inside $I$. By Proposition~\ref{prop:conv:parameter-intervals},
the interval between their endpoints belongs to $\mathcal T$.
The exclusion of two transition parameters makes the endpoints equal to one $\sigma_*$. Openness places the common endpoint in $\mathcal T$,
and Theorem~\ref{gbist:convergence} gives its stated limit.
\end{proof}

For $I=(0,\infty)$, assume also
\begin{equation}\label{gsharp:small-data-family}
 \|u_{0,\sigma}\|_\infty\to0
              \quad\text{as }\sigma\downarrow0,
\end{equation}
and define $\sigma_* =\sup\mathcal V$.

\begin{corollary}\label{gsharp:amplitude}
Assume also $f\in C^1((0,\infty))$. The number $\sigma_*$ belongs to $(0,\infty]$.
Every $0<\sigma<\sigma_*$ gives uniform vanishing, and every
$\sigma>\sigma_*$ gives invasion. At a finite critical parameter,
the solution converges uniformly to one function $U_*\in\mathcal G$.
The stationary limit $U_*$ has compact support precisely when \eqref{ener:absorption} holds; otherwise it is positive everywhere
and strictly decreasing in the radius. If $\sigma_*=\infty$,
every finite parameter gives uniform vanishing.
\end{corollary}

\begin{proof}
The small-data condition and
Corollary~\ref{cor:bar:below-ignition}, with low-reaction level $a$,
make $\mathcal V$ nonempty. By its openness and downward order,
$\mathcal V=(0,\sigma_*)$, with the usual interpretation when
$\sigma_*=\infty$.
If the endpoint is finite, it belongs to neither open parameter set.
Membership in $\mathcal V$ would contradict its definition and
openness; membership in $\mathcal P$ would, by openness, put a
smaller parameter in both sets. Hence $\sigma_*\in\mathcal T$.
Theorem~\ref{gsharp:unique-transition} gives
$\mathcal T=\{\sigma_*\}$, so every larger parameter invades.
The critical limit and its compactness alternatives follow from
Theorem~\ref{gbist:convergence}. If the endpoint is infinite,
downward order gives $\mathcal V=(0,\infty)$ directly.
\end{proof}

\begin{corollary}\label{gsharp:radius}
Under \eqref{ener:bistable}, every fixed height $\eta>a$ has a
unique finite critical radius $R_*(\eta)$. It obeys the bounds
\eqref{ener:radius-bounds}. The ball family vanishes below that
radius and invades above it. At equality, it converges uniformly
to one function in $\mathcal G$, with compact support precisely
when \eqref{ener:absorption} holds.
The map $\eta\mapsto R_*(\eta)$ is continuous and nonincreasing
on $(a,\infty)$, and $R_*(\eta)\to\infty$ as $\eta\downarrow a$.
The two tail conclusions about $R_\infty$ in
Corollary~\ref{ener:radius-curve} hold under their respective
reaction assumptions.

If $f\in C^1((0,\infty))$, then $R_*$ is strictly decreasing,
has range $(R_\infty,\infty)$, and each $R>R_\infty$ has a
unique finite critical height $\eta_*(R)>a$ satisfying
$R_*(\eta_*(R))=R$. At this height the limit belongs to
$\mathcal G$; below it the solution vanishes, and above it the
solution invades. Every finite height vanishes when
$0<R\le R_\infty$.
\end{corollary}

\begin{proof}
At fixed height, the ball family is strictly ordered and continuous
into $L^1$. For $R_1<R_2$, it also satisfies
\eqref{gsharp:translated-family}, with any
$0<\varepsilon<R_2-R_1$.
The quantitative Barenblatt comparison and plateau invasion argument
in Theorem~\ref{ener:sharp-radius} give nonempty vanishing and
invading parameter sets, with exactly the same certified radii.
Theorem~\ref{gsharp:unique-transition} yields the unique radius
and its critical limit. Openness gives the strict bounds in
\eqref{ener:radius-bounds}.

The continuity and nonincrease arguments in
Corollary~\ref{ener:radius-curve} use only these alternatives,
comparison, and openness. They therefore apply here, as does the
limit $R_*(\eta)\to\infty$ when $\eta\downarrow a$.
Its lower-reaction and absorption arguments concern only invading
or vanishing ball data. They give the same two conclusions about
$R_\infty$ under their respective hypotheses.

Now suppose that $f\in C^1((0,\infty))$.
For a fixed radius $R$, the height family
$\eta\mathbf1_{B_R}$ satisfies
\eqref{gsharp:strict-family}--\eqref{gsharp:small-data-family}.
By Corollary~\ref{gsharp:amplitude}, it has at most one transition
height. Two distinct heights with the same critical radius would
both be transition heights for this family. Thus $R_*$ is strictly
decreasing. Its range and inverse relation follow from continuity,
strict decrease, and the endpoint limit. The fixed-height
alternatives give the asserted classification at each $R$.
Finally, strict decrease implies $R_*(\eta)>R_\infty$ for every
finite $\eta>a$, so every finite height vanishes at radii
$R\le R_\infty$.
\end{proof}

\subsection{Strictly ordered parameter families under locally Lipschitz reaction}
\label{pf:section}

We write the initial value as $u(x,0)=\phi_\lambda(x)$, with
$\lambda$ in an interval $I\subset\R$. The spectral separation
argument can be carried out for locally Lipschitz reactions. Its
coefficient convergence is in $L^1$ on a positive ball. An interior
Harnack inequality controls the error in a positive projection of the
difference of two solutions.

\begin{lemma}\label{pf:secant-convergence}
Let $K$ be a compact interval in $(0,\infty)$, let $g$ be
Lipschitz on $K$, and let $W,Y_1(\cdot,t),Y_2(\cdot,t)$ be
radial $C^1$ functions on $\overline B_L$, with values in $K$.
Assume that $W'(r)<0$ for $0<r\le L$, that $Y_1<Y_2$, and that
\[
 Y_i(\cdot,t)\to W\quad\text{in }C^1(\overline B_L)
       \quad\text{as }t\to\infty,\qquad i=1,2.
\]
Define $c_W(x)=g'(W(x))$ at the points where this derivative
exists, and assign any bounded value at the remaining points.
Then
\begin{equation}\label{pf:secant-limit}
 \left\|\frac{g(Y_2(\cdot,t))-g(Y_1(\cdot,t))}
                   {Y_2(\cdot,t)-Y_1(\cdot,t)}-c_W
       \right\|_{L^1(B_L)}\to0
       \quad\text{as }t\to\infty.
\end{equation}
\end{lemma}

\begin{proof}
Choose a bounded measurable representative of $g'$ on $K$.
For $0\le s\le1$, put $Z_s=(1-s)Y_1+sY_2$. Absolute continuity
of $g$ gives
\begin{equation}\label{pf:secant-average}
 \frac{g(Y_2)-g(Y_1)}{Y_2-Y_1}
       =\int_0^1g'(Z_s)\,ds.
\end{equation}
Fix $\varepsilon\in(0,L)$. There is $d_\varepsilon>0$ such that
$W'\le-2d_\varepsilon$ on $[\varepsilon,L]$.
Uniform convergence of the first derivatives gives
$\partial_rZ_s\le-d_\varepsilon$ on this interval, uniformly
in $s\in[0,1]$, for all sufficiently large $t$.
Consequently the inverse radial changes of variable have derivatives
bounded by $d_\varepsilon^{-1}$.

Let $h$ be continuous on $K$. Changing variables from $r$ to
$Z_s(r,t)$ gives a constant $C_1(\varepsilon)$, independent of $s,t,h$,
such that
\[
 \int_{B_L\setminus B_\varepsilon}
       |g'(Z_s)-h(Z_s)|\,dx
 \le C_1(\varepsilon)\|g'-h\|_{L^1(K)}.
\]
Since $W'\le-2d_\varepsilon$ on $[\varepsilon,L]$, the change of variable $r\mapsto W(r)$ also gives $\int_{B_L\setminus B_\varepsilon}|g'(W)-h(W)|\,dx\le C_1(\varepsilon)\|g'-h\|_{L^1(K)}$, increasing $C_1(\varepsilon)$ if necessary.
Approximation of $g'$ in $L^1(K)$ by continuous functions, followed
by uniform convergence $Z_s\to W$, therefore yields
\[
 \sup_{0\le s\le1}\int_{B_L\setminus B_\varepsilon}
       |g'(Z_s(x,t))-g'(W(x))|\,dx\to0
       \quad\text{as }t\to\infty.
\]
The integrand is bounded by twice a Lipschitz constant of $g$ on
$K$. Letting $t\to\infty$ and then
$\varepsilon\to0$ proves \eqref{pf:secant-limit} by
\eqref{pf:secant-average}. The same inverse changes of variable
show that the exceptional set in the definition of $c_W$ has measure
zero; the origin itself has measure zero as well.
\end{proof}

\begin{lemma}\label{pf:lipschitz-separation}
Let $m>1$, $n\ge2$, and let $f\in\Lip_{\loc}([0,\infty))$
with $f(0)=0$. Let $u_1,u_2$ be bounded solutions from nonzero
nonnegative bounded compactly supported radial nonincreasing data
satisfying
\[
 u_{0,1}\le u_{0,2}\quad\text{almost everywhere},\qquad
 \|u_{0,2}-u_{0,1}\|_{L^1(\R^n)}>0.
\]
Put $g(z)=f(z^{1/m})$. Suppose that a radial stationary function
$U$ has flux $W=U^m$, that
$\overline B_{L_1}\subset\{U>0\}$ for some $0<L<L_1$, and
that $W'(r)<0$ for $0<r\le L_1$.
Assume that, with $c_W=g'(W)$ defined almost everywhere, there
are $\mu>0$ and
$\varphi\in H^1_0(B_L)\cap W^{2,p}(B_L)$ for every finite $p$
such that
\begin{equation}\label{pf:interior-eigenfunction}
 \Delta\varphi+c_W\varphi=\mu\varphi\quad\text{in }B_L,
 \qquad \varphi>0\quad\text{in }B_L,\qquad
 \varphi=0\quad\text{on }\partial B_L,\qquad
 \|\varphi\|_\infty=1.
\end{equation}
Then $u_1$ and $u_2$ cannot both converge locally uniformly to $U$
as $t\to\infty$.
\end{lemma}

\begin{proof}
Suppose that both limits equal $U$, and put $Y_i=u_i^m$ and
$D=Y_2-Y_1$. Comparison gives $D\ge0$. On a common bounded
solution range, let $C_1$ be a Lipschitz constant of $f$.
The mass identity and finite propagation give
\[
 \frac{d}{dt}\int_{\R^n}(u_2-u_1)\,dx
 \ge-C_1\int_{\R^n}(u_2-u_1)\,dx.
\]
The integral remains positive by Gronwall's inequality.
At every positive time there is a strict point inside the smaller
positive ball. Otherwise all strict points would lie outside that
ball. Radial nonincrease would then make $u_2$ positive at its
boundary, and continuity would give strictness just inside it.
The positive-region strong maximum principle first propagates a strict
point to the centre at every later time. A prescribed later point where
$u_1>0$ lies, by continuity and radial nonincrease, in a positive
cylinder containing that point and the centre. Applying the principle
on this cylinder gives strictness at the prescribed point.
The first time can precede any prescribed positive target time.
Thus $u_2>u_1$ wherever $u_1>0$ at every positive time.
In particular, $D>0$ on $\overline B_L$ for all sufficiently large
times.

Choose a radius strictly between $L$ and $L_1$.
The common positive limit bounds $u_i$ away from zero on its
closed ball for all sufficiently large times.
Remark~\ref{r2lit:positive-regularity} gives uniform
$C^{2+\alpha,1+\alpha/2}$ estimates for $Y_i$ on smaller
time-translated cylinders. For any sequence $t_j\to\infty$,
compactness supplies a subsequence on which the functions and their
second spatial and first temporal derivatives converge uniformly
on $\overline B_L\times[-1,1]$. Their function limit is the
stationary $W$, by the assumed local convergence of the orbits.
Every such subsequence therefore has derivative limits
$D_x^2W$ and zero. This proves, along the whole orbit,
\begin{equation}\label{pf:positive-core-limits}
 Y_i(\cdot,t)\to W\ \text{in }C^2(\overline B_L),\qquad
 \partial_tY_i(\cdot,t)\to0\ \text{uniformly on }\overline B_L
       \quad\text{as }t\to\infty.
\end{equation}
The uniform parabolic bounds and both limits in \eqref{pf:positive-core-limits} also hold on a closed ball of radius strictly between $L$ and the radius chosen for the positive-region estimates.

Write $\mathfrak a(z)=mz^{(m-1)/m}$ and $a_i=\mathfrak a(Y_i)$.
Direct subtraction of
$\partial_tY_i=a_i(\Delta Y_i+g(Y_i))$ yields
\begin{equation}\label{pf:difference-equation}
 D_t=a_2\Delta D+(a_2b+r)D,\qquad
 b=\frac{g(Y_2)-g(Y_1)}D,\qquad
 r=\frac{a_2-a_1}D\bigl(\Delta Y_1+g(Y_1)\bigr).
\end{equation}
Smoothness of $\mathfrak a$ on the fixed positive range and
\eqref{pf:positive-core-limits} imply
\begin{equation}\label{pf:coefficient-errors}
 \|r(\cdot,t)\|_\infty+
       \|\partial_ta_2(\cdot,t)\|_\infty\to0,\qquad
 \|b(\cdot,t)-c_W\|_{L^1(B_L)}\to0
       \quad\text{as }t\to\infty.
\end{equation}
The second assertion follows from Lemma~\ref{pf:secant-convergence}.
All the coefficients of \eqref{pf:difference-equation} are uniformly
bounded on a larger fixed positive ball, and its principal coefficient
has a positive lower bound there.

For all sufficiently large $t$, define
\begin{equation}\label{pf:projection}
 I(t)=\int_{B_L}\frac{D(x,t)\varphi(x)}{a_2(x,t)}\,dx.
\end{equation}
This is a positive $C^1$ function tending to zero as $t\to\infty$.
Let $\nu$ denote the outward unit normal to $\partial B_L$.
Green's identity, justified by the regularity of $D$ and $\varphi$,
gives
\begin{align}
 I'(t)
 &=-\int_{\partial B_L}D\,\partial_\nu\varphi\,dS
       +\mu\int_{B_L}D\varphi\,dx
       +\int_{B_L}(b-c_W)D\varphi\,dx\notag\\
 &\hspace{8mm}
       +\int_{B_L}
          \left(\frac r{a_2}-\frac{\partial_ta_2}{a_2^2}\right)
          D\varphi\,dx.
 \label{pf:projection-identity}
\end{align}
The boundary term is nonnegative, since $D\ge0$ and
$\partial_\nu\varphi\le0$.
Choose fixed bounds $0<a_-\le a_2\le a_+$ on the positive ball.
By \eqref{pf:coefficient-errors}, for all sufficiently large $t$,
\begin{equation}\label{pf:projection-bound}
 I'(t)\ge\frac{\mu a_-}{2}I(t)
       -\|b(\cdot,t)-c_W\|_{L^1(B_L)}
          \sup_{B_L}D(\cdot,t).
\end{equation}

The interior parabolic Harnack inequality applied to
\eqref{pf:difference-equation} on the larger ball gives a constant
$C_2$, independent of $t$, such that
\begin{equation}\label{pf:harnack}
 \sup_{B_L}D(\cdot,t)
       \le C_2\inf_{B_L}D(\cdot,t+1)
       \le\frac{C_2a_+}{\int_{B_L}\varphi\,dx}I(t+1).
\end{equation}
Here the first comparison is the bounded-domain interior Harnack
inequality with bounded measurable zeroth-order coefficient; see
\cite[Appendix A, Theorem A.3]{LiWang2022}.
The compared points lie a fixed positive distance from the larger
ball's boundary, and the time gap is one. Apply the inequality on
the translated cylinder with time interval $(t-1,t+2)$, so the
earlier time has a fixed positive distance from its initial face.
Time translation therefore leaves the constant unchanged.
The second comparison follows directly
from \eqref{pf:projection} and $a_2\le a_+$.

Combining \eqref{pf:projection-bound}--\eqref{pf:harnack}, we obtain
$\gamma>0$ and a function $\varepsilon(t)\to0$ such that
\[
 I'(t)\ge\gamma I(t)-\varepsilon(t)I(t+1)
       \quad\text{for all sufficiently large }t.
\]
Choose $T$ with $\varepsilon(t)<\gamma/2$ for $t\ge T$.
Since $I>0$ and $I(t)\to0$, the maximum of $I$ on $[T,\infty)$
is positive and is attained at some finite $t_0\ge T$.
Its right derivative there is nonpositive, including when $t_0=T$.
But $I(t_0+1)\le I(t_0)$, so the displayed inequality gives
$I'(t_0)\ge\gamma I(t_0)/2>0$. This contradiction proves the lemma.
\end{proof}

We now assume \eqref{ener:bistable}, with $n\ge2$ and $m>1$.
Let $I\subset\R$ be a nondegenerate interval, and let
$\phi_\lambda$ be nonnegative bounded compactly supported radial
nonincreasing functions satisfying
\begin{equation}\label{pf:family}
 \begin{gathered}
 \lambda\mapsto\phi_\lambda
       \text{ is continuous into }L^1_{\loc}(\R^n),\\
 \phi_{\lambda_1}\le\phi_{\lambda_2}
       \text{ almost everywhere},\qquad
 \|\phi_{\lambda_2}-\phi_{\lambda_1}\|_{L^1(\R^n)}>0
       \quad\text{whenever }\lambda_1<\lambda_2\text{ in }I.
 \end{gathered}
\end{equation}
Bounded measurable data are allowed. On each compact parameter
interval the largest datum bounds all smaller ones and contains their
supports. Thus the local $L^1$ continuity in \eqref{pf:family} is
also global $L^1$ continuity near every parameter.
Let $u_\lambda$ be the solution with initial value $\phi_\lambda$,
and define
\begin{equation}\label{pf:parameter-sets}
 \begin{aligned}
 \mathcal V&=\{\lambda\in I:
           \|u_\lambda(\cdot,t)\|_\infty\to0\text{ as }t\to\infty\},\\
 \mathcal P&=\{\lambda\in I:
           u_\lambda(\cdot,t)\to1\text{ locally uniformly as }t\to\infty\},\\
 \mathcal T&=I\setminus(\mathcal V\cup\mathcal P).
 \end{aligned}
\end{equation}

\begin{theorem}\label{pf:general-bistable}
Under \eqref{ener:bistable} and \eqref{pf:family}, the set
$\mathcal T$ contains at most one parameter.
If $\mathcal T=\{\lambda_*\}$, then
\begin{equation}\label{pf:sharp-alternatives}
 \mathcal V=I\cap(-\infty,\lambda_*),\qquad
 \mathcal P=I\cap(\lambda_*,\infty),
\end{equation}
and there is one nonzero bounded radial nonincreasing stationary
function $U_*$ such that
\begin{equation}\label{pf:critical-limit}
 \|u_{\lambda_*}(\cdot,t)-U_*\|_\infty\to0
       \quad\text{as }t\to\infty,\qquad
 U_*(r)\to0\quad\text{as }r\to\infty.
\end{equation}
The function $U_*$ has compact support if and only if
$\mathcal J<\infty$, where $\mathcal J$ is defined in
\eqref{gbist:integral-value}. It is strictly decreasing at every
positive radius where it is positive. If $\mathcal J=\infty$,
it is positive everywhere.
If $\mathcal T$ is empty, either $\mathcal V=I$ or
$\mathcal P=I$.
In particular, when both $\mathcal V$ and $\mathcal P$ are
nonempty, there is exactly one $\lambda_*\in\operatorname{int}I$,
and
\begin{equation}\label{pf:critical-characterization}
 \lambda_*=\sup\mathcal V=\inf\mathcal P.
\end{equation}
\end{theorem}

\begin{proof}
The local common bounds and supports noted above permit application
of Lemmas~\ref{lem:conv:vanishing-parameter} and
\ref{lem:conv:spreading-parameter}; the required invading plateau
is supplied by Lemma~\ref{ener:all-plateaux}.
Thus $\mathcal V$ and $\mathcal P$ are relatively open, the first
is downward closed, and the second is upward closed.
Their complement $\mathcal T$ is an interval relative to $I$.
For every $\lambda\in\mathcal T$,
Theorem~\ref{gbist:convergence} gives uniform convergence to a
function $U_\lambda\in\mathcal G$, with the stationary class
$\mathcal G$ defined in \eqref{gsharp:stationary-class}.

Comparison makes these stationary limits pointwise ordered.
Lemma~\ref{gsharp:countable-ordered-profiles} makes their collection
at most countable. Each $U_\lambda$ has strictly decreasing flux
on its positive radii, and Lemma~\ref{gsharp:interior-eigenvalue}
supplies \eqref{pf:interior-eigenfunction} on an interior ball.
Lemma~\ref{pf:lipschitz-separation} therefore makes the map
$\lambda\mapsto U_\lambda$ injective on $\mathcal T$.
Hence $\mathcal T$ is at most countable. An interval with two
distinct points contains uncountably many points, so $\mathcal T$
has at most one member.

If it has one member, the order properties force
\eqref{pf:sharp-alternatives}. The limit and its support alternatives
are those in Theorem~\ref{gbist:convergence}.
If $\mathcal T$ is empty, the connected interval $I$ is the union
of the disjoint relatively open sets $\mathcal V$ and $\mathcal P$;
one of them must be empty. If both are nonempty, this last conclusion
is impossible, and their common boundary lies in the interior of $I$.
This proves \eqref{pf:critical-characterization} as well.
\end{proof}

For a nondecreasing family on an open interval
$I=(\alpha,\beta)$, with $\mathcal V\ne\varnothing$, we use
the endpoint conventions
\[
 \lambda_-=\sup\mathcal V,\qquad
 \lambda_+=
 \begin{cases}
 \inf\mathcal P,&\mathcal P\ne\varnothing,\\
 \beta,&\mathcal P=\varnothing.
 \end{cases}
\]
The endpoints $\alpha,\beta$ may be infinite.

\begin{proposition}\label{pf:repeated-transition-data}
Retain the bistable hypotheses and the local $L^1$ continuity in
\eqref{pf:family}, but assume only
$\phi_{\lambda_1}\le\phi_{\lambda_2}$ almost everywhere for
$\lambda_1<\lambda_2$, allowing equal data.
Then $\mathcal T$ is an interval relative to $I$.
If it is nonempty, there is one datum $\phi_*$ such that
\begin{equation}\label{pf:identical-transition-data}
 \phi_\lambda=\phi_*\quad\text{almost everywhere for every }
       \lambda\in\mathcal T.
\end{equation}
All parameters in $\mathcal T$ therefore give the same solution
and the same nonzero stationary limit. If $\mathcal T$ is empty,
either every parameter vanishes or every parameter invades.

If $I=(\alpha,\beta)$ and $\mathcal V\ne\varnothing$, then
$\alpha<\lambda_-\le\lambda_+\le\beta$ and
\begin{equation}\label{pf:nonstrict-intervals}
 \mathcal V=(\alpha,\lambda_-),\qquad
 \mathcal P=(\lambda_+,\beta),\qquad
 \mathcal T=I\cap[\lambda_-,\lambda_+].
\end{equation}
If $\lambda_-=\beta$, all admissible parameters vanish.
If $\lambda_-<\beta$ and $\mathcal P=\varnothing$, every
parameter in $[\lambda_-,\beta)$ has the repeated transition datum
$\phi_*$. These conventions include $\beta=\infty$.
\end{proposition}

\begin{proof}
Comparison and relative openness give the stated interval properties.
For $\lambda\in\mathcal T$, the convergence theorem supplies
$U_\lambda\in\mathcal G$.
The collection of these limits is pointwise ordered and at most
countable, by Lemma~\ref{gsharp:countable-ordered-profiles}.
Lemma~\ref{pf:lipschitz-separation} says that distinct ordered
initial data cannot have the same member of this collection as limit.

Fix $\lambda_1<\lambda_2$ in $\mathcal T$.
On $[\lambda_1,\lambda_2]$, all the data are bounded by
$\phi_{\lambda_2}$ and have a common compact support.
Thus $\lambda\mapsto\int_{\R^n}\phi_\lambda\,dx$ is continuous.
If $\phi_{\lambda_1}$ and $\phi_{\lambda_2}$ differed on a set
of positive measure, their integrals would be different.
The intermediate value theorem would then give uncountably many
distinct integrals, and hence uncountably many distinct data, within
this transition interval. Their stationary limits would be distinct
by separation, contradicting countability.
Consequently the two endpoint data are equal almost everywhere.
Since the pair was arbitrary, this proves
\eqref{pf:identical-transition-data}.
Uniqueness of the Cauchy problem gives the common solution.

If $\mathcal T$ is empty, connectedness excludes two nonempty
disjoint relatively open sets $\mathcal V,\mathcal P$ covering $I$.
For an open interval and a nonempty vanishing set, downward order
and openness give $\mathcal V=(\alpha,\lambda_-)$.
If $\mathcal P$ is nonempty, upward order and openness give
$\mathcal P=(\lambda_+,\beta)$; if it is empty, this formula holds
with $\lambda_+=\beta$. Disjointness gives
$\lambda_-\le\lambda_+$, and complementation proves
\eqref{pf:nonstrict-intervals}. Its endpoint alternatives follow directly.
\end{proof}

For a strictly ordered family on
$I=(\alpha,\beta)$, where $-\infty\le\alpha<\beta\le\infty$,
and with $\mathcal V\ne\varnothing$, define
\begin{equation}\label{pf:endpoint-definition}
 \lambda_*=\sup\mathcal V.
\end{equation}

\begin{corollary}\label{pf:open-interval}
Assume the hypotheses of Theorem~\ref{pf:general-bistable},
with $I=(\alpha,\beta)$ and $\mathcal V\ne\varnothing$.
Then $\lambda_*\in(\alpha,\beta]$, and every
$\lambda\in(\alpha,\lambda_*)$ gives uniform vanishing.
If $\lambda_*<\beta$, then every
$\lambda\in(\lambda_*,\beta)$ gives invasion, and the solution
at $\lambda_*$ has the limit in \eqref{pf:critical-limit}.
If $\lambda_*=\beta$, every admissible parameter gives uniform
vanishing. Moreover, $\lambda_*<\beta$ if and only if
$\mathcal P\ne\varnothing$.
For $I=(0,\infty)$, this gives $\lambda_*\in(0,\infty]$;
the value $\lambda_*=\infty$ means that every finite parameter
vanishes.
\end{corollary}

\begin{proof}
Openness and downward order give
$\mathcal V=(\alpha,\lambda_*)$, with the interpretation that this
is all of $I$ if $\lambda_*=\beta$.
If $\lambda_*<\beta$, it belongs to $I$ and cannot belong to
either open set. Vanishing would contradict its definition and
openness. Invasion would, by openness, put a smaller nearby
parameter in both sets. Theorem~\ref{pf:general-bistable} therefore
applies at $\lambda_*$ and places all larger parameters in
$\mathcal P$. Conversely, any invading parameter has a smaller
invading neighbor, so its existence forces $\lambda_*<\beta$.
\end{proof}

\begin{proposition}\label{pf:endpoint-tests}
Let $I=(\alpha,\beta)$ and assume the hypotheses of
Theorem~\ref{pf:general-bistable}.
The assumption $\mathcal V\ne\varnothing$ follows from
\begin{equation}\label{pf:small-endpoint}
 \phi_\lambda\to0\quad\text{in }L^1_{\loc}(\R^n)
       \quad\text{as }\lambda\downarrow\alpha.
\end{equation}
More generally, it suffices that one member of the family vanishes.
If $\phi_{\lambda_{\rm v}}\le a$ almost everywhere for some
$\lambda_{\rm v}\in I$, then $\lambda_{\rm v}<\lambda_*$.
If, for some $\eta\in(a,1)$ and
$\lambda_{\rm p}\in I$, one has
\begin{equation}\label{pf:upper-plateau-test}
 \phi_{\lambda_{\rm p}}\ge\eta\mathbf1_{B_{R_\eta}}
       \quad\text{almost everywhere},
\end{equation}
where $R_\eta$ is an invasion radius from
Lemma~\ref{ener:all-plateaux}, then $\lambda_{\rm p}\in\mathcal P$.
If $\mathcal V\ne\varnothing$, this also gives
$\lambda_*<\lambda_{\rm p}<\beta$.
\end{proposition}

\begin{proof}
Fix $\lambda_0\in I$. For $\lambda<\lambda_0$, ordering bounds
$\phi_\lambda$ by the fixed compactly supported function
$\phi_{\lambda_0}$. Thus \eqref{pf:small-endpoint} is global
$L^1$ convergence with a common bound and support.
Lemma~\ref{lem:weak:positive-time-continuity}, at any fixed
positive time, gives
$\|u_\lambda(\cdot,1)\|_\infty\to0$ as
$\lambda\downarrow\alpha$.
For all sufficiently small parameters this maximum is below $a$,
and Corollary~\ref{cor:bar:below-ignition} gives vanishing.
The same corollary proves vanishing at $\lambda_{\rm v}$ under
the displayed height bound. Openness then makes its inequality with
$\lambda_*$ strict.
The plateau comparison gives invasion at $\lambda_{\rm p}$.
If $\mathcal V\ne\varnothing$, openness makes the upper inequality
with $\lambda_*$ strict.
\end{proof}

\begin{remark}\label{pf:radius-height}
The positive-range $C^1$ assumption can also be removed from the
strict radius-height conclusion of Corollary~\ref{gsharp:radius}.
At any fixed radius, the family $\eta\mathbf1_{B_R}$ satisfies
\eqref{pf:family}, so Theorem~\ref{pf:general-bistable} permits
at most one transition height. Two different heights cannot have
the same critical radius. The already proved continuity and
nonincrease of $R_*(\eta)$ therefore give strict decrease under
\eqref{ener:bistable} alone. Its range is
$(R_\infty,\infty)$, and the inverse-height conclusions and
finite or infinite endpoints in Corollary~\ref{gsharp:radius}
follow with the same proofs.
\end{remark}
\subsection{Ordered families and stationary limits for general compact data}
\label{phsig:section}

We first prove the interval assertion for the original family
conditions \eqref{phsig:phi1}--\eqref{phsig:phi3}. We then use
reflection and the energy inequality to describe the stationary
limits for arbitrary initial geometry.

\begin{lemma}\label{phsig:local-family}
Assume \eqref{phsig:phi1} and \eqref{phsig:phi2}. On every compact
parameter interval $I\subset(0,\infty)$, the functions $\phi_\sigma$
have a common bound and a common compact support, and the map
$\sigma\mapsto\phi_\sigma$ is continuous into $L^1(\R^n)$.
Moreover, \eqref{phsig:phi3} gives
$\|\phi_\sigma\|_{L^1(\R^n)}\to0$ as $\sigma\downarrow0$.
\end{lemma}

\begin{proof}
Choose $\sigma_0>\max I$. By \eqref{phsig:phi2},
$0\le\phi_\sigma\le\phi_{\sigma_0}$ for every $\sigma\in I$.
Thus $K=\operatorname{supp}\phi_{\sigma_0}$ contains all their
supports, and $\|\phi_{\sigma_0}\|_\infty$ bounds their values.
In view of \eqref{phsig:phi1},
\[
 \|\phi_\sigma-\phi_\rho\|_{L^1(\R^n)}
 \le |K|\|\phi_\sigma-\phi_\rho\|_{L^\infty(\R^n)}\to0
       \quad\text{as }\rho\to\sigma\text{ in }I.
\]
The same domination holds for $0<\sigma\le\sigma_0$.
Applying the displayed estimate with $\phi_\rho$ replaced by zero
and then using \eqref{phsig:phi3} proves the last assertion.
\end{proof}

\begin{proposition}\label{phsig:endpoints}
Let $n\ge1$ and $m>1$. Suppose that
$f\in\Lip_{\loc}([0,\infty))$, $f(0)=f(1)=0$, and
$f<0$ on $(1,\infty)$. Assume that $f\le0$ on $[0,\theta]$
for some $\theta\in(0,1)$, and that the solution with initial
value $\eta\mathbf1_{B_R}$ invades for some $\eta\in(0,1)$
and $R>0$. Under \eqref{phsig:phi1}--\eqref{phsig:phi3},
the intervals in \eqref{phsig:main-intervals} hold.
Furthermore, $\sigma\in\mathcal T$ if and only if
\begin{align}
 &\|u_\sigma(\cdot,t)\|_\infty>\theta
       \quad\text{ for every }t\ge0,
 \label{phsig:transition-norm}\\
 &\min_{x\in\overline B_R(x_0)}u_\sigma(x,t)<\eta
       \quad\text{ for every }x_0\in\R^n\text{ and }t\ge0.
 \label{phsig:transition-ball}
\end{align}
\end{proposition}

\begin{proof}
By Lemma~\ref{phsig:local-family}, the local common bounds,
common supports and $L^1$ continuity required in
Lemmas~\ref{lem:conv:vanishing-parameter} and
\ref{lem:conv:spreading-parameter} hold. Those lemmas give that
$\mathcal V$ is open and downward closed, while $\mathcal P$
is open and upward closed. Their openness can also be read directly
from the finite-time criteria: the strict inequality
$\|u_\sigma(\cdot,T)\|_\infty<\theta$ persists for nearby
parameters by positive-time continuity, and a strict lower bound
above $\eta$ on $\overline B_R$ persists in the same way.
Corollary~\ref{cor:bar:below-ignition} and the assumed invading
plateau then give the corresponding long-time conclusions.

By \eqref{phsig:phi3}, all sufficiently small positive parameters
belong to $\mathcal V$. Hence $\sigma_->0$. Since
$\mathcal V\cap\mathcal P=\varnothing$, the two order properties
give $\sigma_-\le\sigma_+$. If $\sigma_-<\infty$, openness
excludes its membership in $\mathcal V$ and downward closure gives
$\mathcal V=(0,\sigma_-)$. If $\sigma_-=\infty$, the same
order property gives $\mathcal V=(0,\infty)$. For nonempty
$\mathcal P$, openness and upward closure similarly give
$\mathcal P=(\sigma_+,\infty)$. If $\mathcal P$ is empty, the formula agrees with the convention in \eqref{phsig:parameter-sets}. Taking the complement proves
\eqref{phsig:main-intervals} in every endpoint case.

If \eqref{phsig:transition-norm} fails at a finite time, the
solution is compactly supported at that time and
Corollary~\ref{cor:bar:below-ignition} yields vanishing. Every
vanishing solution eventually has norm smaller than $\theta$, so
\eqref{phsig:transition-norm} characterises the complement of
$\mathcal V$. If \eqref{phsig:transition-ball} fails, comparison
with a translate of the invading plateau yields invasion. Conversely,
local uniform convergence to one gives a value above $\eta$ on any
fixed closed ball at all sufficiently large times. Thus
\eqref{phsig:transition-ball} characterises the complement of
$\mathcal P$. The definition of $\mathcal T$ completes the proof.
\end{proof}

\begin{lemma}\label{phsig:boundary-comparison}
Let $\Omega$ be a bounded smooth domain and $T>0$. Let $u$ and $v$
be bounded nonnegative subsolutions and supersolutions, respectively,
on $\Omega\times(0,T)$, with zero-trace test functions in the weak
formulation. Suppose that $u,v\in C([0,T];L^1(\Omega))$,
$u^m,v^m\in L^2((0,T);H^1(\Omega))$, and $f$ is Lipschitz on
their common bounded range. If their initial values are ordered and
the traces satisfy $u^m\le v^m$ on
$\partial\Omega\times(0,T)$, then $u\le v$ on
$\Omega\times(0,T)$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{auto:dirichlet-comparison} applies after
one change in its boundary calculation. For the difference
$z=u-v$, write $az=u^m-v^m$, using the bounded nonnegative secant
slope of $s\mapsto s^m$. The nonnegative backward Dirichlet test
$\varphi_j$ used there has outward normal derivative
$\partial_\nu\varphi_j\le0$. Since the trace of $az$ is
nonpositive, Green's formula gives, for almost every time,
\[
 -\int_\Omega\nabla(az)\cdot\nabla\varphi_j
 =\int_\Omega az\Delta\varphi_j
   -\int_{\partial\Omega}\operatorname{Tr}(az)
                              \partial_\nu\varphi_j
 \le\int_\Omega az\Delta\varphi_j.
\]
The approximation of the coefficient $a$ and the resulting error
estimate are exactly those in that lemma. Its exponential change
of the two densities makes the reaction nondecreasing, so its
one-sided estimate and Gronwall's inequality apply. The ordered
initial values make the positive part of the difference vanish.
The signs of the subsolution and supersolution residuals both favour the comparison inequality, including a
nonnegative measure in the supersolution residual.
\end{proof}

\begin{lemma}\label{phsig:reflection}
Let $u$ have bounded nonnegative compactly supported initial value
$u_0$, with $\operatorname{supp}u_0\subset B_{R_0}$ for some
$R_0>0$. Then
\begin{equation}\label{phsig:radial-comparison}
 u(x,t)\le u(y,t)
 \quad\text{whenever }|x|\ge|y|+2R_0\text{ and }t>0.
\end{equation}
\end{lemma}

\begin{proof}
Fix a unit vector $e$ and $\lambda\ge R_0$. For
$x\cdot e>\lambda$, define
$x^\lambda=x-2(x\cdot e-\lambda)e$. On this half-space,
$u_0(x)=0\le u_0(x^\lambda)$, and the two solutions
$u(x,t)$ and $u(x^\lambda,t)$ have equal traces on its boundary
plane. On any fixed finite time interval, finite propagation
places both supports in a bounded set. Choose a bounded domain
whose boundary agrees with the plane near those supports and
closes smoothly in a region where both functions vanish.
Lemma~\ref{phsig:boundary-comparison} gives
\begin{equation}\label{phsig:plane-comparison}
 u(x,t)\le u(x^\lambda,t)
       \quad\text{ for }x\cdot e>\lambda\text{ and }t>0.
\end{equation}
The finite time interval was arbitrary, which gives the displayed
time range.

For $x,y$ as in \eqref{phsig:radial-comparison}, set
\[
 e=\frac{x-y}{|x-y|},\qquad
 \lambda=\frac{|x|^2-|y|^2}{2|x-y|}.
\]
Since $|x-y|\le|x|+|y|$, one has
$\lambda\ge(|x|-|y|)/2\ge R_0$.
Furthermore, $x\cdot e-\lambda=|x-y|/2>0$ and
$x^\lambda=y$. Applying \eqref{phsig:plane-comparison}
proves \eqref{phsig:radial-comparison}.
\end{proof}

\begin{lemma}\label{phsig:uniform-tail}
Assume \eqref{ener:bistable}. Let $u$ have a bounded nonnegative
compactly supported initial value. Suppose that, for some $R_5>0$,
\begin{equation}\label{phsig:positive-local-error}
 \limsup_{t\to\infty}
      \|u(\cdot,t)-1\|_{L^\infty(B_{R_5})}>0.
\end{equation}
Then, for every $\tau>0$,
\begin{align}
 &\lim_{R\to\infty}\sup_{t\ge\tau}
       \sup_{|x|\ge R}u(x,t)=0,
 \label{phsig:uniform-decay}\\
 &\sup_{t\ge\tau}\|\nabla u(\cdot,t)^m\|_{L^2(\R^n)}<\infty,
 \qquad
 \int_\tau^\infty\!\int_{\R^n}
       |\partial_tu^{(m+1)/2}|^2\,dx\,dt<\infty.
 \label{phsig:uniform-energy}
\end{align}
\end{lemma}

\begin{proof}
Choose $R_0>0$ with $\operatorname{supp}u_0\subset B_{R_0}$,
and let $b$ be defined by \eqref{ener:potential-root}.
Fix $\eta\in(a,b)$, and choose the invading radius $R_\eta$
from Lemma~\ref{ener:all-plateaux}. Put $R_1=R_\eta+2R_0$.
If $u(x,t)\ge\eta$ at a point with $|x|\ge R_1$,
Lemma~\ref{phsig:reflection} gives
$u(y,t)\ge\eta$ throughout $B_{R_\eta}$. The invasion
criterion would then apply. Thus
\begin{equation}\label{phsig:exterior-height}
 u(x,t)<\eta\quad\text{ for }|x|\ge R_1\text{ and }t>0.
\end{equation}

By \eqref{ener:potential-root}, $-F$ is nonnegative on
$[0,\eta]$, while $F(s)\le F(1)$ for every $s\ge0$.
Consequently, with
\[
 C_1=F(1)|B_{R_1}|,\qquad
 C_2=\mathcal E(u(\cdot,\tau))+C_1,
\]
Proposition~\ref{ener:actual-energy} and
\eqref{phsig:exterior-height} give
\begin{equation}\label{phsig:potential-bound}
 \frac12\int_{\R^n}|\nabla u(x,t)^m|^2\,dx
 +\int_{|x|>R_1}[-F(u(x,t))]\,dx
 \le C_2\quad\text{ for every }t\ge\tau.
\end{equation}
Indeed, the omitted part of the potential integral is bounded
below by $-C_1$. In particular,
$\mathcal E(u(\cdot,t))\ge-C_1$, and the same energy inequality
gives both assertions in \eqref{phsig:uniform-energy}.

For $0<\delta<\eta$, define
$C_3(\delta)=\min_{\delta\le s\le\eta}[-F(s)]>0$ and
$\omega_n=|B_1|$. If $u(x,t)\ge\delta$ and
$r=|x|>R_1+2R_0$, then \eqref{phsig:radial-comparison}
and \eqref{phsig:exterior-height} imply
$\delta\le u(y,t)<\eta$ on
$B_{r-2R_0}\setminus\overline B_{R_1}$.
Applying \eqref{phsig:potential-bound} on this annulus yields
\[
 C_3(\delta)\omega_n\bigl((r-2R_0)^n-R_1^n\bigr)\le C_2.
\]
Hence every such point satisfies
\begin{equation}\label{phsig:level-radius}
 |x|\le
 2R_0+\left(R_1^n+\frac{C_2}{\omega_nC_3(\delta)}\right)^{1/n}.
\end{equation}
The right side is independent of $t\ge\tau$.
For each prescribed positive upper bound, choose a smaller
$\delta\in(0,\eta)$ and then use the radius in
\eqref{phsig:level-radius}. This proves
\eqref{phsig:uniform-decay}.
\end{proof}

\begin{lemma}\label{phsig:fixed-support}
Under the hypotheses of Lemma~\ref{phsig:uniform-tail}, suppose
also that \eqref{ener:absorption} holds. For every $\tau>0$
there is a finite $R_4>0$ such that
$\operatorname{supp}u(\cdot,t)\subset\overline B_{R_4}$
for every $t\ge\tau$.
\end{lemma}

\begin{proof}
Choose $0<\delta<\delta_0$, with $\delta_0$ as in
\eqref{ener:absorption}. For $0\le z\le\delta^m$, define
\[
 h(z)=-f(z^{1/m}),\qquad
 H(z)=\int_0^zh(\zeta)\,d\zeta=-F(z^{1/m}),\qquad
 K(z)=\int_0^z\frac{d\zeta}{\sqrt{2H(\zeta)}}.
\]
Set $\ell=K(\delta^m)<\infty$. By
\eqref{phsig:uniform-decay}, choose $R_2>0$ such that
$u(x,t)\le\delta$ for $|x|\ge R_2$ and $t\ge\tau$.
Finite propagation at time $\tau$ permits a choice $R_3>R_2$
with $\operatorname{supp}u(\cdot,\tau)\subset B_{R_3}$.

Define $w(s)=K^{-1}(\ell-s)$ for $0\le s\le\ell$ and
$w(s)=0$ for $s\ge\ell$. Differentiating on $(0,\ell)$ gives
\begin{equation}\label{phsig:absorption-profile}
 w'=-\sqrt{2H(w)},\qquad w''=h(w),\qquad
 w(\ell)=w'(\ell)=w''(\ell)=0.
\end{equation}
For $r\ge R_2$, set
\[
 W(r)=
 \begin{cases}
 \delta^m,&R_2\le r\le R_3,\\
 w(r-R_3),&R_3<r<R_3+\ell,\\
 0,&r\ge R_3+\ell.
 \end{cases}
\]
By \eqref{phsig:absorption-profile},
$W''+(n-1)W'/r\le h(W)$ on each open piece. At $r=R_3$,
the radial derivative jumps from zero to a negative value, so its
contribution to the distributional Laplacian is nonpositive.
At $r=R_3+\ell$, both one-sided derivatives vanish. It follows
that $V(x)=W(|x|)^{1/m}$ is a stationary weak supersolution on
$\{|x|>R_2\}$.

On the inner boundary, $V=\delta\ge u$ for every $t\ge\tau$.
At time $\tau$, the choice of $R_3$ gives $V\ge u$ throughout
the exterior domain. Fix a finite later time and place an outer
boundary beyond the supports of both functions up to that time.
Lemma~\ref{phsig:boundary-comparison} on the resulting annulus
gives $u\le V$. Since the later time is arbitrary, the same
comparison holds for all $t\ge\tau$.
Taking $R_4=R_3+\ell$ proves the assertion.
\end{proof}

\begin{theorem}\label{phsig:stationary-limits}
Assume \eqref{ener:bistable}. Let $u$ have bounded nonnegative
compactly supported initial data and satisfy
\eqref{phsig:positive-local-error} for some $R_5>0$.
Then $\omega(u)$ is a nonempty compact
connected subset of $C_0(\R^n)$, every $U\in\omega(u)$ is
nonnegative and satisfies, in distributions,
\begin{equation}\label{phsig:stationary-equation}
 \Delta U^m+f(U)=0\quad\text{in }\R^n,
 \qquad U(x)\to0\quad\text{as }|x|\to\infty,
\end{equation}
and
\begin{equation}\label{phsig:distance-to-omega}
 \inf_{U\in\omega(u)}\|u(\cdot,t)-U\|_\infty\to0
          \quad\text{as }t\to\infty.
\end{equation}
Every $U\in\omega(u)$ satisfies $U^m\in H^1_{\loc}(\R^n)$,
$\nabla U^m\in L^2(\R^n)$ and $F(U)\in L^1(\R^n)$.
If, in addition,
$\limsup_{t\to\infty}\|u(\cdot,t)\|_\infty>0$,
then every $U\in\omega(u)$ satisfies $\|U\|_\infty\ge a$.
Under \eqref{ener:absorption}, the supports of the orbit for
$t\ge0$ lie in one fixed ball. For $n\ge2$, every nonzero
member of $\omega(u)$ then has the finite decomposition
\eqref{phsig:main-stationary-sum}--\eqref{phsig:main-component-equation}.
\end{theorem}

\begin{proof}
Fix $\tau>0$. The uniform H\"older estimates in
Lemma~\ref{lem:weak:uniform-holder} and
\eqref{phsig:uniform-decay} imply precompactness of
$\{u(\cdot,t):t\ge\tau\}$ in $C_0(\R^n)$.
Indeed, the Arzel\`a--Ascoli theorem gives convergence on each fixed ball. The uniform tail bound then gives convergence in the uniform norm on $\R^n$. These same estimates give
continuity of $t\mapsto u(\cdot,t)$ in that norm away from
time zero. Therefore the closures of the late-time orbits are
nested nonempty compact connected sets. Their intersection is $\omega(u)$; hence $\omega(u)$ is nonempty, compact and connected.
If \eqref{phsig:distance-to-omega} failed, precompactness would
give a sequence of times with a uniform limit in $\omega(u)$
and with distance from $\omega(u)$ bounded below by a positive
number. This proves \eqref{phsig:distance-to-omega}.

Let $t_j\to\infty$. By the same compactness argument in
space-time, a subsequence satisfies
\[
 u(x,t_j+s)\to V(x,s)
 \quad\text{uniformly on }\R^n\times[-1,1].
\]
Put $q=u^{(m+1)/2}$. For a fixed ball $B$ and
$-1\le s_1<s_2\le1$, the time regularity furnished by
Proposition~\ref{ener:actual-energy} gives
\[
 \|q(\cdot,t_j+s_2)-q(\cdot,t_j+s_1)\|_{L^2(B)}^2
 \le(s_2-s_1)
       \int_{t_j-1}^{t_j+1}\!\int_{\R^n}|q_t|^2\,dx\,dt.
\]
The right side tends to zero by
\eqref{phsig:uniform-energy}. Uniform convergence identifies
the local $L^2$ limits of the powers of $u$, so $V$ is independent
of $s$. Write $V(x,s)=U(x)$.

For $\psi\in C_c^\infty(\R^n)$, integrate the weak equation
between $t_j-1$ and $t_j+1$:
\[
 \int_{\R^n}[u(x,t_j+1)-u(x,t_j-1)]\psi(x)\,dx
 =\int_{-1}^1\!\int_{\R^n}
       [u(x,t_j+s)^m\Delta\psi(x)
                        +f(u(x,t_j+s))\psi(x)]\,dx\,ds.
\]
In view of uniform convergence and the compact support of $\psi$,
the left side tends to zero and the right side tends to
$2\int_{\R^n}[U^m\Delta\psi+f(U)\psi]$.
The limiting weak identity is the stationary equation in \eqref{phsig:stationary-equation}. The uniform tail bound \eqref{phsig:uniform-decay} implies decay at spatial infinity. Moreover, the gradient bound in
\eqref{phsig:uniform-energy} gives
$U^m\in H^1_{\loc}(\R^n)$ and $\nabla U^m\in L^2(\R^n)$
by weak compactness and local uniform convergence.
On the fixed ball $B_{R_1}$ from
\eqref{phsig:exterior-height}, boundedness makes $F(U)$ integrable.
Outside this ball, $U\le\eta<b$; Fatou's lemma applied to
\eqref{phsig:potential-bound} therefore gives integrability of
$-F(U)$ there. Thus $F(U)\in L^1(\R^n)$.

If $\limsup_{t\to\infty}\|u(\cdot,t)\|_\infty>0$,
Corollary~\ref{cor:bar:below-ignition}, with $\theta=a$,
gives $\|u(\cdot,t)\|_\infty>a$ at every finite time.
Passing to a uniform limit yields $\|U\|_\infty\ge a$.
Under the finite absorption integral condition \eqref{ener:absorption}, Lemma~\ref{phsig:fixed-support} with $\tau=1$ bounds the support by one fixed ball for $t\ge1$. Finite propagation on $[0,1]$
enlarges this to one support ball for all $t\ge0$.
For $n\ge2$, Theorem~\ref{classstat:decaying} then gives the
stated finite decomposition of every nonzero limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{phsig:main}]
By \eqref{intro:bistable}, the hypotheses of
Proposition~\ref{phsig:endpoints} hold with $\theta=a$;
Lemma~\ref{ener:all-plateaux} gives a compactly supported initial plateau whose solution invades. Hence \eqref{phsig:main-intervals} follows.
For $\sigma\in\mathcal T$, the solution belongs to the
complements of both open alternatives. Thus
Theorem~\ref{phsig:stationary-limits} gives
\eqref{phsig:main-approach} and
\eqref{phsig:main-stationary-equation}, together with compactness
and connectedness of $\omega(u_\sigma)$. The integral in
\eqref{intro:finite-integral} is exactly
\eqref{ener:absorption}. When it is finite,
Lemma~\ref{phsig:fixed-support} and
Theorem~\ref{phsig:stationary-limits} give
\eqref{phsig:main-support}, \eqref{phsig:main-stationary-sum}
and \eqref{phsig:main-component-equation}.
\end{proof}

\paragraph{Linear absorption near zero.}
For the next two statements, let $u$ satisfy the hypotheses of
Theorem~\ref{phsig:stationary-limits}. Assume that there are
$\kappa>0$ and $\delta\in(0,a)$ such that
\begin{equation}\label{r6abs:linear-absorption}
 f(s)\le-\kappa s\quad\text{for }0\le s\le\delta.
\end{equation}
Define
\begin{equation}\label{r6abs:stationary-support-union}
 \mathcal S=\overline{\bigcup_{U\in\omega(u)}\operatorname{supp}U},
 \qquad W=u^m,\qquad q=u^{(m+1)/2}.
\end{equation}
By Lemma~\ref{ener:integral-examples}, \eqref{r6abs:linear-absorption}
makes the integral in \eqref{ener:absorption} finite. Theorem~\ref{phsig:stationary-limits}
therefore places the supports of the orbit and every member of
$\omega(u)$ in one fixed ball. In particular, $\mathcal S$ is compact.

\begin{corollary}\label{r6abs:exponential-outside-limits}
For every compact set $K\subset\mathbb R^n\setminus\mathcal S$
there are constants $C_1,C_2>0$ and a time $T_K>0$ such that
\begin{equation}\label{r6abs:local-decay}
 \sup_{x\in K}u(x,t)\le C_1e^{-\kappa t/4}
 \quad\text{for }t\ge T_K
\end{equation}
and
\begin{equation}\label{r6abs:flux-tail}
 \int_t^\infty\!\int_K
      \bigl(|\nabla W|^2+u^{m+1}\bigr)\,dx\,ds
 \le C_2e^{-\kappa(m+1)t/4}
 \quad\text{for }t\ge T_K.
\end{equation}
\end{corollary}

\begin{proof}
Every $U\in\omega(u)$ vanishes on
$\mathbb R^n\setminus\mathcal S$. By
\eqref{phsig:distance-to-omega}, $u(\cdot,t)$ tends to zero
uniformly on every compact subset of this open set.
Cover $K$ by finitely many balls $B_{L_j/2}(x_j)$ whose larger
closed balls $\overline B_{L_j}(x_j)$ lie in that open set.
For each $j$, choose $\varepsilon_j\in(0,\delta]$ with
\[
 \frac{m}{m-1}\varepsilon_j^{m-1}\le C_3L_j^2/4,
 \qquad C_3=\frac{(m-1)\kappa}{8\{n(m-1)+2\}}.
\]
The uniform convergence to zero on the finitely many larger closed balls allows us to choose one time $T_K$ after which $u\le\varepsilon_j$ on each such ball.
Lemma~\ref{r6abs:local-exponential} gives
\eqref{r6abs:local-decay} on their smaller balls.

Choose $\psi\in C_c^\infty(\mathbb R^n\setminus\mathcal S)$
with $0\le\psi\le1$ and $\psi=1$ near $K$.
Apply \eqref{r6abs:local-decay}, already proved for arbitrary
compact sets, to $\operatorname{supp}\psi$.
After increasing $T_K$, one has $u\le\delta$ there for
every $t\ge T_K$. Testing the weak equation by $\psi^2W$
and using the convex chain rule gives, for $T_K\le t<T_1$,
\begin{align*}
 \frac1{m+1}\int\psi^2u(T_1)^{m+1}
 +\int_t^{T_1}\!\int\psi^2|\nabla W|^2
 &=\frac1{m+1}\int\psi^2u(t)^{m+1}
   -2\int_t^{T_1}\!\int\psi W\nabla\psi\cdot\nabla W\\
 &\quad+\int_t^{T_1}\!\int\psi^2f(u)W.
\end{align*}
The last integral is nonpositive. Young's inequality therefore yields
\[
 \frac12\int_t^{T_1}\!\int\psi^2|\nabla W|^2
 \le\frac1{m+1}\int\psi^2u(t)^{m+1}
       +2\int_t^{T_1}\!\int W^2|\nabla\psi|^2.
\]
By \eqref{r6abs:local-decay}, the two terms on the right are
bounded by a constant times $e^{-\kappa(m+1)t/4}$, uniformly
in $T_1>t$; here $2m>m+1$.
Letting $T_1\to\infty$ proves the gradient part of
\eqref{r6abs:flux-tail}. Integrating
\eqref{r6abs:local-decay} to the power $m+1$ proves its other part.
\end{proof}

For $\chi\in C_c^\infty(\mathbb R^n)$ and $1\le i\le n$, define
\begin{equation}\label{r6abs:localized-error}
 R_{\chi,i}(t)=
 -\int(\nabla\chi\cdot\nabla W)\partial_iW
 +\frac12\int\partial_i\chi\,|\nabla W|^2
 -\int\partial_i\chi\,F(u).
\end{equation}
All spatial integrals in this display are over $\mathbb R^n$.

\begin{proposition}\label{r6abs:localized-translation}
For every $\chi\in C_c^\infty(\mathbb R^n)$ and every $i$,
\begin{equation}\label{r6abs:localized-identity}
 \frac{4m}{(m+1)^2}\int\chi q_t\partial_iq
       =R_{\chi,i}(t)
 \quad\text{for almost every }t>0.
\end{equation}
If $\operatorname{supp}\nabla\chi$ is disjoint from
$\mathcal S$, there are $C_3>0$ and $T_\chi>0$ such that
\begin{equation}\label{r6abs:localized-error-tail}
 \int_t^\infty |R_{\chi,i}(s)|\,ds
 \le C_3e^{-\kappa(m+1)t/4}
 \quad\text{for }t\ge T_\chi.
\end{equation}
\end{proposition}

\begin{proof}
Fix $0<S<T$. Take a smooth ball containing
$\operatorname{supp}\chi$ and all supports of $u$ on $[S,T]$,
with a zero collar for $u$ at its boundary.
Use the regularised Dirichlet solutions $v_\varepsilon$ from the
proof of Lemma~\ref{r6centre:entropy-orthogonality}.
Let $g$ be the bounded-range extension of $f$ used in that proof. Set
\[
 \begin{gathered}
 A_\varepsilon(s)=(s+\varepsilon)^m-\varepsilon^m,\qquad
 W_\varepsilon=A_\varepsilon(v_\varepsilon),\\
 q_\varepsilon=(v_\varepsilon+\varepsilon)^{(m+1)/2}
                  -\varepsilon^{(m+1)/2},\qquad
 F_\varepsilon(s)=\int_0^sA_\varepsilon'(r)g(r)\,dr.
 \end{gathered}
\]
The convergence estimates in Lemma~\ref{r6centre:entropy-orthogonality} give $\nabla W_\varepsilon\to\nabla W$ and $\nabla q_\varepsilon\to\nabla q$ strongly, and $(q_\varepsilon)_t\rightharpoonup q_t$ weakly, in space-time $L^2$ on the chosen ball times $(S,T)$.
Multiplication of the regularised equation by
$\chi\partial_iW_\varepsilon$ gives
\[
 \frac{4m}{(m+1)^2}\int\chi(q_\varepsilon)_t
                                  \partial_iq_\varepsilon
 =-\int(\nabla\chi\cdot\nabla W_\varepsilon)
                                      \partial_iW_\varepsilon
   +\frac12\int\partial_i\chi|\nabla W_\varepsilon|^2
   -\int\partial_i\chi F_\varepsilon(v_\varepsilon).
\]
Multiply by a smooth time test supported in $(S,T)$.
The stated strong and weak convergences pass the gradient terms
and the left side to their limits. Bounded convergence of the
densities passes the potential term to $F(u)$, as in that same
proof. Thus \eqref{r6abs:localized-identity} holds in time
distributions. Every term is locally integrable in time, so it
holds almost everywhere. A countable exhaustion proves it on
$(0,\infty)$.

Now put $K=\operatorname{supp}\nabla\chi$ and suppose
$K\cap\mathcal S=\varnothing$.
Local Lipschitz continuity and $f(0)=0$ give
$|F(s)|\le C_1s^{m+1}$ for all sufficiently small $s$.
Hence \eqref{r6abs:localized-error} gives, at all sufficiently
large times,
\[
 |R_{\chi,i}(t)|\le C_2\int_K
                 (|\nabla W|^2+u^{m+1}).
\]
Integrating the differential inequality and applying \eqref{r6abs:flux-tail} proves
\eqref{r6abs:localized-error-tail}.
\end{proof}

\begin{corollary}\label{phsig:radial-threshold}
Let $n\ge2$ and $m>1$, and assume \eqref{ener:bistable} and
\eqref{phsig:phi1}--\eqref{phsig:phi3}. Suppose in addition
that every $\phi_\sigma$ is radial and nonincreasing about the
same point. Then $\sigma_-=\sigma_+=\sigma_*$ for some
$\sigma_*\in(0,\infty]$. If $\sigma_*<\infty$, then
$u_{\sigma_*}(\cdot,t)$ converges uniformly as $t\to\infty$
to one nonzero radial nonincreasing stationary function, and
that function has compact support precisely when
\eqref{ener:absorption} holds.
\end{corollary}

\begin{proof}
Translate the common centre to the origin. By
Lemma~\ref{phsig:local-family}, the family satisfies the continuity
and local support requirements in \eqref{pf:family}.
For $\sigma_1<\sigma_2$, continuity of the two initial functions
and \eqref{phsig:phi2} give
$\|\phi_{\sigma_2}-\phi_{\sigma_1}\|_{L^1}>0$.
Thus Theorem~\ref{pf:general-bistable} applies and shows that
$\mathcal T$ has at most one member. Proposition~\ref{phsig:endpoints}
then gives $\sigma_-=\sigma_+$, with a finite common endpoint
belonging to $\mathcal T$. The critical limit and its support
criterion follow from Theorem~\ref{pf:general-bistable}.
\end{proof}

\subsection{Order and location of compact stationary components}
\label{phgeom:section}

Throughout this subsection, assume $n\ge2$, $m>1$,
\eqref{intro:bistable}, and \eqref{intro:finite-integral}.
Theorem~\ref{classstat:decaying} represents every nonzero bounded
stationary function tending to zero at infinity as a finite sum of
radial functions on pairwise disjoint positive balls. We first
determine exactly how two such functions can be ordered.

\begin{lemma}\label{phgeom:component-order}
Let $U,V$ be bounded nonnegative stationary functions tending to zero
at infinity, with $U\le V$. Each positive component of $U$ is a
positive component of $V$, and the two functions agree on that
component. Equivalently, $U$ is a sum of some of the components in
the representation of $V$ given by
Theorem~\ref{classstat:decaying}.
\end{lemma}

\begin{proof}
Choose a positive component of $U$. By
Theorem~\ref{classstat:decaying}, it is a ball $B_R(a)$ on which
$U$ equals a strictly decreasing radial function. Since $U\le V$,
this connected ball lies in one positive component $B_S(b)$ of
$V$. Let $Q$ and $P$ denote the respective radial functions,
centred at the origin and extended by zero. Thus
\begin{equation}\label{phgeom:component-comparison}
 Q(x-a)\le P(x-b)\quad\text{for every }x\in\R^n,
 \qquad |a-b|+R\le S.
\end{equation}
If $R=S$, the ball inclusion gives $a=b$, and
Lemma~\ref{ener:radius-uniqueness} gives $Q=P$.

Suppose $R<S$. If $|a-b|=S-R$, let $e$ be the unit vector from
$b$ to $a$. At the points $x=b+(S-d)e$, where $d>0$ is small,
\eqref{phgeom:component-comparison} gives
$Q(R-d)\le P(S-d)$. This contradicts
Lemma~\ref{ener:boundary-radius-order}. It remains to consider
$|a-b|<S-R$.

Translate $b$ to the origin and define
\[
 D=B_{S-R},\qquad
 A=\{z\in D:Q(x-z)\le P(x)\text{ for every }x\in\R^n\}.
\]
The set $A$ is nonempty by \eqref{phgeom:component-comparison}
and is relatively closed in $D$ by uniform continuity of $Q$.
Fix $z\in A$ and put
$d_z(x)=P(x)^m-Q(x-z)^m$. In $B_S$, this nonnegative function
satisfies
\[
 \Delta d_z+c_z(x)d_z=0,
\]
where $c_z$ is the divided difference of $g(s)=f(s^{1/m})$,
with an arbitrary bounded value assigned at equal arguments.
To bound $c_z$ on a compact set $K\subset B_S$, put $\delta_K=\min_K P^m>0$. Where $d_z<\delta_K/2$, both $P^m(x)$ and $Q(x-z)^m$ are at least $\delta_K/2$ and at most $\|P\|_\infty^m$, so local Lipschitz continuity of $g$ bounds the divided difference. Where $d_z\ge\delta_K/2$, we have $|c_z|\le4\sup_{0\le s\le\|P\|_\infty^m}|g(s)|/\delta_K$.

The strong minimum principle therefore gives $d_z>0$ in $B_S$.
Here $d_z$ is positive wherever $Q(x-z)=0$ inside $B_S$, so the
identically zero alternative is excluded. Choose a compact
neighbourhood of $\overline B_R(z)$ contained in $B_S$.
The positive minimum of $d_z$ on that neighbourhood and uniform
continuity of $Q^m$ preserve the order under all sufficiently
small changes of $z$. Outside the neighbourhood, the nearby
translate of $Q$ vanishes. Hence $A$ is relatively open in $D$.
Connectedness of $D$ now gives $A=D$.

Letting $z$ approach a point of $\partial D$ preserves the order
by continuity and gives the internally tangent configuration
already excluded. Thus $R=S$, and the first part of the proof
gives equality of the two selected components. Repeating the
argument for each component of $U$ proves the lemma.
\end{proof}

For a nonzero bounded nonnegative compactly supported datum $u_0$, define
\begin{equation}\label{phgeom:initial-hull}
 K_0=\overline{\operatorname{co}}(\operatorname{ess\,supp}u_0).
\end{equation}
The essential support is the complement of the union of the open
sets on which $u_0$ vanishes almost everywhere. Thus $K_0$ is a
nonempty compact convex set.

\begin{lemma}\label{phgeom:centres}
Let $u$ solve \eqref{eq:model} with the datum $u_0$ in
\eqref{phgeom:initial-hull}. Suppose that, along times
$t_j\to\infty$, the functions $u(\cdot,t_j)$ converge locally
uniformly to a bounded stationary function $U$ tending to zero
at infinity. Every centre of a positive component of $U$
belongs to $K_0$.
\end{lemma}

\begin{proof}
For $e\in\mathbb S^{n-1}$, put
$h(e)=\max_{y\in K_0}y\cdot e$. If $\lambda\ge h(e)$,
the initial function vanishes in the half-space
$\{x:x\cdot e>\lambda\}$. The half-space comparison in
Lemma~\ref{lem:bar:halfspace-comparison}, applied as in the
proof of Lemma~\ref{phsig:reflection}, therefore gives
\begin{equation}\label{phgeom:limit-reflection}
 U(x)\le U\bigl(x-2(x\cdot e-\lambda)e\bigr)
 \quad\text{for }x\cdot e>\lambda,
\end{equation}
after passage to the stated locally uniform limit.

Let $B_R(a)$ be a positive component of $U$. If $a\notin K_0$,
separation from the compact convex set gives a unit vector $e$
with $a\cdot e>h(e)$. Choose
$\lambda\in(h(e),a\cdot e)$ sufficiently close to $a\cdot e$
that $2(a\cdot e-\lambda)<R$. The reflection of $a$ is then a
distinct point of the same ball $B_R(a)$. All other components
vanish at both points. Strict radial decrease of the selected
component contradicts \eqref{phgeom:limit-reflection} at $a$.
Consequently $a\in K_0$.
\end{proof}

Let $b\in(a,1)$ be the unique zero of $F$ on $(a,1)$, and set
\begin{equation}\label{phgeom:radius-constants}
 C_1=\max_{0\le s\le1}f(s)>0,\qquad
 r_0=\left(\frac{2nb^m}{C_1}\right)^{1/2}.
\end{equation}
Choose $\eta\in(a,b)$ and an invading plateau radius $L_\eta$
from Lemma~\ref{ener:all-plateaux}. Define
\begin{equation}\label{phgeom:upper-radius}
 R_0=L_\eta+
       \int_0^{\eta^m}\frac{dz}{\sqrt{-2F(z^{1/m})}}.
\end{equation}
This integral is finite by \eqref{intro:finite-integral}, since
$F<0$ on $(0,b)$.

\begin{proposition}\label{phgeom:radius-bounds}
Every compact radial nonincreasing nonzero stationary function
has support radius $R$ satisfying $r_0<R<R_0$.
Suppose, in addition, that
$\operatorname{ess\,supp}u_0\subset\overline B_A(x_0)$,
where $A>0$, and that $U$ is a decaying stationary limit as in
Lemma~\ref{phgeom:centres}. If $U$ has $k$ positive components,
then
\begin{equation}\label{phgeom:packing}
 k\le\left(1+\frac A{r_0}\right)^n,\qquad
 \operatorname{supp}U\subset\overline B_{A+R_0}(x_0).
\end{equation}
\end{proposition}

\begin{proof}
Let $Q$ be one such radial stationary function, and write $W=Q^m$.
By Lemma~\ref{ener:stationary-properties}, $Q(0)>b$ and
$W'<0$ on $(0,R)$. Integration of the radial equation gives
\[
 -W'(r)=r^{1-n}\int_0^r s^{n-1}f(Q(s))\,ds
       \le\frac{C_1}{n}r.
\]
Integrating again and using $W(R)=0$, we obtain
\[
 b^m<W(0)=\int_0^R-W'(r)\,dr
       \le\frac{C_1R^2}{2n}.
\]
This proves $R>r_0$ by \eqref{phgeom:radius-constants}.

Let $r_\eta\in(0,R)$ be the unique radius at which $Q=\eta$.
If $r_\eta\ge L_\eta$, then
$Q\ge\eta\mathbf1_{B_{L_\eta}}$. Comparison with the invading
solution from this plateau would give $Q\ge1$ at every fixed
point, contrary to its compact support. Hence
$r_\eta<L_\eta$. The stationary radial energy is nonnegative,
because it decreases to zero at $R$. Therefore
\[
 -W'(r)\ge\sqrt{-2F(W(r)^{1/m})}
       \quad\text{for }r_\eta\le r<R.
\]
Integration after the change of variable $z=W(r)$ yields
\[
 R-r_\eta\le
       \int_0^{\eta^m}\frac{dz}{\sqrt{-2F(z^{1/m})}}.
\]
Together with $r_\eta<L_\eta$, this proves $R<R_0$.

By Lemma~\ref{phgeom:centres}, the centres of the positive
components of $U$ lie in $\overline B_A(x_0)$. Their positive
balls are disjoint, and each has radius greater than $r_0$.
The balls of radius $r_0$ about these centres are consequently
disjoint and lie in $B_{A+r_0}(x_0)$. Comparing their volumes
gives the first inequality in \eqref{phgeom:packing}.
The upper radius bound gives its support assertion.
\end{proof}

\subsection{A negative-energy criterion for invasion}
\label{phenergy:section}

The following criterion uses the locally Lipschitz bistable signs
and positive weighted area. The classification of compactly supported stationary functions uses the integral condition at zero. For the energy argument below we instead use the integrability of stationary limits proved in Theorem~\ref{phsig:stationary-limits}.

\begin{lemma}\label{phenergy:pohozaev}
Let $n\ge2$ and $m>1$. Suppose $f$ is locally Lipschitz,
$f(0)=0$, and $U$ is a bounded nonnegative weak stationary
function. Put
\[
 W=U^m,\qquad
 g(z)=f(z^{1/m}),\qquad
 G(z)=\int_0^z g(s)\,ds=F(z^{1/m}).
\]
If $\nabla W\in L^2(\R^n)$ and $G(W)\in L^1(\R^n)$, then
\begin{equation}\label{phenergy:stationary-energy}
 \frac{n-2}{2}\int_{\R^n}|\nabla W|^2\,dx
       =n\int_{\R^n}G(W)\,dx,\qquad
 \mathcal E(U)=\frac1n\int_{\R^n}|\nabla W|^2\,dx\ge0.
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{r5ell:weak-regularity} gives $W\in C^1_{\mathrm{loc}}$.
Since $f$ is locally Lipschitz on $[0,\infty)$, the function
$g(z)=f(z^{1/m})$ is locally H\"older continuous with exponent
$1/m$, including at zero. Interior Schauder estimates therefore
give $W\in C^2_{\mathrm{loc}}(\R^n)$.
Define the vector field
\[
 X=(x\cdot\nabla W)\nabla W
       -\frac{x}{2}|\nabla W|^2+xG(W).
\]
Since $\Delta W+g(W)=0$, differentiation gives
\begin{equation}\label{phenergy:divergence}
 \operatorname{div}X
       =\frac{2-n}{2}|\nabla W|^2+nG(W).
\end{equation}
For $r>0$, set
\[
 A(r)=\int_{\partial B_r}
             \bigl(|\nabla W|^2+|G(W)|\bigr)\,dS.
\]
The hypotheses imply $\int_1^\infty A(r)\,dr<\infty$.
There is consequently a sequence $R_j\to\infty$ with
$R_jA(R_j)\to0$. Indeed, a positive lower bound for $rA(r)$
at all sufficiently large radii would make this integral diverge.

The divergence theorem applied to \eqref{phenergy:divergence}
on $B_{R_j}$ has a boundary term bounded by
\[
 \left|\int_{\partial B_{R_j}}X\cdot\nu\,dS\right|
       \le\frac32R_jA(R_j)\to0.
\]
Since $|\nabla W|^2$ and $G(W)$ belong to $L^1(\R^n)$, the volume integrals in \eqref{phenergy:divergence} converge as $R_j\to\infty$. The vanishing boundary integral gives $n\int_{\R^n}G(W)\,dx=(n-2)\int_{\R^n}|\nabla W|^2\,dx/2$. Substituting this equality into $\mathcal E(U)$ gives the second identity in \eqref{phenergy:stationary-energy}. This is the Pohozaev calculation
\cite{Pohozaev1965} with the boundary terms justified by the
two stated integrability assumptions.
\end{proof}

\begin{theorem}\label{phenergy:invasion}
Assume $n\ge2$, $m>1$, and \eqref{intro:bistable}.
Let $u$ solve \eqref{eq:model} from a bounded nonnegative
compactly supported datum. If
$\mathcal E(u(\cdot,T))<0$ at some $T>0$, then $u$ invades.
The same conclusion holds if $u_0^m\in H^1(\R^n)$ and
$\mathcal E(u_0)<0$.
\end{theorem}

\begin{proof}
Suppose the solution satisfies
\eqref{phsig:positive-local-error} for some $R_5>0$. By
Lemma~\ref{phsig:uniform-tail}, there is a fixed ball $B_{R_1}$
such that $F(u(x,t))\le0$ outside that ball for all positive
times. The same lemma bounds the flux gradient and the integral
of $-F(u)$ outside $B_{R_1}$, uniformly after each positive
time. By Theorem~\ref{phsig:stationary-limits}, we can therefore choose times $t_j\to\infty$ and a bounded stationary function $U$ with
\[
 u(\cdot,t_j)\to U\quad\text{uniformly},\qquad
 \nabla U^m\in L^2(\R^n),\qquad F(U)\in L^1(\R^n).
\]
Lemma~\ref{phenergy:pohozaev} gives $\mathcal E(U)\ge0$.

Set $F_+(s)=\max\{F(s),0\}$ and
$F_-(s)=\max\{-F(s),0\}$. The function $F_+(u(\cdot,t_j))$
vanishes outside $B_{R_1}$, and uniform convergence gives
\[
 \int_{\R^n}F_+(u(x,t_j))\,dx
       \to\int_{\R^n}F_+(U(x))\,dx.
\]
Weak lower semicontinuity for the flux gradients and Fatou's
lemma for $F_-$ now yield
\begin{equation}\label{phenergy:lower-semicontinuity}
 \mathcal E(U)\le
       \liminf_{j\to\infty}\mathcal E(u(\cdot,t_j)).
\end{equation}
By Proposition~\ref{ener:actual-energy}, the right side is at
most $\mathcal E(u(\cdot,T))<0$. This contradicts
$\mathcal E(U)\ge0$. Consequently
$\|u(\cdot,t)-1\|_{L^\infty(B_R)}\to0$ for every $R>0$,
which is local uniform convergence to one.

If $u_0^m\in H^1$ and $\mathcal E(u_0)<0$, the last assertion
of Proposition~\ref{ener:actual-energy} gives negative energy
at every positive time. The first part of the proof applies.
\end{proof}

\begin{corollary}\label{phenergy:parameter-bound}
Under the reaction and family assumptions of
Theorem~\ref{phsig:main}, suppose that for some $\sigma_0>0$
either $\mathcal E(u_{\sigma_0}(\cdot,T))<0$ at a positive
time, or $\phi_{\sigma_0}^m\in H^1(\R^n)$ and
$\mathcal E(\phi_{\sigma_0})<0$. Then
$\sigma_+<\sigma_0<\infty$.
\end{corollary}

\begin{proof}
Theorem~\ref{phenergy:invasion} gives
$\sigma_0\in\mathcal P$. Since
$\mathcal P=(\sigma_+,\infty)$ by
\eqref{phsig:main-intervals}, the stated strict bound follows.
\end{proof}

\subsection{Limiting energies along ordered families}
\label{phlevels:section}

The energy has the same value at every stationary limit of a solution
with fixed support. Combining the limiting energy with the order of stationary components allows us to distinguish the stationary limits along the parameter interval $\mathcal T$.

\begin{lemma}\label{phlevels:energy-on-omega}
Let $n\ge2$ and $m>1$, and assume
\eqref{intro:bistable} and \eqref{intro:finite-integral}.
Let $u$ have bounded nonnegative compactly supported initial data
and satisfy \eqref{phsig:positive-local-error} for some $R_5>0$.
For every $U\in\omega(u)$,
\begin{equation}\label{phlevels:energy-identity}
 \mathcal E(U)=
       \lim_{t\to\infty}\mathcal E(u(\cdot,t)).
\end{equation}
\end{lemma}

\begin{proof}
By Theorem~\ref{phsig:stationary-limits}, one ball contains the
support of $u(\cdot,t)$ for every $t\ge0$.
Choose a larger smooth ball $\Omega$ whose boundary has a fixed
zero collar for the flux. Proposition~\ref{ener:actual-energy}
and the lower energy bound in Lemma~\ref{phsig:uniform-tail}
show that the limit on the right side of
\eqref{phlevels:energy-identity} exists and is finite.

We first justify the test by $u^m$ at almost every time. For every
$0<S<T<\infty$,
\[
 u\in H^1((S,T);H^{-1}(\Omega)),\qquad
 u^m\in L^2((S,T);H^1_0(\Omega)).
\]
Indeed, the weak equation gives
$u_t=\Delta u^m+f(u)$ in $L^2((S,T);H^{-1}(\Omega))$.
Define $B(s)=s^{m+1}/(m+1)$ for $s\ge0$. By convexity,
\begin{align*}
 \int_\Omega u(x,t)^m[u(x,t+h)-u(x,t)]\,dx
 &\le\int_\Omega[B(u(x,t+h))-B(u(x,t))]\,dx\\
 &\le\int_\Omega u(x,t+h)^m[u(x,t+h)-u(x,t)]\,dx.
\end{align*}
Multiply by a nonnegative smooth time test supported in $(S,T)$,
divide by $h>0$, and let $h\downarrow0$. The difference quotients
of $u$ converge to $u_t$ in $L^2(H^{-1})$, while the time
translations of $u^m$ converge in $L^2(H^1_0)$. Hence both outer
expressions have the same limit. This proves
\[
 \frac{d}{dt}\int_\Omega B(u(x,t))\,dx
      =\langle u_t,u^m\rangle_{H^{-1},H^1_0}
\]
in distributions in time. The right side is integrable, so the
primitive is absolutely continuous.

Set $q=u^{(m+1)/2}$. The time regularity in
Proposition~\ref{ener:actual-energy} and the fixed support give
$q\in H^1((S,T);L^2(\Omega))$. Thus the Hilbert-space chain
rule gives
$\frac{d}{dt}\int B(u)=\frac{2}{m+1}\int q q_t$.
Testing the weak equation with $u^m$ therefore yields
\begin{equation}\label{phlevels:flux-test}
 \int_{\R^n}|\nabla u(x,t)^m|^2\,dx
 =\int_{\R^n}f(u(x,t))u(x,t)^m\,dx
       -\frac{2}{m+1}\int_{\R^n}q(x,t)q_t(x,t)\,dx
\end{equation}
for almost every $t>0$. The flux test is valid on any compact interval of positive times, so the identity holds for almost every positive time.

Fix $U\in\omega(u)$ and choose $t_j\to\infty$ with
$u(\cdot,t_j)\to U$ uniformly. The time-translate argument in
Theorem~\ref{phsig:stationary-limits} gives, after a subsequence,
\begin{equation}\label{phlevels:translated-convergence}
 u(x,t_j+s)\to U(x)
       \quad\text{uniformly for }(x,s)\in\R^n\times[0,1].
\end{equation}
Choose absolute times $s_j\in[t_j,t_j+1]$ at which
\eqref{phlevels:flux-test} holds and
\[
 \|q_t(\cdot,s_j)\|_{L^2(\R^n)}^2
 \le2\int_{t_j}^{t_j+1}\!\int_{\R^n}|q_t|^2\,dx\,dt.
\]
The mean-value estimate on $[t_j,t_j+1]$ supplies such $s_j$; if $\int_{t_j}^{t_j+1}\|q_t(\cdot,t)\|_2^2\,dt=0$, then $q_t=0$ almost everywhere on $\R^n\times[t_j,t_j+1]$. By
\eqref{phsig:uniform-energy},
$\|q_t(\cdot,s_j)\|_2\to0$. Boundedness and the common support
give a uniform bound for $\|q(\cdot,s_j)\|_2$.
It follows from \eqref{phlevels:flux-test} and
\eqref{phlevels:translated-convergence} that
\begin{equation}\label{phlevels:gradient-limit}
 \lim_{j\to\infty}
       \int_{\R^n}|\nabla u(x,s_j)^m|^2\,dx
       =\int_{\R^n}f(U)U^m\,dx
       =\int_{\R^n}|\nabla U^m|^2\,dx.
\end{equation}
The last equality follows by testing the stationary weak equation
with $U^m\in H^1_0(\Omega)$; density justifies this test.

The flux gradients converge weakly to $\nabla U^m$ by their
uniform bound and the uniform convergence of the densities.
By \eqref{phlevels:gradient-limit}, they converge strongly in
$L^2$. Uniform convergence on the common support also gives
convergence of the potential integrals. Hence
$\mathcal E(u(\cdot,s_j))\to\mathcal E(U)$.
Since $s_j\to\infty$, we obtain \eqref{phlevels:energy-identity}.
\end{proof}

Assume \eqref{intro:bistable} and \eqref{intro:finite-integral}.
For the family in \eqref{phsig:phi1}--\eqref{phsig:phi3}, write
\begin{equation}\label{phlevels:family-energy}
 E_\sigma=
       \lim_{t\to\infty}\mathcal E(u_\sigma(\cdot,t))
       \quad\text{ for }\sigma\in\mathcal T.
\end{equation}
By the energy lemma just proved, $E_\sigma$ exists and is finite.
The radius $r_0>0$ in
\eqref{phgeom:radius-constants} depends only on $n,m$ and $f$.

\begin{theorem}\label{phlevels:family}
Let $n\ge2$ and $m>1$. Assume
\eqref{intro:bistable}, \eqref{intro:finite-integral}, and
\eqref{phsig:phi1}--\eqref{phsig:phi3}.
Then $E_\sigma>0$ for every $\sigma\in\mathcal T$, and
$\sigma\mapsto E_\sigma$ is nondecreasing on $\mathcal T$.
For $\alpha,\beta\in\mathcal T$ with $\alpha\le\beta$, choose
$A>0$ and $x_0\in\R^n$ such that
$\operatorname{supp}\phi_\beta\subset\overline B_A(x_0)$.
Then
\begin{equation}\label{phlevels:finite-image}
 \#\{E_\sigma:\alpha\le\sigma\le\beta\}
       \le\left\lfloor\left(1+\frac A{r_0}\right)^n\right\rfloor.
\end{equation}
Whenever $\sigma_1,\sigma_2\in\mathcal T$ and
$E_{\sigma_1}=E_{\sigma_2}$, one has
\begin{equation}\label{phlevels:equal-energy}
 \begin{gathered}
 \|u_{\sigma_1}(\cdot,t)-u_{\sigma_2}(\cdot,t)\|_\infty
          \to0\quad\text{as }t\to\infty,\\
 \omega(u_{\sigma_1})=\omega(u_{\sigma_2}).
 \end{gathered}
\end{equation}
For each value attained by $E_\sigma$ on $[\alpha,\beta]$,
the parameters at which it is attained form an interval.
\end{theorem}

\begin{proof}
For $\sigma\in\mathcal T$, Theorem~\ref{phsig:main} gives
a nonzero compact stationary member of $\omega(u_\sigma)$.
Lemma~\ref{phlevels:energy-on-omega} identifies its energy with
$E_\sigma$. By Lemma~\ref{phenergy:pohozaev}, each nonzero
compactly supported stationary function $Q$ satisfies
\begin{equation}\label{phlevels:positive-component-energy}
 \mathcal E(Q)=\frac1n\int_{\R^n}|\nabla Q^m|^2\,dx>0.
\end{equation}
This proves $E_\sigma>0$.

Fix $\sigma_1<\sigma_2$ in $\mathcal T$.
The compactness in Theorem~\ref{phsig:main} permits simultaneous
uniform convergence, along one sequence of times, to
$U_1\in\omega(u_{\sigma_1})$ and
$U_2\in\omega(u_{\sigma_2})$. Comparison gives $U_1\le U_2$.
By Lemma~\ref{phgeom:component-order}, every positive component
of $U_1$ is an identical component of $U_2$. The energy is additive
over the disjoint positive components, since both the flux gradients
and the potential separate on them. Thus
\eqref{phlevels:positive-component-energy} gives
$\mathcal E(U_1)\le\mathcal E(U_2)$, with equality precisely
when $U_1=U_2$. Applying Lemma~\ref{phlevels:energy-on-omega}
proves the monotonicity of $E_\sigma$.

If $E_{\sigma_1}=E_{\sigma_2}$, equality in the component energy inequality makes the two stationary limits equal along every simultaneously convergent sequence.
If the norm in \eqref{phlevels:equal-energy} stayed above a
positive number along some sequence, compactness would supply a
simultaneously convergent subsequence with unequal limits.
Therefore that norm tends to zero. Each uniform limit of one
trajectory along a sequence of times is then the limit of the
other trajectory along that same sequence, which proves equality
of their $\omega$-limit sets.

For $\alpha\le\sigma\le\beta$, comparison of the initial
data gives
$\operatorname{supp}\phi_\sigma\subset\overline B_A(x_0)$.
Proposition~\ref{phgeom:radius-bounds} therefore bounds the
number of positive components of every stationary limit by
\[
 N=\left\lfloor\left(1+\frac A{r_0}\right)^n\right\rfloor.
\]
If the set on the left side of \eqref{phlevels:finite-image}
had more than $N$ elements, choose
$\alpha\le\sigma_1<\cdots<\sigma_{N+1}\le\beta$ with
distinct limiting energies. Extract simultaneous stationary
limits for these finitely many trajectories. By
Lemma~\ref{phgeom:component-order}, their positive components
form nested finite collections. At every successive parameter,
the distinct energies give at least one additional component.
The last limit would have at least $N+1$ positive components, contrary to the bound above. This proves
\eqref{phlevels:finite-image}. Finally, every level set of a
nondecreasing real-valued function on an interval is an interval,
which proves the last assertion.
\end{proof}

\subsection{Initial families with local \texorpdfstring{$L^1$}{L1} continuity}
\label{phweak:section}

The interval and energy arguments apply to a larger class of initial
families. For every $\sigma>0$, let $\phi_\sigma$ be a bounded
nonnegative measurable function with compact essential support.
Assume
\begin{equation}\label{phweak:family}
 \begin{gathered}
 \phi_{\sigma_1}\le\phi_{\sigma_2}\text{ almost everywhere}
       \quad\text{whenever }0<\sigma_1<\sigma_2,\\
 \sigma\mapsto\phi_\sigma
       \in C((0,\infty);L^1_{\loc}(\R^n)),\qquad
 \phi_\sigma\to0\text{ in }L^1_{\loc}(\R^n)
       \quad\text{as }\sigma\downarrow0.
 \end{gathered}
\end{equation}
Write $u_\sigma$ for the corresponding weak solution and define
$\mathcal V,\mathcal P,\mathcal T,\sigma_-,\sigma_+$ by
\eqref{phsig:parameter-sets}. In the following statement, support
at time zero means essential support; at positive times it is the
support of the continuous representative.
Under \eqref{intro:bistable} and \eqref{intro:finite-integral},
define $E_\sigma$ for
$\sigma\in\mathcal T$ by \eqref{phlevels:family-energy}.

\begin{theorem}\label{phweak:main}
Let $n\ge2$ and $m>1$, and assume \eqref{intro:bistable}.
For the family in \eqref{phweak:family}, all conclusions of
Theorem~\ref{phsig:main} hold. Under
\eqref{intro:finite-integral}, all conclusions of
Theorem~\ref{phlevels:family} also hold, with essential support
in its hypothesis on $\phi_\beta$.
\end{theorem}

\begin{proof}
Fix $\sigma_0>0$. The first condition in
\eqref{phweak:family} gives
\begin{equation}\label{phweak:domination}
 0\le\phi_\sigma\le\phi_{\sigma_0}
       \quad\text{almost everywhere for }0<\sigma\le\sigma_0.
\end{equation}
Choose a bounded ball containing the essential support of
$\phi_{\sigma_0}$. The local $L^1$ continuity in
\eqref{phweak:family} is consequently global $L^1$ continuity
on every compact subinterval of $(0,\sigma_0)$.
By \eqref{phweak:domination}, every $\phi_\sigma$ for $0<\sigma\le\sigma_0$ vanishes almost everywhere outside that ball. Thus the local $L^1$ convergence to zero in \eqref{phweak:family} yields
\begin{equation}\label{phweak:small-mass}
 \|\phi_\sigma\|_{L^1(\R^n)}\to0
       \quad\text{as }\sigma\downarrow0.
\end{equation}

Let $M=\max\{1,\|\phi_{\sigma_0}\|_\infty\}$.
Comparison bounds all the corresponding solutions by $M$.
If $C_1$ is a Lipschitz constant of $f$ on $[0,M]$,
Lemma~\ref{lem:weak:comparison} gives, for $0<\sigma,\rho<\sigma_0$,
\begin{equation}\label{phweak:positive-time-integral}
 \|u_\sigma(\cdot,T)-u_\rho(\cdot,T)\|_1
       \le e^{C_1T}\|\phi_\sigma-\phi_\rho\|_1
       \quad\text{for every }T>0.
\end{equation}
For each fixed $T>0$, Lemma~\ref{lem:weak:uniform-holder}
gives a common spatial H\"older modulus, uniform in the centre
of the unit ball and in these parameters. Thus the convergence
in \eqref{phweak:positive-time-integral} implies convergence
in the uniform norm. Indeed, if the absolute difference were
at least $\varepsilon>0$ at some point, that modulus would
make it at least $\varepsilon/2$ throughout a ball whose
positive radius depends only on $\varepsilon,T,M,n,m$ and $f$.
Its integral would have a fixed positive lower bound. Thus $\sigma\mapsto u_\sigma(\cdot,T)$ is continuous in the uniform norm.

Comparison with the zero solution in Lemma~\ref{lem:weak:comparison} gives $\|u_\sigma(\cdot,1)\|_1\le e^{C_1}\|\phi_\sigma\|_1\to0$ by \eqref{phweak:small-mass}. The common spatial H\"older modulus at time one then gives $\|u_\sigma(\cdot,1)\|_\infty\to0$ as $\sigma\downarrow0$.
Corollary~\ref{cor:bar:below-ignition}, with ignition level
$a$, therefore places all sufficiently small parameters in
$\mathcal V$.
The fixed-time uniform continuity just proved makes
$\mathcal V$ and $\mathcal P$ open by the finite-time tests
in the proof of Proposition~\ref{phsig:endpoints}.
Comparison makes $\mathcal V$ downward closed and
$\mathcal P$ upward closed. The interval argument in that
proposition now gives \eqref{phsig:main-intervals}, including
all infinite endpoint cases.

For every $\sigma\in\mathcal T$, the definition in
\eqref{phsig:parameter-sets} gives
$\limsup_{t\to\infty}\|u_\sigma(\cdot,t)\|_\infty>0$
and \eqref{phsig:positive-local-error} for some $R_5>0$.
In particular, the datum is nonzero.
Theorem~\ref{phsig:stationary-limits} applies to bounded
measurable compactly supported data and gives all the stationary-limit
assertions. Under \eqref{intro:finite-integral}, its support
conclusion includes the initial essential support by finite
propagation. This proves the conclusions of
Theorem~\ref{phsig:main}.

Finally, by \eqref{phweak:domination}, the initial supports on each compact parameter interval lie in a common compact set. Theorem~\ref{phlevels:family} applies because its proof uses comparison,
the stationary component order, and the energy identity of
Lemma~\ref{phlevels:energy-on-omega}. The comparison, stationary component order, and energy identity apply to the present bounded compactly supported data. The same proof
therefore gives positivity and monotonicity of $E_\sigma$,
the finite-image bound, and the conclusions at equal energies.
\end{proof}

\begin{remark}\label{phweak:uniform-support}
Assume the hypotheses of Theorem~\ref{phweak:main}.
If all initial essential supports for $\sigma\in\mathcal T$
lie in one ball $\overline B_A(x_0)$, where $A>0$ and
$x_0\in\R^n$, then under
\eqref{intro:finite-integral},
\begin{equation}\label{phweak:global-energy-bound}
 \#\{E_\sigma:\sigma\in\mathcal T\}
       \le\left\lfloor\left(1+\frac A{r_0}\right)^n\right\rfloor,
\end{equation}
where $r_0$ is defined in \eqref{phgeom:radius-constants}.
To prove this, place any finite collection of transition parameters
in the compact interval determined by its smallest and largest
members and apply \eqref{phlevels:finite-image}.
In particular, a finite upper endpoint $\sigma_+$ gives
finitely many limiting energies on the whole transition interval.
\end{remark}

For example, fix $\eta>a$ and put
$\phi_\sigma=\eta\mathbf1_{B_\sigma}$ for $\sigma>0$.
The order of the balls and the identity
\[
 \|\phi_\sigma-\phi_\rho\|_1
       =\eta|B_1|\,|\sigma^n-\rho^n|
       \quad\text{for }\sigma,\rho>0
\]
verify \eqref{phweak:family}. The initial height is the fixed
number $\eta$, and the radius is the parameter.

\subsection{Dependence of the limiting energy on the parameter}
\label{phcont:section}

Throughout this subsection, let $n\ge2$ and $m>1$, and assume
\eqref{intro:bistable}, \eqref{intro:finite-integral}, and
\eqref{phsig:phi1}--\eqref{phsig:phi3}.
Retain $E_\sigma$ from \eqref{phlevels:family-energy}.
For $T\ge1$ and $\sigma\in\mathcal T$, define
\begin{equation}\label{phcont:average-definition}
 \mathcal A_T(\sigma)=
       \int_T^{T+1}\mathcal E(u_\sigma(\cdot,t))\,dt.
\end{equation}
For every value $e$ attained by $E_\sigma$ on $\mathcal T$, set
\begin{equation}\label{phcont:level-definition}
 \mathcal L_e=\{\sigma\in\mathcal T:E_\sigma=e\}.
\end{equation}

\begin{lemma}\label{phcont:averages}
For every $T\ge1$, the function $\mathcal A_T$ is continuous
on $\mathcal T$ in its relative topology. Moreover,
\begin{equation}\label{phcont:infimum}
 E_\sigma=\inf_{T\ge1}\mathcal A_T(\sigma)
       \quad\text{for }\sigma\in\mathcal T.
\end{equation}
\end{lemma}

\begin{proof}
Set
\[
 B(s)=\frac{s^{m+1}}{m+1},\qquad
 H(s)=\frac12f(s)s^m-F(s)\quad\text{for }s\ge0.
\]
The chain rule in Lemma~\ref{phlevels:energy-on-omega},
followed by integration of \eqref{phlevels:flux-test}, gives
\begin{equation}\label{phcont:average-identity}
 \begin{aligned}
 \mathcal A_T(\sigma)
 &=\frac12\int_{\R^n}
       [B(u_\sigma(x,T))-B(u_\sigma(x,T+1))]\,dx\\
 &\quad+\int_T^{T+1}\!\int_{\R^n}H(u_\sigma(x,t))\,dx\,dt.
 \end{aligned}
\end{equation}
The absolute continuity of the primitive in that lemma
justifies the endpoint values for every $T\ge1$.

Fix $\sigma_0\in\mathcal T$ and choose finite positive
parameters $\sigma_1<\sigma_0<\sigma_2$.
By \eqref{phsig:phi2}, all initial functions with parameter
in $[\sigma_1,\sigma_2]$ are bounded by $\phi_{\sigma_2}$
and have support in its compact support. Consequently
\eqref{phsig:phi1} gives
\[
 \|\phi_\lambda-\phi_{\sigma_0}\|_{L^1(\R^n)}\to0
       \quad\text{as }\lambda\to\sigma_0.
\]
Put $M=\max\{1,\|\phi_{\sigma_2}\|_\infty\}$, and let
$C_1$ be a Lipschitz constant for $f$ on $[0,M]$.
Scalar comparison bounds all these solutions by $M$.
Applying Lemma~\ref{lem:weak:comparison} in both orders gives
\begin{equation}\label{phcont:solution-continuity}
 \sup_{0\le t\le T+1}
       \|u_\lambda(\cdot,t)-u_{\sigma_0}(\cdot,t)\|_1
 \le e^{C_1(T+1)}
       \|\phi_\lambda-\phi_{\sigma_0}\|_1.
\end{equation}
Both $B$ and $H$ vanish at zero and are Lipschitz on $[0,M]$.
Let $C_2$ and $C_3$ be respective Lipschitz constants.
By \eqref{phcont:average-identity} and
\eqref{phcont:solution-continuity},
\[
 |\mathcal A_T(\lambda)-\mathcal A_T(\sigma_0)|
 \le(C_2+C_3)e^{C_1(T+1)}
       \|\phi_\lambda-\phi_{\sigma_0}\|_1
       \quad\text{for }\lambda\in\mathcal T
                    \cap[\sigma_1,\sigma_2].
\]
The displayed bound gives continuity of $\mathcal A_T$ at $\sigma_0$. Finally, the energy is
nonincreasing in time and has limit $E_\sigma$.
Its averages over $[T,T+1]$ therefore converge to $E_\sigma$
from above, which proves \eqref{phcont:infimum}.
\end{proof}

\begin{theorem}\label{phcont:energy-continuity}
The function $\sigma\mapsto E_\sigma$ is upper semicontinuous
on $\mathcal T$ and satisfies
\begin{equation}\label{phcont:right-continuity}
 \lim_{\substack{\lambda\downarrow\sigma\\
                  \lambda\in\mathcal T}}E_\lambda=E_\sigma
       \quad\text{for }\sigma\in\mathcal T
                    \text{ with }\sigma<\sigma_+.
\end{equation}
For each such $\sigma$, there is $\delta>0$ such that
\begin{equation}\label{phcont:constant-right}
 [\sigma,\sigma+\delta]\subset\mathcal T,\qquad
 E_\lambda=E_\sigma
       \quad\text{for }\sigma\le\lambda\le\sigma+\delta.
\end{equation}

For each attained value $e$, the set $\mathcal L_e$ has the
following endpoints. If a value larger than $e$ is attained,
then there are
$0<s_e<t_e<\infty$ such that
$\mathcal L_e=[s_e,t_e)$.
If $e$ is the largest attained value and $\sigma_+<\infty$,
then $\mathcal L_e=[s_e,\sigma_+]$ for some
$0<s_e\le\sigma_+$.
If $e$ is the largest attained value and $\sigma_+=\infty$,
then $\mathcal L_e=[s_e,\infty)$ for some $s_e>0$.
\end{theorem}

\begin{proof}
Fix $\sigma\in\mathcal T$ and $\varepsilon>0$.
By \eqref{phcont:infimum}, choose $T\ge1$ such that
$\mathcal A_T(\sigma)<E_\sigma+\varepsilon$.
Continuity in Lemma~\ref{phcont:averages} gives
\[
 \limsup_{\substack{\lambda\to\sigma\\
                    \lambda\in\mathcal T}}E_\lambda
 \le\lim_{\substack{\lambda\to\sigma\\
                    \lambda\in\mathcal T}}\mathcal A_T(\lambda)
 =\mathcal A_T(\sigma)<E_\sigma+\varepsilon.
\]
Letting $\varepsilon\downarrow0$ proves upper semicontinuity.
For $\lambda>\sigma$ in $\mathcal T$,
Theorem~\ref{phlevels:family} gives $E_\lambda\ge E_\sigma$.
The energy order and upper semicontinuity prove \eqref{phcont:right-continuity}.

If $\sigma<\sigma_+$, choose $\beta\in\mathcal T$ with
$\sigma<\beta$. By Theorem~\ref{phlevels:family}, the
energies attained on $[\sigma,\beta]$ form a finite set.
If they all equal $E_\sigma$, take $\delta=\beta-\sigma$.
Otherwise define the positive number
\[
 C_4=\min\{E_\lambda-E_\sigma:
        \lambda\in[\sigma,\beta],\ E_\lambda>E_\sigma\}.
\]
By \eqref{phcont:right-continuity}, a sufficiently small
$\delta\in(0,\beta-\sigma)$ satisfies
$E_\lambda<E_\sigma+C_4$ for
$\sigma\le\lambda\le\sigma+\delta$.
Monotonicity and the definition of $C_4$ then force
$E_\lambda=E_\sigma$ throughout that interval.
This proves \eqref{phcont:constant-right}.

Fix an attained value $e$. By Theorem~\ref{phlevels:family},
$\mathcal L_e$ is an interval. Let $s_e=\inf\mathcal L_e$.
The description of $\mathcal T$ in
\eqref{phsig:main-intervals} gives $s_e\in\mathcal T$
and $s_e>0$. When $s_e<\sigma_+$ and $s_e\notin\mathcal L_e$,
choose members of $\mathcal L_e$ decreasing to $s_e$.
Equation~\eqref{phcont:right-continuity} gives $E_{s_e}=e$,
which places $s_e$ in $\mathcal L_e$ as well.
If $s_e=\sigma_+<\infty$,
nonemptiness already gives $\mathcal L_e=\{s_e\}$.
In both cases $E_{s_e}=e$, so the left endpoint belongs to
$\mathcal L_e$.

Suppose a larger value is attained and put
$t_e=\sup\mathcal L_e$. Monotonicity makes $t_e$ finite,
and \eqref{phcont:constant-right} at $s_e$ gives $t_e>s_e$.
If $t_e<\sigma_+$ and $E_{t_e}=e$, the same formula at
$t_e$ would give members of $\mathcal L_e$ larger than
its supremum. If $t_e=\sigma_+<\infty$, the larger
attained value and monotonicity give $E_{t_e}>e$ directly.
Thus $t_e$ is excluded and $\mathcal L_e=[s_e,t_e)$.

Finally, if $e$ is the largest attained value, monotonicity
gives $E_\lambda=e$ for every
$\lambda\in\mathcal T$ with $\lambda\ge s_e$.
The two possible upper endpoints of $\mathcal T$ give the
last two assertions.
\end{proof}

\begin{corollary}\label{phcont:finite-partition}
Let $\alpha,\beta\in\mathcal T$ with $\alpha\le\beta$.
There are an integer $k\ge1$ and parameters
$\alpha=a_1<\cdots<a_k\le\beta$ such that
\begin{equation}\label{phcont:partition}
 \begin{aligned}
 E_\lambda&=E_{a_j}
       &&\text{for }a_j\le\lambda<a_{j+1},\quad 1\le j<k,\\
 E_\lambda&=E_{a_k}
       &&\text{for }a_k\le\lambda\le\beta,
 \end{aligned}
\end{equation}
and $E_{a_j}<E_{a_{j+1}}$ for $1\le j<k$.
Any two parameters in the same interval of
\eqref{phcont:partition} satisfy \eqref{phlevels:equal-energy}.
\end{corollary}

\begin{proof}
By Theorem~\ref{phlevels:family}, only finitely many energies
are attained on $[\alpha,\beta]$.
Theorem~\ref{phcont:energy-continuity} gives the stated
endpoints of their successive level sets after intersection
with this compact interval. The last interval contains
$\beta$ and may consist of that point alone.
This proves \eqref{phcont:partition}, including $k=1$
when $\alpha=\beta$. The last assertion follows from
Theorem~\ref{phlevels:family}.
\end{proof}

\begin{corollary}\label{phcont:uniform-support}
Suppose there are $A>0$ and $x_0\in\R^n$ such that
\[
 \operatorname{supp}\phi_\sigma\subset\overline B_A(x_0)
       \quad\text{for every }\sigma\in\mathcal T.
\]
With $r_0$ from \eqref{phgeom:radius-constants}, one has
\begin{equation}\label{phcont:global-finite-image}
 \#\{E_\sigma:\sigma\in\mathcal T\}
       \le\left\lfloor\left(1+\frac A{r_0}\right)^n\right\rfloor.
\end{equation}
If $\mathcal T$ is nonempty, its energy levels give a finite
partition of the whole interval. More precisely, there are
an integer $k\ge1$ and parameters $a_1,\ldots,a_k\in\mathcal T$ with
$a_1=\sigma_-$ and $a_j<a_{j+1}$ for $1\le j<k$ such that
$E_\lambda=E_{a_j}$ on $[a_j,a_{j+1})$ for $1\le j<k$.
The last interval is $[a_k,\sigma_+]$ if $\sigma_+<\infty$,
and $[a_k,\infty)$ if $\sigma_+=\infty$.
The energy is constant on each interval and strictly increases
between successive intervals. The finite last interval may
be the singleton $\{\sigma_+\}$.
\end{corollary}

\begin{proof}
The original family assumptions imply \eqref{phweak:family}.
Remark~\ref{phweak:uniform-support} therefore gives
\eqref{phcont:global-finite-image}. If $\mathcal T$ is nonempty,
arrange its finitely many attained energies in increasing order.
Theorem~\ref{phcont:energy-continuity} gives the left endpoint
of each level set and the two possible forms of the final one.
These sets give the asserted partition.
\end{proof}

\begin{remark}\label{phcont:weaker-family}
All conclusions of Lemma~\ref{phcont:averages},
Theorem~\ref{phcont:energy-continuity}, and
Corollaries~\ref{phcont:finite-partition} and
\ref{phcont:uniform-support} remain valid when
\eqref{phsig:phi1}--\eqref{phsig:phi3} are replaced by
\eqref{phweak:family}. At time zero, support is then understood
as essential support. Indeed, \eqref{phweak:domination}
turns local $L^1$ continuity into global $L^1$ continuity
on every compact parameter interval and bounds the initial functions uniformly on that interval. The positive-time estimate
\eqref{phweak:positive-time-integral} then gives
\eqref{phcont:solution-continuity}. Thus the proof of
Lemma~\ref{phcont:averages} applies directly.
Theorem~\ref{phweak:main} gives the parameter intervals, monotonicity and finiteness of the set of energy values on compact parameter intervals used in the preceding proofs.
\end{remark}
\subsection{The number of stationary components}
\label{phcount:section}

Throughout this subsection, let $n\ge2$ and $m>1$, and assume
\eqref{intro:bistable} and \eqref{intro:finite-integral}.
Retain the zero $b\in(a,1)$ of $F$ and the radii $r_0,R_0$
from \eqref{phgeom:radius-constants}--\eqref{phgeom:upper-radius}.
For each bounded nonnegative stationary function $U$ tending to zero
at infinity, let $k(U)$ be the number of its positive components,
and set $k(0)=0$. By Theorem~\ref{classstat:decaying}, this number
is finite; each nonzero component is radial and strictly decreasing
about its centre, where its value is greater than $b$.

\begin{lemma}\label{phcount:stationary-separation}
Let $U$ and $V$ be bounded nonnegative stationary functions tending
to zero at infinity. If
\begin{equation}\label{phcount:stationary-close}
 \|U-V\|_\infty<\frac b4,
\end{equation}
then $k(U)=k(V)$.
\end{lemma}

\begin{proof}
Choose $\delta$ with
$\|U-V\|_\infty<\delta<b/4$ and put $c=b/2$.
If $U=0$, \eqref{phcount:stationary-close} gives
$\|V\|_\infty<b$; the lower bound for the maximum of every
nonzero stationary component therefore gives $V=0$.
If $V=0$, the norm bound gives $\|U\|_\infty<b$, which likewise forces $U=0$.
We may consequently assume that both functions have positive
components.

For each positive component of $U$, the corresponding part of
$\{U>c-\delta\}$ is a nonempty open ball. These balls are
pairwise disjoint. Every connected component of $\{V>c\}$ is
also a ball and, by the norm bound, lies in $\{U>c-\delta\}$.
Each connected component of $\{V>c\}$ is therefore contained in exactly one connected component of $\{U>c-\delta\}$.
This defines a map from the positive components of $V$ to those
of $U$. At the centre of any positive component of $U$, one has
$U>b$ and hence $V>b-\delta>c$. Thus every component of $U$
is attained by this map.

Suppose that two positive components of $V$ map to the same
component of $U$, and denote their centres by $y_1,y_2$.
Since $V(y_i)>b$, the norm bound gives
\[
 U(y_i)>b-\delta>c+\delta\quad\text{for }i=1,2.
\]
Both points therefore lie in the same ball belonging to
$\{U>c+\delta\}$. By the norm bound again, this ball is
contained in $\{V>c\}$. Its connectedness places $y_1$ and
$y_2$ in the same connected component of $\{V>c\}$.
The two selected components of $V$ coincide. Hence the map is
injective as well as surjective, which proves $k(U)=k(V)$.
\end{proof}

Put $\eta=b/4$ and use the sets $\mathcal C_\eta(w)$ defined
in \eqref{phcount:two-level-components}.

\begin{lemma}\label{phcount:two-level-stability}
Let $U$ be a bounded nonnegative stationary function tending to
zero at infinity, and let $w$ be bounded, nonnegative and
continuous. If
\begin{equation}\label{phcount:two-level-close}
 \|w-U\|_\infty<\frac b8,
\end{equation}
then $\#\mathcal C_\eta(w)=k(U)$.
\end{lemma}

\begin{proof}
Choose $\delta$ with
$\|w-U\|_\infty<\delta<\eta/2$.
If $U=0$, then $w<\eta$, and both asserted numbers are zero.
Suppose $U$ has a positive component. By the norm bound,
\begin{equation}\label{phcount:level-inclusions}
 \{U>\eta+\delta\}\subset\{w>\eta\}
             \subset\{U>\eta-\delta\}.
\end{equation}
The positive superlevel sets of each stationary component are
balls. Hence every connected component of $\{w>\eta\}$ lies
in the ball belonging to exactly one component of $U$ at level
$\eta-\delta$. For each component of $U$, its centre satisfies
$w>b-\delta>2\eta$. Therefore at least one member of
$\mathcal C_\eta(w)$ lies in its ball at level $\eta-\delta$.

If $D\in\mathcal C_\eta(w)$ lies in that ball, choose
$x\in D$ with $w(x)>2\eta$. The choice of $\delta$ gives
\[
 U(x)>2\eta-\delta>\eta+\delta.
\]
Thus $D$ meets the inner ball at level $\eta+\delta$.
By \eqref{phcount:level-inclusions}, this inner ball is a
connected subset of $\{w>\eta\}$ and belongs to one of its
connected components. Every member of $\mathcal C_\eta(w)$
lying in the selected outer ball consequently equals that same
component. Each positive component of $U$ gives exactly one
member of $\mathcal C_\eta(w)$, proving the lemma.
\end{proof}

\begin{theorem}\label{phcount:orbit-count}
Let $u$ solve \eqref{eq:model} with bounded nonnegative
measurable initial data of compact essential support. Suppose
that \eqref{phsig:positive-local-error} holds for some $R_5>0$.
There are an integer $k\ge0$ and $T_1>0$ such that
\begin{equation}\label{phcount:orbit-count-conclusions}
 \begin{aligned}
 k(U)&=k&&\text{for every }U\in\omega(u),\\
 \#\mathcal C_\eta(u(\cdot,t))&=k&&\text{for every }t\ge T_1.
 \end{aligned}
\end{equation}
Moreover, $k=0$ if and only if
$\|u(\cdot,t)\|_\infty\to0$ as $t\to\infty$.
\end{theorem}

\begin{proof}
By Theorem~\ref{phsig:stationary-limits}, $\omega(u)$ is a
nonempty compact connected set of decaying stationary functions.
Lemma~\ref{phcount:stationary-separation} shows that
$U\mapsto k(U)$ is locally constant on this set. Its image in
the discrete set of nonnegative integers is connected, so the
image consists of a single integer $k$. This proves the first
identity in \eqref{phcount:orbit-count-conclusions}.

By \eqref{phsig:distance-to-omega}, there is $T_1>0$ such that
for every $t\ge T_1$ one can choose $U_t\in\omega(u)$ with
$\|u(\cdot,t)-U_t\|_\infty<b/8$.
Positive-time continuity and
Lemma~\ref{phcount:two-level-stability} now give the second
identity in \eqref{phcount:orbit-count-conclusions}.
If $k=0$, every member of $\omega(u)$ equals zero, and
\eqref{phsig:distance-to-omega} gives uniform vanishing.
Conversely, uniform vanishing gives $\omega(u)=\{0\}$ and
therefore $k=0$.
\end{proof}

For a quantitative energy bound, put
\begin{equation}\label{phcount:energy-constants}
 \begin{gathered}
 r_1=\frac{r_0}{\sqrt2},\qquad \omega_n=|B_1|,\qquad
 I_n=\int_{r_1}^{R_0}s^{1-n}\,ds,\qquad
 C_2=\frac{\omega_n b^{2m}}{4I_n}>0.
 \end{gathered}
\end{equation}
In particular,
\[
 I_2=\log(R_0/r_1),\qquad
 I_n=\frac{r_1^{2-n}-R_0^{2-n}}{n-2}
       \quad\text{for }n\ge3.
\]

\begin{lemma}\label{phcount:component-energy}
Every nonzero compact radial nonincreasing stationary function
$Q$ satisfies $\mathcal E(Q)>C_2$.
\end{lemma}

\begin{proof}
Write $W=Q^m$ and let $R$ be its support radius.
By Proposition~\ref{phgeom:radius-bounds}, $r_0<R<R_0$.
The radial equation and the definition of $C_1$ in
\eqref{phgeom:radius-constants} give
\[
 -W'(r)=r^{1-n}\int_0^r s^{n-1}f(Q(s))\,ds
       \le\frac{C_1r}{n}.
\]
Since $W(0)>b^m$, integration and
\eqref{phcount:energy-constants} yield
\[
 W(r_1)>b^m-\frac{C_1r_1^2}{2n}=\frac{b^m}{2}.
\]
By $W(R)=0$ and the Cauchy--Schwarz inequality,
\[
 \frac{b^{2m}}4<W(r_1)^2
 \le\left(\int_{r_1}^R |W'(r)|^2r^{n-1}\,dr\right)
       \left(\int_{r_1}^R r^{1-n}\,dr\right)
 \le I_n\int_0^R|W'(r)|^2r^{n-1}\,dr.
\]
Finally, the Pohozaev identity in
\eqref{phlevels:positive-component-energy} gives
\[
 \mathcal E(Q)=\omega_n\int_0^R|W'(r)|^2r^{n-1}\,dr
       >\frac{\omega_n b^{2m}}{4I_n}=C_2.
\]
\end{proof}

For the ordered family in
\eqref{phsig:phi1}--\eqref{phsig:phi3}, define
\begin{equation}\label{phcount:parameter-count}
 k_\sigma=k(U)\quad\text{for }\sigma\in\mathcal T
                  \text{ and any }U\in\omega(u_\sigma).
\end{equation}
Theorem~\ref{phcount:orbit-count} makes this definition independent
of the selected stationary limit.

\begin{theorem}\label{phcount:parameter-law}
The function $\sigma\mapsto k_\sigma$ is positive,
integer-valued and nondecreasing on $\mathcal T$.
For $\sigma_1<\sigma_2$ in $\mathcal T$,
\begin{equation}\label{phcount:energy-increment}
 E_{\sigma_2}-E_{\sigma_1}
       \ge C_2(k_{\sigma_2}-k_{\sigma_1}).
\end{equation}
For any two parameters in $\mathcal T$, the following three
properties are equivalent:
\begin{equation}\label{phcount:equivalent-levels}
 \begin{gathered}
 k_{\sigma_1}=k_{\sigma_2},\qquad
 E_{\sigma_1}=E_{\sigma_2},\qquad
 \|u_{\sigma_1}(\cdot,t)-u_{\sigma_2}(\cdot,t)\|_\infty
                    \to0\text{ as }t\to\infty.
 \end{gathered}
\end{equation}
For every $\sigma\in\mathcal T$ with $\sigma<\sigma_+$,
there is $\delta>0$ such that
\begin{equation}\label{phcount:right-constant}
 [\sigma,\sigma+\delta]\subset\mathcal T,\qquad
 k_\lambda=k_\sigma
       \quad\text{for }\sigma\le\lambda\le\sigma+\delta.
\end{equation}
For $\alpha,\beta\in\mathcal T$ with $\alpha\le\beta$,
\begin{equation}\label{phcount:level-number}
 \#\{k_\sigma:\alpha\le\sigma\le\beta\}
       \le k_\beta-k_\alpha+1.
\end{equation}
The level sets of $k_\sigma$ are exactly the energy level sets
described in Theorem~\ref{phcont:energy-continuity}.
\end{theorem}

\begin{proof}
For $\sigma\in\mathcal T$, every member of
$\omega(u_\sigma)$ is nonzero by Theorem~\ref{phsig:main};
hence $k_\sigma\ge1$.
Fix $\sigma_1<\sigma_2$ in $\mathcal T$, and extract
simultaneous uniform limits $U_1,U_2$ of the two solutions
along a common sequence of times tending to infinity.
Comparison gives $U_1\le U_2$.
By Lemma~\ref{phgeom:component-order}, $U_1$ is a sum of
$k_{\sigma_1}$ components of $U_2$.
Thus $k_{\sigma_1}\le k_{\sigma_2}$.
The energy is additive over the disjoint components, and
Lemma~\ref{phlevels:energy-on-omega} identifies the two
stationary energies with $E_{\sigma_1},E_{\sigma_2}$.
Applying Lemma~\ref{phcount:component-energy} to the additional
components proves \eqref{phcount:energy-increment}.

If $k_{\sigma_1}=k_{\sigma_2}$, component inclusion gives $U_1=U_2$ along every simultaneously convergent subsequence.
Uniform precompactness then implies asymptotic equality of the
two solutions: a sequence with their uniform distance bounded
below by a positive number would yield unequal simultaneous
limits. Their stationary energies consequently agree.
Conversely, equality of the limiting energies gives asymptotic
equality and equality of the two stationary limit sets by
Theorem~\ref{phlevels:family}; either conclusion gives equality
of the counts in \eqref{phcount:parameter-count}.
Asymptotic equality itself also gives equality of the stationary
limit sets. These implications prove all equivalences in
\eqref{phcount:equivalent-levels}.

The right constancy in
Theorem~\ref{phcont:energy-continuity}, together with
\eqref{phcount:equivalent-levels}, proves
\eqref{phcount:right-constant}. On $[\alpha,\beta]$, every
attained count is an integer between $k_\alpha$ and $k_\beta$;
this proves \eqref{phcount:level-number}.
Finally, the first two equivalences in
\eqref{phcount:equivalent-levels} identify the count level sets
with the energy level sets, including their endpoints.
\end{proof}

\subsection{A single threshold from spatial translations}
\label{phtrans:section}

Assume $n\ge2$, $m>1$, \eqref{intro:bistable}, and
\eqref{intro:finite-integral}. For a family satisfying
\eqref{phsig:phi1}--\eqref{phsig:phi3}, use
$A_{\sigma_1,\sigma_2}$ from \eqref{phtrans:admissible-set}.
This is a compact set containing zero. Indeed, zero belongs to it
by \eqref{phsig:phi2}, and continuity under translations makes it
closed. If $\phi_{\sigma_1}(x_0)>0$, then every
$h\in A_{\sigma_1,\sigma_2}$ satisfies
$x_0+h\in\operatorname{supp}\phi_{\sigma_2}$, which gives
boundedness.

\begin{lemma}\label{phtrans:finite-shifts}
Suppose $\sigma_1,\sigma_2\in\mathcal T$ and
$\sigma_1<\sigma_2$. Choose any sequence $t_j\to\infty$
along which both solutions converge uniformly, and let $U_2$
denote the limit of $u_{\sigma_2}(\cdot,t_j)$. If $U_2$ has
$k_2$ positive components, then
\begin{equation}\label{phtrans:cardinality}
 \#A_{\sigma_1,\sigma_2}\le k_2.
\end{equation}
In particular, if
$\operatorname{supp}\phi_{\sigma_2}\subset\overline B_A(x_0)$,
then
\begin{equation}\label{phtrans:packing-bound}
 \#A_{\sigma_1,\sigma_2}
       \le\left(1+\frac A{r_0}\right)^n,
\end{equation}
where $r_0$ is defined in \eqref{phgeom:radius-constants}.
\end{lemma}

\begin{proof}
By Theorem~\ref{phsig:main}, the two orbits are precompact in
the uniform norm, and their limits along the common sequence
are nonzero compactly supported stationary functions. Write $U_1$ for the
limit of the first orbit. Comparison and translation invariance
give
\[
 u_{\sigma_1}(x-h,t)\le u_{\sigma_2}(x,t)
       \quad\text{for every }h\in A_{\sigma_1,\sigma_2}.
\]
Uniform convergence along $t_j$ therefore implies
\begin{equation}\label{phtrans:limit-order}
 U_1(x-h)\le U_2(x)
       \quad\text{for every }x\in\R^n
       \text{ and every }h\in A_{\sigma_1,\sigma_2}.
\end{equation}
The same subsequence serves every $h$, since translation preserves
the uniform norm.

Fix one positive component of $U_1$, with centre $a_1$.
By Lemma~\ref{phgeom:component-order} and
\eqref{phtrans:limit-order}, its translate by $h$ is one of the
positive components of $U_2$. Strict radial decrease makes
$a_1+h$ the unique centre of that component. Thus the injective
map $h\mapsto a_1+h$ sends $A_{\sigma_1,\sigma_2}$ into the
set of $k_2$ component centres of $U_2$. This proves
\eqref{phtrans:cardinality}. Proposition~\ref{phgeom:radius-bounds}
then gives \eqref{phtrans:packing-bound}.
\end{proof}

\begin{theorem}\label{phtrans:sharp}
Let $n\ge2$ and $m>1$. Assume \eqref{intro:bistable},
\eqref{intro:finite-integral}, and
\eqref{phsig:phi1}--\eqref{phsig:phi3}, and suppose
$A_{\sigma_1,\sigma_2}$ is infinite whenever
$0<\sigma_1<\sigma_2$. There is
$\sigma_*\in(0,\infty]$ such that
\begin{equation}\label{phtrans:sharp-sets}
 \sigma_-=\sigma_+=\sigma_*,\qquad
 \mathcal V=(0,\sigma_*),\qquad
 \mathcal P=(\sigma_*,\infty).
\end{equation}
If $\sigma_*<\infty$, the set $\omega(u_{\sigma_*})$
has the properties in Theorem~\ref{phsig:main}, and every
component centre of each of its members lies in
$\overline{\operatorname{co}}(\operatorname{supp}\phi_{\sigma_*})$.
If $\sigma_*=\infty$, every finite parameter gives uniform
vanishing.
\end{theorem}

\begin{proof}
Lemma~\ref{phtrans:finite-shifts} gives at most one member of
$\mathcal T$. By \eqref{phsig:main-intervals}, $\mathcal T$ equals
$(0,\infty)\cap[\sigma_-,\sigma_+]$, with $\sigma_->0$.
Consequently $\sigma_-=\sigma_+$, which gives
\eqref{phtrans:sharp-sets}. At a finite common endpoint,
openness of $\mathcal V$ and $\mathcal P$ places that endpoint
in $\mathcal T$. Theorem~\ref{phsig:main} and
Lemma~\ref{phgeom:centres} give the assertions about its limits.
At an infinite common endpoint, \eqref{phtrans:sharp-sets}
gives $\mathcal V=(0,\infty)$.
\end{proof}

For general convex sets, we construct families satisfying the condition on translated initial functions.
Let $K\subset\R^n$ be compact and convex, with zero in its
interior. Choose $r,R>0$ so that
$\overline B_r\subset K\subset\overline B_R$, and define its
Minkowski functional by
\begin{equation}\label{phtrans:gauge}
 p_K(x)=\inf\{t>0:x\in tK\}.
\end{equation}

\begin{lemma}\label{phtrans:gauge-properties}
The function $p_K$ is positively homogeneous and subadditive,
and satisfies
\begin{equation}\label{phtrans:gauge-bounds}
 \frac{|x|}{R}\le p_K(x)\le\frac{|x|}{r},\qquad
 |p_K(x)-p_K(y)|\le\frac{|x-y|}{r}.
\end{equation}
Moreover, $\{p_K<\sigma\}$ is a bounded connected open set
for every $\sigma>0$.
\end{lemma}

\begin{proof}
The inclusions between the balls and $K$ give the first two
bounds directly from \eqref{phtrans:gauge}. Replacing $t$ by
$t/s$ in that definition gives $p_K(sx)=sp_K(x)$ for $s>0$.
If $x\in tK$ and $y\in sK$, convexity gives
\[
 \frac{x+y}{t+s}
 =\frac{t}{t+s}\frac xt+\frac{s}{t+s}\frac ys\in K.
\]
Taking infima yields $p_K(x+y)\le p_K(x)+p_K(y)$.
Apply subadditivity to $x=y+(x-y)$ and then interchange $x,y$. The upper ball bound gives the Lipschitz estimate in
\eqref{phtrans:gauge-bounds}. Hence the sublevel set is open
and bounded. Positive homogeneity joins each of its points to
zero by a segment contained in the same set, proving
connectedness.
\end{proof}

\begin{corollary}\label{phtrans:convex-family}
For $\sigma>0$, set
\begin{equation}\label{phtrans:convex-data}
 \phi_\sigma(x)=(\sigma-p_K(x))_+.
\end{equation}
This family satisfies \eqref{phsig:phi1}--\eqref{phsig:phi3}
and has a finite critical parameter $\sigma_*>0$ with the
conclusions of Theorem~\ref{phtrans:sharp}.
For every $\eta\in(a,1)$ and invading plateau radius
$L_\eta$ from Lemma~\ref{ener:all-plateaux}, one has
\begin{equation}\label{phtrans:convex-critical-bound}
 a<\sigma_*<\eta+\frac{L_\eta}{r}.
\end{equation}
\end{corollary}

\begin{proof}
By Lemma~\ref{phtrans:gauge-properties}, each initial function
is continuous and compactly supported, with connected positive
set $\{p_K<\sigma\}$. The positive-part map is nondecreasing
and has Lipschitz constant one. Evaluation at zero therefore gives
\[
 \|\phi_{\sigma_2}-\phi_{\sigma_1}\|_\infty
       =\sigma_2-\sigma_1\quad\text{for }0<\sigma_1<\sigma_2,
 \qquad \|\phi_\sigma\|_\infty=\sigma.
\]
These identities prove \eqref{phsig:phi1}--\eqref{phsig:phi3}.
If $|h|\le r(\sigma_2-\sigma_1)$, the Lipschitz bound in
\eqref{phtrans:gauge-bounds} gives
\[
 \sigma_1-p_K(x-h)
       \le\sigma_1-p_K(x)+\frac{|h|}{r}
       \le\sigma_2-p_K(x).
\]
Taking positive parts shows that
$\overline B_{r(\sigma_2-\sigma_1)}
\subset A_{\sigma_1,\sigma_2}$. Hence
Theorem~\ref{phtrans:sharp} applies.

For $\sigma\le a$, the norm bound and
Corollary~\ref{cor:bar:below-ignition} give vanishing. Openness
of $\mathcal V$ at $\sigma=a$ yields $\sigma_*>a$. At
$\sigma=\eta+L_\eta/r$, \eqref{phtrans:gauge-bounds} gives
$\phi_\sigma\ge\eta$ on $B_{L_\eta}$.
Lemma~\ref{ener:all-plateaux} gives invasion at that parameter.
Since $\mathcal P$ is open, its left endpoint is strictly
smaller. This proves \eqref{phtrans:convex-critical-bound}.
\end{proof}

\subsection{Prescribed transition intervals}
\label{phex:section}

For every reaction satisfying \eqref{ener:bistable} and \eqref{ener:absorption}, the construction prescribes
the endpoints of the parameter sets and the number of positive
components in the stationary limit. Each family has a fixed initial
positivity set. One smooth reaction satisfies these assumptions for
every $m>1$:
\begin{equation}\label{phex:reaction}
 f_0(s)=\frac{s(s-\tfrac14)(1-s)}{1+s^2}
       \quad\text{for }s\ge0.
\end{equation}

\begin{lemma}\label{phex:reaction-properties}
The function $f_0$ in \eqref{phex:reaction} belongs to
$C^\infty([0,\infty))$ and is globally Lipschitz.
It satisfies $\int_0^1 f_0(s)\,ds>0$.
For every $m>1$, the assumptions \eqref{ener:bistable} and
\eqref{ener:absorption} hold with $f=f_0$ and $a=1/4$.
\end{lemma}

\begin{proof}
The denominator in \eqref{phex:reaction} is positive, so the three
zeros and the signs required in \eqref{ener:bistable} follow from
the numerator. The identity
\[
 f_0(s)=-s+\frac54+\frac{\frac34s-\frac54}{1+s^2}
\]
shows that $f_0'$ is bounded on $[0,\infty)$.
Thus $f_0$ is smooth and globally Lipschitz.
For $F_0(s)=m\int_0^s r^{m-1}f_0(r)\,dr$, the inequalities
$1/2\le(1+s^2)^{-1}\le1$ on $[0,1]$ give
\begin{align}
 F_0(1)
 &=m\int_0^1\frac{s^{m+1}(1-s)}{1+s^2}\,ds
       -\frac m4\int_0^1\frac{s^m(1-s)}{1+s^2}\,ds\notag\\
 &\ge\frac{m}{2(m+2)(m+3)}
       -\frac{m}{4(m+1)(m+2)}\notag\\
 &=\frac{m(m-1)}{4(m+1)(m+2)(m+3)}>0.
 \label{phex:area}
\end{align}
Equation \eqref{phex:area} gives $F_0(1)>0$, the weighted integral condition in \eqref{ener:bistable}.
The inequalities for $(1+s^2)^{-1}$ are strict on $(0,1)$ and give
\begin{equation}\label{phex:unweighted-area}
 \int_0^1 f_0(s)\,ds
 >\frac12\int_0^1s^2(1-s)\,ds
       -\frac14\int_0^1s(1-s)\,ds=0.
\end{equation}

Since $f_0'(0)=-1/4$, integration near zero gives
\begin{equation}\label{phex:primitive-origin}
 F_0(s)=-\frac{m}{4(m+1)}s^{m+1}(1+o(1))
       \quad\text{as }s\downarrow0.
\end{equation}
By \eqref{phex:primitive-origin}, there is $C_1>0$ such that
\[
 [-2F_0(z^{1/m})]^{-1/2}
       \le C_1z^{-(m+1)/(2m)}
       \quad\text{for all sufficiently small }z>0.
\]
Because $(m+1)/(2m)<1$, the integral near zero is finite.
For every $\delta\in(0,1/4)$, the remaining part of the integral
over $(0,\delta^m]$ is finite by continuity and $F_0<0$ there.
This proves \eqref{ener:absorption}.
\end{proof}

\begin{lemma}\label{phex:stationary-comparison}
Let $n\ge2$ and $m>1$, and assume \eqref{ener:bistable}
and \eqref{ener:absorption}. There exist $R>0$ and a nonzero
radial nonincreasing stationary function $Q\in C_c(\R^n)$
such that
\begin{equation}\label{phex:stationary-function}
 \{Q>0\}=B_R(0),\qquad Q^m\in C_c^2(\R^n),\qquad
 \Delta Q^m+f(Q)=0\quad\text{in }\R^n.
\end{equation}
For $c>0$, let $v_c$ be the solution of \eqref{eq:model}
with initial value $cQ$. Then $v_1(x,t)=Q(x)$ for every
$x\in\R^n$ and $t\ge0$, and
\begin{equation}\label{phex:amplitude-limits}
 \begin{aligned}
 &\|v_c(\cdot,t)\|_\infty\to0
       &&\text{if }0<c<1,\\
 &v_c(\cdot,t)\to1\text{ locally uniformly in }\R^n
       &&\text{if }c>1
 \end{aligned}
 \quad\text{as }t\to\infty.
\end{equation}
Moreover,
\begin{equation}\label{phex:fixed-support}
 0\le v_c(x,t)\le Q(x)
       \quad\text{for }0<c\le1,\ x\in\R^n,\ t\ge0.
\end{equation}
\end{lemma}

\begin{proof}
By Theorem~\ref{intnec:characterization}, there is a nonzero
compactly supported radial nonincreasing stationary function $Q$.
Lemma~\ref{ener:stationary-properties} gives a radius $R>0$
and the regularity in \eqref{phex:stationary-function}.
The family $c\mapsto cQ$, with $c\in(0,\infty)$, satisfies
\eqref{pf:family}. Indeed, it is continuous in $L^1(\R^n)$,
and the $L^1$ distance between two ordered members is
$(c_2-c_1)\|Q\|_{L^1}>0$.
By uniqueness, the solution with $c=1$ equals $Q$ for every
time. Since $Q$ is nonzero and compactly supported, $c=1$
belongs to the set $\mathcal T$ in \eqref{pf:parameter-sets}.
Theorem~\ref{pf:general-bistable} now gives
\eqref{phex:amplitude-limits}, with critical value $c=1$.
Finally, Lemma~\ref{lem:weak:comparison}, applied to $cQ\le Q$,
gives \eqref{phex:fixed-support}.
\end{proof}

\begin{lemma}\label{phex:disjoint-solutions}
Let $m>1$, and let $f\in\Lip_{\loc}([0,\infty))$ satisfy
$f(0)=0$. For a fixed integer $k\ge1$, let
$v_0,\ldots,v_k$ be bounded nonnegative energy solutions of
\eqref{eq:model}. Suppose that there are pairwise disjoint
compact sets $K_0,\ldots,K_k\subset\R^n$ such that
\begin{equation}\label{phex:disjoint-support-assumption}
 v_j(x,t)=0\quad\text{for almost every }x\notin K_j,
       \text{ every }t\ge0,\text{ and }0\le j\le k.
\end{equation}
Then $\sum_{j=0}^k v_j$ is the energy solution whose initial
value is $\sum_{j=0}^k v_j(\cdot,0)$.
\end{lemma}

\begin{proof}
Put $v=\sum_{j=0}^k v_j$. By
\eqref{phex:disjoint-support-assumption}, at most one summand
is positive almost everywhere in space and time. Since $f(0)=0$,
we obtain the identities
\begin{equation}\label{phex:nonlinear-sum}
 v^m=\sum_{j=0}^k v_j^m,
       \qquad f(v)=\sum_{j=0}^k f(v_j).
\end{equation}
Each $v_j$ is continuous into $L^1(\R^n)$, so the same holds
for their finite sum. In view of \eqref{phex:nonlinear-sum},
$v^m\in L^2((0,T);H^1(\R^n))$ for every $T>0$.
For any test function in \eqref{eq:weak:identity}, adding the
weak equations for $v_0,\ldots,v_k$ and using \eqref{phex:nonlinear-sum} gives the weak identity for $v$.
Its initial value is the sum of the initial values by the
$L^1$ continuity. Thus $v$ belongs to the solution class in
Definition~\ref{def:weak}, and Lemma~\ref{lem:weak:comparison}
gives the asserted uniqueness.
\end{proof}

For a family $\phi_\sigma$, let $u_\sigma$ denote the solution
of \eqref{eq:model} with initial value $\phi_\sigma$, and put
\begin{equation}\label{phex:parameter-sets}
 \begin{aligned}
 \mathcal V&=\{\sigma>0:
       \|u_\sigma(\cdot,t)\|_\infty\to0
       \text{ as }t\to\infty\},\\
 \mathcal P&=\{\sigma>0:
       u_\sigma(\cdot,t)\to1\text{ locally uniformly in }\R^n
       \text{ as }t\to\infty\},\\
 \mathcal T&=(0,\infty)\setminus(\mathcal V\cup\mathcal P).
 \end{aligned}
\end{equation}
Intervals with an infinite endpoint are interpreted in the extended
real line. In particular, $[\infty,\infty]\cap(0,\infty)$
and $(\infty,\infty)$ are empty.

\begin{theorem}\label{phex:prescribed-interval}
Let $n\ge2$ and $m>1$, and assume \eqref{ener:bistable}
and \eqref{ener:absorption}. For every integer $k\ge1$ and every
pair $0<\rho\le\tau\le\infty$, there is a family
$\phi_\sigma\in\mathcal X_n$, $\sigma>0$, satisfying
\eqref{phsig:phi1}--\eqref{phsig:phi3}, such that
$\{\phi_\sigma>0\}$ is a fixed union of $k+1$ pairwise
separated balls and
\begin{equation}\label{phex:prescribed-sets}
 \mathcal V=(0,\rho),\qquad
 \mathcal P=(\tau,\infty),\qquad
 \mathcal T=[\rho,\tau]\cap(0,\infty).
\end{equation}
If $\rho<\infty$, there is a nonzero compactly supported
stationary function $U$ whose positive set has exactly $k$
connected components, and
\begin{equation}\label{phex:common-stationary-limit}
 \|u_\sigma(\cdot,t)-U\|_\infty\to0
       \quad\text{as }t\to\infty
       \quad\text{for every }\sigma\in[\rho,\tau]\cap(0,\infty).
\end{equation}
\end{theorem}

\begin{proof}
Choose $Q$ and $R$ as in Lemma~\ref{phex:stationary-comparison}.
Fix a unit vector $e\in\R^n$ and define
\begin{equation}\label{phex:translations}
 x_j=4jRe,\qquad Q_j(x)=Q(x-x_j)
       \quad\text{for }0\le j\le k.
\end{equation}
The closed balls $\overline B_R(x_j)$ are pairwise disjoint.
For $\sigma>0$, set
\begin{equation}\label{phex:beta}
 \beta(\sigma)=\frac{\sigma}{2(1+\sigma)}.
\end{equation}
If $\rho<\infty$ and $\tau<\infty$, define
\begin{equation}\label{phex:alpha-finite}
 \alpha(\sigma)=
 \begin{cases}
 \sigma/\rho,&0<\sigma\le\rho,\\
 1,&\rho\le\sigma\le\tau,\\
 1+\sigma-\tau,&\sigma\ge\tau.
 \end{cases}
\end{equation}
If $\rho<\infty$ and $\tau=\infty$, define
\begin{equation}\label{phex:alpha-half-infinite}
 \alpha(\sigma)=\min\{\sigma/\rho,1\}.
\end{equation}
For $\rho=\tau=\infty$, define instead
\begin{equation}\label{phex:alpha-infinite}
 \alpha(\sigma)=\frac{\sigma}{1+\sigma}.
\end{equation}
In all three cases, put
\begin{equation}\label{phex:family}
 \phi_\sigma(x)=\alpha(\sigma)\sum_{j=1}^kQ_j(x)
                    +\beta(\sigma)Q_0(x).
\end{equation}

Both coefficients in \eqref{phex:family} are positive.
It follows from \eqref{phex:stationary-function} and
\eqref{phex:translations} that $\phi_\sigma\in\mathcal X_n$
and
\[
 \{\phi_\sigma>0\}=\bigcup_{j=0}^kB_R(x_j)
       \quad\text{for every }\sigma>0.
\]
The function $\alpha$ is continuous and nondecreasing, while
$\beta$ is continuous and strictly increasing.
In particular, for $0<\sigma_1<\sigma_2$,
\begin{equation}\label{phex:strict-order}
 \phi_{\sigma_1}\le\phi_{\sigma_2},\qquad
 \phi_{\sigma_2}(0)-\phi_{\sigma_1}(0)
   =[\beta(\sigma_2)-\beta(\sigma_1)]Q(0)>0.
\end{equation}
By the disjointness of the supports in \eqref{phex:translations},
\begin{equation}\label{phex:continuity}
 \|\phi_{\sigma_2}-\phi_{\sigma_1}\|_\infty
  =\|Q\|_\infty
       \max\{|\alpha(\sigma_2)-\alpha(\sigma_1)|,
               |\beta(\sigma_2)-\beta(\sigma_1)|\}.
\end{equation}
Thus \eqref{phex:strict-order} and \eqref{phex:continuity}
give \eqref{phsig:phi1} and \eqref{phsig:phi2}.
Since both coefficients tend to zero as $\sigma\downarrow0$,
the same norm formula gives \eqref{phsig:phi3}.

Suppose that $\alpha(\sigma)\le1$. By
\eqref{phex:fixed-support}, the solutions
$v_{\alpha(\sigma)}(x-x_j,t)$, $1\le j\le k$, and
$v_{\beta(\sigma)}(x,t)$ vanish outside their respective fixed
closed balls. Lemma~\ref{phex:disjoint-solutions} therefore gives
the exact formula
\begin{equation}\label{phex:solution-sum}
 u_\sigma(x,t)=\sum_{j=1}^k
       v_{\alpha(\sigma)}(x-x_j,t)+v_{\beta(\sigma)}(x,t).
\end{equation}
When $\sigma<\rho$, the definitions of $\alpha$ give
$\alpha(\sigma)<1$, and \eqref{phex:beta} gives
$\beta(\sigma)<1$. By \eqref{phex:amplitude-limits}, every
summand in \eqref{phex:solution-sum} tends to zero uniformly.
Hence $\sigma\in\mathcal V$.

If $\rho<\infty$ and $\sigma\in[\rho,\tau]\cap(0,\infty)$,
then $\alpha(\sigma)=1$. Define
\begin{equation}\label{phex:stationary-sum}
 U(x)=\sum_{j=1}^k Q_j(x).
\end{equation}
By \eqref{phex:stationary-function} and
\eqref{phex:nonlinear-sum}, $U$ is a compactly supported
stationary function with exactly $k$ positive components.
Equations \eqref{phex:solution-sum} and
\eqref{phex:amplitude-limits} give
\[
 \|u_\sigma(\cdot,t)-U\|_\infty
   =\|v_{\beta(\sigma)}(\cdot,t)\|_\infty\to0
       \quad\text{as }t\to\infty.
\]
Since $U$ is nonzero and vanishes outside a compact set,
these parameters belong to $\mathcal T$.

For $\tau<\infty$ and $\sigma>\tau$, we have
$\alpha(\sigma)>1$. Comparison with the first summand of the
initial value in \eqref{phex:family} gives
\begin{equation}\label{phex:spreading-lower}
 u_\sigma(x,t)\ge
       v_{\alpha(\sigma)}(x-x_1,t).
\end{equation}
By \eqref{phex:amplitude-limits}, the right side tends to one
locally uniformly. Let $z_\sigma$ solve
\[
 z_\sigma'=f(z_\sigma),\qquad
 z_\sigma(0)=\max\{1,\|\phi_\sigma\|_\infty\}.
\]
Proposition~\ref{prop:weak:existence} gives
$u_\sigma(x,t)\le z_\sigma(t)$.
The sign of $f$ above one implies $z_\sigma(t)\to1$ as
$t\to\infty$. Together with \eqref{phex:spreading-lower},
this proves $\sigma\in\mathcal P$.
These three cases classify every finite positive parameter and
give \eqref{phex:prescribed-sets}.
For $\rho=\tau=\infty$, the first case applies to every
$\sigma>0$ by \eqref{phex:alpha-infinite}.
\end{proof}

\subsection{Strict order on the initial positive components}
\label{phstrict:section}

Throughout this subsection, let $n\ge2$ and $m>1$, and assume
$f\in\Lip_{\mathrm{loc}}([0,\infty))$,
\eqref{intro:bistable} and \eqref{intro:finite-integral}.
The initial functions in the final theorem belong to
$\mathcal X_n$ from \eqref{phsig:data-class}.
Put $g(z)=f(z^{1/m})$ for $z\ge0$.

\begin{lemma}\label{phstrict:retention}
Let $u$ have a nonnegative continuous compactly supported initial
function. If $0\le s<t$, then
\[
 \{u(\cdot,s)>0\}\subset\{u(\cdot,t)>0\}.
\]
Every connected component of $\{u(\cdot,t)>0\}$ contains a
connected component of $\{u_0>0\}$.
\end{lemma}

\begin{proof}
Scalar comparison bounds $u$ by a constant $M$.
Choose $C_1>0$ with $f(z)\ge-C_1z$ for $0\le z\le M$.
If $u(x_0,s)>0$, continuity gives a ball on which the initial
slice at time $s$ dominates a positive-time Barenblatt profile
centred at $x_0$. Multiplication of that profile by
$e^{-C_1(t-s)}$ and the change of diffusion time
\[
 \tau(t)=\frac{1-e^{-(m-1)C_1(t-s)}}{(m-1)C_1}
\]
give a subsolution of the equation with reaction $-C_1u$.
Comparison places it below $u$ for every later time. Its value
at $x_0$ remains positive, proving the inclusion. The same
construction applies at $s=0$, since $u_0$ is continuous.

Fix $t_*>0$ and a connected component $D$ of
$\{u(\cdot,t_*)>0\}$. Finite propagation makes $D$ bounded.
By the inclusion just proved, $u=0$ on $\partial D$ for all
$0<t\le t_*$. For almost every such time, the restriction
$u^m|_D$ belongs to $H^1_0(D)$.
To see this without a regularity assumption on $\partial D$,
approximate it by $(u^m-\varepsilon)_+|_D$.
For each positive $\varepsilon$, this function has compact
support in $D$ and its zero extension belongs to $H^1$.
As $\varepsilon\downarrow0$, the gradients converge in
$L^2(D)$ and the functions converge in $L^2(D)$.

Suppose $u_0=0$ almost everywhere in $D$.
The weak equation on $D$ and the convex chain rule used in
Lemma~\ref{phlevels:energy-on-omega} give
\[
 \frac{1}{m+1}\frac{d}{dt}\int_D u^{m+1}\,dx
       +\int_D|\nabla u^m|^2\,dx
       =\int_Df(u)u^m\,dx
       \le C_2\int_Du^{m+1}\,dx
\]
on every compact subinterval of $(0,t_*)$.
Here $C_2$ is a Lipschitz constant of $f$ on $[0,M]$.
The weak equation and its restriction to the component give $u_t\in L^2(H^{-1}(D))$ and $u^m\in L^2(H^1_0(D))$, which justify the chain rule.
Continuity into $L^1$ at time zero and boundedness give
$\int_Du(x,s)^{m+1}\,dx\to0$ as $s\downarrow0$.
Gronwall's inequality therefore gives $u=0$ in
$D\times(0,t_*)$. Continuity at $t_*$ contradicts the choice
of $D$. Thus $D$ meets $\{u_0>0\}$.
Each connected component of $\{u_0>0\}$ is contained in
$\{u(\cdot,t_*)>0\}$ by the first assertion, and connectedness
places the component meeting $D$ entirely inside $D$.
\end{proof}

\begin{lemma}\label{phstrict:strict-order}
Let $u_1,u_2$ have initial functions
$\varphi_1,\varphi_2\in\mathcal X_n$ with
$\varphi_1\le\varphi_2$. Suppose that
\begin{equation}\label{phstrict:component-increase}
 \int_D(\varphi_2-\varphi_1)\,dx>0
 \quad\text{for every connected component }D
              \text{ of }\{\varphi_1>0\}.
\end{equation}
Then
\begin{equation}\label{phstrict:positive-order}
 u_2(x,t)>u_1(x,t)
       \quad\text{whenever }t>0\text{ and }u_1(x,t)>0.
\end{equation}
\end{lemma}

\begin{proof}
Comparison gives $u_2\ge u_1$.
Fix an initial component $D$ in
\eqref{phstrict:component-increase}. Continuity of the two
initial functions gives a ball with closure in $D$ on which
both $\varphi_1$ and $\varphi_2-\varphi_1$ have positive
lower bounds. A smaller Barenblatt comparison keeps $u_1$
positive on a smaller ball for a short positive time interval.
The $L^1$ initial trace and the positive integral of the
initial difference give a point of strict inequality in that
ball at an arbitrarily small positive time.

Put $Y_i=u_i^m$ and $Z=Y_2-Y_1$.
On every compact space-time cylinder on which $u_1>0$,
positive-region regularity gives
\begin{equation}\label{phstrict:local-difference}
 Z_t=a_2\Delta Z+(a_2c+r)Z,
 \qquad a_i=mY_i^{(m-1)/m},
\end{equation}
where
\[
 c=\frac{g(Y_2)-g(Y_1)}{Y_2-Y_1},\qquad
 r=\frac{a_2-a_1}{Y_2-Y_1}\bigl(\Delta Y_1+g(Y_1)\bigr),
 \qquad g(z)=f(z^{1/m}).
\]
At points where $Y_2=Y_1$, assign the quotient in $r$ its
continuous value $(m-1)Y_1^{-1/m}$ and assign $c$ any bounded
value. The coefficients are bounded on the cylinder and $a_2$
has a positive lower bound. The strong maximum principle
therefore propagates a strict point along every finite chain
of positive cylinders.

By Lemma~\ref{phstrict:retention}, every point of $D$ remains
positive for all positive times. Applying the strong maximum principle along a compact path in $D$ propagates strict order to every point of $D$ at every positive time.
Now fix $u_1(x,t)>0$ and let $D_t$ be its positive component
at time $t$. By Lemma~\ref{phstrict:retention}, the positive component at time $t$ contains an initial component $D\subset D_t$. A compact path in $D_t$ joins $x$
to a point of $D$. By continuity, a neighbourhood of that path
stays positive for a short interval ending at $t$.
Strictness at its endpoint in $D$ propagates to $(x,t)$ by
\eqref{phstrict:local-difference}. This proves
\eqref{phstrict:positive-order}.
\end{proof}

\begin{lemma}\label{phstrict:nonradial-secants}
Let $K$ be a compact interval in $(0,\infty)$ and let $g$ be
Lipschitz on $K$. Let $W\in C^1(\overline B_L)$ be radial,
with values in $K$ and $W'(r)<0$ for $0<r\le L$.
Suppose $Y_i(\cdot,t)\in C^1(\overline B_L)$ have values in
$K$, satisfy $Y_1\le Y_2$, and converge to $W$ in
$C^1(\overline B_L)$ as $t\to\infty$.
Let $C_1$ be a Lipschitz constant of $g$ on $K$. Choose a Borel
representative $h$ of $g'$ with $|h(s)|\le C_1$ for every
$s\in K$, and define
\begin{equation}\label{phstrict:secant-definition}
 c(x,t)=\int_0^1h((1-s)Y_1(x,t)+sY_2(x,t))\,ds,
 \qquad c_W(x)=h(W(x)).
\end{equation}
Then $g(Y_2)-g(Y_1)=c(Y_2-Y_1)$ and
\[
 \|c(\cdot,t)-c_W\|_{L^1(B_L)}\to0
       \quad\text{as }t\to\infty.
\]
If the $C^1$ convergence is uniform with respect to an additional
parameter, then this $L^1$ convergence is uniform with respect
to that parameter as well.
\end{lemma}

\begin{proof}
For $\varepsilon<r<L$, write $x=r\omega$ with
$\omega\in\mathbb S^{n-1}$. Uniform $C^1$ convergence gives
$\partial_r((1-s)Y_1+sY_2)\le-d_\varepsilon<0$
uniformly in $\omega$ and $s\in[0,1]$ for all sufficiently
large times. The inverse changes of variable in the proof of
Lemma~\ref{pf:secant-convergence} can therefore be made on
each ray. Their Jacobian bounds are uniform in $\omega$.
Integration over the sphere gives the same $L^1$ estimate on
$B_L\setminus B_\varepsilon$. The bound $2C_1$
controls the remaining ball. Approximation of $g'$
by continuous functions and then $\varepsilon\downarrow0$
prove the asserted convergence. Absolute continuity of $g$
gives the difference identity when $Y_1<Y_2$; at equality both
sides are zero. The inverse changes of variable also show
that $c_W=g'(W)$ almost everywhere. All bounds depend only on the common
$C^1$ convergence and the fixed $W$, giving the last assertion.
\end{proof}

Put $\eta=b/4$, where $F(b)=0$ and $b\in(a,1)$.

\begin{theorem}\label{phstrict:late-equality}
Let $u_1,u_2$ solve \eqref{eq:model} from bounded nonnegative
measurable initial functions of compact essential support, and
suppose $u_1\le u_2$.
Assume that $u_2$ satisfies
\eqref{phsig:positive-local-error} for some $R_5>0$ and that
\[
 \limsup_{t\to\infty}\|u_1(\cdot,t)\|_\infty>0.
\]
Then there is $T_1>0$ such that
\begin{equation}\label{phstrict:late-equality-formula}
 u_1(x,t)=u_2(x,t)
       \quad\text{for }t\ge T_1\text{ and }u_1(x,t)\ge\eta.
\end{equation}
\end{theorem}

\begin{proof}
Both solutions have their supports in one fixed ball, by
Lemma~\ref{phsig:fixed-support} and comparison.
Theorem~\ref{phsig:stationary-limits} gives uniform
precompactness of both orbits, and every time-translated
subsequence has stationary limits. By
Theorem~\ref{phcount:orbit-count}, the limit set of $u_1$
consists of nonzero stationary functions.
Write $Y_i=u_i^m$ and $Z=Y_2-Y_1\ge0$, and define
\[
 A(t)=\max\{Z(x,t):u_1(x,t)\ge\eta\}
\]
for all sufficiently large $t$. The set being maximised over
is nonempty and compact: every stationary limit of $u_1$ has
maximum greater than $b$, and the supports are uniformly bounded.

We first prove $A(t)\to0$. If this failed, simultaneous
uniform convergence along a sequence would give stationary
limits $U_1\le U_2$ and points $x_j\to x_*$ such that
$U_1(x_*)\ge\eta$ and $U_2(x_*)>U_1(x_*)$.
Lemma~\ref{phgeom:component-order} makes the positive
component of $U_1$ containing $x_*$ an identical component
of $U_2$. This contradicts the strict inequality and proves
the claim.

Suppose \eqref{phstrict:late-equality-formula} fails at
arbitrarily large times. Choose $T_j\to\infty$ such that
\[
 M_j=\sup\{Z(x,t):t\ge T_j,\ u_1(x,t)\ge\eta\}>0.
\]
Since $A(t)\to0$ and the defining space-time set is closed
in each finite time strip, the supremum is attained at some
$(x_j,t_j)$ with $t_j\ge T_j$. In particular,
\begin{equation}\label{phstrict:normalisation}
 Z(x_j,t_j)=M_j,\qquad
 Z(x,t_j+s)\le M_j
       \quad\text{if }s\ge0\text{ and }u_1(x,t_j+s)\ge\eta.
\end{equation}
Pass to a subsequence so that $x_j\to x_*$ and both
time-translated solutions converge uniformly on each fixed
time strip to stationary functions $U_1\le U_2$.
The component of $U_1$ containing $x_*$ is, by
Lemma~\ref{phgeom:component-order}, an identical component
of $U_2$. Translate its centre to zero and denote its
positive ball by $B_R$ and its radial flux by $W$.
Thus $U_1=U_2=W^{1/m}$ on $B_R$, and
$W(x_*)^{1/m}\ge\eta$.

For every $L<R$, positive-region regularity gives, uniformly
on $\overline B_L$ and bounded translated time intervals,
\begin{equation}\label{phstrict:positive-translates}
 Y_i(\cdot,t_j+s)\to W\text{ in }C^2,\qquad
 \partial_tY_i(\cdot,t_j+s)\to0.
\end{equation}
The compactness argument for positive time translates in \eqref{pf:positive-core-limits} applies here. Positive lower bounds on a slightly larger ball give interior derivative estimates; local uniform convergence to the stationary limit identifies every subsequential derivative limit.

Set $z_j(x,s)=Z(x,t_j+s)/M_j$ on the positive ball.
It satisfies \eqref{phstrict:local-difference}, with the
time-translated coefficients, on each fixed smaller cylinder.
On each fixed smaller cylinder the coefficients of \eqref{phstrict:local-difference} are uniformly bounded, the coefficient $a_{2,j}$ of the Laplacian is bounded below by a positive constant, and
\begin{equation}\label{phstrict:coefficient-limits}
 a_{2,j}\to a_*(x):=mW(x)^{(m-1)/m},\quad
 r_j\to0,\quad \partial_sa_{2,j}\to0,
 \qquad c_j\to g'(W)\text{ in }L^1(B_L).
\end{equation}
The first three convergences are uniform; the last is uniform
on bounded time intervals by
Lemma~\ref{phstrict:nonradial-secants}.
Here the coefficient $c_j$ is chosen by
\eqref{phstrict:secant-definition}, including at points where
$Z=0$. The definition of the divided difference in the lemma ensures that \eqref{phstrict:local-difference} holds also at points where the difference vanishes.

We next obtain bounds independent of $j$ and of future time
for the limiting function. Fix $L<R$ and a slightly larger
radius below $R$. The interior Harnack inequality on this
larger ball, as in \eqref{pf:harnack}, bounds
\[
 \sup_{B_L}z_j(\cdot,s)
       \le C_3(L)z_j(0,s+1)
       \le C_3(L)
\]
for $-1\le s\le S$, once $j$ is sufficiently large for
the fixed $S>0$. The last inequality follows from
\eqref{phstrict:normalisation}, since $W(0)^{1/m}>b$
and $s+1\ge0$. The Harnack constant depends on the fixed
positive ball and the uniform coefficient bounds, so it is
independent of $j$ and $S$.
Choose $L$ containing $x_*$ and the closed ball of the
positive eigenfunction in Lemma~\ref{gsharp:interior-eigenvalue}.
For all large $j$, $x_j\in B_L$.
A second forward Harnack comparison, from the point
$z_j(x_j,0)=1$ to the later time interval $[1,2]$, gives
\begin{equation}\label{phstrict:normalised-positive}
 z_j(x,s)\ge C_4(L)>0
       \quad\text{for }x\in B_L\text{ and }1\le s\le2.
\end{equation}

For completeness, compactness can be obtained in the weak
energy class. Divide the difference equation by $a_{2,j}$
and test locally with a spatial cutoff times $z_j$.
The preceding uniform bound, the positive bounds for
$a_{2,j}$ and the bounds for $\partial_sa_{2,j}$ give
uniform $L^2$ bounds for $\nabla z_j$ on smaller cylinders.
Moreover
\[
 \partial_s\left(\frac{z_j}{a_{2,j}}\right)
 =\Delta z_j+
   \left(c_j+\frac{r_j}{a_{2,j}}
                -\frac{\partial_sa_{2,j}}{a_{2,j}^2}\right)z_j
\]
is bounded in $L^2(H^{-1})$ there. The spatial derivatives
of $a_{2,j}$ are uniformly bounded by
\eqref{phstrict:positive-translates}.
Choose $L_2$ with $L<L_2<R$ and a function
$\zeta\in C_c^\infty(B_{L_2})$ equal to one on $B_L$.
The functions $q_j=\zeta z_j/a_{2,j}$ are bounded in
$L^2(H^1_0(B_{L_2}))$ on each compact time interval, and their
time derivatives are bounded in $L^2(H^{-1}(B_{L_2}))$.
Indeed, the displayed equation gives the derivative bound, while
the positive lower bound for $a_{2,j}$ and its bounded spatial
derivatives give the spatial bound.
The compact embedding $H^1_0(B_{L_2})\Subset L^2(B_{L_2})$ and the
time-translation estimate in $H^{-1}$ therefore give strong
$L^2$ compactness of $q_j$ on smaller cylinders.
One may verify the time-translation criterion directly by
using the time derivative bound to obtain
\[
 \|q_j(\cdot+h)-q_j\|_{L^2((a,b-h);H^{-1})}\le C_5h
       \quad\text{for }0<h<b-a
\]
on each fixed interval $[a,b]\Subset(-1,\infty)$.
Duality between $H^{-1}$ and $H^1_0$, followed by
Cauchy--Schwarz in time, then gives
\[
 \int_a^{b-h}\|q_j(s+h)-q_j(s)\|_{L^2}^2\,ds
       \le C_6h.
\]
The spatial gradient bound gives the spatial translation
estimate. The Fr\'echet--Kolmogorov criterion proves the asserted
compactness. Since $a_{2,j}\to a_*$ uniformly, the same strong
compactness holds for $z_j$.

A diagonal subsequence converges to a nonnegative weak
solution $z$ on $B_R\times(-1,\infty)$. In view of
\eqref{phstrict:coefficient-limits}, passage to the weak
equation gives
\begin{equation}\label{phstrict:limit-linear-equation}
 z_s=a_*(x)\bigl(\Delta z+g'(W(x))z\bigr).
\end{equation}
Here the secant term passes to the limit because the
coefficients converge in $L^1$, are uniformly bounded, and
$z_j$ are locally uniformly bounded and converge strongly
in $L^2$. The Harnack bounds pass to the limit and yield
\[
 0\le z\le C_3(L)\text{ on }B_L\times[0,\infty),\qquad
 z\ge C_4(L)\text{ on }B_L\times[1,2]
\]
for the selected $L$. Thus $z$ is nonzero and bounded for
all future times on the ball containing the unstable
Dirichlet eigenfunction.

Let $B_\ell\Subset B_L$, $\lambda>0$ and $\varphi>0$ be
given by Lemma~\ref{gsharp:interior-eigenvalue}, with
$\|\varphi\|_\infty=1$. Choose a time $s_0\in(1,2)$ at which the positive lower bound for the limit holds as an $L^2$ trace,
and put $\mu=\frac12\lambda\min_{\overline B_\ell}a_*>0$.
The function
\[
 C_4(L)e^{\mu(s-s_0)}\varphi(x)
\]
is a subsolution of \eqref{phstrict:limit-linear-equation}
on $B_\ell\times[s_0,\infty)$, with zero lateral boundary
values and initial value below $z$.
Weak parabolic comparison gives $z(x,s)\ge C_4(L)e^{\mu(s-s_0)}\varphi(x)$ for $x\in B_\ell$ and $s\ge s_0$. Since $\mu>0$ and $\varphi>0$ in $B_\ell$, this contradicts $z\le C_3(L)$.
This contradiction proves \eqref{phstrict:late-equality-formula}.
\end{proof}

\begin{theorem}\label{phstrict:unique-threshold}
Assume \eqref{phsig:phi1}--\eqref{phsig:phi3}.
Suppose that, whenever $0<\sigma_1<\sigma_2$, condition
\eqref{phstrict:component-increase} holds with
$\varphi_i=\phi_{\sigma_i}$.
Then
\begin{equation}\label{phstrict:sharp-parameter}
 \sigma_- =\sigma_+ =:\sigma_*\in(0,\infty].
\end{equation}
For $0<\sigma<\sigma_*$ the solution vanishes uniformly;
for $\sigma>\sigma_*$ it invades. If $\sigma_*<\infty$,
its stationary limit set and fixed support satisfy all
conclusions of Theorem~\ref{phsig:main}.
\end{theorem}

\begin{proof}
Suppose two parameters $\sigma_1<\sigma_2$ belonged to
$\mathcal T$. Comparison orders their solutions, and
Lemma~\ref{phstrict:strict-order} gives strict inequality
wherever the smaller solution is positive.
Theorem~\ref{phstrict:late-equality} gives equality at its
level $\eta$ for all sufficiently large times.
These level sets are nonempty because every stationary
limit of the smaller transition solution has maximum
greater than $b$. The two conclusions contradict each other.
Thus $\mathcal T$ contains at most one parameter.
The interval identities in \eqref{phsig:main-intervals}
then imply \eqref{phstrict:sharp-parameter}, including the
case $\sigma_*=\infty$. The remaining assertions follow
from Theorem~\ref{phsig:main}.
\end{proof}

\begin{corollary}\label{phstrict:connected-family}
If \eqref{phsig:phi1}--\eqref{phsig:phi3} hold and
$\{\phi_\sigma>0\}$ is connected for every $\sigma>0$,
then \eqref{phstrict:sharp-parameter} and the conclusions
of Theorem~\ref{phstrict:unique-threshold} hold.
\end{corollary}

\begin{proof}
Fix $\sigma_1<\sigma_2$ and put
$D_i=\{\phi_{\sigma_i}>0\}$. If the integral in
\eqref{phstrict:component-increase} were zero, continuity
and order would give $\phi_{\sigma_2}=\phi_{\sigma_1}$
on $D_1$. Every boundary point of $D_1$ would then have
zero value for $\phi_{\sigma_2}$. Thus $D_1$ would be both
open and relatively closed in the connected set $D_2$.
Since $D_1$ is nonempty, $D_1=D_2$, and the initial
functions would agree everywhere. This contradicts
\eqref{phsig:phi2}. Hence
\eqref{phstrict:component-increase} holds, and the theorem
applies.
\end{proof}

\begin{corollary}\label{phstrict:amplitude-family}
Let $\phi\in\mathcal X_n$, and let $h:(0,\infty)\to(0,\infty)$
be continuous and strictly increasing, with
$h(\sigma)\to0$ as $\sigma\downarrow0$.
For $\phi_\sigma=h(\sigma)\phi$, the conclusions of
Theorem~\ref{phstrict:unique-threshold} hold.
\end{corollary}

\begin{proof}
The three family assumptions hold directly. On every positive
component $D$ of $\phi$,
\[
 \int_D(\phi_{\sigma_2}-\phi_{\sigma_1})\,dx
   =(h(\sigma_2)-h(\sigma_1))\int_D\phi\,dx>0
       \quad\text{for }\sigma_1<\sigma_2.
\]
Apply Theorem~\ref{phstrict:unique-threshold}.
\end{proof}

\begin{corollary}\label{phstrict:amplitude-bounds}
Let $\phi\in\mathcal X_n$ and let $\sigma_*$ be the critical
parameter for $\phi_\sigma=\sigma\phi$.
If \eqref{quant:lower-reaction} holds, then
\[
 \frac{a}{\|\phi\|_\infty}<\sigma_*<\sigma_0<\infty,
\]
where $\sigma_0$ is given by
\eqref{quant:finite-amplitude-constants}.
If \eqref{eq:intro:absorption} holds with $p\ge m+2/n$ and
$\operatorname{supp}\phi\subset\overline B_{b_*}$, where
$b_*$ is the radius in Theorem~\ref{thm:intro:absorption},
then $\sigma_*=\infty$.
\end{corollary}

\begin{proof}
At $\sigma=a/\|\phi\|_\infty$, the initial function is at
most $a$, so Corollary~\ref{cor:bar:below-ignition} gives
vanishing. Under \eqref{quant:lower-reaction},
Proposition~\ref{quant:finite-amplitude} gives invasion at
$\sigma=\sigma_0$. The openness of the two parameter sets
and Corollary~\ref{phstrict:amplitude-family} give the strict
bounds. Under the last hypotheses,
Corollary~\ref{quant:infinite-amplitude} gives vanishing for
every finite amplitude, which yields $\sigma_*=\infty$.
\end{proof}

\begin{remark}\label{phstrict:weaker-continuous-families}
The conclusions of Theorem~\ref{phstrict:unique-threshold}
also hold under \eqref{phweak:family} when
\[
 \phi_\sigma\in C_c(\mathbb R^n;[0,\infty))\setminus\{0\}
       \quad\text{for every }\sigma>0
\]
and \eqref{phstrict:component-increase} holds for every pair
$\sigma_1<\sigma_2$. In this formulation the positive sets
may have infinitely many connected components, while parameter
continuity and convergence to zero are required only in
$L^1_{\mathrm{loc}}$.

Indeed, Theorem~\ref{phweak:main} gives the interval structure
and all stationary-limit conclusions used in the proof.
Continuity of the initial functions turns their
almost-everywhere order into pointwise order.
The proof of Lemma~\ref{phstrict:retention} applies to each
positive component separately. In the proof of
Lemma~\ref{phstrict:strict-order}, each prescribed positive
point is joined to one initial component by a compact path;
the number of other components plays no role.
Hence those two lemmas hold for the class displayed above.
Theorem~\ref{phstrict:late-equality} then excludes two
distinct transition parameters by the same argument as in
Theorem~\ref{phstrict:unique-threshold}.
\end{remark}
\subsection{Initial components that determine ordered stationary limits}
\label{r6common:section}

Throughout this subsection, let $n\ge2$ and $m>1$, and assume
\eqref{intro:bistable} and \eqref{intro:finite-integral}.
The reaction is locally Lipschitz on $[0,\infty)$. We begin with continuous nonnegative compactly supported initial functions whose positive sets may have infinitely many connected components.

\begin{lemma}\label{r6common:restricted-uniqueness}
Let $0\le v\le u$ be two solutions from continuous nonnegative
compactly supported initial functions. Let $T>0$, and let $D$
be a connected component of $\{u(\cdot,T)>0\}$.
If either $u(\cdot,0)=v(\cdot,0)$ on $D$ or
$u(\cdot,T)=v(\cdot,T)$ on $D$, then
\begin{equation}\label{r6common:restricted-equality}
 u=v\quad\text{on }D\times[0,T].
\end{equation}
For bounded measurable initial functions of compact essential
support, the same conclusion holds with equality at time zero
understood almost everywhere.
\end{lemma}

\begin{proof}
Finite propagation makes $D$ bounded. Positivity retention gives
$u=0$ on $\partial D\times(0,T]$, and $0\le v\le u$ gives $v=0$ on $\partial D\times(0,T]$.
For almost every positive time, $u^m|_D$ and $v^m|_D$ belong
to $H^1_0(D)$. Indeed, the continuous function
$(u^m-\varepsilon)_+|_D$ has compact support in $D$ and its
zero extension belongs to $H^1(\mathbb R^n)$.
The Sobolev truncation identity and dominated convergence give
its convergence to $u^m|_D$ in $H^1(D)$ as
$\varepsilon\downarrow0$. Closure of $H^1_0(D)$ gives $u^m|_D\in H^1_0(D)$. For $v^m$, use the truncations $(v^m-\varepsilon)_+|_D$ and $0\le v\le u$ to obtain $v^m|_D\in H^1_0(D)$ in the same way.

Put $e=u-v$ and $d=u^m-v^m$. Choose a common bound $C_4$ for
$u$ and $v$ on $\mathbb R^n\times[0,T]$, and let $C_2$ be
a Lipschitz constant for $f$ on $[0,C_4]$. With
$C_1=mC_4^{m-1}$, we have
\begin{equation}\label{r6common:ordered-flux-bounds}
 0\le d\le C_1e,\qquad
 -C_2e\le f(u)-f(v)\le C_2e.
\end{equation}
The restricted weak difference equation is
\begin{equation}\label{r6common:restricted-equation}
 e_t=\Delta d+f(u)-f(v),\qquad
 d\in L^2_{\mathrm{loc}}((0,T);H^1_0(D)).
\end{equation}

The Poincar\'e inequality and the compact embedding of
$H^1_0(D)$ into $L^2(D)$ give a first Dirichlet eigenpair
$(\lambda_1,\psi)$ with $\lambda_1>0$,
$\psi\in H^1_0(D)$ and $\|\psi\|_2=1$.
Choose $\psi\ge0$. Interior elliptic regularity and the strong
minimum principle give $\psi>0$ in the connected set $D$.
Its weak eigenfunction identity is
\[
 \int_D\nabla\psi\cdot\nabla\zeta\,dx
   =\lambda_1\int_D\psi\zeta\,dx
       \quad\text{for every }\zeta\in H^1_0(D).
\]
Set $I(t)=\int_De(x,t)\psi(x)\,dx$.
Approximating $\psi$ by smooth compactly supported test
functions in \eqref{r6common:restricted-equation} gives
$I\in AC_{\mathrm{loc}}((0,T))$ and
\[
 I'(t)=-\lambda_1\int_Dd\psi\,dx
           +\int_D(f(u)-f(v))\psi\,dx
       \quad\text{for almost every }t\in(0,T).
\]
By \eqref{r6common:ordered-flux-bounds},
\begin{equation}\label{r6common:inverse-estimate}
 -C_3 I(t)\le I'(t)\le C_2I(t),
       \qquad C_3=\lambda_1C_1+C_2.
\end{equation}

The initial $L^1$ traces and boundedness imply $L^2$ traces.
Since $\psi\in L^2(D)$, the function $I$ extends continuously
to zero; positive-time continuity gives its value at $T$.
Integration of \eqref{r6common:inverse-estimate} yields
\[
 I(t)\le e^{C_2(t-s)}I(s),\qquad
 I(s)\le e^{C_3(t-s)}I(t)
       \quad\text{for }0\le s\le t\le T.
\]
Either hypothesis of the lemma therefore gives $I=0$ on
$[0,T]$. Since $e\ge0$ and $\psi>0$ in $D$, the two
solutions agree almost everywhere on $D$ at every time.
Their positive-time continuity gives pointwise equality for
$0<t\le T$. Continuity of the prescribed initial functions
gives equality at zero in the continuous case. This proves
\eqref{r6common:restricted-equality} and its measurable-data
version.
\end{proof}

\begin{lemma}\label{r6common:positive-equality}
Let $u_1\le u_2$ be solutions from bounded nonnegative measurable
initial functions $u_{0,1},u_{0,2}$ of compact essential support.
Suppose that $x_0\in\mathbb R^n$ and $T>0$ satisfy
$u_1(x_0,T)=u_2(x_0,T)>0$, and let $D$ be the positive component
of $u_1(\cdot,T)$ containing $x_0$. Then
\[
 u_1=u_2\quad\text{on }D\times(0,T],\qquad
 u_{0,1}=u_{0,2}\quad\text{almost everywhere in }D.
\]
\end{lemma}

\begin{proof}
Suppose that $u_2(y,T)>u_1(y,T)$ at some $y\in D$.
Join $y$ to $x_0$ by a compact path in $D$.
By continuity at positive times, there are a neighbourhood of the compact path and a time interval ending at $T$ on which $u_1$ is bounded away from zero. The strict inequality at $y$ also holds slightly
before $T$. The local difference equation
\eqref{phstrict:local-difference} is uniformly parabolic on this
neighbourhood. The strong maximum principle, applied along a
finite chain of overlapping cylinders, gives
$u_2(x_0,T)>u_1(x_0,T)$, a contradiction.
Thus the two solutions agree throughout $D$ at time $T$.
Their continuity gives $u_2=0$ on $\partial D$, so $D$ is also
a full positive component of $u_2(\cdot,T)$.
Lemma~\ref{r6common:restricted-uniqueness}, with $u=u_2$ and
$v=u_1$, proves the assertion.
\end{proof}

\begin{lemma}\label{r6common:measurable-strict-order}
Let $0\le\varphi_1\le\varphi_2$ be bounded measurable
functions of compact essential support, and let $u_1,u_2$ be
their solutions. Suppose that
\begin{equation}\label{r6common:strict-on-positive-data}
 \varphi_2>\varphi_1
       \quad\text{almost everywhere on }\{\varphi_1>0\}.
\end{equation}
Then
\begin{equation}\label{r6common:measurable-positive-order}
 u_2(x,t)>u_1(x,t)
       \quad\text{whenever }t>0\text{ and }u_1(x,t)>0.
\end{equation}
\end{lemma}

\begin{proof}
Comparison gives $u_1\le u_2$.
Suppose that $u_1(x_0,T)=u_2(x_0,T)>0$, and let $D$ be the
positive component of $u_1(\cdot,T)$ containing $x_0$.
Lemma~\ref{r6common:positive-equality} gives
$\varphi_1=\varphi_2$ almost everywhere on $D$.
Together with \eqref{r6common:strict-on-positive-data}, this
implies that $\{\varphi_1>0\}\cap D$ has measure zero.
Thus $\varphi_1=0$ almost everywhere on $D$.
Lemma~\ref{r6common:restricted-uniqueness}, applied to the
zero solution and $u_1$, gives $u_1=0$ on $D\times(0,T]$.
This contradicts $u_1(x_0,T)>0$ and proves
\eqref{r6common:measurable-positive-order}.
\end{proof}

\begin{proposition}\label{r6common:initial-agreement-on-limit}
Let $u_1\le u_2$ be solutions from bounded nonnegative measurable
initial functions $u_{0,1},u_{0,2}$ of compact essential support,
and suppose that
$u_2$ satisfies \eqref{phsig:positive-local-error} for some $R_5>0$.
For every nonzero $U\in\omega(u_1)$,
\begin{equation}\label{r6common:initial-agreement-set}
 u_{0,1}=u_{0,2}\quad\text{almost everywhere on }\{U>0\}.
\end{equation}
For continuous initial functions, equality holds at every point
of $\{U>0\}$.
\end{proposition}

\begin{proof}
Theorem~\ref{phsig:stationary-limits} and comparison give uniform
precompactness for the lower orbit. Choose a sequence $t_j\to\infty$
with $u_1(\cdot,t_j)\to U$ uniformly.
By Theorem~\ref{classstat:decaying}, the positive set of $U$ is a
finite union of balls. Fix one such ball $B_R(y)$ and a radius
$0<r<R$. Uniform convergence gives positivity of $u_1(\cdot,t_j)$
on $\overline B_r(y)$ for all sufficiently large $j$.
The stationary peak satisfies $U(y)>b$ by
\eqref{classstat:peak}. Theorem~\ref{phstrict:late-equality}
therefore gives $u_1(y,t_j)=u_2(y,t_j)>0$ for all sufficiently
large $j$. The ball $\overline B_r(y)$ lies in the lower positive
component containing $y$ at each of these times.
Lemma~\ref{r6common:positive-equality} yields equality of the
initial functions almost everywhere on $B_r(y)$.
Taking a countable sequence $r\uparrow R$, and then the finite
union of stationary components, proves
\eqref{r6common:initial-agreement-set}.
Continuity of the initial functions gives pointwise equality
when they are continuous.
\end{proof}

For two continuous nonnegative compactly supported initial
functions $0\le\varphi_1\le\varphi_2$, define
\begin{equation}\label{r6common:retained-data}
 \begin{gathered}
 \mathcal D_{12}=
 \left\{D:
 \begin{array}{l}
 D\text{ is a connected component of }\{\varphi_1>0\},\\
 \varphi_1=\varphi_2\text{ throughout }D
 \end{array}\right\},\qquad
 C_{12}=\bigcup_{D\in\mathcal D_{12}}D,\\
 c_{12}(x)=
 \begin{cases}
 \varphi_1(x),&x\in C_{12},\\
 0,&x\notin C_{12}.
 \end{cases}
 \end{gathered}
\end{equation}
The function $c_{12}$ is continuous. At a point where
$\varphi_1>0$, membership in $C_{12}$ is locally constant.
At a zero of $\varphi_1$, continuity follows from
$0\le c_{12}\le\varphi_1$. It also has compact support.
Let $u_i$ be the solution from $\varphi_i$, and let $v_{12}$ be
the solution from $c_{12}$.
Comparison gives $0\le v_{12}\le u_1\le u_2$.

\begin{lemma}\label{r6common:equality-component}
Suppose $u_1(x,T)=u_2(x,T)>0$, where $T>0$.
Let $D$ be the connected component of $\{u_1(\cdot,T)>0\}$
containing $x$. Then
\begin{equation}\label{r6common:component-identity}
 u_1=v_{12}\quad\text{on }D\times[0,T].
\end{equation}
Consequently,
\begin{equation}\label{r6common:strict-point}
 u_1(x,t)>\|v_{12}(\cdot,t)\|_\infty
 \quad\Longrightarrow\quad u_2(x,t)>u_1(x,t)
       \quad\text{for }t>0.
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{r6common:positive-equality} gives
$\varphi_1=\varphi_2$ throughout $D$.
By Lemma~\ref{phstrict:retention}, every initial positive component
meeting $D$ lies entirely in $D$. Each such component therefore
belongs to $\mathcal D_{12}$, and
\eqref{r6common:retained-data} gives $c_{12}=\varphi_1$ on $D$.
Apply Lemma~\ref{r6common:restricted-uniqueness} to
$v_{12}\le u_1$ to obtain \eqref{r6common:component-identity}.
At any point where the two positive solutions agree, \eqref{r6common:component-identity} gives $u_1(x,t)\le\|v_{12}(\cdot,t)\|_\infty$.
Its contrapositive is \eqref{r6common:strict-point}.
\end{proof}

\begin{theorem}\label{r6common:asymptotic-equality}
If $u_2$ satisfies \eqref{phsig:positive-local-error} for some
$R_5>0$, then
\begin{equation}\label{r6common:uniform-equality}
 \|u_1(\cdot,t)-v_{12}(\cdot,t)\|_\infty\to0
       \quad\text{as }t\to\infty.
\end{equation}
The same conclusion holds after any positive-time restart,
with \eqref{r6common:retained-data} formed from the two solution
slices at that time.
\end{theorem}

\begin{proof}
If $u_1$ vanishes, comparison proves
\eqref{r6common:uniform-equality}. Otherwise, comparison and the
scalar upper bound tending to one show that $u_1$ also satisfies
\eqref{phsig:positive-local-error}.
Theorem~\ref{phsig:stationary-limits} then gives a fixed support
ball and uniform precompactness for its orbit.
By Theorem~\ref{phstrict:late-equality}, there is $T_1>0$ such that
\begin{equation}\label{r6common:late-high-equality}
 u_1(x,t)=u_2(x,t)
 \quad\text{whenever }t\ge T_1\text{ and }u_1(x,t)\ge b/4.
\end{equation}

Suppose \eqref{r6common:uniform-equality} fails.
There are $\varepsilon>0$, times $t_j\to\infty$ and points
$x_j$ in the fixed support ball such that
\[
 u_1(x_j,t_j)-v_{12}(x_j,t_j)\ge\varepsilon.
\]
After passing to a subsequence, uniform precompactness gives
$u_1(\cdot,t_j)\to U$ uniformly for a stationary limit $U$,
and $x_j\to x_*$.
Thus $U(x_*)\ge\varepsilon$.
By Theorem~\ref{classstat:decaying}, the positive component of
$U$ containing $x_*$ is a ball with a maximum greater than $b$.
Choose a point $y$ in that component with $U(y)>b$, and a compact
path within the component from $x_*$ to $y$.
Adjoining a small closed ball about $x_*$ gives a compact connected
set on which $U$ has a positive lower bound.

The compact connected set formed by the path and the closed ball has a strictly positive minimum of $U$. Uniform convergence $u_1(\cdot,t_j)\to U$ and $x_j\to x_*$ therefore place that set and $x_j$ in one positive component $D_j$ of $u_1(\cdot,t_j)$ for all sufficiently large $j$. Since $U(y)>b$, the same convergence gives $u_1(y,t_j)>b/4$.
By \eqref{r6common:late-high-equality}, the two solutions agree
at $(y,t_j)$. Lemma~\ref{r6common:equality-component} therefore
gives $u_1=v_{12}$ throughout $D_j$ at time $t_j$, contradicting
the choice of $x_j$. This proves
\eqref{r6common:uniform-equality}.
At a positive restart time, the two slices are continuous and
compactly supported. The equality argument applies with these slices as the initial functions, proving the positive-restart assertion.
\end{proof}

\begin{corollary}\label{r6common:ordered-invasion}
If
\[
 \|v_{12}(\cdot,t)\|_\infty\to0,\qquad
 \limsup_{t\to\infty}\|u_1(\cdot,t)\|_\infty>0,
\]
then $u_2$ invades. In particular, $u_2$ invades if $c_{12}\le a$ and $\limsup_{t\to\infty}\|u_1(\cdot,t)\|_\infty>0$.
\end{corollary}

\begin{proof}
If $u_2$ satisfied \eqref{phsig:positive-local-error},
Theorem~\ref{r6common:asymptotic-equality} would give
$\|u_1(\cdot,t)\|_\infty\to0$, a contradiction.
Hence $u_2\to1$ locally uniformly.
When $c_{12}\le a$, Corollary~\ref{cor:bar:below-ignition}
gives vanishing of $v_{12}$, since $f\le0$ on $[0,a]$.
\end{proof}

For a family satisfying \eqref{phsig:phi1}--\eqref{phsig:phi3},
write $c_{\sigma_1,\sigma_2}$ and $v_{\sigma_1,\sigma_2}$ for
the datum and solution in \eqref{r6common:retained-data}, with
$\varphi_i=\phi_{\sigma_i}$.
Consider the condition
\begin{equation}\label{r6common:family-extinction}
 \|v_{\sigma_1,\sigma_2}(\cdot,t)\|_\infty\to0
       \quad\text{as }t\to\infty
       \quad\text{for every }0<\sigma_1<\sigma_2.
\end{equation}
A condition stated directly in terms of the initial functions is
the following: for every $0<\sigma_1<\sigma_2$ and every connected
component $D$ of $\{\phi_{\sigma_1}>0\}$ with
$\sup_D\phi_{\sigma_1}>a$, require
\begin{equation}\label{r6common:height-condition}
 \int_D(\phi_{\sigma_2}-\phi_{\sigma_1})\,dx>0.
\end{equation}

\begin{theorem}\label{r6common:family-threshold}
Assume \eqref{phsig:phi1}--\eqref{phsig:phi3}.
Under \eqref{r6common:family-extinction},
\begin{equation}\label{r6common:sharp-threshold}
 \sigma_-=\sigma_+=:\sigma_*\in(0,\infty].
\end{equation}
The solution vanishes for $0<\sigma<\sigma_*$ and invades for
$\sigma>\sigma_*$. At a finite $\sigma_*$, all stationary-limit
and fixed-support conclusions of Theorem~\ref{phsig:main} hold.
These conclusions also hold if
\eqref{r6common:height-condition} is assumed for every
$0<\sigma_1<\sigma_2$.
\end{theorem}

\begin{proof}
If $\sigma_1<\sigma_2$ both belonged to $\mathcal T$,
Corollary~\ref{r6common:ordered-invasion} and
\eqref{r6common:family-extinction} would give invasion at
$\sigma_2$. Thus $\mathcal T$ contains at most one parameter.
The interval identities in \eqref{phsig:main-intervals} imply
\eqref{r6common:sharp-threshold}, including the case
$\sigma_*=\infty$. The remaining conclusions follow from
Theorem~\ref{phsig:main}.

Under \eqref{r6common:height-condition}, every component on which
the two initial functions agree has height at most $a$.
By \eqref{r6common:retained-data},
$0\le c_{\sigma_1,\sigma_2}\le a$.
Corollary~\ref{cor:bar:below-ignition} therefore gives
\eqref{r6common:family-extinction}, proving the last assertion.
\end{proof}

\begin{corollary}\label{r6common:connected-later}
Let $u_{0,1}\le u_{0,2}$ be bounded measurable nonnegative compactly
supported data with
$\|u_{0,2}-u_{0,1}\|_{L^1(\mathbb R^n)}>0$.
If $\{u_2(\cdot,s)>0\}$ is connected at some $s>0$ and
$\limsup_{t\to\infty}\|u_1(\cdot,t)\|_\infty>0$,
then $u_2$ invades.
\end{corollary}

\begin{proof}
Let $C_1$ be a Lipschitz constant of $f$ on the common bounded
range of the two solutions. The global mass identity and
comparison give
\[
 \frac{d}{dt}\int_{\mathbb R^n}(u_2-u_1)\,dx
       =\int_{\mathbb R^n}(f(u_2)-f(u_1))\,dx
       \ge-C_1\int_{\mathbb R^n}(u_2-u_1)\,dx.
\]
Gronwall's inequality shows that the integral remains positive
at every finite time.

Suppose $u_1(\cdot,s)=u_2(\cdot,s)$ on a positive component $D$
of $u_1(\cdot,s)$. Continuity would give $u_2(\cdot,s)=0$ on
$\partial D$. Hence $D$ would be open and relatively closed
in the connected set $\{u_2(\cdot,s)>0\}$, and therefore equal
to $\{u_2(\cdot,s)>0\}$. The equality on $D$ and the zero values outside $D$ would then give $u_1(\cdot,s)=u_2(\cdot,s)$ everywhere, contradicting the positive integral.
Thus the datum in \eqref{r6common:retained-data}, formed at time
$s$, is zero. Applying
Corollary~\ref{r6common:ordered-invasion} after that restart
proves the assertion.
\end{proof}

\subsection{Radial bistable solutions and their parameter families}
\label{r6rbi:section}

Throughout this subsection, let $n\ge2$ and $m>1$, and assume
$f\in\operatorname{Lip}_{\mathrm{loc}}([0,\infty))$ and
\eqref{intro:bistable}.
Radial functions are centred at the origin.

\begin{lemma}\label{r6rbi:radial-stationary}
Every nonzero bounded nonnegative radial stationary function
tending to zero at infinity satisfies
\eqref{rstat:ground-class}. Its support is compact if and only if \eqref{intro:finite-integral} holds; under that integral condition the stationary function belongs to $\mathcal Q$.
Two such stationary functions with the same value at the
origin coincide.
\end{lemma}

\begin{proof}
By the radial classification in Theorem~\ref{rstat:bistable}, a nonzero stationary function that tends to zero belongs to the class \eqref{rstat:ground-class}.
Proposition~\ref{rstat:ground-existence} gives the compactness
criterion and positivity at every radius in the divergent
integral case.

For the uniqueness assertion, put $W_i=U_i^m$.
Their common central value is positive, so
$g(z)=f(z^{1/m})$ has a Lipschitz constant $C_1$ on a
positive interval containing both fluxes near the origin.
For $D(r)=\max_{0\le s\le r}|W_1(s)-W_2(s)|$, the radial
integral equation \eqref{rstat:radial-integral} gives
\[
 D(r)\le\frac{C_1r^2}{2n}D(r).
\]
Thus $D(r)=0$ for all sufficiently small $r$.
Ordinary differential equation uniqueness extends equality
throughout their common positive interval.
If the common positive interval has a finite right endpoint, continuity makes both fluxes zero at that endpoint, and \eqref{rstat:ground-class} fixes
both continuations as zero. Otherwise equality holds at every
radius.
\end{proof}

\begin{theorem}\label{r6rbi:convergence}
Let $u_0$ be bounded, measurable, nonnegative, compactly
supported, and radial. Exactly one of the following alternatives
holds:
\begin{enumerate}
\item $u(\cdot,t)\to1$ locally uniformly as $t\to\infty$;
\item $\|u(\cdot,t)\|_\infty\to0$ as $t\to\infty$;
\item $u(\cdot,t)\to U$ uniformly on $\mathbb R^n$ as
$t\to\infty$, for one nonzero bounded radial stationary
function $U$ tending to zero at infinity.
\end{enumerate}
In the third alternative, $U$ satisfies
\eqref{rstat:ground-class} and has compact support if and only
if \eqref{intro:finite-integral} holds.
Under \eqref{intro:divergent-integral}, it is positive
everywhere and strictly decreasing at positive radii.
Under \eqref{intro:finite-integral}, the supports of the
entire orbit in the last two alternatives lie in one fixed ball.
\end{theorem}

\begin{proof}
Suppose that the first two alternatives both fail.
Theorem~\ref{phsig:stationary-limits} gives uniform
precompactness. Every member of $\omega(u)$ is
nonzero, stationary and decays at infinity.
Rotation invariance and uniqueness preserve radiality.
By Lemma~\ref{r6rbi:radial-stationary}, every
$U\in\omega(u)$ satisfies $U(0)>b$.
By precompactness, there is $T_0>0$ such that
\begin{equation}\label{r6rbi:central-positive}
 u(0,t)>b/2\quad\text{for every }t\ge T_0.
\end{equation}
Indeed, if \eqref{r6rbi:central-positive} failed at arbitrarily large times, a sequence of such times would yield a uniform stationary limit with central value at most $b/2$.

First assume \eqref{intro:finite-integral}.
Theorem~\ref{phsig:stationary-limits} now gives a fixed
support ball, and
Lemma~\ref{r6rbi:radial-stationary} gives
$\omega(u)\subset\mathcal Q$.
For $t\ge T_0$, let $B_{\rho(t)}$ be the positive component
of $u(\cdot,t)$ containing the origin.
Radiality and continuity make this component a ball.
Positivity retention shows that $\rho(t)$ is nondecreasing,
and the fixed support bound gives
\begin{equation}\label{r6rbi:central-radius}
 \rho(t)\to\rho_\infty\in(0,\infty).
\end{equation}
Every $U\in\omega(u)$ has support radius at most $\rho_\infty$.
To see this, let $r$ lie strictly below the support radius of
$U$. Uniform convergence to $U$ along a sequence makes
$u$ positive on $\overline B_r$ at those times.
This ball then belongs to the central positive component, so
$r<\rho_\infty$. Letting $r$ approach the stationary support
radius proves the assertion.

We show that $u(0,t)$ has a limit.
Suppose instead that its lower and upper limits are distinct.
For every $q$ strictly between them, temporal continuity gives
arbitrarily large times at which $u(0,t)=q$.
Uniform precompactness along those times gives a stationary limit $Q_q\in\omega(u)$ with $Q_q(0)=q$.
By Lemma~\ref{r6rbi:radial-stationary}, this central value
determines the profile. Distinct values of $q$ give distinct
profiles, and Lemma~\ref{ener:radius-uniqueness} shows that at
most one of them has support radius $\rho_\infty$.
Choose another value of $q$, and denote its support radius
by $R_q<\rho_\infty$.

By \eqref{r6rbi:central-radius}, there is $T_q>T_0$ such that
$\rho(t)>R_q$ for every $t>T_q$.
Put $W_q=Q_q^m$ and define
\[
 N_q(t)=\#\{r\in[0,R_q]:u(r,t)^m=W_q(r)\}.
\]
Fix a compact interval $J\Subset(T_q,\infty)$.
Since $u(R_q,t)>0$ there and $W_q(R_q)=0$, continuity gives
$L<R_q$ and a slightly larger time interval on which
\[
 u(r,t)^m-W_q(r)>0
       \quad\text{for }L\le r\le R_q.
\]
The flux $W_q$ is positive on $[0,L]$.
Lemma~\ref{r2lit:radial-zero} therefore gives finiteness and
nonincrease of $N_q$ on $J$.
At each time when $u(0,t)=q$, the flux difference has a
multiple zero at the origin, and that lemma gives a strict
drop of $N_q$.

These counts agree on overlapping time intervals, since their
removed collars contain no intersections.
Consequently $N_q$ is a finite nonincreasing integer on
$(T_q,\infty)$ and can have only finitely many strict drops.
This contradicts the arbitrarily late crossings of the
central value $q$.
Thus $u(0,t)\to q_*$.

Suppose next that \eqref{intro:divergent-integral} holds.
If $u(0,t)$ had distinct lower and upper limits, choose a
value $q$ strictly between them.
Temporal continuity and uniform precompactness would give
a stationary limit $U_q$ with $U_q(0)=q$.
By Lemma~\ref{r6rbi:radial-stationary}, $U_q>0$ at every
radius. Put $W_q=U_q^m$ and define
\[
 N_q(t)=\#\{r\ge0:u(r,t)^m=W_q(r)\}
       \quad\text{for }t>0.
\]
Fix a compact positive time interval, with a slightly larger
interval available for interior estimates.
Finite propagation gives a radius $L$ beyond the support
of $u$ throughout the larger interval.
The stationary flux is positive on $[0,L]$, and
\[
 u(L,t)^m-W_q(L)=-W_q(L)<0.
\]
There are no intersections beyond $L$.
Lemma~\ref{r2lit:radial-zero} therefore gives a finite
nonincreasing count on the chosen interval, with a strict
drop at every time when $u(0,t)=q$.
Such a zero is multiple because both radial derivatives
vanish at the origin.

Increasing the cutoff adds only a region where $u=0$ and
$W_q>0$. The counts on overlapping compact time intervals
therefore agree.
Consequently $N_q$ is finite and nonincreasing on
$(0,\infty)$, and its value at one fixed positive time
allows only finitely many later strict drops.
The arbitrarily late crossings of $q$ give a contradiction.
Thus $u(0,t)\to q_*$ also in this case.

Every member of $\omega(u)$ now has central value $q_*$.
Lemma~\ref{r6rbi:radial-stationary} identifies all these
members with one stationary function $U$.
Uniform precompactness, or
\eqref{phsig:distance-to-omega}, gives convergence of the
whole orbit to $U$.
The radial stationary classification in that lemma gives the shape and support of $U$.
If the solution instead vanishes and
\eqref{intro:finite-integral} holds, the fixed support
conclusion follows from Theorem~\ref{phsig:stationary-limits}.
The three alternatives have distinct limits, which proves
their mutual exclusivity and completes the proof.
\end{proof}

For the remaining results in this subsection, assume
\eqref{intro:finite-integral}.

\begin{theorem}\label{r6rbi:family-interval}
Assume \eqref{phsig:phi1}--\eqref{phsig:phi3}, and suppose
that every $\phi_\sigma$ is radial.
The interval identities \eqref{phsig:main-intervals} hold.
If $\mathcal T$ is nonempty, there is one $Q\in\mathcal Q$
such that
\begin{equation}\label{r6rbi:common-limit}
 \|u_\sigma(\cdot,t)-Q\|_\infty\to0
       \quad\text{as }t\to\infty
       \quad\text{for every }\sigma\in\mathcal T.
\end{equation}
The same conclusions hold under \eqref{phweak:family}
when every initial function is radial.
\end{theorem}

\begin{proof}
Theorem~\ref{phsig:main} gives the parameter intervals.
At every $\sigma\in\mathcal T$,
Theorem~\ref{r6rbi:convergence} gives a limit
$Q_\sigma\in\mathcal Q$.
For two ordered transition parameters, comparison gives
$Q_{\sigma_1}\le Q_{\sigma_2}$.
Theorem~\ref{ener:ordered-radial} gives $Q_{\sigma_1}=Q_{\sigma_2}$.
Fixing one transition parameter therefore gives
\eqref{r6rbi:common-limit} for all the others.
For the family in \eqref{phweak:family}, Theorem~\ref{phweak:main} identifies the same vanishing, transition and invasion intervals. Theorem~\ref{r6rbi:convergence} gives convergence for the bounded measurable radial initial functions. The comparison argument
then gives the same common limit.
\end{proof}

\begin{lemma}\label{r6rbi:initial-agreement}
Let $u_1\le u_2$ be radial solutions from bounded measurable
nonnegative compactly supported initial functions $u_{0,1},u_{0,2}$.
Suppose that $u_1$ converges uniformly to $Q\in\mathcal Q$
and that $u_2$ satisfies \eqref{phsig:positive-local-error}.
If $\{Q>0\}=B_R$, then
\begin{equation}\label{r6rbi:initial-agreement-ball}
 u_{0,1}=u_{0,2}\quad\text{almost everywhere in }B_R.
\end{equation}
\end{lemma}

\begin{proof}
Uniform convergence places $Q$ in $\omega(u_1)$.
Proposition~\ref{r6common:initial-agreement-on-limit} gives equality
of the initial functions almost everywhere on $\{Q>0\}=B_R$.
\end{proof}

\begin{corollary}\label{r6rbi:transition-initial-data}
Under the hypotheses of Theorem~\ref{r6rbi:family-interval},
suppose that $\mathcal T$ is nonempty. Let $Q$ be its common
stationary limit and let $R$ be the support radius of $Q$.
Then
\[
 \phi_{\sigma_1}=\phi_{\sigma_2}
       \quad\text{almost everywhere in }B_R
       \quad\text{for every }\sigma_1,\sigma_2\in\mathcal T.
\]
For continuous initial functions, this equality holds at
every point of $B_R$.
\end{corollary}

\begin{proof}
Order any two distinct transition parameters increasingly.
Comparison orders their solutions, and
Theorem~\ref{r6rbi:family-interval} gives uniform convergence
of both to $Q$. Lemma~\ref{r6rbi:initial-agreement} gives
the asserted equality almost everywhere.
Continuity extends it to every point when the initial
functions are continuous.
\end{proof}

Retain the radius $r_0$ from
\eqref{phgeom:radius-constants}.
For a radial family, consider the condition
\begin{equation}\label{r6rbi:central-increase}
 \int_{B_{r_0}}(\phi_{\sigma_2}-\phi_{\sigma_1})\,dx>0
       \quad\text{for every }0<\sigma_1<\sigma_2.
\end{equation}

\begin{corollary}\label{r6rbi:sharp-family}
Assume \eqref{phsig:phi1}--\eqref{phsig:phi3}, and suppose
that every $\phi_\sigma$ is radial.
Either \eqref{r6rbi:central-increase} or
\eqref{r6common:family-extinction} implies
$\sigma_-=\sigma_+=:\sigma_*\in(0,\infty]$.
At a finite $\sigma_*$, the solution converges uniformly
to one member of $\mathcal Q$.
The condition \eqref{r6common:height-condition}, imposed on
every ordered parameter pair, also gives these conclusions.
Under \eqref{phweak:family}, radiality together with
\eqref{r6rbi:central-increase} gives the same conclusions.
\end{corollary}

\begin{proof}
Suppose that $\sigma_1<\sigma_2$ both belong to $\mathcal T$.
By Theorem~\ref{r6rbi:family-interval}, both solutions converge
to the same $Q\in\mathcal Q$.
Proposition~\ref{phgeom:radius-bounds} gives
$\{Q>0\}=B_R$ with $R>r_0$.
Lemma~\ref{r6rbi:initial-agreement} then contradicts
\eqref{r6rbi:central-increase}.
Under \eqref{r6common:family-extinction}, the same exclusion
follows from Corollary~\ref{r6common:ordered-invasion}.
Thus the transition set contains at most one parameter.
The interval identities give the common endpoint, and
Theorem~\ref{r6rbi:family-interval} gives its uniform limit.
The assertion under \eqref{r6common:height-condition}
follows from Theorem~\ref{r6common:family-threshold}.
For the family in \eqref{phweak:family}, the argument using
\eqref{r6rbi:central-increase} applies to its measurable
initial functions, and Theorem~\ref{phweak:main} identifies the parameter intervals.
\end{proof}

\begin{lemma}\label{r6rbi:annular-supersolution}
For every $R>0$, there are $R_1>R$ and a continuous radial
stationary supersolution $Z$ such that
\begin{equation}\label{r6rbi:annular-data}
 0\le Z<a,\qquad
 \{Z>0\}=\{x:R<|x|<R_1\},\qquad
 Z^m\in H^1(\mathbb R^n).
\end{equation}
For $0<c\le1$, the solution $w_c$ from $cZ$ satisfies
$0\le w_c\le Z$ and vanishes uniformly.
\end{lemma}

\begin{proof}
Let $V_R$ be the stationary function in
Theorem~\ref{rstat:outgoing}, and put $W_R=V_R^m$.
Theorem~\ref{rstat:outgoing} gives $W_R(R)=W_R'(R)=0$ and
$W_R'>0$ immediately to the right of $R$.
Choose $r_1>R$ sufficiently close to $R$ that $W_R'>0$ on $(R,r_1]$ and $z_0:=W_R(r_1)<a^m$.
Put
\[
 h(z)=-f(z^{1/m}),\qquad H(z)=\int_0^zh(s)\,ds,\qquad
 K(z)=\int_0^z\frac{ds}{\sqrt{2H(s)}}
       \quad\text{for }0\le z\le z_0.
\]
Since $H(z)=-F(z^{1/m})$, the finite integral assumption
gives $\ell:=K(z_0)<\infty$.
Define $w(s)=K^{-1}(\ell-s)$ for $0\le s\le\ell$.
Then $w(0)=z_0$, $w'=-\sqrt{2H(w)}$, $w''=h(w)$,
and $w(\ell)=w'(\ell)=w''(\ell)=0$.
Choose $r_2>r_1$, put $R_1=r_2+\ell$, and define
\[
 Z(x)^m=
 \begin{cases}
 0,&|x|\le R,\\
 W_R(|x|),&R<|x|<r_1,\\
 z_0,&r_1\le|x|\le r_2,\\
 w(|x|-r_2),&r_2<|x|<R_1,\\
 0,&|x|\ge R_1.
 \end{cases}
\]
On the first positive interval, the radial Laplacian equals
$h(Z^m)$ by the equation for $W_R$.
On the constant interval it is zero, and on the last interval
it is
$h(Z^m)+(n-1)w'(|x|-r_2)/|x|\le h(Z^m)$.
At $r_1$, the radial derivative jumps from
$W_R'(r_1)>0$ to zero; at $r_2$, it jumps from zero to
$w'(0)<0$. Both jumps contribute nonpositive measures to
the Laplacian. The derivatives vanish at the two zero
endpoints. Thus
\[
 \Delta Z^m+f(Z)\le0
       \quad\text{in distributions on }\mathbb R^n.
\]
The construction also gives \eqref{r6rbi:annular-data}.
Comparison yields $0\le w_c\le Z$ for $c\le1$.
Since $Z<a$, Corollary~\ref{cor:bar:below-ignition}
gives uniform vanishing of every $w_c$.
\end{proof}

\begin{theorem}\label{r6rbi:prescribed-interval}
For every $0<\rho\le\tau\le\infty$, there is a radial
family satisfying \eqref{phsig:phi1}--\eqref{phsig:phi3}
such that every $\phi_\sigma$ has the same positive set,
consisting of a central ball and one disjoint concentric annulus,
and for which
\begin{equation}\label{r6rbi:prescribed-sets}
 \mathcal V=(0,\rho),\qquad
 \mathcal P=(\tau,\infty),\qquad
 \mathcal T=[\rho,\tau]\cap(0,\infty).
\end{equation}
If $\rho<\infty$, all transition solutions converge uniformly
to one compact radial stationary function.
\end{theorem}

\begin{proof}
Choose $Q$ and its support radius $R_Q$ from
Lemma~\ref{phex:stationary-comparison}.
Choose $R>R_Q$ and the corresponding $Z$ from
Lemma~\ref{r6rbi:annular-supersolution}.
Their closed supports are disjoint.
Use $\alpha(\sigma)$ from
\eqref{phex:alpha-finite},
\eqref{phex:alpha-half-infinite}, or
\eqref{phex:alpha-infinite}, according to the prescribed
endpoints, and use $\beta(\sigma)$ from \eqref{phex:beta}.
Define
\begin{equation}\label{r6rbi:explicit-family}
 \phi_\sigma=\alpha(\sigma)Q+\beta(\sigma)Z
       \quad\text{for }\sigma>0.
\end{equation}
Both coefficients are positive and continuous.
The first is nondecreasing; the second is strictly increasing.
Both tend to zero as $\sigma\downarrow0$.
Since the supports are disjoint and $Z\not\equiv0$,
\eqref{r6rbi:explicit-family} satisfies
\eqref{phsig:phi1}--\eqref{phsig:phi3}.
Its positive set has exactly the two components stated in
the theorem.

When $\alpha(\sigma)\le1$, the solution from
$\alpha(\sigma)Q$ remains below $Q$, while the solution
from $\beta(\sigma)Z$ remains below $Z$.
Lemma~\ref{phex:disjoint-solutions} therefore gives
\[
 u_\sigma=v_{\alpha(\sigma)}+w_{\beta(\sigma)}.
\]
By \eqref{phex:amplitude-limits} and
Lemma~\ref{r6rbi:annular-supersolution}, this sum vanishes
when $\alpha(\sigma)<1$, and converges uniformly to $Q$
when $\alpha(\sigma)=1$.
When $\alpha(\sigma)>1$, comparison with
$v_{\alpha(\sigma)}$ and the scalar upper bound give invasion.
The definitions of $\alpha$ identify these three cases with
the intervals in \eqref{r6rbi:prescribed-sets}.
\end{proof}

\subsection{A single threshold for a divergent stationary integral}
\label{phdivgen:section}

Throughout this subsection, let $n\ge2$ and $m>1$, and assume
$f\in\Lip_{\mathrm{loc}}([0,\infty))$ and
\eqref{intro:bistable}. Suppose that
\begin{equation}\label{phdivgen:divergent-integral}
 \int_0^{\delta^m}\frac{dz}{\sqrt{-2F(z^{1/m})}}=\infty
       \quad\text{for some }\delta\in(0,a).
\end{equation}
Put $g(z)=f(z^{1/m})$ for $z\ge0$, and let $h$ be the Borel
representative in \eqref{phgen:derivative-representative}.

\begin{lemma}\label{phdivgen:local-difference-integral}
Let $u_1,u_2$ be bounded nonnegative solutions of
\eqref{eq:model}, with $u_1\le u_2$. Let $B$ be a ball, and
let $\psi_B$ be its positive first Dirichlet eigenfunction,
normalised by $\|\psi_B\|_\infty=1$, with eigenvalue
$\lambda_B>0$. Define
\[
 I_B(t)=\int_B(u_2(x,t)-u_1(x,t))\psi_B(x)\,dx.
\]
If $0\le u_i\le M$ and $C_1$ is a Lipschitz constant of $f$
on $[0,M]$, then
\begin{equation}\label{phdivgen:weighted-difference-bound}
 I_B(t)\ge
 e^{-(\lambda_BmM^{m-1}+C_1)t}I_B(0)
       \quad\text{for every }t\ge0.
\end{equation}
\end{lemma}

\begin{proof}
Put $Z=u_2^m-u_1^m\ge0$. The weak equations, tested with the
zero extension of $\psi_B$, show that $I_B$ is locally
absolutely continuous at positive times and
\[
 I_B'(t)=-\int_B\nabla Z\cdot\nabla\psi_B\,dx
       +\int_B(f(u_2)-f(u_1))\psi_B\,dx
\]
for almost every $t>0$. This test is justified by
$Z\in L^2(H^1(B))$ and $\psi_B\in H_0^1(B)$.
For almost every such time, the trace of $Z$ on $\partial B$
is nonnegative. Green's formula for the smooth eigenfunction
and the $H^1$ function $Z$ gives
\[
 -\int_B\nabla Z\cdot\nabla\psi_B\,dx
 =-\lambda_B\int_B Z\psi_B\,dx
       -\int_{\partial B}Z\,\partial_\nu\psi_B\,dS
 \ge-\lambda_B\int_B Z\psi_B\,dx,
\]
because $\partial_\nu\psi_B<0$.
The mean-value estimate gives
$Z\le mM^{m-1}(u_2-u_1)$, while the reaction term is bounded
below by $-C_1I_B$. Hence
\[
 I_B'(t)\ge-(\lambda_BmM^{m-1}+C_1)I_B(t)
       \quad\text{for almost every }t>0.
\]
Gronwall's inequality on positive time intervals and the
$L^1$ initial trace prove \eqref{phdivgen:weighted-difference-bound}.
\end{proof}

\begin{lemma}\label{phdivgen:positive-compact-sets}
Let $u$ have bounded nonnegative measurable initial data of
compact essential support. Assume
\eqref{phsig:positive-local-error} for some $R_5>0$ and
\[
 \limsup_{t\to\infty}\|u(\cdot,t)\|_\infty>0.
\]
Then every member of $\omega(u)$ is positive throughout
$\mathbb R^n$. For every compact set $K\subset\mathbb R^n$, there
are $C_1>0$ and $T_K>0$ such that
\begin{equation}\label{phdivgen:uniform-positive-compact}
 u(x,t)\ge C_1\quad\text{for }x\in K\text{ and }t\ge T_K.
\end{equation}
\end{lemma}

\begin{proof}
Theorem~\ref{phsig:stationary-limits} gives a nonempty compact
stationary limit set in the uniform norm, with
$\|U\|_\infty\ge a$ for every member. Corollary~\ref{classstat:infinite-positive} makes each of these
functions positive throughout $\mathbb R^n$.
For a nonempty compact $K$, the map
$(U,x)\mapsto U(x)$ is continuous on the compact product
$\omega(u)\times K$. Positivity therefore gives
\[
 C_1=\frac12\min_{U\in\omega(u),\ x\in K}U(x)>0.
\]
The uniform distance convergence
\eqref{phsig:distance-to-omega} yields
\eqref{phdivgen:uniform-positive-compact} for all sufficiently
large times. The assertion for the empty set is immediate.
\end{proof}

\begin{lemma}\label{phdivgen:strict-positive-compact}
Let $u_1,u_2$ have bounded nonnegative measurable initial data
of compact essential support, with
\[
 u_{0,1}\le u_{0,2}\quad\text{almost everywhere},\qquad
 \|u_{0,2}-u_{0,1}\|_{L^1(\mathbb R^n)}>0.
\]
Suppose $u_1$ satisfies the hypotheses of
Lemma~\ref{phdivgen:positive-compact-sets}.
For every compact set $K\subset\mathbb R^n$, there is $T_K>0$
such that
\begin{equation}\label{phdivgen:strict-positive-compact-formula}
 u_2(x,t)>u_1(x,t)
       \quad\text{for }x\in K\text{ and }t\ge T_K.
\end{equation}
\end{lemma}

\begin{proof}
Comparison gives $u_2\ge u_1$. Choose a ball $B_0$ containing
both initial supports in its interior. Its positive Dirichlet
eigenfunction gives $I_{B_0}(0)>0$, so
Lemma~\ref{phdivgen:local-difference-integral} gives
$I_{B_0}(t)>0$ at every finite time.
Choose a larger ball $B_1$ containing $\overline B_0\cup K$
in its interior. By \eqref{phdivgen:uniform-positive-compact},
$u_1$ has a positive lower bound on $\overline B_1$ after
some time $T_1>0$. The positivity of $I_{B_0}(T_1)$ and
positive-time continuity give a point $y\in B_0$ with
$u_2(y,T_1)>u_1(y,T_1)$.

Put $Y_i=u_i^m$ and $Z=Y_2-Y_1$. On every compact time
interval after $T_1$, positive-region regularity gives
\begin{equation}\label{phdivgen:flux-difference}
 Z_t=a_2\Delta Z+(a_2c+r)Z,\qquad
 a_i=mY_i^{(m-1)/m},
\end{equation}
where
\[
 c=\frac{g(Y_2)-g(Y_1)}{Y_2-Y_1},\qquad
 r=\frac{a_2-a_1}{Y_2-Y_1}
             \bigl(\Delta Y_1+g(Y_1)\bigr).
\]
Bounded values are assigned at equality points. The coefficients
are bounded on $\overline B_1$ on each such time interval,
and $a_2$ has a positive lower bound.
The strong maximum principle propagates the strict point at
$y$ throughout $B_1$ for every later time. Taking
$T_K=T_1+1$ proves the assertion.
\end{proof}

\begin{lemma}\label{phdivgen:stationary-separation}
Let $\mathcal K$ be a compact subset of $C_0(\mathbb R^n)$
consisting of nonzero bounded nonnegative weak stationary
functions. There is $C_1>0$ such that
\begin{equation}\label{phdivgen:stationary-distance}
 \|U-V\|_\infty\ge C_1
 \quad\text{whenever }U,V\in\mathcal K,\ U\le V,
                   \text{ and }U\ne V.
\end{equation}
\end{lemma}

\begin{proof}
Suppose there were ordered distinct pairs $U_j,V_j\in\mathcal K$
with $\|U_j-V_j\|_\infty\to0$.
Compactness gives, after a subsequence, uniform convergence of
both functions to one $U\in\mathcal K$.
By Corollary~\ref{classstat:infinite-positive}, all these
stationary functions are positive. Their fluxes belong to
$C^2$ by Lemma~\ref{r5ell:weak-regularity}.
Set $W=U^m$, $Y_{1,j}=U_j^m$ and $Y_{2,j}=V_j^m$.
On every fixed ball, interior Poisson estimates applied to the
difference of the elliptic equations give
\[
 Y_{i,j}\to W\quad\text{in }C^1\text{ on every compact set}.
\]
Indeed, the functions and their reaction terms converge
uniformly on a slightly larger ball, so the interior
$W^{2,p}$ estimate and $p>n$ give this convergence.

Corollary~\ref{r5ell:bistable-decaying-energy} gives
$\nabla W\in L^2(\mathbb R^n)$.
By Lemma~\ref{r5ell:general-interior-eigenvalue}, choose a
ball $B_R$ and $\varphi\in H_0^1(B_R)\cap C^1(\overline B_R)$
with $\|\varphi\|_\infty=1$ such that
\begin{equation}\label{phdivgen:negative-stationary-test}
 \int_{B_R}(|\nabla\varphi|^2-h(W)\varphi^2)\,dx<0.
\end{equation}
Define $c_j$ throughout $\mathbb R^n$ by the formula in
\eqref{phgen:secant-definition} for $Y_{1,j},Y_{2,j}$.
Positivity of the two fluxes makes $c_j$ locally bounded.
Lemma~\ref{phgen:secant-lower-limit}, with weight $\varphi^2$,
gives
\begin{equation}\label{phdivgen:negative-secant-test}
 \limsup_{j\to\infty}
       \int_{B_R}(|\nabla\varphi|^2-c_j\varphi^2)\,dx<0.
\end{equation}
On the other hand, $D_j=Y_{2,j}-Y_{1,j}$ is nonnegative,
nonzero, and satisfies $\Delta D_j+c_jD_j=0$.
Local boundedness of the divided difference and the strong
maximum principle give $D_j>0$ throughout $\mathbb R^n$.
In particular, $D_j$ has a positive minimum on
$\overline B_R$. Testing its equation with
$\varphi^2/D_j\in H_0^1(B_R)$ yields the exact identity
\[
 \int_{B_R}(|\nabla\varphi|^2-c_j\varphi^2)\,dx
   =\int_{B_R}
        \left|\nabla\varphi-\frac{\varphi\nabla D_j}{D_j}\right|^2dx
   \ge0.
\]
This contradicts \eqref{phdivgen:negative-secant-test} and
proves \eqref{phdivgen:stationary-distance}.
\end{proof}

\begin{lemma}\label{phdivgen:asymptotic-separation}
Let $u_1,u_2$ have bounded nonnegative measurable initial data
of compact essential support satisfying
\begin{equation}\label{phdivgen:strict-initial-order}
 u_{0,1}\le u_{0,2}\quad\text{almost everywhere},\qquad
 \|u_{0,2}-u_{0,1}\|_{L^1(\mathbb R^n)}>0.
\end{equation}
Assume that $u_2$ satisfies \eqref{phsig:positive-local-error}
for some $R_5>0$ and that
\begin{equation}\label{phdivgen:lower-nonvanishing}
 \limsup_{t\to\infty}\|u_1(\cdot,t)\|_\infty>0.
\end{equation}
Then
\[
 \limsup_{t\to\infty}
       \|u_2(\cdot,t)-u_1(\cdot,t)\|_\infty>0.
\]
\end{lemma}

\begin{proof}
Suppose, to the contrary, that
\begin{equation}\label{phdivgen:asymptotic-equality}
 \|u_2(\cdot,t)-u_1(\cdot,t)\|_\infty\to0
       \quad\text{as }t\to\infty.
\end{equation}
Scalar comparison and $f<0$ on $(1,\infty)$ give
\[
 \lim_{t\to\infty}\|(u_i(\cdot,t)-1)_+\|_\infty=0
       \quad\text{for }i=1,2.
\]
Since $u_1\le u_2$, the positive local error for $u_2$
therefore also gives a positive local error for $u_1$.
Theorem~\ref{phsig:stationary-limits} applies to both orbits.
Condition~\eqref{phdivgen:lower-nonvanishing} and comparison
make all their stationary limits nonzero.
Lemma~\ref{phdivgen:positive-compact-sets} gives $U(x)>0$ for every $x\in\mathbb R^n$ and every $U\in\omega(u_1)\cup\omega(u_2)$.

Put $\eta=a/2$, $Y_i=u_i^m$, and $Z=Y_2-Y_1$.
For all sufficiently large $t$, define
\[
 A(t)=\max\{Z(x,t):u_1(x,t)\ge\eta\}.
\]
The maximising set is nonempty because every stationary limit
of $u_1$ has maximum at least $a$. The uniform tail bound in
Lemma~\ref{phsig:uniform-tail} places the sets $\{x:u_1(x,t)\ge\eta\}$ in one fixed ball for all sufficiently large $t$. By Lemma~\ref{phdivgen:strict-positive-compact},
$A(t)>0$ at all sufficiently large times, while
\eqref{phdivgen:asymptotic-equality} gives $A(t)\to0$.

Choose $T_j\to\infty$ and put
\[
 M_j=\sup\{Z(x,t):t\ge T_j,\ u_1(x,t)\ge\eta\}>0.
\]
The decay of $A$ confines this supremum to a finite time
interval, and the spatial level sets lie in a fixed compact
ball. Continuity therefore gives maximisers $(x_j,t_j)$,
with $t_j\ge T_j$, such that
\begin{equation}\label{phdivgen:normalisation}
 Z(x_j,t_j)=M_j,\qquad
 Z(x,t_j+s)\le M_j
       \quad\text{if }s\ge0\text{ and }u_1(x,t_j+s)\ge\eta.
\end{equation}
After a subsequence, $x_j\to x_*$ and both translated
solutions converge uniformly on each bounded time strip to
one positive stationary function $U$.
A maximum of $U$ is attained because $U\in C_0$ is positive.
Translate a point of maximum to zero and put $W=U^m$.
Then $U(x_*)\ge\eta$ and $U(0)\ge a>\eta$.

On every fixed ball and bounded translated time interval,
estimates on the positive set give
\begin{equation}\label{phdivgen:positive-translates}
 Y_i(\cdot,t_j+s)\to W\text{ in }C^2,\qquad
 \partial_tY_i(\cdot,t_j+s)\to0.
\end{equation}
Indeed, the uniform positive lower bound on a larger compact
ball makes the equation uniformly parabolic there. Interior
Schauder compactness and the stationary function limit identify
all derivative limits, as in \eqref{pf:positive-core-limits}.

Set $z_j(x,s)=Z(x,t_j+s)/M_j$. Equation
\eqref{phdivgen:flux-difference} gives
\[
 (z_j)_s=a_j\Delta z_j+(a_jc_j+r_j)z_j,
       \qquad a_j=a_{2}(x,t_j+s).
\]
On each compact positive cylinder,
\begin{equation}\label{phdivgen:coefficient-limits}
 a_j\to a_*(x):=mW(x)^{(m-1)/m},\qquad
 r_j\to0,\qquad \partial_sa_j\to0
\end{equation}
uniformly. Define $c_j$ by \eqref{phgen:secant-definition}
with the fixed representative $h$ and the time-translated
fluxes. By \eqref{phgen:exact-secant}, the difference equation holds for the chosen coefficient, including at coincident fluxes.
Lemma~\ref{phgen:secant-lower-limit} gives a common bound for
$c_j$ on each compact cylinder and
\[
 \|(h(W)-c_j(\cdot,s))_+\|_{L^1(B_L)}\to0
\]
uniformly on every bounded time interval.
After a weak-star subsequence on each cylinder,
\begin{equation}\label{phdivgen:potential-lower-limit}
 c_j\rightharpoonup^* c_*,\qquad
 c_*(x,s)\ge h(W(x))\quad\text{almost everywhere},
\end{equation}
by \eqref{phgen:weak-star-lower-bound}.

The stationary energy bounds in
Theorem~\ref{phsig:stationary-limits} give
$\nabla W\in L^2(\mathbb R^n)$.
By Lemma~\ref{r5ell:general-interior-eigenvalue}, there are a ball $B_\ell$, a positive Dirichlet eigenfunction $\varphi$ and $\lambda>0$ satisfying
\begin{equation}\label{phdivgen:interior-eigenfunction}
 \Delta\varphi+h(W)\varphi=\lambda\varphi,
 \qquad \varphi|_{\partial B_\ell}=0,\qquad
 \|\varphi\|_\infty=1.
\end{equation}
Choose $L>\max\{\ell,|x_*|\}$ and a slightly larger ball.
On these fixed balls, the coefficients in
\eqref{phdivgen:coefficient-limits} have common bounds and a
common positive ellipticity constant.
The forward interior Harnack inequality gives
\[
 \sup_{B_L}z_j(\cdot,s)
       \le C_1z_j(0,s+1)\le C_1
       \quad\text{for }-1\le s\le S,
\]
once $j$ is sufficiently large for the fixed $S>0$.
The last inequality follows from \eqref{phdivgen:normalisation},
because $s+1\ge0$ and $U(0)>\eta$.
The constant $C_1$ depends on the fixed balls and coefficient
bounds, so it is independent of $S$.
A second forward Harnack comparison from
$z_j(x_j,0)=1$ gives
\begin{equation}\label{phdivgen:harnack-lower}
 z_j(x,s)\ge C_2>0
       \quad\text{for }x\in B_L\text{ and }1\le s\le2.
\end{equation}

We justify passage to the linear limit in the weak energy
class. Local testing after division by $a_j$ gives uniform
$L^2$ bounds for $\nabla z_j$, using the bound on
$\partial_sa_j$. Moreover,
\[
 \partial_s\left(\frac{z_j}{a_j}\right)
 =\Delta z_j+
   \left(c_j+\frac{r_j}{a_j}
              -\frac{\partial_sa_j}{a_j^2}\right)z_j.
\]
For a fixed smooth spatial cutoff $\zeta$, the functions
$\zeta z_j/a_j$ are bounded in $L^2(H_0^1)$ and their
time derivatives in $L^2(H^{-1})$ on each compact cylinder.
Here the spatial derivatives of $a_j$ are bounded by
\eqref{phdivgen:positive-translates}.
The time-translation estimate and compact embedding in the proof of Theorem~\ref{phstrict:late-equality} give strong $L^2$ compactness. Uniform convergence of $a_j$ gives the same
compactness for $z_j$.
The weak-star convergence of $c_j$ and strong $L^2$
convergence of the locally bounded $z_j$ allow passage to
the product $c_jz_j$ in distributions.
A diagonal subsequence consequently yields a nonnegative
weak solution
\begin{equation}\label{phdivgen:linear-limit}
 z_s=a_*(x)\bigl(\Delta z+c_*(x,s)z\bigr)
       \quad\text{on }\mathbb R^n\times(-1,\infty).
\end{equation}
The upper and positive lower bounds from Harnack's inequality pass to the limit and give
\[
 0\le z\le C_1\text{ on }B_L\times[0,\infty),\qquad
 z\ge C_2\text{ on }B_L\times[1,2].
\]

Choose $s_0\in(1,2)$ for which the lower bound holds as an
$L^2$ trace, and put
$\mu=\lambda\min_{\overline B_\ell}a_*/2>0$.
By \eqref{phdivgen:interior-eigenfunction} and
\eqref{phdivgen:potential-lower-limit},
\[
 C_2e^{\mu(s-s_0)}\varphi(x)
\]
is a subsolution of \eqref{phdivgen:linear-limit} on
$B_\ell\times[s_0,\infty)$, with zero lateral boundary values
and initial value below $z$.
Weak comparison gives $z(x,s)\ge C_2e^{\mu(s-s_0)}\varphi(x)$ for $x\in B_\ell$ and $s\ge s_0$. Since $\mu>0$ and $\varphi>0$ in $B_\ell$, this contradicts $z\le C_1$ on $B_\ell$.
This contradiction proves the asserted positive upper limit
of the uniform distance.
\end{proof}

\begin{theorem}\label{phdivgen:ordered-invasion}
Let $u_1,u_2$ have bounded nonnegative measurable initial data
of compact essential support satisfying
\eqref{phdivgen:strict-initial-order}.
If \eqref{phdivgen:lower-nonvanishing} holds, then
$u_2(\cdot,t)\to1$ locally uniformly as $t\to\infty$.
\end{theorem}

\begin{proof}
Suppose that $u_2$ satisfies
\eqref{phsig:positive-local-error} for some $R_5>0$.
For $0\le\theta\le1$, let $v_\theta$ solve
\eqref{eq:model} with initial value
\[
 v_\theta(x,0)=(1-\theta)u_{0,1}(x)+\theta u_{0,2}(x).
\]
Comparison gives $u_1\le v_\theta\le u_2$.
The lower bound and \eqref{phdivgen:lower-nonvanishing} make
each $v_\theta$ nonvanishing. Scalar comparison above one,
as in the proof of Lemma~\ref{phdivgen:asymptotic-separation},
shows that each $v_\theta$ satisfies a positive local error.
Hence Theorem~\ref{phsig:stationary-limits} applies to $v_\theta$ for every $\theta\in[0,1]$.

Define
\[
 \mathcal K=
 \overline{\bigcup_{0\le\theta\le1}\omega(v_\theta)}^{\,C_0(\mathbb R^n)}.
\]
This is a compact set of nonzero nonnegative decaying weak
stationary functions. The inequality $v_\theta\le u_2$ and
Lemma~\ref{phsig:uniform-tail} give a common spatial tail for
every member of the union. Each stationary function $U$
satisfies $0\le U\le1$. Its flux $W=U^m$ solves
$\Delta W=-g(W)$, so interior Poisson estimates on unit balls
give a common local $C^{1,\alpha}$ bound, for some
$\alpha\in(0,1)$. The constants are independent of the ball
centre and of $U$, because $g$ is bounded on $[0,1]$.
The inequality $|s^{1/m}-t^{1/m}|\le|s-t|^{1/m}$ for
$s,t\ge0$ therefore gives a common spatial H\"older modulus
for $U$. Arzel\`a--Ascoli on bounded balls, followed by the
common tail estimate, gives compactness in $C_0$.
Every member of the union has uniform norm at least $a$; continuity of the uniform norm preserves the lower bound on the closure.
The stationary equation also passes to uniform limits by
integration against compactly supported smooth test functions.
Thus each $U\in\mathcal K$ belongs to $C_0(\R^n)$, satisfies $\Delta U^m+f(U)=0$ in distributions and has $\|U\|_\infty\ge a>0$.

Let $C_1>0$ be given by
Lemma~\ref{phdivgen:stationary-separation} for $\mathcal K$.
Compactness gives a finite cover of $\mathcal K$ by $N$ open
balls of radius $C_1/3$ in the uniform norm.
Choose $N+1$ parameters
$0\le\theta_0<\cdots<\theta_N\le1$.
Extract simultaneous uniform stationary limits
$V_0,\ldots,V_N$ along one sequence of times tending to
infinity. Comparison gives
\[
 V_0\le\cdots\le V_N,\qquad V_i\in\mathcal K.
\]
Two of $V_0,\ldots,V_N$ lie in the same covering ball, so
$\|V_i-V_j\|_\infty<2C_1/3$ for some $i<j$.
By \eqref{phdivgen:stationary-distance}, $V_i=V_j$.

Consider the joint limit set of the ordered pair
$(v_{\theta_i},v_{\theta_j})$:
\[
 \mathcal O=\left\{(U,V):
 \begin{array}{l}
 \text{there are }t_k\to\infty\text{ such that}\\
 (v_{\theta_i}(\cdot,t_k),v_{\theta_j}(\cdot,t_k))
          \to(U,V)\text{ in }C_0\times C_0
 \end{array}\right\}.
\]
Positive-time continuity and precompactness of the two
orbits show that $\mathcal O$ is nonempty, compact and
connected, by the nested-tail argument in the proof of
Theorem~\ref{phsig:stationary-limits}.
Every $(U,V)\in\mathcal O$ satisfies
$U,V\in\mathcal K$ and $U\le V$.
By \eqref{phdivgen:stationary-distance}, the continuous
function $(U,V)\mapsto\|U-V\|_\infty$ takes its values in
$\{0\}\cup[C_1,\infty)$.
Its image is connected and contains zero, because
$(V_i,V_j)\in\mathcal O$ and $V_i=V_j$.
Consequently its image consists only of zero.
Precompactness now gives
\[
 \|v_{\theta_j}(\cdot,t)-v_{\theta_i}(\cdot,t)\|_\infty
       \to0\quad\text{as }t\to\infty.
\]
Their initial difference has integral
$(\theta_j-\theta_i)\|u_{0,2}-u_{0,1}\|_1>0$.
Lemma~\ref{phdivgen:asymptotic-separation} therefore contradicts
this convergence.
This contradiction proves that $u_2(\cdot,t)\to1$ locally
uniformly as $t\to\infty$.
\end{proof}

\begin{theorem}\label{phdivgen:unique-threshold}
Assume \eqref{phsig:phi1}--\eqref{phsig:phi3}.
Then
\begin{equation}\label{phdivgen:sharp-parameter}
 \sigma_-=\sigma_+=:\sigma_*\in(0,\infty].
\end{equation}
The solution vanishes uniformly for $0<\sigma<\sigma_*$
and invades for $\sigma>\sigma_*$.
If $\sigma_*<\infty$, its stationary limit set is nonempty,
compact and connected in the uniform norm, every member is
positive throughout $\mathbb R^n$, and
\eqref{phsig:main-approach} holds at $\sigma=\sigma_*$.
\end{theorem}

\begin{proof}
Theorem~\ref{phsig:main} gives the two parameter intervals
and the intermediate set $\mathcal T$.
If $\sigma_1<\sigma_2$ both belonged to $\mathcal T$, then
\eqref{phsig:phi2} and continuity of the initial functions
would give \eqref{phdivgen:strict-initial-order}.
The lower solution satisfies
\eqref{phdivgen:lower-nonvanishing}, so
Theorem~\ref{phdivgen:ordered-invasion} would put the larger
parameter in the invasion interval. This contradicts its
membership in $\mathcal T$.
Thus $\mathcal T$ contains at most one parameter, and
\eqref{phsig:main-intervals} yields
\eqref{phdivgen:sharp-parameter}, including the infinite endpoint.
At a finite endpoint, Theorem~\ref{phsig:main} and
Lemma~\ref{phdivgen:positive-compact-sets} give all the asserted
stationary-limit properties.
\end{proof}

\begin{corollary}\label{r6rbi:divergent-family}
Let $n\ge2$ and $m>1$, and assume
$f\in\operatorname{Lip}_{\mathrm{loc}}([0,\infty))$,
\eqref{intro:bistable}, \eqref{intro:divergent-integral}, and
\eqref{phsig:phi1}--\eqref{phsig:phi3}.
Suppose that every $\phi_\sigma$ is radial about the origin.
Then $\sigma_-=\sigma_+=:\sigma_*\in(0,\infty]$.
The solution vanishes uniformly for $0<\sigma<\sigma_*$
and invades for $\sigma>\sigma_*$.
At a finite $\sigma_*$, it converges uniformly to one
positive radial stationary function tending to zero at
infinity and strictly decreasing at positive radii.

The same conclusions hold for radial families satisfying
\eqref{phweak:family} and
\[
 \|\phi_{\sigma_2}-\phi_{\sigma_1}\|_{L^1(\mathbb R^n)}>0
       \quad\text{whenever }0<\sigma_1<\sigma_2.
\]
\end{corollary}

\begin{proof}
Theorem~\ref{phdivgen:unique-threshold} gives the common
endpoint and the vanishing and invasion intervals.
A finite endpoint belongs to $\mathcal T$ by
\eqref{phsig:main-intervals}.
Theorem~\ref{r6rbi:convergence} therefore gives uniform
convergence to one nonzero stationary function.
Its positivity and strict radial decrease follow from the
divergent integral assertion of that theorem.

For the weaker family assumptions, Theorem~\ref{phweak:main} identifies the vanishing, transition and invasion intervals.
The strict integral order permits
Theorem~\ref{phdivgen:ordered-invasion} to exclude two
distinct transition parameters.
The same radial convergence theorem then identifies the
unique stationary limit at a finite endpoint.
\end{proof}

\begin{corollary}\label{phdivgen:radial-critical-limits}
Under the hypotheses of Theorem~\ref{phdivgen:unique-threshold},
suppose in addition that $g$ satisfies
\eqref{r5ell:integral-condition}.
If $\sigma_*<\infty$, every member of
$\omega(u_{\sigma_*})$ is radially symmetric about one point,
with strictly decreasing radial profile.
\end{corollary}

\begin{proof}
For the family under consideration, Theorem~\ref{phdivgen:unique-threshold} shows that every stationary limit is positive and tends to zero at infinity. Corollary~\ref{r5ell:integral-bistable}
then gives the stated symmetry.
\end{proof}

\paragraph{Amplitude families.}
For the next corollary, assume the local Lipschitz bistable hypotheses
\eqref{intro:bistable}, with either value of the stationary integral.

For a bounded nonnegative measurable function $\phi$ of compact
essential support with $\|\phi\|_{L^1(\mathbb R^n)}>0$, set
\begin{equation}\label{r6amp:family}
 \phi_\sigma=\sigma\phi\quad\text{for }\sigma>0,
\end{equation}
and let $u_\sigma$ denote the corresponding solution.

\begin{corollary}\label{r6amp:measurable-threshold}
Let $n\ge2$ and $m>1$, and assume
$f\in\operatorname{Lip}_{\mathrm{loc}}([0,\infty))$ and
\eqref{intro:bistable}.
For the family in \eqref{r6amp:family}, there is a unique
$\sigma_*\in(0,\infty]$ such that
\begin{equation}\label{r6amp:intervals}
 \mathcal V=(0,\sigma_*),\qquad
 \mathcal P=(\sigma_*,\infty),\qquad
 \mathcal T=\{\sigma_*\}\cap(0,\infty).
\end{equation}
At a finite $\sigma_*$, the stationary-limit conclusions of
Theorem~\ref{phsig:stationary-limits} hold for $u_{\sigma_*}$.
If $\sigma_*<\infty$ and $\phi$ is radial, there is one nonzero stationary function
$U$ such that
\[
 \|u_{\sigma_*}(\cdot,t)-U\|_\infty\to0
       \quad\text{as }t\to\infty.
\]
The limit $U$ satisfies \eqref{rstat:ground-class}. Its support is compact precisely when
\eqref{intro:finite-integral} holds.
\end{corollary}

\begin{proof}
The family \eqref{r6amp:family} satisfies
\eqref{phweak:family}. Indeed, multiplication by $\sigma$
is continuous in $L^1(\mathbb R^n)$, preserves order and
compact essential support, and tends to zero in $L^1$ as
$\sigma\downarrow0$.
Theorem~\ref{phweak:main} therefore gives the interval
identities \eqref{phsig:main-intervals}.
For every $0<\sigma_1<\sigma_2$,
\begin{equation}\label{r6amp:strict-order}
 \phi_{\sigma_2}-\phi_{\sigma_1}
       =(\sigma_2-\sigma_1)\phi>0
       \quad\text{almost everywhere on }\{\phi>0\}.
\end{equation}

Suppose that two parameters $\sigma_1<\sigma_2$ belong to
$\mathcal T$. First assume \eqref{intro:finite-integral}.
By \eqref{r6amp:strict-order} and
Lemma~\ref{r6common:measurable-strict-order}, the larger
solution is strictly greater wherever the smaller solution
is positive at a positive time.
Theorem~\ref{phsig:stationary-limits} gives a nonzero
stationary limit $U_1$ of the smaller solution.
By Theorem~\ref{classstat:decaying} and
\eqref{classstat:peak}, there is a point $x_1$ with
$U_1(x_1)>b$.
Along times tending to infinity at which the smaller solution
converges uniformly to $U_1$, its value at $x_1$ therefore
exceeds $b/4$.
Theorem~\ref{phstrict:late-equality} gives equality of the
two solutions at these points for all sufficiently large
times, contradicting the strict order.

If \eqref{intro:divergent-integral} holds, then
\[
 \|\phi_{\sigma_2}-\phi_{\sigma_1}\|_1
       =(\sigma_2-\sigma_1)\|\phi\|_1>0.
\]
Theorem~\ref{phdivgen:ordered-invasion} makes the larger
solution invade, again contradicting its membership in
$\mathcal T$.
Thus $\mathcal T$ contains at most one parameter in either
case. The interval identities give
\eqref{r6amp:intervals}, including $\sigma_*=\infty$.

At a finite common endpoint, the same interval identities
place $\sigma_*$ in $\mathcal T$, and Theorem~\ref{phsig:stationary-limits} identifies the stationary limits.
When $\phi$ is radial, Theorem~\ref{r6rbi:convergence}
gives uniform convergence to one nonzero stationary function
and identifies its profile and support as stated.
\end{proof}

\appendix
\section{Vanishing from small supports}\label{sec:small-support}
\begin{theorem}\label{thm:intro:absorption}
Let $m>1$ and $n\ge1$.
Suppose $p\ge p_c$ and \eqref{eq:intro:absorption} holds.
There is a radius $b_*>0$ determined by
$n,m,p,\theta,K,C_{11}$ and $A_0$. Every nonnegative bounded datum
supported in a ball of radius $b_*$ gives
\begin{equation}\label{eq:intro:extinction}
 \lim_{t\to\infty}\|u(\cdot,t)\|_{L^\infty(\R^n)}=0.
\end{equation}
The radius is independent of $\|u_0\|_\infty$.
\end{theorem}
\begin{proof}
Theorems~\ref{abs:main} and \ref{crit:main} prove the assertion above and at the critical exponent, respectively.
\end{proof}

\subsection{Complete vanishing under strong absorption}
\label{abs:section}

For initial data supported in $\overline B_b$, we first bound $\|u(\cdot,t_0)\|_\infty$ and the radius of a ball containing $\supp u(\cdot,t_0)$ by quantities independent of $\|u_0\|_\infty$. A subsequent Barenblatt comparison gives an upper bound on $\|u(\cdot,t_0+1)\|_\infty$ in terms of the height and the support radius at time $t_0$.

Throughout this subsection, $n\ge1$, $m>1$, and $f\in\Lip_{\loc}([0,\infty))$ with $f(0)=0$. We assume that there are
constants $\theta>0$, $K\ge0$, $C_{11}>0$, $A_0>0$, and $p>m$ such that
\begin{equation}\label{abs:reaction}
\begin{aligned}
 f(s)&\le0 &&\text{for }0\le s\le\theta,\\
 f(s)&\le Ks &&\text{for }s\ge0,\\
 f(s)&\le-C_{11}s^p &&\text{for }s\ge A_0.
\end{aligned}
\end{equation}
Condition \eqref{abs:reaction} implies existence of a global bounded energy solution for
every bounded nonnegative compactly supported initial function. Indeed,
the proof of Proposition~\ref{prop:weak:existence} applies with the constant
upper solution $\max\{A_0,\|u_0\|_{L^\infty}\}$ in place of the bound used
there. All comparisons below take place between functions that are bounded
on the time interval under consideration.

\subsubsection{A uniform estimate in terms of height and radius}

We use the notation
\begin{equation}\label{abs:barenblatt-constants}
 \kappa=n(m-1)+2,\qquad
 d_n=\frac{m-1}{2m\kappa},\qquad
 S_K(t)=
 \begin{cases}
 \dfrac{e^{K(m-1)t}-1}{K(m-1)},&K>0,\\[2mm]
 t,&K=0.
 \end{cases}
\end{equation}
The number $d_n$ is the coefficient in the Barenblatt profile
\eqref{eq:bar:profile}.

\begin{lemma}\label{abs:smoothing}
Suppose that $f(s)\le Ks$ for $s\ge0$. Let $A,R>0$, and assume that
\[
 0\le u_0(x)\le A\mathbf1_{\overline B_R}(x)
 \quad\text{for almost every }x\in\R^n.
\]
Put $s_0=d_nR^2/A^{m-1}$. Then, for every $t>0$,
\begin{align}
 \|u(\cdot,t)\|_{L^\infty}
 &\le 2^{1/(m-1)}e^{Kt}A
 \left(\frac{s_0}{S_K(t)+s_0}\right)^{n/\kappa},
 \label{abs:smoothing-exact}\\
 \|u(\cdot,t)\|_{L^\infty}
 &\le 2^{1/(m-1)}d_n^{n/\kappa}
       e^{Kt}S_K(t)^{-n/\kappa}(AR^n)^{2/\kappa}.
 \label{abs:smoothing-mass}
\end{align}
Moreover, the solution has bounded support on every bounded time interval.
\end{lemma}

\begin{proof}
Define
\[
 \lambda=2A^{m-1}s_0^{n(m-1)/\kappa}
\]
and consider the shifted Barenblatt solution
\begin{equation}\label{abs:barenblatt-upper}
 B(x,s)=(s+s_0)^{-n/\kappa}
 \left[\lambda-d_n|x|^2(s+s_0)^{-2/\kappa}\right]_+^{1/(m-1)}.
\end{equation}
At $s=0$ its support is $\overline B_{\sqrt2R}$, and
$B(x,0)=A$ when $|x|=R$. Radial monotonicity therefore gives
$B(\cdot,0)\ge u_0$. The function
\[
 \overline u(x,t)=e^{Kt}B(x,S_K(t))
\]
satisfies
\[
 \overline u_t=\Delta(\overline u^m)+K\overline u
 \ge\Delta(\overline u^m)+f(\overline u).
\]
At the boundary of $\{\overline u(\cdot,t)>0\}$, the normal derivative of $\overline u^m=e^{mKt}B^m(\cdot,S_K(t))$ vanishes by the Barenblatt formula. Thus $\overline u$ is a weak supersolution, and
Lemma~\ref{lem:weak:comparison} gives $u\le\overline u$.

The maximum of \eqref{abs:barenblatt-upper} is attained at the origin.
Substituting the chosen $\lambda$ gives \eqref{abs:smoothing-exact}. Since $S_K(t)>0$, the smoothing estimate also gives
\[
 \begin{split}
 \|u(\cdot,t)\|_{L^\infty}
 &\le 2^{1/(m-1)}e^{Kt}A
       \left(\frac{d_nR^2}{A^{m-1}S_K(t)}\right)^{n/\kappa}\\
 &=2^{1/(m-1)}d_n^{n/\kappa}e^{Kt}S_K(t)^{-n/\kappa}
       (AR^n)^{2/\kappa},
 \end{split}
\]
where we used $\kappa-n(m-1)=2$. Since $u\le\overline u$, \eqref{abs:barenblatt-upper} gives $\supp u(\cdot,t)\subset\overline B_{(\lambda/d_n)^{1/2}(S_K(t)+s_0)^{1/\kappa}}$. The radius on the right is bounded on each bounded time interval.
\end{proof}

\begin{lemma}\label{abs:below-threshold}
Assume that $f(s)\le0$ on $[0,\theta]$. If $u_0$ is bounded,
nonnegative, compactly supported, and $u_0\le\theta$, then
\[
 \|u(\cdot,t)\|_{L^\infty(\R^n)}\to0
 \quad\text{as }t\to\infty.
\]
\end{lemma}

\begin{proof}
Let $z$ solve the pure porous medium equation with initial value $u_0$.
Comparison with the constant $\theta$ gives $0\le z\le\theta$.
Consequently
\[
 z_t-\Delta(z^m)-f(z)=-f(z)\ge0,
\]
so $u\le z$ by Lemma~\ref{lem:weak:comparison}. Choose $R>0$ such
that $\supp u_0\subset\overline B_R$. The construction in
Lemma~\ref{abs:smoothing}, with $K=0$ and $A=\theta$, bounds $z$ by a
shifted Barenblatt solution. By \eqref{abs:smoothing-exact} with $K=0$ and $A=\theta$, $\|z(\cdot,t)\|_\infty\to0$ as $t\to\infty$; the comparison $0\le u\le z$ gives uniform vanishing.
\end{proof}

\subsubsection{Simultaneous bounds on the height and the support}

Set
\begin{equation}\label{abs:pressure-constants}
 a_m=\frac m{m-1},\qquad
 q=\frac{m+p-2}{m-1},\qquad
 \alpha=\frac2{q-2},\qquad
 a=mC_{11}a_m^{-q},\qquad k=(m-1)K.
\end{equation}
Then $q>2$ and
\begin{equation}\label{abs:exponent-identities}
 \frac2\alpha=q-2=\frac{p-m}{m-1},
 \qquad \alpha q=2\alpha+2.
\end{equation}
For $v=a_mu^{m-1}$, define $g(v)=mu^{m-2}f(u)$ when $v>0$ and $g(0)=0$. Substituting $u=(v/a_m)^{1/(m-1)}$ into the upper bounds for $f$ in \eqref{abs:reaction} gives
\begin{equation}\label{abs:pressure-reaction}
 g(v)\le kv\quad\text{ for }v\ge0,\qquad
 g(v)\le-av^q\quad\text{ for }v\ge V_0,\qquad
 V_0=a_mA_0^{m-1}.
\end{equation}

Fix the positive constants
\begin{equation}\label{abs:shell-constants}
\begin{aligned}
 C_1&=(m-1)\alpha(\alpha+1)+\alpha^2,\\
 C_2&=\frac{C_1}{\alpha}\,2^{1+1/\alpha},\\
 C_3&=\left(\frac{2^qC_1}{a}\right)^{1/2},\\
 C_4&=2+\frac{C_2}{a(q-1)C_3^2}
          +\frac{k}{\alpha a(q-1)}.
\end{aligned}
\end{equation}
They depend only on $m,p,C_{11},K$.

\begin{lemma}\label{abs:height-support}
Assume \eqref{abs:reaction}. For $H\ge\max\{1,V_0\}$, set
\begin{equation}\label{abs:height-support-scales}
 b=C_3H^{-1/\alpha},\qquad
 t_H=\frac{H^{1-q}}{a(q-1)}.
\end{equation}
If $u_0$ is bounded, nonnegative, and supported in $\overline B_b$,
then there is a time $t_0\in[0,t_H]$ such that
\begin{equation}\label{abs:height-support-bound}
 u(x,t_0)\le
 \left(\frac H{a_m}\right)^{1/(m-1)}
 \mathbf1_{\overline B_{C_4b}}(x).
\end{equation}
The constants $b,t_H,C_4$ are independent of the height of $u_0$.
\end{lemma}

\begin{proof}
Let $v_0=a_mu_0^{m-1}$ and put
\[
 M=\max\{H,\|v_0\|_{L^\infty}\},\qquad
 h(t)=[M^{1-q}+a(q-1)t]^{-1/(q-1)}.
\]
The time
\begin{equation}\label{abs:stopping-time}
 t_0=\frac{H^{1-q}-M^{1-q}}{a(q-1)}
\end{equation}
belongs to $[0,t_H]$, and $h$ decreases from $M$ to $H$ on
$[0,t_0]$. If $M=H$, then $0\le v_0\le H$ almost everywhere and $\supp u_0\subset\overline B_b\subset\overline B_{C_4b}$. Thus \eqref{abs:height-support-bound} holds with $t_0=0$.
We henceforth assume $M>H$.

Define
\begin{equation}\label{abs:outer-speed}
 c=C_2\frac Hb+\frac{kb}{\alpha}.
\end{equation}
For $r=|x|$ in the annulus $b+ct<r<2b+ct$, write
\[
 z=\frac{r-ct-b}{b}\in(0,1),\qquad
 w(r,t)=H(z^{-\alpha}-1).
\]
We first prove $w_t-(m-1)w\Delta w-|\nabla w|^2-g(w)\ge0$ for $b+ct<r<2b+ct$. Direct
differentiation gives
\[
 w_t=\frac{\alpha Hc}{b}z^{-\alpha-1},\qquad
 w_r=-\frac{\alpha H}{b}z^{-\alpha-1},\qquad
 w_{rr}=\frac{\alpha(\alpha+1)H}{b^2}z^{-\alpha-2}.
\]
Because $w_r<0$, the radial Laplacian satisfies
$\Delta w=w_{rr}+(n-1)w_r/r\le w_{rr}$. Therefore
\begin{equation}\label{abs:shell-residual}
\begin{split}
 w_t-(m-1)w\Delta w-|\nabla w|^2-g(w)
 \ge{}&\frac{\alpha Hc}{b}z^{-\alpha-1}
       -\frac{C_1H^2}{b^2}z^{-2\alpha-2}-g(w).
\end{split}
\end{equation}

If $0<z\le2^{-1/\alpha}$, then
$w\ge H\ge V_0$ and $w\ge(H/2)z^{-\alpha}$. Using
\eqref{abs:exponent-identities} and \eqref{abs:shell-constants}, we find
\[
 -g(w)\ge a2^{-q}H^qz^{-2\alpha-2}
        =\frac{C_1H^2}{b^2}z^{-2\alpha-2}.
\]
For $0<z\le2^{-1/\alpha}$, the last two terms on the right of \eqref{abs:shell-residual} have nonnegative sum. The remaining term $(\alpha Hc/b)z^{-\alpha-1}$ is positive. If $2^{-1/\alpha}\le z<1$, then $0\le w\le H$
and $g(w)\le kH$. After division by
$(\alpha H/b)z^{-\alpha-1}$, nonnegativity follows from
\[
 \begin{split}
 \frac{C_1}{\alpha}\frac Hb z^{-\alpha-1}
       +\frac{kb}{\alpha}z^{\alpha+1}
 &\le \frac{C_1}{\alpha}\frac Hb\,2^{1+1/\alpha}
       +\frac{kb}{\alpha}=c.
 \end{split}
\]
The supersolution inequality holds throughout the positive annulus.

To obtain a finite global comparison function, define
\[
 R_j(t)=b+ct+b[1+h(t)/H]^{-1/\alpha},\qquad
 R_o(t)=2b+ct,
\]
and set
\begin{equation}\label{abs:patched-pressure}
 \overline v(r,t)=
 \begin{cases}
 h(t),&0\le r\le R_j(t),\\
 w(r,t),&R_j(t)<r<R_o(t),\\
 0,&r\ge R_o(t).
 \end{cases}
\end{equation}
The identities $w(R_j(t),t)=h(t)$ and $w(R_o(t),t)=0$ give continuity of $\overline v$ at both interfaces. For $r<R_j(t)$ and $0\le t\le t_0$, $\overline v=h(t)\ge H\ge V_0$ and $\nabla\overline v=0$. Hence $\overline v_t-g(\overline v)=h'-g(h)\ge0$ by $h'=-ah^q$ and \eqref{abs:pressure-reaction}. We next determine the surface contributions to $\overline u_t-\Delta\overline u^m-f(\overline u)$ at $r=R_j(t)$ and $r=R_o(t)$.

Put $\overline u=(\overline v/a_m)^{1/(m-1)}$. In every positive smooth
piece,
\begin{equation}\label{abs:residual-conversion}
\begin{split}
 &\overline v_t-(m-1)\overline v\Delta\overline v
             -|\nabla\overline v|^2-g(\overline v)\\
 &\hspace{20mm}
 =m\overline u^{m-2}
       \bigl(\overline u_t-\Delta(\overline u^m)-f(\overline u)\bigr).
\end{split}
\end{equation}
At $r=R_j(t)$, the inner radial derivative of $\overline u^m$ is zero and the outer radial derivative is negative because $w_r<0$. The surface part of $\Delta(\overline u^m)$ has density $\partial_r(\overline u^m)(R_j(t)+,t)$ with respect to $\mathcal H^{n-1}\lfloor_{\partial B_{R_j(t)}}$. Its contribution to $\overline u_t-\Delta(\overline u^m)-f(\overline u)$ is therefore nonnegative. There is no surface measure in
$\overline u_t$, since $\overline u$ is continuous.

At $r=R_o(t)$, the pressure vanishes linearly, with inner slope
$-\alpha H/b$. Hence $\overline u^m$ vanishes to order
$m/(m-1)>1$, and its outward flux tends to zero. As $r\uparrow R_o(t)$, the spatial second derivatives of $\overline u^m$ and the time derivative of $\overline u$ are $O((R_o(t)-r)^{(2-m)/(m-1)})$. Since $(2-m)/(m-1)>-1$, these derivatives are locally integrable.
The traces $\overline u(R_o(t),t)=0$ and $\partial_r(\overline u^m)(R_o(t)-,t)=0$ eliminate the time and spatial boundary terms at $r=R_o(t)$ in the weak formulation. The speed also satisfies
$c\ge\alpha H/b$, since $C_2>\alpha$. Near the origin $\overline u$ is constant in space. The nonpositive flux jump at $R_j(t)$ and the vanishing flux at $R_o(t)$, together with \eqref{abs:residual-conversion}, show that $\overline u$ is a weak supersolution. On every bounded interval of the construction, $\overline u^m$ and its spatial gradient are square integrable, and $\overline u$ is continuous into $L^1$ by the common support and height bounds. Hence Lemma~\ref{lem:weak:comparison} applies.

At time zero, $\overline v=M\ge v_0$ on $B_b$, and $u_0$ is zero
outside this ball. Comparison gives $u\le\overline u$ on $[0,t_0]$.
Since $h(t_0)=H$,
\[
 \|v(\cdot,t_0)\|_{L^\infty}\le H,
 \qquad \supp u(\cdot,t_0)\subset\overline B_{2b+ct_0}.
\]
The exponent relation \eqref{abs:exponent-identities} yields
\[
 \frac{ct_H}{b}
 =\frac{C_2}{a(q-1)C_3^2}
   +\frac{k}{\alpha a(q-1)}H^{1-q}
 \le C_4-2.
\]
It follows that $2b+ct_0\le C_4b$, proving
\eqref{abs:height-support-bound}.
\end{proof}

\subsubsection{Complete vanishing}

\begin{theorem}\label{abs:main}
Assume \eqref{abs:reaction} and
\begin{equation}\label{abs:supercritical}
 p>m+\frac2n.
\end{equation}
There exists $b_*>0$, depending only on
$n,m,p,\theta,K,C_{11},A_0$, such that every bounded nonnegative initial
function supported in a ball of radius $b_*$ gives a solution satisfying
\[
 \|u(\cdot,t)\|_{L^\infty(\R^n)}\to0
 \quad\text{as }t\to\infty.
\]
The radius $b_*$ is independent of $\|u_0\|_{L^\infty}$.
\end{theorem}

\begin{proof}
Translation invariance allows us to centre the support ball at the
origin. With the constants in \eqref{abs:shell-constants}, let
\[
 \varepsilon=\frac n\alpha-\frac1{m-1}
       =\frac{n(p-m)/2-1}{m-1}>0.
\]
Choose $H\ge\max\{1,V_0\}$, to be fixed below, and put
$b=C_3H^{-1/\alpha}$. Lemma~\ref{abs:height-support} gives a time
$t_0\le t_H$ and the bound
\[
 u(x,t_0)\le A\mathbf1_{\overline B_R}(x),\qquad
 A=(H/a_m)^{1/(m-1)},\qquad R=C_4C_3H^{-1/\alpha}.
\]
The height $A$ and support radius $R$ in the preceding bound satisfy
\begin{equation}\label{abs:small-envelope}
 AR^n=a_m^{-1/(m-1)}(C_4C_3)^nH^{-\varepsilon}.
\end{equation}

Set $S_*=S_K(1)>0$ and define
\[
 C_5=2^{1/(m-1)}d_n^{n/\kappa}e^KS_*^{-n/\kappa},
 \qquad
 C_6=C_5\left[a_m^{-1/(m-1)}(C_4C_3)^n\right]^{2/\kappa}.
\]
Applying \eqref{abs:smoothing-mass} from time $t_0$, at the fixed
positive time increment one, gives
\[
 \|u(\cdot,t_0+1)\|_{L^\infty}
 \le C_5(AR^n)^{2/\kappa}
 =C_6H^{-2\varepsilon/\kappa}.
\]
We may therefore fix
\begin{equation}\label{abs:choice-H}
 H=\max\left\{1,V_0,
        \left(\frac{2C_6}{\theta}\right)^{\kappa/(2\varepsilon)}\right\},
 \qquad b_*=C_3H^{-1/\alpha}.
\end{equation}
For every datum supported in $\overline B_{b_*}$, \eqref{abs:choice-H} gives $\|u(\cdot,t_0+1)\|_\infty\le\theta/2$. Lemma~\ref{abs:smoothing} bounds $\supp u(\cdot,t_0+1)$. Applying Lemma~\ref{abs:below-threshold} with initial function $u(\cdot,t_0+1)$ yields uniform convergence to zero.
\end{proof}

In \eqref{abs:small-envelope}, the exponent
$\varepsilon=[n(p-m)/2-1]/(m-1)$ is positive exactly when
$p>m+2/n$. For $p>m+2/n$, $R=C_4C_3H^{-1/\alpha}\to0$ and $AR^n=a_m^{-1/(m-1)}(C_4C_3)^nH^{-\varepsilon}\to0$ as $H\to\infty$. At $p=m+2/n$, $\varepsilon=0$, so $AR^n$ is independent of $H$. Section~\ref{crit:section} obtains decay
of the mass by integrating a differential inequality.

\subsection{Complete vanishing at the critical exponent}
\label{crit:section}

At $p=m+2/n$, the product $AR^n$ in \eqref{abs:small-envelope} is independent of $H$. We derive a logarithmic upper bound on the mass of a solution with a reaction that dominates $f$ and depends only on the constants in \eqref{abs:reaction}. The resulting height and support bounds at positive times yield H\"older estimates independent of $\|u_0\|_\infty$.

Throughout this subsection, assume \eqref{abs:reaction} and
\begin{equation}\label{crit:exponent}
 p=m+\frac2n.
\end{equation}
Retain $\kappa,d_n,a_m,q,\alpha,a,V_0,C_1,C_2,C_3,C_4$ from
Section~\ref{abs:section}. In particular,
\begin{equation}\label{crit:identities}
 \alpha=n(m-1),\qquad
 p-1=\frac\kappa n,\qquad
 \alpha(q-1)=\kappa.
\end{equation}
Let $\omega_n=|B_1|$, and define
\begin{equation}\label{crit:canonical-reaction}
 L=K+C_{11}A_0^{p-1}>0,\qquad G(s)=Ls-C_{11}s^p\quad\text{ for }s\ge0.
\end{equation}
For $0\le s\le A_0$ we have $G(s)\ge Ks\ge f(s)$, and for
$s\ge A_0$ we have $G(s)\ge-C_{11}s^p\ge f(s)$. Thus
\begin{equation}\label{crit:reaction-order}
 f(s)\le G(s)\le Ls\quad\text{ for }s\ge0.
\end{equation}

\subsubsection{Uniform regularity after the initial height has decreased}

\begin{lemma}\label{crit:canonical-bound}
Let $z$ be the nonnegative bounded weak solution of
\begin{equation}\label{crit:canonical-equation}
 z_t=\Delta z^m+Lz-C_{11}z^p
\end{equation}
with a bounded compactly supported initial function. For $t>0$,
\begin{equation}\label{crit:height-bound}
 \|z(\cdot,t)\|_{L^\infty}
 \le \left[\frac{C_{11}}{L}
                  \left(1-e^{-(p-1)Lt}\right)\right]^{-1/(p-1)}.
\end{equation}
Suppose in addition that, for a fixed $R_*>0$,
\begin{equation}\label{crit:fixed-forcing-support}
 \supp z(\cdot,t)\subset\overline B_{R_*}
 \quad\text{ for }1/4\le t\le2.
\end{equation}
There are $\gamma\in(0,1)$ and $C_7\ge1$, depending only on
$n,m,p,L,C_{11},R_*$, such that
\begin{equation}\label{crit:holder}
 |z(x,1)-z(y,1)|\le C_7|x-y|^\gamma
 \quad\text{ for }x,y\in\R^n,\ |x-y|\le1.
\end{equation}
The constants in \eqref{crit:height-bound} and \eqref{crit:holder} are independent of the initial height; the H\"older estimate uses the additional prescribed support bound $R_*$.
\end{lemma}

\begin{proof}
Existence and comparison follow from the proof of
Proposition~\ref{prop:weak:existence}, using the invariant bound
$\max\{\|z(\cdot,0)\|_\infty,(L/C_{11})^{1/(p-1)}\}$.
For a positive initial maximum $Y_0$, the scalar solution of
$Y'=LY-C_{11}Y^p$ is
\[
 Y(t)=\left[e^{-(p-1)Lt}Y_0^{1-p}
       +\frac{C_{11}}{L}\left(1-e^{-(p-1)Lt}\right)\right]^{-1/(p-1)}.
\]
For $Y_0=\|z(\cdot,0)\|_\infty>0$, comparison gives $0\le z(x,t)\le Y(t)$. Dropping the positive term $e^{-(p-1)Lt}Y_0^{1-p}$ inside the brackets increases the upper bound for $Y(t)$ and gives \eqref{crit:height-bound}. If $z(\cdot,0)=0$ almost everywhere, uniqueness gives $z=0$, which also satisfies \eqref{crit:height-bound}.

In particular, for $t\ge1/4$ the solution is bounded by
\begin{equation}\label{crit:uniform-height}
 Q_*:=\left[\frac{C_{11}}{L}
              \left(1-e^{-(p-1)L/4}\right)\right]^{-1/(p-1)}.
\end{equation}
Define $\widetilde z(x,s)=z(x,s+1/4)$ for $0\le s\le7/4$ and extend it for $s>7/4$ by solving the pure porous medium equation from $\widetilde z(\cdot,7/4)=z(\cdot,2)$. By \eqref{crit:uniform-height} and comparison with $Q_*$, $0\le\widetilde z\le Q_*$, and
\[
 \widetilde z_s-\Delta\widetilde z^m=h(x,s),\qquad
 h(x,s)=G(\widetilde z(x,s))\mathbf1_{(0,7/4)}(s).
\]
The left and right $L^1(\R^n)$ traces of $\widetilde z$ at $s=7/4$ both equal $z(\cdot,2)$. Consequently $\widetilde z_s$ has no distributional jump term at $s=7/4$.
Put $P=4(n+1)$ and $Q=4$. Then
\[
 \frac2Q+\frac nP<1,
 \qquad
 \|h\|_{L^{Q/2}((0,\infty);L^{P/2,\mathrm w}(\R^n))}
 \le\left(\frac74\right)^{2/Q}
       (LQ_*+C_{11}Q_*^p)|B_{R_*}|^{2/P}.
\]
Here $L^{r,\mathrm w}$ denotes weak $L^r$, with the norm
$\sup_E |E|^{-1+1/r}\int_E|h|$ over compact sets of positive
measure, as in the cited theorem.
Indeed, $|h|\le LQ_*+C_{11}Q_*^p$ and $h=0$ outside $\overline B_{R_*}\times(0,7/4)$ up to sets of measure zero, by \eqref{crit:fixed-forcing-support}. With $\|\widetilde z\|_\infty\le Q_*$, the displayed bound for $h$, and zero divergence-form forcing, Mizuno's H\"older theorem \cite[Theorem 1.4]{Mizuno2013} gives a spatial H\"older estimate for $\widetilde z$ after any fixed positive time. Apply the estimate for $s\ge1/2$ at $s=3/4$. Since $\widetilde z(\cdot,3/4)=z(\cdot,1)$, we obtain \eqref{crit:holder}. The constants depend only on $n,m,p,L,C_{11},R_*$ through $Q_*$ and the bound for $h$.
\end{proof}

\begin{lemma}\label{crit:mass-maximum}
Let $z$ satisfy the support assumption of
Lemma~\ref{crit:canonical-bound}. For $\eta>0$, set
\begin{equation}\label{crit:mass-threshold}
 r_\eta=\min\left\{1,
                \left(\frac{\eta}{2C_7}\right)^{1/\gamma}\right\},
 \qquad \mu_\eta=\frac\eta2\,\omega_n r_\eta^n.
\end{equation}
If $\|z(\cdot,1)\|_{L^1}<\mu_\eta$, then
$\|z(\cdot,1)\|_{L^\infty}<\eta$.
\end{lemma}

\begin{proof}
Finite propagation and positive-time continuity imply that
$z(\cdot,1)$ attains its maximum. If its value at a maximum point
$x_*$ were at least $\eta$, \eqref{crit:holder} would give
$z(x,1)\ge\eta/2$ throughout $B_{r_\eta}(x_*)$. Integration over $B_{r_\eta}(x_*)$ gives $\|z(\cdot,1)\|_{L^1}\ge (\eta/2)|B_{r_\eta}|=\mu_\eta$, contradicting $\|z(\cdot,1)\|_{L^1}<\mu_\eta$.
\end{proof}

\subsubsection{The logarithmic decrease of the mass}

Define the positive constants
\begin{equation}\label{crit:envelope-constants}
\begin{aligned}
 A_*&=a_m^{-1/(m-1)}C_3^n,
 &s_*&=d_nC_4^2A_*^{1-m},\\
 \Lambda_*&=2A_*^{m-1}s_*^{n(m-1)/\kappa},
 &E_*&=\max\{s_*,e^{2L(m-1)}\},\\
 C_8&=\left(\frac{\Lambda_*}{d_n}\right)^{1/2}E_*^{1/\kappa},
 &C_9&=\omega_n C_8^n,\\
 C_{10}&=C_{11}C_9^{1-p},
 &b_0&=\min\{1,C_3\max\{1,V_0\}^{-1/\alpha}\}.
\end{aligned}
\end{equation}
All these constants depend only on $n,m,p,K,C_{11},A_0$.

\begin{lemma}\label{crit:logarithmic-mass}
Let $0<b\le b_0$, and let $u_0$ be bounded, nonnegative, and
supported in $\overline B_b$. There is a time
\begin{equation}\label{crit:initial-time}
 0\le t_0\le\frac{b^\kappa}{a(q-1)C_3^\kappa}
\end{equation}
such that the solution $z_b$ of \eqref{crit:canonical-equation} with
initial function
\begin{equation}\label{crit:canonical-data}
 z_b(x,0)=A_*b^{-n}\mathbf1_{\overline B_{C_4b}}(x)
\end{equation}
satisfies
\begin{equation}\label{crit:upper-comparison}
 u(x,t_0+t)\le z_b(x,t)\quad\text{ for }t\ge0.
\end{equation}
For $0\le t\le2$,
\begin{equation}\label{crit:support-bound}
 \supp z_b(\cdot,t)
 \subset\overline B_{C_8(b^\kappa+t)^{1/\kappa}}.
\end{equation}
For $0<t\le2$,
\begin{equation}\label{crit:mass-bound}
 \|z_b(\cdot,t)\|_{L^1}
 \le e^{Lt}
 \left[(p-1)C_{10}\log\left(1+\frac{t}{b^\kappa}\right)
                                                   \right]^{-1/(p-1)}.
\end{equation}
\end{lemma}

\begin{proof}
Set $H=(C_3/b)^\alpha$. The definition of $b_0$ gives
$H\ge\max\{1,V_0\}$. By Lemma~\ref{abs:height-support}, at a time
$t_0\le H^{1-q}/[a(q-1)]$ the solution satisfies
\[
 u(x,t_0)\le(H/a_m)^{1/(m-1)}
                      \mathbf1_{\overline B_{C_4b}}(x).
\]
By \eqref{crit:identities}, $(H/a_m)^{1/(m-1)}=A_*b^{-n}$ and $H^{1-q}/[a(q-1)]=b^\kappa/[a(q-1)C_3^\kappa]$, giving \eqref{crit:initial-time} and the bound by \eqref{crit:canonical-data}.
If $\|a_mu_0^{m-1}\|_\infty\le H$, the bound holds with $t_0=0$. In either case, $u(\cdot,t_0)\le A_*b^{-n}\mathbf1_{\overline B_{C_4b}}=z_b(\cdot,0)$. Since $f(s)\le G(s)$ for $s\ge0$ by \eqref{crit:reaction-order}, comparison gives \eqref{crit:upper-comparison}.

Since $G(s)\le Ls$, the Barenblatt comparison in
Lemma~\ref{abs:smoothing} applies to $z_b$ with height $A_*b^{-n}$,
radius $C_4b$, and linear reaction rate $L$. Its time shift and profile
parameter are
\[
 s_0=\frac{d_n(C_4b)^2}{(A_*b^{-n})^{m-1}}
       =s_*b^\kappa,
 \qquad
 2(A_*b^{-n})^{m-1}s_0^{n(m-1)/\kappa}=\Lambda_*.
\]
In particular, $\Lambda_*$ is independent of $b$. The Barenblatt supersolution from Lemma~\ref{abs:smoothing}, with the preceding parameters, has support radius
\[
 \left(\frac{\Lambda_*}{d_n}\right)^{1/2}
             \bigl(s_*b^\kappa+S_L(t)\bigr)^{1/\kappa},
 \qquad
 S_L(t)=\frac{e^{L(m-1)t}-1}{L(m-1)}.
\]
For $0\le t\le2$,
$S_L(t)\le e^{2L(m-1)}t$. By the definition of $E_*$ in \eqref{crit:envelope-constants}, $s_*b^\kappa+S_L(t)\le E_*(b^\kappa+t)$ for $0\le t\le2$. Substitution into the Barenblatt support radius gives \eqref{crit:support-bound} with $C_8=(\Lambda_*/d_n)^{1/2}E_*^{1/\kappa}$.

Write $M(t)=\int_{\R^n}z_b(x,t)\,dx$. The mass identity gives, for
almost every $t>0$,
\[
 M'(t)=LM(t)-C_{11}\int_{\R^n}z_b(x,t)^p\,dx.
\]
The initial mass is $A_*\omega_nC_4^n>0$. Since $G$ is Lipschitz on the bounded range of $z_b$ and $G(0)=0$, the lower mass estimate \eqref{eq:weak:mass-bounds} gives $M(t)>0$ at every finite time. By H\"older's
inequality and \eqref{crit:support-bound},
\[
 \int_{\R^n}z_b^p\,dx
 \ge\frac{M(t)^p}
 {\bigl[C_9(b^\kappa+t)^{n/\kappa}\bigr]^{p-1}}
 =\frac{C_9^{1-p}M(t)^p}{b^\kappa+t},
\]
where the last equality uses $n(p-1)=\kappa$. Consequently,
\begin{equation}\label{crit:mass-differential}
 M'(t)\le LM(t)-\frac{C_{10}M(t)^p}{b^\kappa+t}
 \qquad\text{for almost every }0<t<2.
\end{equation}
Set $N(t)=e^{-Lt}M(t)$. Then
\[
 N'(t)\le-\frac{C_{10}e^{(p-1)Lt}N(t)^p}{b^\kappa+t}
          \le-\frac{C_{10}N(t)^p}{b^\kappa+t}.
\]
Since $N(t)>0$ and $p>1$, multiplication by $(1-p)N^{-p}<0$ gives $(N^{1-p})'\ge (p-1)C_{10}/(b^\kappa+t)$ for almost every $0<t<2$. Integration from zero to $t$ gives
\[
 N(t)^{1-p}\ge N(0)^{1-p}
       +(p-1)C_{10}\log\left(1+\frac{t}{b^\kappa}\right).
\]
Since $N(0)^{1-p}>0$ and $1-p<0$, we obtain $N(t)\le[(p-1)C_{10}\log(1+t/b^\kappa)]^{-1/(p-1)}$ for $0<t\le2$. Using $M(t)=e^{Lt}N(t)$ gives \eqref{crit:mass-bound}.
\end{proof}

\subsubsection{The endpoint vanishing theorem}

\begin{theorem}\label{crit:main}
Assume \eqref{abs:reaction} with $p=m+2/n$. There exists $b_*>0$,
depending only on $n,m,p,\theta,K,C_{11},A_0$, such that every bounded
nonnegative initial function supported in a ball of radius $b_*$
gives a solution satisfying
\[
 \|u(\cdot,t)\|_{L^\infty(\R^n)}\to0
 \quad\text{as }t\to\infty.
\]
The radius is independent of the height and the symmetry of the datum.
\end{theorem}

\begin{proof}
By translation invariance, centre the support ball at the origin.
For $0<b\le b_0\le1$ and $1/4\le t\le2$, \eqref{crit:support-bound} gives $\supp z_b(\cdot,t)\subset\overline B_{R_*}$ with $R_*=3^{1/\kappa}C_8$, because $b^\kappa+t\le3$.
Fix $\gamma,C_7$ from Lemma~\ref{crit:canonical-bound} with this
$R_*$. Use $\eta=\theta/2$ in \eqref{crit:mass-threshold}, and put
\begin{equation}\label{crit:radius-choice}
 J_*=\frac{(2e^L/\mu_\eta)^{p-1}}{(p-1)C_{10}},
 \qquad
 b_*=\min\{b_0,(e^{J_*}-1)^{-1/\kappa}\}.
\end{equation}
The quantities $J_*$ and $b_*$ depend only on $n,m,p,\theta,K,C_{11},A_0$: the reaction $G$, the radius $R_*$, and the constants $C_7,\gamma$ of \eqref{crit:holder} have this dependence. Lemma~\ref{crit:logarithmic-mass}, with $b=b_*$, gives
a time $t_0$ and an upper solution $z_b$. At time one,
\[
 \|z_b(\cdot,1)\|_{L^1}
 \le e^L\bigl[(p-1)C_{10}\log(1+b_*^{-\kappa})\bigr]^{-1/(p-1)}
 \le\frac{\mu_\eta}{2}<\mu_\eta.
\]
Lemma~\ref{crit:mass-maximum}, applied with $\eta=\theta/2$, gives $\|z_b(\cdot,1)\|_\infty<\theta/2$. In view of \eqref{crit:upper-comparison}, $\|u(\cdot,t_0+1)\|_\infty\le\|z_b(\cdot,1)\|_\infty<\theta/2$. Finite propagation gives compact support of $u(\cdot,t_0+1)$. Since $\|u(\cdot,t_0+1)\|_\infty<\theta$, Lemma~\ref{abs:below-threshold} gives uniform vanishing.
\end{proof}

\begin{corollary}\label{crit:at-or-above}
The conclusion of Theorem~\ref{abs:main} holds under
\eqref{abs:reaction} whenever $p\ge m+2/n$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{abs:main} for $p>m+2/n$ and
Theorem~\ref{crit:main} for $p=m+2/n$.
\end{proof}

\end{document}